\documentclass[11pt]{article}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{longtable,booktabs,array}
\usepackage[margin=2.4cm]{geometry}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}

\ifdefined\annotated\newcommand{\steps}[1]{\hspace*{\fill}{\footnotesize[\,S: \texttt{#1}\,]}}\else\newcommand{\steps}[1]{\ignorespaces}\fi
\usepackage{graphicx}

\ifdefined\annotated\newcommand{\annot}[1]{#1}\else\newcommand{\annot}[1]{}\fi

\newcommand{\FK}{\mathrm{FK}}
\newcommand{\ch}{\mathrm h}
\newcommand{\cv}{\mathrm v}
\newcommand{\jb}{\mathrm b}
\newcommand{\jt}{\mathrm t}
\newcommand{\jl}{\mathrm l}
\newcommand{\jr}{\mathrm r}
\space%
\title{\Large Delocalisation of integer-valued height functions with convex potentials\\ on the triangular and square lattices}
\author{Leon Hostetler\\[2pt]{\normalsize Department of Physics, Indiana University Bloomington}}
\date{Version 3, 29 December 2026}%
\begin{document}
\maketitle
\begin{abstract}
We prove delocalisation of integer-valued height functions on planar lattices, for explicit ranges of even convex potentials $V$: the mean of $|h(x)|$, with $h=0$ outside a finite set $D$, is unbounded in $D$.
On the square lattice the solid-on-solid model $V(k)=b|k|$ is delocalised for $0<b\le\log2$, and with $b_h,b_v>0$ on horizontal and vertical edges whenever $e^{-b_h}+e^{-b_v}\ge1$. For the integer-valued Gaussian field $V(k)=\lambda k^2/2$ there,
the variance at the centre of a box diverges if $0<\lambda\le\log2$, also when $\lambda$ varies from edge to edge; under a local criterion $\lambda$ may exceed $\log2$ in one direction. On the triangular lattice every even convex $V$ with $V(1)>V(0)$ is delocalised if its second differences are at most $\log2$. A fourth theorem treats doubly periodic planar graphs built from triangles and single edges, at most three at a vertex, assuming positive association of the absolute heights.
To our knowledge, explicit ranges in print on the square lattice reached only $b=\frac14\log2$ (Lammers and Ott) and $\lambda=\frac23\log2$ (Aizenman, Harel, Peled and Shapiro).
For the solid-on-solid model and the Gaussian field on the square lattice, with constant $b,\lambda\in(0,\log2]$, there is no shift-invariant Gibbs measure of finite mean, and by a theorem in a preprint of Lammers the variance in square boxes grows at least logarithmically. By a theorem of Aizenman et al.\ the two-point function of the Villain model on the square and hexagonal lattices does not decay exponentially for any $\beta\ge1/\log2$.
By a theorem of van Engelenburg and Lis the two-point function of the XY model with weight $\exp(K\cos(\theta_x-\theta_y))$ on the square lattice is at least $1/(8|x-y|_\infty)$ for every $K\ge K_0=2.0582\ldots$
The work was produced with extensive use of AI systems; Appendix~\ref{sec:howchecked} says how.
\end{abstract}
\space%
\tableofcontents
\section{Introduction}\label{sec:intro}

\subsection{The model and the question}\label{int:sec:model}
A \emph{height function} assigns an integer $h(x)$ to every vertex $x$ of an infinite planar graph; we think of a discrete surface over the graph. Its energy is a
sum over the edges $xy$ of $V(h(x)-h(y))$, where the \emph{potential} $V:\Z\to[0,\infty]$ is even and convex, with $V(0)=0$ and $\sum_ke^{-V(k)}<\infty$. For a finite set $D$ of vertices the
\emph{height law on $D$} is the probability law of the height function that is $0$ off $D$ and has probability proportional to
\[
\prod_{xy}e^{-V(h(x)-h(y))},
\]
the product over the edges with at least one end in $D$. We write $\E_D$ for its mean. If different edges carry different potentials, the factor of the edge $e=xy$ is $e^{-V_e(h(x)-h(y))}$. Two examples have been studied for a long time: the \emph{solid-on-solid model}, $V(k)=b|k|$, and the
\emph{integer-valued Gaussian field}, $V(k)=\lambda k^2/2$.

The question is whether the surface stays near height $0$, where its boundary is held, or wanders off. We call the model \emph{delocalised} if
\[
\sup_D\,\E_D|h(x)|=\infty\qquad\text{for every vertex } x,
\]
the supremum over all finite sets $D$, and \emph{localised} if these means are bounded. A steep potential localises the surface, a flat one is expected to delocalise it, and on
planar lattices the passage from one to the other is the roughening transition. One reason for the interest in delocalisation is duality: in~\cite{vEL23} and~\cite{AHPS} the delocalisation of heights implies slow decay of the correlations of two-dimensional spin models with a continuous symmetry. Two such consequences are drawn in Corollaries~\ref{cons:cor:villain} and~\ref{cons:cor:xy}. The question of this paper is how steep an explicitly given potential may be while delocalisation
can still be proved.

\subsection{The state of knowledge before this paper}\label{int:sec:before}
Fr\"ohlich and Spencer~\cite{FS81} proved delocalisation, with logarithmic growth, for the solid-on-solid model and the integer-valued Gaussian field when the potential is flat enough. Their multiscale method (an exposition is~\cite{KP17})
gives no explicit value of the parameter; the same is true of the recent quantitative theorem of Ott and Schweiger~\cite[Theorem~1.1]{OS25}, which allows an arbitrary tilt. For the solid-on-solid model the statement of Fr\"ohlich and Spencer is \cite[Theorem~7.3 and (7.18)]{FS81}. Ott and Schweiger remark that the proof printed there ``does not actually give the estimate'' of that theorem, and they supply the logarithmic delocalisation of the variances for this model as a by-product of their results \cite[footnote~1 and Remark~4.1]{OS25}.
Without explicit values, delocalisation is also known on periodic planar graphs for the heights dual to spin models at low temperature~\cite[Theorem~5.4]{vELdual}, and for disordered and for some non-convex
interactions~\cite[Theorems~1.6, 1.9 and~1.12]{DEG26}.

Explicit conditions are more recent. Lammers~\cite[Theorem~2.5]{Lam20} treats shift-invariant planar graphs of maximum degree three. If the first step of the potential costs at most
$\log2$, that is $V(\pm1)\le V(0)+\log2$, there is no shift-invariant Gibbs measure. Nothing is asked of the later steps. For other graphs Lammers and Ott~\cite[Theorem~2.5]{LO24} prove the absence of
shift-invariant Gibbs measures when the slopes of the potential are at most $(\log2)/m$, where $m$ is the maximum degree. For the solid-on-solid model this means $0<b\le\frac14\log2$ on the square lattice and
$0<b\le\frac16\log2$ on the triangular lattice; at half of these values they have delocalisation at every slope of the surface~\cite[Theorem~2.6]{LO24}. For a class of
potentials that contains the two examples they show in addition that the absolute values of the heights are positively associated~\cite[Theorem~2.8]{LO24}, and that the absence of
such measures is then equivalent to the divergence of the variance in finite volumes~\cite[Theorem~2.7]{LO24}.

For the integer-valued Gaussian field on the square lattice Aizenman, Harel, Peled and Shapiro~\cite[Theorem~1.2]{AHPS} obtained the range $0<\lambda\le\frac23\log2$, by a comparison with a graph of
degree three to which Lammers' theorem applies. The same theorem says that on every periodic planar graph, the triangular lattice included, the field is delocalised for small $\lambda$; no number is given for the triangular lattice, but their
Theorem~10.1 contains an explicit sufficient condition for periodic planar graphs, which they say can be improved. On the triangular lattice, where the degree is $6$ and their number $r=2\lceil\log_26\rceil$ is $6$, this condition reads $e^{-9\lambda}\ge\frac12$, that is $0<\lambda\le\frac19\log2=0.0770\ldots$; the evaluation is ours.

For heights that change by at most one along each edge of the triangular lattice, with weight $t$ for a change, the answer is known in the range $\frac12\le t^2\le1$: Glazman and Manolescu~\cite[Theorem~1.1]{GM21} proved
delocalisation with logarithmic variance at $t=1$, and Glazman and Lammers~\cite[Theorems~1 and~2]{GL23} in the whole range. The left end $t^2=\frac12$ is conjectured to be
critical~\cite{GHZ25}. See also Glazman, Harel and Zelesko~\cite[Theorem~2]{GHZ25}, who work with the loops that separate the heights. Logarithmic bounds for Lipschitz heights on other lattices are due to
Karrila~\cite[Theorems~1.1 and~6.1]{Kar23}. On the square lattice, for heights that change by at most one along each edge, with weight $t$ for a change, the author's preprint~\cite[Theorem~1.1]{HosG} has a logarithmic lower bound for the variance at the single value $t=1/\phi$, where $\phi=(1+\sqrt5)/2$.

To our knowledge the largest explicit range in print for the solid-on-solid model on the square lattice is $0<b\le\frac14\log2$~\cite[Theorem~2.5]{LO24}. For the integer-valued
Gaussian field on the square lattice we are not aware of a larger explicit value than the $\frac23\log2$ of~\cite{AHPS}. On the triangular lattice we know of no explicit range in print for unbounded potentials other than those that follow from~\cite[Theorem~2.5]{LO24} and from the condition
of~\cite[Theorem~10.1]{AHPS}. For comparison, numerical work puts the roughening point of the solid-on-solid model on the square lattice at $b=0.80608(2)$ and that of the Gaussian field
at $\lambda=1.3306(4)$~\cite{HP97}, whereas $\frac14\log2=0.1732\ldots$ and $\frac23\log2=0.4620\ldots$.

\subsection{The results}\label{int:sec:results}
We prove four theorems. Three are proved directly on the graph in question, and the one on the Gaussian field on the square lattice is deduced from the triangular lattice.

\begin{theorem}[Triangular lattice]\label{thm:intro-tri}
Let $T$ be the triangular lattice: its vertex set is $\Z^2$, and $x$ is adjacent to $x\pm(1,0)$, $x\pm(0,1)$ and $x\pm(1,-1)$. Let $V:\Z\to[0,\infty)$ be even and convex, with $V(0)=0$, $V(1)>0$ and
$\sum_ke^{-V(k)}<\infty$, and suppose that
\[
V(k+1)-2V(k)+V(k-1)\ \le\ \log2\qquad\text{for every } k\ge0 .
\]
For a finite set $D$ of vertices let $\E_D$ be the mean of the law of the height functions $h:\Z^2\to\Z$ with $h=0$ off $D$ and weight $\prod e^{-V(h(x)-h(y))}$, the product over the edges $xy$ of $T$ with at least one end in $D$. Then
\[
\sup_D\,\E_D|h(x)|=\infty\qquad\text{for every vertex } x,
\]
the supremum over all finite sets $D$ of vertices.
\end{theorem}

This is Corollary~\ref{cor:seconddiff}. It covers the solid-on-solid model for $0<b\le\frac12\log2$, the integer-valued Gaussian field for $0<\lambda\le\log2$, and the weights $e^{-V(k)}=I_k(K)/I_0(K)$ for $K\ge2.0582154$, where
the $I_k$ are the modified Bessel functions; the last ones are the weights dual to the XY model on the hexagonal lattice. The condition at $k=0$ says $2V(1)\le\log2$. The hypothesis $V(1)>0$ is kept for simplicity: the more general Theorem~\ref{thm:deloc} does not need it.
Theorem~\ref{thm:deloc} is a more general form, in which $V$ may take the value $\infty$. It covers the uniform law on the height functions that change by at most $M$ along each edge, for every integer $M\ge1$, and it includes the
result of Glazman and Lammers for changes by at most one, without their logarithmic rate. The full list is Proposition~\ref{prop:instances}.

\begin{theorem}[Square lattice]\label{thm:intro-square}
Let the horizontal edges of $\Z^2$ carry the potential $V_h$ and the vertical edges the potential $V_v$. Let each of the two be a function $V:\Z\to[0,\infty)$ that is even and convex, with $V(0)=0$, strictly increasing on $\{0,1,2,\dots\}$, and with
$\sum_ke^{-V(k)}<\infty$. Suppose that
\begin{equation}\label{int:eq:S}
\exp\Bigl(-\sup_{k\ge0}\bigl(V_h(k+1)-V_h(k)\bigr)\Bigr)+\exp\Bigl(-\sup_{k\ge0}\bigl(V_v(k+1)-V_v(k)\bigr)\Bigr)\ \ge\ 1 .
\end{equation}
Then $\sup_D\E_D|h(x)|=\infty$ for every $x\in\Z^2$, where $\E_D$ is the mean of the height law on $D$ and the supremum is over all finite sets $D$. If $V_h=V_v=V$, condition \eqref{int:eq:S} says that $V(k+1)-V(k)\le\log2$ for every $k\ge0$.
\end{theorem}

This is Theorem~\ref{thm:square}. It covers the solid-on-solid model for $0<b\le\log2$, and the anisotropic model with $b_h$ on horizontal and $b_v$ on vertical edges, $b_h,b_v>0$, whenever $e^{-b_h}+e^{-b_v}\ge1$ (Corollary~\ref{cor:sos}); for example $b_h=\log10$ and $b_v=\log\frac{10}9$ are allowed, since $\frac1{10}+\frac9{10}=1$. Like
Theorem~\ref{thm:intro-tri} it makes no hypothesis on correlations. The slopes of a quadratic potential are unbounded, so the Gaussian field needs a statement of its own.

\begin{theorem}[Integer-valued Gaussian field on the square lattice]\label{thm:intro-gauss}
Let $0<\lambda\le\log2$, and let $h$ be the integer-valued Gaussian field on $\Z^2$ with $h=0$ outside the box $[-(n-1),n-1]^2$ and weight $\exp(-\lambda(h(x)-h(y))^2/2)$ on each edge $xy$ of $\Z^2$ that meets the box. Then the variance
of $h(0)$ tends to infinity as $n\to\infty$.
\end{theorem}

This is Theorem~\ref{thm:gauss}. It is deduced from Theorem~\ref{thm:intro-tri}: the triangular lattice is the square lattice with one diagonal added in every unit square, and for Gaussian weights additional edges can only lower the variance, by an inequality of Regev and Stephens-Davidowitz~\cite{RSD17} in the form given in~\cite{AHPS}. The coefficient $\lambda$ may even vary from edge to edge, and in one direction it may then exceed $\log2$ (Corollary~\ref{gau:cor:inhom}). The theorem gives no rate; a logarithmic lower bound follows from it by a theorem of Lammers (Corollary~\ref{cons:cor:log}).

The proof for the square lattice is a variant of a proof for graphs that are cut into small pieces. For such graphs we have the following statement. It needs a hypothesis on
correlations: for every finite $D$ the law of $|h|=(|h(x)|)_{x\in D}$ under the height law on $D$ satisfies
\begin{equation}\label{int:eq:AF}
\E_D\bigl[F(|h|)\,G(|h|)\bigr]\ \ge\ \E_D\bigl[F(|h|)\bigr]\,\E_D\bigl[G(|h|)\bigr]
\end{equation}
for all bounded functions $F$, $G$ that are non-decreasing in each coordinate. We then say that the absolute values are \emph{positively associated}.

\begin{theorem}[Planar graphs with small blocks]\label{thm:intro-blocks}
Let $G$ be a simple, connected, locally finite, infinite graph, drawn in the plane without crossings, with edges drawn as polygonal arcs and every face bounded by a cycle of $G$. Let a group $\Lambda_G$ of translations of the plane, of rank two, map the drawing to itself, with finitely many orbits of
vertices. Let the edges be partitioned, invariantly under $\Lambda_G$, into \emph{triangle blocks} (the three edges of a face bounded by a $3$-cycle) and \emph{edge blocks} (single edges), so that every vertex is in at most three blocks. Let each block $B$ carry on its edges, invariantly under
$\Lambda_G$, one potential $V_B:\Z\to\R$, even and convex, with $V_B(0)=0$, strictly increasing on $\{0,1,2,\dots\}$, and with $\sum_ke^{-V_B(k)}<\infty$, such that
\begin{align*}
&V_B(1)\le\log2 &&\text{if } B \text{ is an edge block},\\
&V_B(k+1)-2V_B(k)+V_B(k-1)\le\log2\quad\text{for all } k\ge0 &&\text{if } B \text{ is a triangle block}.
\end{align*}
Suppose that the absolute values are positively associated in the sense of~\eqref{int:eq:AF}. Then $\sup_D\E_D|h(x)|=\infty$ for every vertex $x$, the supremum over all finite sets $D$ of vertices.

The hypothesis~\eqref{int:eq:AF} is satisfied if for every block $B$ the second difference $V_B(k+1)-2V_B(k)+V_B(k-1)$ is non-increasing on $\{0,1,2,\dots\}$.
\end{theorem}

This is Theorem~\ref{thm:blocks}. Its last sentence is the theorem of Lammers and Ott~\cite[Theorem~2.8]{LO24}. Under its hypotheses the means diverge along every sequence of finite sets that exhausts the graph (Corollary~\ref{grd:cor:blocks}). The triangular lattice is an example, with the up triangles as blocks: each vertex is in three of them. Another one is the kagome lattice, where each vertex is in two triangles (Corollary~\ref{cons:cor:kagome}). Without triangle blocks the graph has maximum degree three, and there Lammers'
theorem~\cite[Theorem~2.5]{Lam20} asks for less; what our theorem adds is in the triangle blocks.

\emph{Consequences.} A finite even convex potential $V$ with $\sum_ke^{-V(k)}<\infty$ is \emph{super-Gaussian} if its second difference $V(k+1)-2V(k)+V(k-1)$ is non-increasing on $\{0,1,2,\dots\}$; the solid-on-solid model and the integer-valued Gaussian field are examples. For super-Gaussian potentials the theorems above have three consequences (Section~\ref{cons:sec}). First, we show that an invariant Gibbs measure $\mu$ of finite mean, that is, with $\E_\mu|h(x)|<\infty$ for all $x$, bounds the finite volumes: averaged over the orbits of vertices, the probability of $\{|h(x)|\ge m\}$ in a finite set with boundary value $0$ is at most that under $\mu$, for every $m\ge1$ (Theorem~\ref{cons:thm:dominate}). So under the conditions of Theorems~\ref{thm:intro-tri}--\ref{thm:intro-blocks} there is no
Gibbs measure of finite mean that is invariant under a group of translations of rank two of the graph with its potentials (Corollary~\ref{cons:cor:gibbs}). With the equivalence of Lammers and Ott~\cite[Theorem~2.7]{LO24} as stated, the condition on the mean can be omitted; Remark~\ref{cons:rem:scope} gives this form and says why we do not rest on it.
On the square and on the triangular lattice Proposition~\ref{cons:prop:general} extends the statement for measures of finite mean to the potentials of Theorems~\ref{thm:square} and~\ref{thm:deloc} that are not super-Gaussian, and we deduce that the average of $\E_{B_N}|h(v)|$ over the sites $v$ of a box $B_N$ tends to infinity (Proposition~\ref{box:prop:average}).
Secondly, by the dichotomy of Lammers~\cite[Theorem~4]{Lam22}, a preprint, on the square lattice with the same super-Gaussian potential on all edges, under the conditions of Theorem~\ref{thm:intro-square} or of Theorem~\ref{thm:intro-gauss}, the variance of $h(0)$ in the box $[-(n-1),n-1]^2$ is at least $c\log n$ for $n\ge8000$, with a universal constant $c>0$ (Corollary~\ref{cons:cor:log}). This statement covers the solid-on-solid model for $0<b\le\log2$ and the Gaussian field for $0<\lambda\le\log2$. For the Gaussian field it extends to coefficients in $(0,\log2]$ that vary from edge to edge, and to the triangular lattice for $0<\lambda\le\frac13\log2$ (Corollary~\ref{cons:cor:loginhom}).
Thirdly, by~\cite[Theorem~1.4]{AHPS}, the ranges for the Gaussian field give slow decay of correlations in the Villain model on the square and on the hexagonal lattice for $\beta\ge1/\log2$ (Corollary~\ref{cons:cor:villain}); on the square lattice the range that follows from~\cite{AHPS} alone is $\beta\ge3/(2\log2)$.
For the XY model with the cosine interaction, weight $\exp(K\cos(\theta_u-\theta_v))$ on each edge, whose dual heights have Bessel weights, Theorem~\ref{thm:deloc} and theorems of van Engelenburg and Lis~\cite{vEL23} give the following for $K\ge2.0582154$ (Corollary~\ref{cons:cor:xy}): on the hexagonal and on the square lattice the two-point function does not decay exponentially, and on the square lattice it is at least $1/(8|x-y|_\infty)$ for all $x\ne y$.

Table~\ref{tab:ranges} compares the ranges with those that we found in print.
\begin{table}[tp]\centering\footnotesize
\caption{Explicit ranges in print, to our knowledge, and in this paper. The conclusions differ in form: those of \cite[Thm.~2.5]{LO24} and \cite[Thm.~2.5]{Lam20} are that there is no shift-invariant Gibbs measure, without a condition on the mean; those of our four theorems are that means or variances in finite volume are unbounded; the last four rows are about spins (Corollaries~\ref{cons:cor:villain} and~\ref{cons:cor:xy}). For potentials with non-increasing second difference the two kinds of statement are related by~\cite[Thm.~2.7]{LO24}. A dagger ($\dagger$) marks the ranges of this paper in which there is, in addition, no shift-invariant Gibbs measure of finite mean, by Corollary~\ref{cons:cor:gibbs}, and none at all if \cite[Thm.~2.7]{LO24} is used as stated (Remark~\ref{cons:rem:scope}). In the rows without a dagger that concern a single height potential on the square or the triangular lattice there is no such measure of finite mean either, by Proposition~\ref{cons:prop:general}. A dash means that we know of no range stated in this form in the works cited; we made no search for it. The parameters $b$, $b_h$, $b_v$, $\lambda$ are positive. Decimal
values of upper ends are rounded down, numbers followed by dots are truncated, and $2.0582154$ is slightly larger than $K_0$ (Corollary~\ref{cons:cor:xy}).}\label{tab:ranges}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.23\textwidth}>{\raggedright\arraybackslash}p{0.10\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}>{\raggedright\arraybackslash}p{0.23\textwidth}@{}}
\toprule
model & lattice & range in print & this paper\\
\midrule
solid-on-solid, $V(k)=b|k|$ & square & $b\le\frac14\log2=0.1732\ldots$ \cite[Thm.~2.5]{LO24} & $b\le\log2=0.6931\ldots$$^{\dagger}$\\\addlinespace[1pt]
anisotropic solid-on-solid & square & $b_h,b_v\le\frac14\log2$ \cite[Thm.~2.5]{LO24} & $e^{-b_h}+e^{-b_v}\ge1$$^{\dagger}$\\\addlinespace[1pt]
convex $V$ with bounded slopes & square & slopes $\le\frac14\log2$ \cite[Thm.~2.5]{LO24} & slopes in $(0,\log2]$; $\dagger$ if $V$ is super-Gaussian\\\addlinespace[1pt]
Gaussian, $V(k)=\lambda k^2/2$ & square & $\lambda\le\frac23\log2=0.4620\ldots$ \cite[Thm.~1.2]{AHPS} & $\lambda\le\log2=0.6931\ldots$$^{\dagger}$\\\addlinespace[1pt]
Gaussian, $\lambda_e$ varying from edge to edge & square & -- (the range $\lambda_e\in(0,\frac23\log2]$ follows from \cite[Thm.~1.2, Cor.~C.4]{AHPS}) & all $\lambda_e\in(0,\log2]$; also some larger ones, such as $\frac43\log2$ on horizontal with $\frac12\log2$ on vertical edges (Cor.~\ref{gau:cor:inhom})\\\addlinespace[3pt]
solid-on-solid & triangular & $b\le\frac16\log2=0.1155\ldots$ \cite[Thm.~2.5]{LO24} & $b\le\frac12\log2=0.3465\ldots$$^{\dagger}$\\\addlinespace[1pt]
Gaussian & triangular & small $\lambda$, no number stated \cite[Thm.~1.2]{AHPS}; the condition of \cite[Thm.~10.1]{AHPS} is $\lambda\le\frac19\log2=0.0770\ldots$ (our evaluation) & $\lambda\le\log2=0.6931\ldots$$^{\dagger}$\\\addlinespace[1pt]
$e^{-V(k)}=I_k(K)/I_0(K)$ & triangular & large $K$ \cite[Thm.~5.4]{vELdual}; the condition of \cite[Thm.~10.1]{AHPS} is $K\ge16.77\ldots$ (our evaluation, $r=6$) & $K\ge2.0582154$\\\addlinespace[1pt]
changes by at most $M$, all of equal weight & triangular & $M=1$, with logarithmic rate \cite{GM21,GL23} & every $M\ge1$, no rate\\\addlinespace[1pt]
changes by at most $1$, weight $t$ & triangular & $\frac12\le t^2\le1$, with logarithmic rate \cite{GL23} & the same range, no rate\\\addlinespace[3pt]
edge blocks only & degree $\le3$ & $V(1)\le\log2$ \cite[Thm.~2.5]{Lam20} & contained in \cite{Lam20} up to the form of the conclusion\\\addlinespace[3pt]
Villain model, slow decay of correlations & square & $\beta\ge3/(2\log2)=2.1640\ldots$ \cite[Thms.~1.2, 1.4]{AHPS} & $\beta\ge1/\log2=1.4426\ldots$, by \cite[Thm.~1.4]{AHPS}\\\addlinespace[1pt]
Villain model, slow decay of correlations & hexagonal & large $\beta$, no number stated \cite[Thms.~1.2, 1.4]{AHPS}; the condition of \cite[Thm.~10.1]{AHPS} is $\beta\ge9/\log2=12.98\ldots$ (our evaluation) & $\beta\ge1/\log2=1.4426\ldots$, by \cite[Thm.~1.4]{AHPS}\\\addlinespace[1pt]
XY model, cosine interaction, slow decay of correlations & square & $K\ge3.2175354$ on the even sublattice \cite[Thm.~3.19]{Q17}; the condition in \cite[proof of Thm.~15]{vEL23} is $K\ge4.1164\ldots$ (our evaluation) & $K\ge2.0582154$, by \cite[Prop.~9, Thm.~1]{vEL23}\\\addlinespace[1pt]
XY model, cosine interaction, slow decay of correlations & hexagonal & large $K$, no number stated \cite[Thm.~15]{vEL23}; the condition of \cite[Thm.~10.1]{AHPS} is $K\ge16.77\ldots$ (our evaluation, $r=6$) & $K\ge2.0582154$, by \cite[Prop.~9]{vEL23}\\
\bottomrule
\end{tabular}
\end{table}

\emph{Reading guide.} A reader interested only in the triangular lattice (Theorem~\ref{thm:intro-tri}) reads Sections~\ref{spi:sec:setting}--\ref{mea:sec}. For the square lattice (Theorem~\ref{thm:intro-square}) one can take Theorem~\ref{thm:measure} and Corollary~\ref{mea:cor:mixing} as statements and read Sections~\ref{blk:sec}, \ref{pla:sec:planar}, \ref{cen:sec} and~\ref{sqr:sec}, with Lemma~\ref{abs:lem:norm}; for super-Gaussian potentials, such as the solid-on-solid model, the construction of Section~\ref{mea:sec} is not needed if Section~\ref{abs:sec} is read in its place (Remark~\ref{sqr:rem:second}). For the graphs with small blocks (Theorem~\ref{thm:intro-blocks}) these are
Sections~\ref{blk:sec}--\ref{abs:sec} and Corollary~\ref{grd:cor:every}, with Lemma~\ref{grd:lem:gradient} on which it rests. A reader interested only in the Gaussian field on the square lattice (Theorem~\ref{thm:intro-gauss}) can take Theorem~\ref{thm:intro-tri} and Theorem~\ref{thm:absassoc} as statements and read Section~\ref{gau:sec}, which is short. The consequences are in Section~\ref{cons:sec}; the statement on the XY model (Section~\ref{cons:ssec:xy}) needs of this paper only Theorem~\ref{thm:deloc} and Proposition~\ref{prop:instances}(iii), taken as statements, and one short argument from the proof of Lemma~\ref{cons:lem:growth}(a). Table~\ref{tab:deps} lists what each statement rests on.

\subsection{What is new, what is not, and how the two halves are related}\label{int:sec:new}
Lammers' theorem is about graphs of degree three. We work on the triangular and on the square lattice themselves. In the first, the second and the fourth theorem the scheme is the one of~\cite{Lam20}. One assumes that the heights are localised, takes an
infinite-volume measure with positive association, builds from the heights a percolation in which a symmetric situation is decided by a fair coin, and obtains a contradiction with the help of a theorem that forbids two complementary infinite clusters.
Lammers explains why his percolation does not reach the two lattices~\cite[Section~4.2]{Lam20}: bond percolation with fair coins is supercritical on the triangular lattice, and on the square lattice the percolation would be, in his words, self-complementary and not
self-dual. We answer the two difficulties as follows.

\emph{On the triangular lattice} (Sections~\ref{spi:sec:setting}--\ref{mea:sec}) the coins are placed on the up triangles. These form a triangular lattice again, and on this lattice a set of sites and its complement play the same role. What differs from~\cite{Lam20} is the rule for the spin of a triangle and an inequality for a single triangle, Lemma~\ref{spi:lem:key}, in which the condition on the second differences appears.

\emph{On graphs with small blocks and on the square lattice} (Sections~\ref{blk:sec}--\ref{sqr:sec}) every block carries a random state that ties some of its vertices together if their heights are at most $0$, and a second one for heights at least $0$. The condition on the potential makes it
possible to realise the two so that they exclude each other. On the square lattice, where a vertex is in four blocks, this alone is not enough, and we compare the state of an edge with the state of the edge that is obtained by a shift through half a diagonal of a unit square.

The two halves meet in three places. The construction of the measure in Section~\ref{mea:sec} serves the triangular and the square lattice alike (Theorem~\ref{thm:measure}, on which it rests, holds for graphs with vertex set $\Z^2$ and edges of finitely many translation classes, planar or not), and it is the reason why Theorems~\ref{thm:intro-tri} and~\ref{thm:intro-square} need no hypothesis on correlations. The
arguments for the uniqueness of infinite clusters are variants of one another. And the proof of Theorem~\ref{thm:intro-gauss} uses both halves: it starts from the triangular lattice, and it uses the association of the absolute values (Theorem~\ref{thm:absassoc}). Otherwise they can be read independently. For the potentials on the triangular lattice to which both apply, Theorem~\ref{thm:intro-blocks}
gives a second proof of delocalisation.

The following is not ours. The theorems on non-coexistence are due to Sheffield~\cite[Theorem~9.3.1]{She05} and to Duminil-Copin, Raoufi and Tassion~\cite[Theorem~1.5]{DRT17}. The extremality of the measure is obtained by Sheffield's cluster swapping~\cite{She05}; we write the argument out, together with the construction of the measure, for heights of finite mean and for the graphs and potentials
that we need. For convex nearest-neighbour potentials on $\Z^2$ Sheffield had proved that for every admissible slope there is a unique minimal gradient phase~\cite[Theorem~9.1.1]{She05}. The association of the absolute values is the theorem of Lammers and Ott~\cite[Theorem~2.8]{LO24}. The monotonicity of the integer-valued Gaussian field in its coefficients, by which we pass from the triangular to the square lattice, is due to Regev and Stephens-Davidowitz~\cite{RSD17} and, in the form used, to~\cite{AHPS}. For heights that change by at most one the result is due to Glazman
and Lammers~\cite{GL23}, and its two end points to~\cite{DGPS21} and~\cite{GM21}.

\subsection{What is not claimed}\label{int:sec:notclaimed}
\begin{itemize}
\item \emph{Transition points.} We do not locate any transition and prove no two-sided power law, for heights or for spins; for the Villain model and the XY model we have only the lower bounds of Corollaries~\ref{cons:cor:villain} and~\ref{cons:cor:xy}, and for the transition point of the XY model on the square lattice only the upper bound $2.0582154$ on the inverse temperature that the latter contains. We do not say that the constant $\log2$ is optimal, or that $2.0582154$ is near the transition of the XY model, which numerical work puts near $1.12$ on the square lattice~\cite{CPRV96} (Section~\ref{sec:numerics}).
\item \emph{Rates.} Theorem~\ref{thm:intro-gauss} says that a variance diverges, and the other theorems that a mean is unbounded. The theorems themselves give no rate. Apart from the Bessel weights named below, a logarithmic lower bound is claimed only in Corollary~\ref{cons:cor:log}, on the square lattice for a super-Gaussian potential that is the same on all edges, and in Corollary~\ref{cons:cor:loginhom}, for Gaussian fields with coefficients that may vary, in $(0,\log2]$ on the square lattice and in $(0,\frac13\log2]$ on the triangular lattice, or under the weaker condition~\eqref{cons:eq:corner}. For the Bessel weights on the square lattice with one parameter $K\ge2.0582154$ on all edges such a bound is noted after Proposition~\ref{cons:prop:besselsquare}. We claim no other rate: none for other potentials that are not super-Gaussian, for different horizontal and vertical potentials that are not quadratic, for other potentials or other coefficients on the triangular lattice, for a coefficient above $\log2$ on the square lattice, or for the other graphs of Theorem~\ref{thm:intro-blocks}. An upper bound on the variance is given for Gaussian fields only (Proposition~\ref{cons:prop:upper}).
\item \emph{Gibbs measures.} Our four theorems are about finite volumes. Corollary~\ref{cons:cor:gibbs} excludes shift-invariant Gibbs measures for super-Gaussian potentials, and only those of finite mean.
Proposition~\ref{cons:prop:general} does the same for the other potentials of Theorems~\ref{thm:square} and~\ref{thm:deloc}.
For measures of infinite mean we have no proof of our own; for super-Gaussian potentials the theorem of Lammers and Ott~\cite[Theorem~2.7]{LO24}, as stated, excludes them too, and Remark~\ref{cons:rem:scope} says why we do not rest on it. About Gibbs measures that are not shift-invariant we say nothing.
\item \emph{Sequences of domains.} Theorems~\ref{thm:intro-tri} and~\ref{thm:intro-square} are about the supremum over all finite sets $D$. For their potentials we show in addition that the average of $\E_{B_N}|h(v)|$ over the sites $v$ of the box $B_N$ tends to infinity, and that the means diverge along some increasing sequence of squares that exhausts the lattice (Proposition~\ref{box:prop:average}). For the centre of a box, and for every sequence that exhausts the graph, we state divergence only if the absolute values are positively associated: under the hypotheses of Theorem~\ref{thm:intro-blocks} (Corollary~\ref{grd:cor:blocks}) and for super-Gaussian potentials (Corollary~\ref{cons:cor:gibbs}). Theorem~\ref{thm:intro-gauss} is about boxes.
\item \emph{Lammers' conjecture.} Lammers~\cite[Section~4.2]{Lam20} conjectures the square-lattice statement under a condition on the first slope only, with the conclusion that there is no shift-invariant Gibbs measure. Our hypothesis bounds all slopes, and we do not prove the conjecture in general. Corollary~\ref{cons:cor:gibbs}(a) contains it for the solid-on-solid model and measures of finite mean, in the full range $0<b\le\log2$ of the conjecture, and case~(b) gives its conclusion for the Gaussian field with $0<\lambda\le\log2$, again for measures of finite mean; with \cite[Theorem~2.7]{LO24} as stated both hold for all shift-invariant Gibbs measures (Remark~\ref{cons:rem:scope}). But the conjecture includes the Gaussian field up to $\lambda=2\log2=1.3862\ldots$, which is above the numerical estimate $1.3306(4)$
of the roughening point \cite{HP97}; this does not disprove it (Remark~\ref{cons:rem:gibbs}).
\item \emph{Unbounded slopes on the square lattice.} Theorem~\ref{thm:intro-square} says nothing about the Gaussian weights or the Bessel weights $I_k(K)/I_0(K)$, whose slopes are unbounded. For the Bessel weights on the square lattice Proposition~\ref{cons:prop:besselsquare} gives divergence of the variance for $K\ge2.0582154$, and we claim nothing for smaller $K$. For the Gaussian field on the square lattice with equal coefficients nothing is said about delocalisation when $\lambda>\log2$; if the coefficients differ, one of them may exceed $\log2$, but only within the condition of Corollary~\ref{gau:cor:inhom}(b).
\item \emph{The hypothesis on correlations.} Theorem~\ref{thm:intro-blocks} is stated under~\eqref{int:eq:AF}, and this hypothesis does not follow from convexity and the bound on the slopes. The following example is on the square lattice, a graph to which Theorem~\ref{thm:intro-blocks} does not apply. For $D$ consisting of two neighbouring sites of the square lattice and the weights $e^{-V(0)}=1$, $e^{-V(k)}=\frac9{10}2^{-(|k|-1)}$ for $k\ne0$, for which all slopes are at most $\log2$, the events $\{|h(x)|\ge1\}$ and
$\{|h(y)|\ge1\}$ have the covariance $-0.00235\ldots$ (Remark~\ref{sqr:rem:affails}). This is a failure of the hypothesis and not of delocalisation: Theorem~\ref{thm:intro-square} covers this potential. Explicit ranges without the hypothesis were known before, for slopes at most $\frac14\log2$ on the square lattice~\cite[Theorem~2.5]{LO24}.
\item \emph{Edge blocks only.} In this case Theorem~\ref{thm:intro-blocks} is contained in~\cite[Theorem~2.5]{Lam20} up to the form of the conclusion. On the honeycomb lattice, for potentials invariant under $\Z^2$, the conclusion in finite volume is \cite[Theorem~C.1]{Q17}, proved there by writing out Lammers' argument. Lammers needs neither positive association nor strict increase, and he concludes that no shift-invariant Gibbs measure exists.
\item \emph{Spin models.} The only statements on spin models are Corollaries~\ref{cons:cor:villain} and~\ref{cons:cor:xy}. For the Villain model on the square and on the hexagonal lattice at $\beta\ge1/\log2$ the sums of the two-point function over spheres are at least $1$. The step from heights to spins is a theorem of Aizenman, Harel, Peled and Shapiro~\cite[Theorem~1.4]{AHPS}. For the XY model with the cosine interaction the same holds at $K\ge2.0582154$, and on the square lattice there is in addition a lower bound for every pair of points; here the step from heights to spins and the dichotomy on the square lattice are theorems of van Engelenburg and Lis~\cite{vEL23}. We claim no lower bound for every pair of points for the Villain model or on the hexagonal lattice, no value of a decay exponent, and no bound for one beyond what these inequalities contain, and we prove nothing about clock models.
\item \emph{Novelty.} What we say about the ranges in print is said to our knowledge, on the basis of literature searches that have limits (Appendix~\ref{sec:howchecked}). For the XY model with the cosine interaction we have not found, in the works cited or searched, a smaller explicit value than $2.0582154$ from which on slow decay is shown on the square or on the hexagonal lattice. For Theorem~\ref{cons:thm:dominate}, Lemma~\ref{cons:lem:moments}, Proposition~\ref{cons:prop:general}, the bound on height differences (Lemma~\ref{grd:lem:gradient}), the averages over boxes (Proposition~\ref{box:prop:average}) and the kagome lattice (Corollary~\ref{cons:cor:kagome}) no search was made, and we claim no novelty.
\end{itemize}

\subsection{What remains, and where this could lead}\label{int:sec:after}
For super-Gaussian potentials on the square lattice, the same on all edges, Lammers' dichotomy~\cite[Theorem~4]{Lam22} says that a delocalised model has at least logarithmic variance, and Corollary~\ref{cons:cor:log} applies it to the delocalisation proved here. The natural next step is a rate where that theorem is not available: for potentials that are not super-Gaussian, for different potentials on horizontal and vertical edges other than quadratic ones, and for the triangular lattice, where a logarithmic
lower bound is known for heights that change by at most one~\cite{GM21,GL23} and, by Corollary~\ref{cons:cor:loginhom}, for the Gaussian field with $0<\lambda\le\frac13\log2$. The constant $\log2$ is where the present argument stops. In general it is not where the transition is believed to be (heights that change by at most one are the exception): for the solid-on-solid model on the square lattice it is at $0.86$ of the numerical roughening point, and for the Gaussian field at $0.52$. For the graphs of
Theorem~\ref{thm:intro-blocks} positive association of the absolute values is still a hypothesis. Section~\ref{sec:conclusion} returns to these points.
\space%
\section{Overview of the proofs}\label{sec:overview}

This section describes the proofs without proving anything. A reader who stops at its end should be able to say what was done and why.

\paragraph{How to read this paper.} The paper can be read at three depths. The introduction and this section give the results, the architecture of the proofs (Figure~\ref{fig:proof}) and the reasons for their shape.
Sections~\ref{spi:sec:setting}--\ref{gau:sec} give each argument with its idea and most of the proofs. Appendices~\ref{spi:app:spins}--\ref{pla:app:planar} contain the remaining proofs, and Appendix~\ref{pla:app:self} a second proof of non-coexistence on the graphs with small blocks and on the square lattice, which does not use the printed theorem. A reader interested in the triangular lattice alone needs Sections~\ref{spi:sec:setting}--\ref{mea:sec}. A reader interested in the
square lattice alone can start with Theorem~\ref{thm:measure} and Corollary~\ref{mea:cor:mixing}, taken as statements, and go on to Sections~\ref{blk:sec}, \ref{pla:sec:planar}, \ref{cen:sec} and~\ref{sqr:sec}, with Lemma~\ref{abs:lem:norm} from Section~\ref{abs:sec}. Section~\ref{cons:sec} draws three consequences for super-Gaussian potentials: there is no invariant Gibbs measure of finite mean, which is proved there; on the square lattice the variance grows at least logarithmically, by a theorem of Lammers; and correlations decay slowly in the Villain model, by a theorem of Aizenman, Harel, Peled and Shapiro. It also contains a statement of this kind on the XY model with the cosine interaction, by theorems of van Engelenburg and Lis. Section~\ref{sec:literature} compares the results with the printed ones and lists what each statement rests on. Table~\ref{tab:notation}
at the end of this section collects the notation that recurs.

\subsection{The common scheme}\label{ovw:sec:scheme}
The proofs on the triangular lattice, on graphs with small blocks and on the square lattice are by contradiction; the Gaussian field on the square lattice is treated by a comparison (Section~\ref{ovw:sec:gauss}). Suppose that the heights are localised, so that $\E_D|h(x)|$ is bounded in $D$. Three things then happen.

\emph{A measure in infinite volume.} The bounds allow one to construct a random height function on the whole lattice whose law is invariant under translations, satisfies the equilibrium (Gibbs) condition, and has positive association: two events that are both favoured by larger heights are positively correlated.

\emph{A percolation.} From this height function one builds two complementary random sets, one that marks where the surface is low and one that marks where it is not. The sets are monotone in the heights, so that they inherit the positive association.

\emph{A theorem of the plane.} In the plane two complementary infinite connected sets get in each other's way. If their law is translation-invariant and associated, they cannot both exist. This is the theorem on non-coexistence of Sheffield~\cite{She05} and of Duminil-Copin, Raoufi and Tassion~\cite{DRT17}.

What remains is to show that localised heights would produce both infinite sets, or would lead to another contradiction if they do not. This is the step in which the potential matters.

\begin{figure}[p]\centering
\includegraphics[width=0.87\textwidth]{fig_proof.pdf}
\caption{The proofs of the four theorems and of their consequences. Each box is a statement and each arrow means ``is used for''. Left column: the triangular lattice (Sections~\ref{spi:sec:setting}--\ref{mea:sec}). Right column: small blocks and the square lattice (Sections~\ref{blk:sec}--\ref{sqr:sec}). The frames in brown are results of other authors that enter the proofs; the frames in blue
are the four theorems and the consequences. The construction of the measure on the left also serves the square lattice. In the right column uniqueness and non-coexistence are used twice: for the statement that both kinds percolate, and for the final contradiction. At the bottom: the consequences for super-Gaussian potentials (Section~\ref{cons:sec}), with the comparison of Theorem~\ref{cons:thm:dominate}, which also uses the association of the absolute values; the lines from Theorems~\ref{thm:intro-square} and~\ref{thm:intro-blocks} run together. The statement on the XY model (Corollary~\ref{cons:cor:xy}) is not drawn.}\label{fig:proof}
\end{figure}

\subsection{Why the constant is \texorpdfstring{$\log2$}{log 2}}\label{ovw:sec:log2}
There is always one situation that is exactly balanced, and it has to be decided by a fair coin. The coin costs a factor $\frac12$, and the potential must be flat enough to pay for it.

On a triangle the balanced situation is that of the heights $-k,0,k$. If nothing distinguishes up from down, such a triangle is called ``up'' with probability $\frac12$. When the middle height $0$ is replaced by $1$, the weight changes by the factor $e^{-(V(k+1)-2V(k)+V(k-1))}$ (for $k\ge1$),
and this factor must not fall below $\frac12$. That is how the \emph{second} differences enter on the triangular lattice.

On the square lattice the balanced situation is a vertex $v$ of height $0$ with a neighbour of height $p\ge0$ on one side and a neighbour of height $-p'\le0$ on the other. The two edges at $v$ want to be open for the ``high'' and for the ``low'' percolation, with the probabilities $1-e^{-(V(p+1)-V(p))}$ and $1-e^{-(V(p'+1)-V(p'))}$. They must not both be open.
This can be arranged if the two probabilities add up to at most $1$, and for that it suffices that every slope is at most $\log2$. That is how the \emph{slopes} enter on the square lattice.

\paragraph{One case in numbers.} Take the solid-on-solid model on the square lattice at the end of the range, $V(k)=k\log2$ for $k\ge0$, so that the weight of an edge is $2^{-|h(x)-h(y)|}$. All slopes are $\log2$. Each of the two edges at $v$ is open with probability $1-\frac12=\frac12$, whatever $p$ and $p'$ are. The sum is exactly $1$, and one fair coin decides which of
the two is open. For a slightly steeper potential, with $e^{-b}=0.49$, each probability is $0.51$, the sum is $1.02$, and the two events cannot be kept apart.
On the triangular lattice the same model reaches the end of the range at $b=\frac12\log2$. There the balanced triangle with three heights $0$ has to be compared with the triangle with heights $0,0,1$, whose weight is $e^{-2b}$, and this is $\frac12$.

\subsection{The triangular lattice (left column of Figure~\ref{fig:proof})}\label{ovw:sec:tri}
\emph{The measure.} Averaging the finite-volume laws over translations and passing to a limit gives an invariant Gibbs measure of finite mean that minimises the free energy per site; one of its ergodic components is such a minimiser too. Positive association does not survive such averages by itself. It does hold if the measure is extremal, that is, not a mixture of different Gibbs measures. To see that this component is extremal one takes two
independent copies and exchanges them on large random regions where the exchange costs nothing; this is Sheffield's cluster swapping (Theorem~\ref{thm:measure}). The resulting measure has a mean height $m$. The rest of the proof shows that no real number can be equal to $m$ (Proposition~\ref{ncx:prop:nogood}).

\emph{Spins.} Every up triangle receives a spin: $+1$ if the middle one of its three heights is positive, $-1$ if it is negative; if it is $0$ the sign of the sum decides, and if the sum is $0$ as well a fair coin decides.

\emph{An exploration.} Suppose that the triangles of spin $-1$ have no infinite cluster. One reveals the heights from far away, passing only through triangles of spin $-1$. In a large ball the exploration dies out before it reaches the origin, with probability close to $1$. At its end the origin lies in a hidden region, and all that is known about the boundary of this region pushes the
heights upwards. An inequality for a single triangle, Lemma~\ref{spi:lem:key}, makes this precise, and it uses the condition on the second differences. The conclusion is $m\ge\frac12$ (Proposition~\ref{prop:halfmean}). In the same way $m\le-\frac12$ if the triangles of spin $+1$ have no infinite cluster.

\emph{Only one sign percolates.} The up triangles form a triangular lattice again. By the theorem on non-coexistence the two signs cannot both have an infinite cluster (Proposition~\ref{prop:noncoex}). The hypothesis of that theorem that needs work is the uniqueness of the infinite clusters. So $|m|\ge\frac12$. The same holds for the heights
$h-k$, for every integer $k$, and this excludes every $m$ that is not halfway between two integers.

\emph{Half-integers.} They are excluded by the same reasoning, applied to the sets $\{h\ge k+1\}$ and $\{h\le k\}$ in the place of the spins (Proposition~\ref{prop:meaninterval}). No value of $m$ is left, and the heights are delocalised (Theorem~\ref{thm:deloc}).

\subsection{Small blocks and the square lattice (right column of Figure~\ref{fig:proof})}\label{ovw:sec:blocks}
\emph{States of blocks.} Here the edges of the graph are grouped into blocks, triangles or single edges. Given the heights, every block takes a random \emph{lower state}: it ties together some of its vertices of height at most $0$. An \emph{upper state} does the same for heights at least $0$. The laws are chosen such that, once the distances of the heights from $\frac12$ and the ties on both sides of $\frac12$ are given, the sides on which the heights lie are independent fair coins, one for each finite
set of vertices that are tied together, as in the random-cluster representation of the Ising model (Lemma~\ref{cen:lem:fair}).

\emph{The measure.} For the square lattice the measure is again that of the first half (Lemma~\ref{sqr:lem:measure}). For general graphs with several orbits of vertices that construction is not made. If the absolute values of the heights are positively associated, there is another one: the absolute values have a limit as the domain grows,
and the signs are put back by coins, except that an infinite cluster, if there is one, receives the sign $+$ (Proposition~\ref{prop:mixgood}).

\emph{Both kinds percolate.} After a vertical shift by an integer, the measure is symmetric under $h\mapsto-h$ (Lemma~\ref{cen:lem:centre}). In this position the low vertices and the high vertices, as tied by the states, both have an infinite cluster (Proposition~\ref{prop:bothkinds}). Here uniqueness and non-coexistence of infinite clusters are used a first time.

\emph{They are kept apart.} The condition on the potentials allows the two states of a block to be realised so that at most one of them is present (Lemma~\ref{cen:lem:coupling}). The infinite cluster of the upper states then runs through the part of the plane that the lower states leave free. At a vertex of height $0$ it has to get past the lower states, and here it matters that there
are at most three blocks at a vertex: if two of them carry the infinite cluster of the upper states, a single third block cannot separate them (Lemma~\ref{cen:lem:free}).

\emph{The contradiction.} So the region covered by the lower states and the free region both have an infinite cluster, and each has only one (Proposition~\ref{prop:onecluster}). The theorem on non-coexistence, applied to the graph of vertices, edges and faces, which is a triangulation, forbids this (Proposition~\ref{prop:nopair}). This gives an unbounded mean at one vertex. As the mean absolute height difference on an edge is bounded uniformly in the finite set (Lemma~\ref{grd:lem:gradient}), the means are unbounded at every vertex. This proves Theorem~\ref{thm:blocks}.

\emph{The square lattice.} Four edges meet at every vertex, and the step with the third block fails. The way out is to compare the upper state of an edge with the lower state of \emph{another} edge, the one obtained by a shift through half a diagonal of a unit square. The shifted edge is perpendicular to the first one, has one end in common with it, and separates two faces. An infinite cluster of
upper edges, moved by half a diagonal, becomes a chain of faces that the free region connects (Lemmas~\ref{sqr:lem:shift}--\ref{sqr:lem:free}). The two edges see different heights at their other ends, and therefore all slopes of the potential have to be bounded. This proves Theorem~\ref{thm:square}.

\subsection{The Gaussian field on the square lattice}\label{ovw:sec:gauss}
For the quadratic potential the slopes are unbounded and the second difference is the constant $\lambda$. So the triangular lattice is the right place for it, and Theorem~\ref{thm:gauss} is obtained by a comparison of the two lattices. The triangular lattice is the square lattice with one diagonal added in every unit square. For Gaussian weights additional edges can only lower the variance (Lemma~\ref{gau:lem:compare}), by the inequality of Regev and Stephens-Davidowitz~\cite{RSD17} in the form given in~\cite{AHPS}. So the variance on $\Z^2$ is at least that on the triangular lattice. Delocalisation there speaks of a supremum over all finite sets; that it holds along the boxes follows from the
positive association of the absolute values (Lemma~\ref{gau:lem:boxes} and Theorem~\ref{thm:absassoc}).

\subsection{Why this route}\label{ovw:sec:why}
Three other ways to delocalisation should be compared with this one. The multiscale method of Fr\"ohlich and Spencer~\cite{FS81} gives more precise information, but its constants are not evaluated. The comparison with graphs of degree three, by which~\cite{AHPS} extend Lammers' theorem, gives explicit values, but each change of the graph
costs part of the parameter: on the square lattice the coupling of the Gaussian field is multiplied by $3$ before Lammers' bound $2\log2$ is applied. The argument of Lammers and Ott~\cite[Theorem~2.5]{LO24} works on the graph itself, but it asks for slopes of at most $(\log2)/m$, where $m$ is the maximum degree. Working on the lattice itself avoids this cost. The price is that the percolation has to be adapted to each lattice, and that the condition on the potential concerns all heights and not only the first step.

\paragraph{Letters with more than one meaning.} Table~\ref{tab:notation} collects the notation that recurs. The letter $L_n$ always denotes a ball in the graph distance, and $B_N$, $B_R$ denote squares; $B$ without a subscript is usually a block from Section~\ref{blk:sec} on; in statements about two events $A$, $B$ it is an event. A few letters have a local meaning, which is fixed where they are introduced. The letter $m$ is the mean height in Sections~\ref{spi:sec:setting}--\ref{ncx:sec:reflection}, the number of classes of edges in
Section~\ref{mea:sec}, an integer level in Section~\ref{cen:sec}, and the maximum degree where the theorem of Lammers and Ott is quoted. The letter $\kappa$ is the range of the edges in Sections~\ref{mea:sec} and~\ref{cons:sec} and the law of the coins in Appendix~\ref{spi:app:spins}. The letter $c$ stands for the coins in Sections~\ref{spi:sec:setting}--\ref{ncx:sec:noncoex} and for an integer offset between two height functions in Section~\ref{mea:sec}. The letter $T$ is the
triangular lattice; in Section~\ref{mea:sec} it is any of the graphs admitted there, and $\mathcal T_c^\pm$ are regions in it.

{\small
\setlength{\LTcapwidth}{\textwidth}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.21\textwidth}>{\raggedright\arraybackslash}p{0.54\textwidth}>{\raggedright\arraybackslash}p{0.18\textwidth}@{}}
\caption{Notation that recurs.}\label{tab:notation}\\
\toprule
symbol & meaning & introduced in\\
\midrule
\endfirsthead
\toprule
symbol & meaning & introduced in\\
\midrule
\endhead
\bottomrule
\endfoot
$T$, $U$ & the triangular lattice; the set of its up triangles & Definition~\ref{def:setting}\\
$V$, $w=e^{-V}$ & potential, weight & Definition~\ref{def:setting}\\
$V'(k)$, $V''(k)$ & slope $V(k+1)-V(k)$; second difference $V(k+1)-2V(k)+V(k-1)$ & Definition~\ref{def:blocks}\\
$\gamma_D(\cdot\,|\,\psi)$; $\mu_D$, $\E_D=\E_{\mu_D}$ & height law on $D$ with values $\psi$ off $D$; the same with $\psi=0$, and its mean & Definitions~\ref{def:setting}, \ref{def:blocks}\\
good measure & invariant, ergodic Gibbs measure of finite mean with the FKG inequality for all increasing events & Definition~\ref{def:good}\\
$\sigma(\Delta)$, $c(\Delta)$ & spin and coin of an up triangle & Section~\ref{spi:ssec:spins}\\
mixing measure & invariant, mixing Gibbs measure, associated for events of finitely many heights & Definition~\ref{def:mixgood}\\
$G$, $\widehat G$, $\Lambda_G$ & planar graph; graph of its vertices, edges and faces; group of translations & Definition~\ref{def:blocks}, Section~\ref{blk:ssec:regions}\\
$B$, $X_B$, $Y_B$ & block; its lower and its upper state & Section~\ref{blk:sec}\\
$\mathcal R_X$, $\mathcal R_X^c$ & lower region; free region & Section~\ref{blk:sec}\\
$\tau_{1/2}(e)$ & the edge $e$ shifted by half a diagonal & Section~\ref{sqr:sec}\\
$\lambda$, $b$, $K$ & parameters of the Gaussian, the solid-on-solid and the Bessel weights; in Proposition~\ref{prop:instances} the Gaussian weight is $e^{-bk^2}$, $\lambda=2b$ & Section~\ref{sec:intro}\\
\end{longtable}}
\space%
\section{The triangular lattice: statement and strategy}\label{spi:sec:setting}

This section fixes the model, states the delocalisation theorem on the triangular lattice, and explains how it is proved. The
proof is by contradiction. If the heights stayed bounded in mean, there would be a translation-invariant equilibrium state with a
finite mean height; the one idea is that no real number can be the value of this mean. All values other than half-integers are excluded by a
percolation argument with spins attached to the triangles of the lattice, and the half-integers by a similar argument with the level
sets of the heights. There are two difficulties. The first is to obtain a state with enough structure from the mere boundedness of the
means. The second is to choose the spins so that a certain reflection of the heights is favourable, and this is where the hypotheses on
the potential come from.

\subsection{The model}\label{spi:ssec:model}

\begin{definition}[Setting]\label{def:setting}
\emph{The lattice.} The triangular lattice $T$ has vertex set $V(T)=\Z^2$, and $x$ is adjacent to $x\pm(1,0)$, $x\pm(0,1)$ and
$x\pm(1,-1)$. An \emph{up triangle} is a set
\[
\Delta(i,j)=\{(i,j),\,(i+1,j),\,(i,j+1)\},\qquad (i,j)\in\Z^2,
\]
and $U$ denotes the set of all up triangles. Every edge of $T$ lies in exactly one up triangle, and every vertex in exactly three.
A \emph{shift} is a translation by a vector $v\in\Z^2$; it acts on heights by $(\theta_vh)(x)=h(x+v)$.

\emph{The potential.} A \emph{potential} is an even function $V:\Z\to[0,\infty]$ with $V(0)=0$ which is convex and satisfies
$\sum_ke^{-V(k)}<\infty$. Convex means that $V(s)\le tV(p)+(1-t)V(q)$ for all integers $p\le s\le q$ with $s=tp+(1-t)q$, $t\in[0,1]$
(with $0\cdot\infty=0$). The value $V=\infty$ is allowed, and $V$ need not be strictly increasing on $\{0,1,2,\dots\}$. The \emph{weight} is
$w=e^{-V}$, so that $w(k)=0$ where $V(k)=\infty$.

\emph{The height function.} A height function is a map $h:V(T)\to\Z$; it is \emph{admissible} if $w(h(x)-h(y))>0$ on every edge
$xy$. For a finite set $D$ of vertices and an admissible $\psi$, let $\gamma_D(\cdot\,|\,\psi)$ be the law of the height function
that equals $\psi$ off $D$ and has probability proportional to
\[
\prod_{xy\,\cap\,D\neq\emptyset}w\bigl(h(x)-h(y)\bigr),
\]
the product over the edges with at least one end in $D$. We write $\E_D$ for the mean under $\gamma_D(\cdot\,|\,0)$, that is, with
boundary value $0$. The model is \emph{delocalised} if $\sup_D\E_D|h(x)|=\infty$ for every vertex $x$, the supremum over all finite
sets $D$ of vertices. A \emph{Gibbs measure} is a probability measure $\mu$ on $\Z^{V(T)}$, carried by the admissible height functions,
with $\mu\gamma_D=\mu$ for every finite $D$. \steps{Section 0, D.0}
\end{definition}

The product defining $\gamma_D(\cdot\,|\,\psi)$ can be normalised. The sum of the weights is finite: keep one edge for each
vertex of $D$, along a forest rooted outside $D$, bound the other factors by $1$, and sum over the vertices one after the other, from the
leaves to the roots; each sum is at most $\sum_kw(k)$. It is positive because $h=\psi$ has positive weight. Since the family of all finite sets
is invariant under shifts, the supremum in the definition of delocalisation has the same value at every vertex. So the model is either
delocalised, or it is \emph{localised} in the sense that $\sup_D\E_D|h(x)|<\infty$ for one and hence for every $x$. This statement is the
\emph{localisation hypothesis} on $T$. We refer to it as~\eqref{hyp:local}; under this label it is displayed in Section~\ref{mea:sec}, for more general graphs. \steps{Section 0, Steps 1-2, D.0, D.2}

Convexity enters this part of the proof through the following inequality: of two pairs of integers with the same sum, the pair that lies
inside the other has at least the weight of the other one.

\begin{lemma}[Inner pairs weigh at least as much]\label{spi:lem:lc}
Let $V$ be a potential and $w=e^{-V}$. Then $w$ is even, $w(0)=1$, $w$ is non-increasing on $\{0,1,2,\dots\}$, and
\begin{equation}\label{spi:eq:lc}
w(a)\,w(b)\le w(c)\,w(d)\qquad\text{for all integers } a\le c,d\le b\ \text{ with } a+b=c+d .
\end{equation}
\steps{Section 0, D.1}
\end{lemma}
\begin{proof}
If $V(a)$ or $V(b)$ is infinite, the left side of \eqref{spi:eq:lc} is $0$. Otherwise $V$ is finite on the integers of $[a,b]$ by
convexity. If $a=b$ there is nothing to show. If $a<b$, then $c=ta+(1-t)b$ and $d=(1-t)a+tb$ for some $t\in[0,1]$, so
$V(c)\le tV(a)+(1-t)V(b)$ and $V(d)\le(1-t)V(a)+tV(b)$; adding gives $V(c)+V(d)\le V(a)+V(b)$. For the monotonicity let $0\le j\le k$.
Then $j$ lies in $[-k,k]$, and convexity gives $V(j)\le\max(V(-k),V(k))=V(k)$.
\steps{D.1}
\end{proof}

\subsection{The theorem}\label{spi:ssec:theorem}

\begin{theorem}[Delocalisation on the triangular lattice]\label{thm:deloc}
Let $V$ be a potential, placed on every edge of $T$, and let $w=e^{-V}$. Assume
\begin{align}
&2\,w(1)^2\ge1, \tag{C1}\label{spi:eq:C1}\\
&2\,w(k-1)\,w(k+1)\ge w(k)^2\qquad\text{for every } k\ge1 \text{ with } w(2k)>0. \tag{C2}\label{spi:eq:C2}
\end{align}
Then the model is delocalised: $\sup_D\E_D|h(x)|=\infty$ for every vertex $x$ of $T$, the supremum over all finite sets $D$
of vertices.
\steps{Section 0, Step 11}
\end{theorem}

\begin{corollary}[Second differences at most $\log2$]\label{cor:seconddiff}
Let $T$ be the triangular lattice and $V:\Z\to[0,\infty)$ even and convex, $V(0)=0$, $V(1)>0$, $\sum_ke^{-V(k)}<\infty$, with
$V(k+1)-2V(k)+V(k-1)\le\log2$ for every $k\ge0$. Let $\E_D$ be the mean of the height law with $h=0$ off $D$ and weight $\prod e^{-V(h(x)-h(y))}$ over
the edges with an end in $D$. Then $\sup_D\E_D|h(x)|=\infty$ for every vertex $x$, the supremum over all finite sets $D$.
\steps{Section 0, Step 11}
\end{corollary}
\begin{proof}
Such a $V$ is a potential, and $w=e^{-V}$ is positive everywhere. For $k=0$ the condition reads $2V(1)\le\log2$, since $V$ is even and $V(0)=0$; this is
$2w(1)^2\ge1$, that is \eqref{spi:eq:C1}. For $k\ge1$ it reads $2w(k-1)w(k+1)\ge w(k)^2$, and this is \eqref{spi:eq:C2}. So Theorem~\ref{thm:deloc} applies.
\steps{Section 0, Step 11}
\end{proof}

For the weight with $w(\pm1)=t$ and $w(k)=0$ for $|k|\ge2$, condition \eqref{spi:eq:C2} is void and \eqref{spi:eq:C1} reads
$t^2\ge\frac12$. In this case the theorem is due to Glazman and Lammers~\cite[Theorem~1]{GL23}, who also obtain the logarithmic growth of
the variance \cite[Theorem~2]{GL23}; it is included here because the proof covers it, not as a new result. The two end points are earlier: $t^2=\frac12$ is contained in \cite[Theorem~1]{DGPS21} and $t=1$ in \cite[Theorem~1.1]{GM21}; see also \cite[Theorem~2]{GHZ25}. For the solid-on-solid weight $e^{-b|k|}$ on $T$, whose vertices have degree six, the absence of a shift-invariant Gibbs measure for $b\le(\log2)/6$ is \cite[Theorem~2.5]{LO24}; Theorem~\ref{thm:deloc} gives unbounded means for $b\le(\log2)/2$. For more general potentials
Lammers~\cite[Section~4.2]{Lam20} remarks that it is perhaps reasonable to expect delocalisation on the triangular lattice for convex symmetric
potentials under the first condition alone. The overall strategy of our proof, an exploration of the heights with the symmetry broken by coins,
followed by a non-coexistence theorem, is that of \cite{Lam20}; what differs is the percolation, which here lives on the up triangles, the
rule that defines the spins, and the inequality for a single triangle in Section~\ref{spi:ssec:key}. The instances we have in mind are listed
in Proposition~\ref{prop:instances}. \annot{(Section 0, Remark 6.2.)}

\paragraph{What the conditions say.} If $V$ is finite, conditions \eqref{spi:eq:C1} and \eqref{spi:eq:C2} together say that every second
difference is at most $\log2$:
\[
V(k+1)-2V(k)+V(k-1)\le\log2\qquad(k\ge0),
\]
where the case $k=0$, by evenness and $V(0)=0$, is $2V(1)\le\log2$. The number $\log2$ is the price of a fair coin. In the proof two
configurations on a triangle are compared, and the hypotheses are needed only when the first of them is exactly balanced around
height $0$: a coin then decides whether it counts, so it enters with a factor $\frac12$. The two conditions say that the second
configuration has at least half the weight of the first. The hypothesis $V(1)>0$ of Corollary~\ref{cor:seconddiff} is not needed for this; Theorem~\ref{thm:deloc} is stated without it. \steps{Section 0, Step 3}

Two cases show the conditions at work. For the solid-on-solid potential $V(k)=b|k|$ at $b=\frac12\log2$ one has $w(k)=2^{-|k|/2}$. Here
$w(1)^2=\frac12$, so \eqref{spi:eq:C1} holds with equality, while $w(k-1)w(k+1)=w(k)^2$ for $k\ge1$, so \eqref{spi:eq:C2} holds with a
factor $2$ to spare. For a hard wall take $w(k)=1$ for $|k|\le M$ and $w(k)=0$ for $|k|>M$, with $M\ge1$. Then \eqref{spi:eq:C1} reads
$2\ge1$. Condition \eqref{spi:eq:C2} is asked only when $2k\le M$; then $k+1\le M$ as well, and it reads $2\ge1$. At $k=M$ the
inequality $2w(M-1)w(M+1)\ge w(M)^2$ would be false, its left side being $0$; but it is not asked, since $w(2M)=0$. The restriction to
$w(2k)>0$ is thus what admits hard walls, and it costs nothing: the inequality for $k$ is used only for a triangle carrying the heights
$-k,k,0$, and such a triangle has an edge of weight $w(2k)$. \steps{Section 0, Step 3, Section 5}

\subsection{The good measure}\label{spi:ssec:good}

An event $A$ of height functions is \emph{increasing} if $h\in A$ and $h\le h'$ at every vertex imply $h'\in A$; it may depend on
infinitely many heights.

\begin{definition}[Good measure]\label{def:good}
A probability measure $\mu$ on $\Z^{V(T)}$ is \emph{good} if it is a shift-invariant Gibbs measure, if it is ergodic, that is, every
shift-invariant event has $\mu$-probability $0$ or $1$, if it satisfies the \emph{FKG inequality}
\[
\mu(A\cap B)\ge\mu(A)\,\mu(B)\qquad\text{for all increasing events } A,B ,
\]
and if $\E_\mu|h(r)|<\infty$, where $r$ is a fixed vertex (by shift-invariance its choice is immaterial).
\steps{Section 1}
\end{definition}

Each property has its task. The Gibbs property lets us resample the heights in a finite set; ergodicity makes ``there is an infinite
cluster'' an event of probability $0$ or $1$; the FKG inequality, for events that may depend on infinitely many heights, is a hypothesis
of the non-coexistence theorem; and the mean, which is finite, is the number that the proof shows to be impossible. That such a measure exists as
soon as the model is localised and $w(1)>0$ is the content of Theorem~\ref{thm:measure}, which is stated for more general lattices and potentials;
here we need the following case.

\begin{proposition}[Localisation gives a good measure]\label{spi:prop:exists}
Let $V$ be a potential with $w(1)>0$, placed on every edge of $T$. If the model is localised, then there is a good measure. In
particular this holds under \eqref{spi:eq:C1}, which implies $w(1)>0$.
\steps{Steps 1-2}
\end{proposition}
\begin{proof}
The hypotheses of Theorem~\ref{thm:measure} for the triangular lattice, with the same potential in the three directions of its edges, are
that $V$ is even and convex with $V(0)=0$, that $w(1)>0$, that $\sum_kw(k)<\infty$, and the localisation hypothesis~\eqref{hyp:local}. The
first and the third are part of the definition of a potential, and the last is the assumption that the model is localised. The theorem
gives a shift-invariant and ergodic Gibbs measure, carried by the admissible height functions, with a finite mean of $|h(x)|$ and with the
FKG inequality for all increasing events. These are the properties of Definition~\ref{def:good}.
\steps{Steps 1-2, D.61}
\end{proof}

Condition \eqref{spi:eq:C2} plays no role in this proposition. The remaining stages use nothing of the construction of
the measure, only the properties in Definition~\ref{def:good}, and show that under \eqref{spi:eq:C1} and \eqref{spi:eq:C2} no good
measure exists. In them we often pass from a good measure to its image under $h\mapsto h-k$ with $k\in\Z$, under $h\mapsto-h$, or under a
composition of such maps. These images are again good, essentially because the weight $w$ is even; this is Lemma~\ref{lem:images}.
\annot{(Steps 1-2, Step 11.)}

\subsection{How the proof goes}\label{spi:ssec:plan}

From now on $\mu$ is a good measure and $m=\E_\mu h(r)$ is its mean height, which does not depend on $r$. The stages are collected in
Table~\ref{spi:tab:stages}.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}p{3.7cm}p{3.7cm}p{7.6cm}@{}}
\toprule
stage & where & purpose\\
\midrule
the good measure & Theorem~\ref{thm:measure}, Proposition~\ref{spi:prop:exists} & localised heights would give an ergodic Gibbs measure
with a finite mean $m$\\[2pt]
the spins & Section~\ref{spi:ssec:spins} & every up triangle gets a sign telling on which side of height $0$ it lies, a coin deciding in
the case of balance\\[2pt]
the reflection of one triangle & Lemmas~\ref{spi:lem:key} and~\ref{spi:lem:triangle} & next to a height $\le0$, a triangle of sign $+1$ prefers
$p\ge1$ to its mirror image $1-p$; the hypotheses on $w$ are used here\\[2pt]
the exploration & Proposition~\ref{prop:halfmean} & if the triangles of sign $-1$ form no infinite cluster, then $m\ge\frac12$; if those of
sign $+1$ form none, then $m\le-\frac12$\\[2pt]
non-coexistence & Proposition~\ref{prop:noncoex} & infinite clusters of both signs cannot occur together; so $m\notin(-\frac12,\frac12)$
and, after a vertical shift, $m\notin(k-\frac12,k+\frac12)$ for every integer $k$\\[2pt]
the reflection of level sets & Proposition~\ref{prop:meaninterval} & the same scheme for the sets $\{h\ge1\}$ and $\{h\le0\}$ excludes
$m\in(0,1)$ and, after a vertical shift, $m\in(k,k+1)$\\[2pt]
conclusion & after these propositions & no real number is left for $m$\\
\bottomrule
\end{tabular}
\caption{The stages of the proof of Theorem~\ref{thm:deloc}.}\label{spi:tab:stages}
\end{table}

\emph{The good measure.} If the theorem failed, the mean absolute heights would be bounded uniformly in the finite domain, and
Proposition~\ref{spi:prop:exists} would give a good measure. The construction is carried out separately, for lattices with vertex set $\Z^2$
and a finite set of edge directions, and enters the rest of the argument only through its statement.

\emph{The spins and the reflection.} The map $h\mapsto1-h$ exchanges the heights $\ge1$ with the heights $\le0$; its centre is
$\frac12$, and this is where the number $\frac12$ comes from. We give every up triangle a spin $\pm1$ according to the median of its three
heights, then their sum, and finally a fair coin to break the remaining ties. The spins are non-decreasing in the heights and coins, and change sign when all
heights and coins do. The rule is chosen so that, under the conditions \eqref{spi:eq:C1} and \eqref{spi:eq:C2}, the following holds. Let one vertex of a triangle have a height
$x\le0$ and a second one a height $e$ with $w(x-e)>0$. Then replacing the height $1-p$ by $p\ge1$ at the third vertex does not decrease the product of the weight of the triangle and the probability that its spin is $+1$.

\emph{The exploration.} We reveal the heights outside a large ball and then enter the ball through triangles of spin $-1$ only. In the
region that stays hidden the conditional law favours the heights over their reflections under $h\mapsto1-h$, that is, larger heights over smaller ones, so the mean of a hidden height is at least $\frac12$. If the
triangles of spin $-1$ have no infinite cluster, the centre $r$ of a large ball stays hidden with probability close to $1$, and therefore
$m\ge\frac12$.

\emph{Non-coexistence.} With adjacency given by common vertices, the up triangles again form a triangular lattice, on which the spins define
a site percolation. Each sign has at most one infinite cluster, and by the FKG inequality and planarity infinite clusters of both signs do
not coexist. So one of the two signs has no infinite cluster, and $m\ge\frac12$ or $m\le-\frac12$. Applied to the images of $\mu$ under
$h\mapsto h-k$, this leaves for $m$ only the numbers in $\Z+\frac12$.

\emph{The reflection of level sets.} These last values are excluded by repeating the scheme without coins, with the sets
$\{h\ge1\}$ and $\{h\le0\}$ in place of the two signs and the reflection $h\mapsto2-h$ about the height $1$. It gives $m\ge1$ or $m\le0$,
hence $m\notin(0,1)$ and, by vertical shifts, $m\notin(k,k+1)$ for every integer $k$. The two exclusions together leave no value for $m$. So a
good measure does not exist, and the model is delocalised. The argument gives no rate of growth.
\annot{(Steps 5, 6, 8, 9, 10, 11, Remark 6.2.)}
\space%
\section{The spins and the exploration}\label{spi:sec:spins}

In this section we attach a spin $\pm1$ to every up triangle and show that if the triangles of spin $-1$ do not percolate, then the mean
height is at least $\frac12$ (Proposition~\ref{prop:halfmean}). The idea is to reveal the heights from far away, passing only
through triangles of spin $-1$: the exploration then stops at triangles which either have all their revealed heights at least $1$, or
have spin $+1$ although one of their heights is at most $0$. Both kinds of boundary push the hidden heights upwards, in the sense that a hidden
configuration $u$ and its mirror image $1-u$ are comparable in the right direction. The difficulty is the second kind of boundary: there the
revealed height pushes downwards, and only the information that the spin is $+1$ compensates for it. That this
compensation is sufficient is an inequality for a single triangle, Lemma~\ref{spi:lem:key}, and it is the only place where conditions
\eqref{spi:eq:C1} and \eqref{spi:eq:C2} are used in full.

Throughout the section $V$ is a potential, with values in $[0,\infty]$, and $w=e^{-V}$; the letters $T$, $U$ and $r$ are as in
Definitions~\ref{def:setting} and~\ref{def:good}.

\subsection{The spin of a triangle}\label{spi:ssec:spins}

We want a rule that tells whether a triangle lies above or below height $0$, is monotone in the three heights, and treats up
and down symmetrically. The median of the three heights gives a first answer, their sum a second one if the median is $0$; if
the sum is $0$ as well, no symmetric rule can decide, and we toss a coin. For integers $a,b,c$ let $\mathrm{med}(a,b,c)$ be their median and put
\begin{equation}\label{spi:eq:s}
s(a,b,c)=\begin{cases}
1 & \text{if } \mathrm{med}(a,b,c)>0,\ \text{ or } \mathrm{med}(a,b,c)=0 \text{ and } a+b+c>0,\\
\frac12 & \text{if } \mathrm{med}(a,b,c)=0 \text{ and } a+b+c=0,\\
0 & \text{otherwise.}
\end{cases}
\end{equation}
The function $s$ is symmetric in its arguments; it is non-decreasing in each of them, since the median and the sum are; and
$s(-a,-b,-c)=1-s(a,b,c)$. The value $\frac12$ is taken exactly on the triples $\{-k,0,k\}$ with $k\ge0$.
\steps{Section 2}

Let $c=(c(\Delta))_{\Delta\in U}$ be independent fair coins with values $\pm1$, independent of the heights $h$. If $h$ has law $\mu$, we
write $\PP$ for the joint law of $(h,c)$ and $\E$ for its mean. The \emph{spin} of $\Delta=\{x,y,z\}\in U$ is
\[
\sigma(\Delta)=\begin{cases}
+1 & \text{if } s(h(x),h(y),h(z))=1,\ \text{ or if it is } \tfrac12 \text{ and } c(\Delta)=+1,\\
-1 & \text{otherwise.}
\end{cases}
\]
Three properties follow at once from those of $s$. The spins are non-decreasing functions of $(h,c)$. The map $(h,c)\mapsto(-h,-c)$ turns
$\sigma$ into $-\sigma$. Given $h$, the spins are independent and
\begin{equation}\label{spi:eq:Psigma}
\PP(\sigma(\Delta)=+1\,|\,h)=s\bigl(h|_\Delta\bigr).
\end{equation}
We regard $U$ as a graph, two up triangles being adjacent if they share a vertex; a \emph{cluster} of $\{\sigma=+1\}$ or of $\{\sigma=-1\}$
is a connected component of the set of up triangles with that spin. \steps{Section 2, Step 5}

The triangles are the natural units here because every edge of $T$ lies in exactly one of them. Put
\[
W(a,b,c)=w(a-b)\,w(b-c)\,w(a-c).
\]
For a finite set $D$ of vertices, the weight in the definition of $\gamma_D$ is then the product of $W(h|_\Delta)$ over the up triangles
$\Delta$ meeting $D$, up to factors of edges with both ends outside $D$, which are fixed and positive. So weights and spins factorise over the same sets,
and it suffices to understand one triangle. \steps{Section 2}

\subsection{The reflection inequality for one triangle}\label{spi:ssec:key}

The exploration will know of certain heights only their distance from $\frac12$, that is, it will know that the height is $p$ or
$1-p$ with a given $p\ge1$. The next lemma says that in a triangle which contains a height $x\le0$ but has spin $+1$, the larger of the two values
has at least the weight of the smaller one. The coin probability $s$ is part of the weight, because the spin has been observed.

\begin{lemma}[Reflection in a triangle of spin $+1$]\label{spi:lem:key}
Let $V$ be a potential whose weight $w$ satisfies \eqref{spi:eq:C1} and \eqref{spi:eq:C2}. Let $x\le0$ and $e$ be integers with $w(x-e)>0$, and let
$p\ge1$. Then
\begin{equation}\label{spi:eq:key}
W(x,e,1-p)\,s(x,e,1-p)\ \le\ W(x,e,p)\,s(x,e,p).
\end{equation}
\steps{Step 3}
\end{lemma}
\begin{proof}
The proof goes through the possible values of $e$. In most cases the left side vanishes, because two heights at most $0$ leave little room for
spin $+1$; the balanced triples $(0,0,0)$ and $(-k,k,0)$ need the hypotheses, and the rest is convexity. Write $x=-j$
with $j\ge0$ and $i=p-1\ge0$, so that $1-p=-i$ and $p=i+1$.

\emph{The second height is negative.} If $e<0$, the three heights $-j,e,-i$ are at most $0$ and not all $0$. Their median is at most $0$ and their sum
is negative, so the left side of \eqref{spi:eq:key} is $0$.

\emph{The second height is zero.} If $e=0$, the median and the sum of $-j,0,-i$ are at most $0$, and the sum is negative unless $i=j=0$. So the
left side is $0$ except for the triple $(0,0,0)$, where it equals $\frac12$. In that case the right side is $W(0,0,1)\,s(0,0,1)=w(1)^2$, and the
inequality is \eqref{spi:eq:C1}.

\emph{The second height is positive.} Let $e=k\ge1$. The median of $-j,k,-i$ is $\max(-j,-i)$. If $i$ and $j$ are both at least $1$, it is negative and
the left side is $0$. If $i=0$ or $j=0$, the right side has $s=1$, because $p\ge1$ and $k\ge1$ are both positive. Two
cases remain.

If $i=0$, that is $p=1$, we compare the triples $(-j,k,0)$ and $(-j,k,1)$. Both weights contain the factor $w(j+k)=w(x-e)>0$; after division by it the claim is
\[
s(-j,k,0)\,w(j)\,w(k)\ \le\ w(j+1)\,w(k-1).
\]
For $j>k$ the median is $0$ and the sum negative, so $s=0$. For $j<k$ we have $s=1$, and $j\le j+1,k-1\le k$ with $(j+1)+(k-1)=j+k$, so the claim is
\eqref{spi:eq:lc}. For $j=k$ we have $s=\frac12$, and the claim is $\frac12w(k)^2\le w(k+1)w(k-1)$; since $w(2k)=w(j+k)>0$, this is \eqref{spi:eq:C2}.

If $j=0$ and $i\ge1$, we compare $(0,k,-i)$ and $(0,k,i+1)$. After division by $w(k)=w(x-e)>0$, and since $s\le1$ on the left, it
suffices that $w(i)\,w(k+i)\le w(i+1)\,w(i+1-k)$. By \eqref{spi:eq:lc}, $w(i)\,w(k+i)\le w(i+1)\,w(k+i-1)$, because
$i\le i+1,\,k+i-1\le k+i$. Moreover $|i+1-k|\le i+k-1$ because $k\ge1$ and $i\ge1$, so $w(k+i-1)\le w(i+1-k)$ by monotonicity.
\steps{Step 3}
\end{proof}

\begin{remark}[Where the threshold comes from]\label{spi:rem:threshold}
The two hypotheses are used only at the triples $(0,0,0)$ and $(-k,k,0)$, on which $s=\frac12$; the factor $\frac12$ in them is the coin. For the first of
these triples the condition cannot be avoided within this scheme. Any rule $s$ with values in $[0,1]$ and $s(-a,-b,-c)=1-s(a,b,c)$ has $s(0,0,0)=\frac12$ and
$s(0,0,1)\le1$, so \eqref{spi:eq:key} for $x=e=0$ and $p=1$ forces $2w(1)^2\ge1$. For instance, with $w(1)=\frac{12}{17}$ one has
$2w(1)^2=\frac{288}{289}<1$ and \eqref{spi:eq:key} fails there. For the solid-on-solid weight at $b=\frac12\log2$ the two sides are both
equal to $\frac12$.

The second condition cannot be avoided either. Suppose that $s$ is, in addition, symmetric in its three arguments, as
\eqref{spi:eq:s} is, and let $k\ge1$ with $w(2k)>0$. The triple $(-k,0,k)$ with all signs changed is a permutation of itself, so that
$s(-k,0,k)=\frac12$. Now \eqref{spi:eq:key} for $x=-k$, $e=k$ and $p=1$, with $s\le1$ on the right, gives
\[
\tfrac12\,w(2k)\,w(k)^2\ \le\ W(-k,k,1)\,s(-k,k,1)\ \le\ w(2k)\,w(k-1)\,w(k+1),
\]
which is \eqref{spi:eq:C2}. So \eqref{spi:eq:C1} and \eqref{spi:eq:C2} are both necessary for the inequality \eqref{spi:eq:key} under
every rule of this kind. This is a statement about this comparison, not about the model. \steps{Step 3, Remark 6.2, Section 7}
\end{remark}

We now put the inequality into the form in which it can be multiplied over triangles. For integer vectors $u,v$ on a finite set $A$ let $u\vee v$ and $u\wedge v$ be the coordinatewise
maximum and minimum, and $1-v$ the vector with coordinates $1-v_i$. We say that a function $G\ge0$ on $\Z^A$ \emph{prefers its reflection upwards}
if
\begin{equation}\label{spi:eq:R}
G(u\vee v)\,G\bigl(1-(u\wedge v)\bigr)\ \ge\ G(u)\,G(1-v)\qquad\text{for all } u,v\in\Z^A .
\end{equation}
In terms of the reflected function $G'(v)=G(1-v)$ this reads $G(u\vee v)\,G'(u\wedge v)\ge G(u)\,G'(v)$, which has the form of the condition in
Holley's theorem~\cite[Theorem~6]{Hol74} on the domination of one law by another. That theorem is stated for strictly positive probability distributions on a finite distributive lattice, and our functions have zeros; so we do not apply it, and derive what we need from the theorem of Ahlswede and Daykin (Lemma~\ref{spi:lem:mean}). The property is inherited by products: if $G_1$ and $G_2$ depend on the
coordinates in subsets $A_1,A_2$ of $A$ and have it there, then $G_1G_2$ has it on $A$. \steps{Step 4, Step 5}

\begin{lemma}[Triangle factors prefer their reflection upwards]\label{spi:lem:triangle}
Let $V$ be a potential, let $\Delta=\{x,y,z\}$ be an up triangle, and let $A$ be a non-empty subset of its vertices. In each of the following cases the function $G$ on
$\Z^A$, in which the heights at the vertices of $\Delta\setminus A$ are fixed, satisfies \eqref{spi:eq:R}.
\begin{enumerate}
\item[(i)] $A$ is arbitrary, all fixed heights are at least $1$, and $G=W$.
\item[(ii)] $A=\{z\}$, the height at $x$ is fixed at a value $x\le0$ and that at $y$ at a value $e$ with $w(x-e)>0$, $p\ge1$, and
$G(z)=W(x,e,z)\,s(x,e,z)$ for $z\in\{p,1-p\}$, $G(z)=0$ for other $z$.
\item[(iii)] $A=\{y,z\}$, the height at $x$ is fixed at a value $x\le0$, $p,q\ge1$, and $G(y,z)=W(x,y,z)\,s(x,y,z)$ for $y\in\{p,1-p\}$ and
$z\in\{q,1-q\}$, $G(y,z)=0$ for other $(y,z)$.
\end{enumerate}
In \textup{(ii)} and \textup{(iii)} the weight is assumed to satisfy \eqref{spi:eq:C1} and \eqref{spi:eq:C2}; in \textup{(i)} it need not.
\steps{Step 4}
\end{lemma}

Case (i) is convexity, edge by edge. In cases (ii) and (iii) the function $G$ lives on two and on four points, and \eqref{spi:eq:R} comes down to the
statement that raising one height from $1-p$ to $p$ does not decrease $G$, which is Lemma~\ref{spi:lem:key}. The proof is in
Appendix~\ref{spi:app:spins}.

\subsection{The exploration}\label{spi:ssec:explore}

Let $\mu$ be a good measure and $n\ge1$, and let $L_n$ be the ball of radius $n$ about $r$ in the graph distance of $T$. We reveal the pair
$(h,c)$ step by step. During the procedure we keep the set $R$ of \emph{revealed} vertices, whose heights are known, and the set of up
triangles that have been \emph{examined}. At the start $R$ is the complement of $L_n$ and no triangle is examined. As long as there is an
unexamined up triangle which contains both a revealed vertex of height at most $0$ and an unrevealed vertex, we take the first one,
$\Delta$, in an order fixed in advance, and reveal its spin.
\begin{itemize}
\item If $\sigma(\Delta)=-1$, we reveal the heights at all vertices of $\Delta$, and these vertices join $R$.
\item If $\sigma(\Delta)=+1$, we reveal only $|h(v)-\frac12|$ for the vertices $v\in\Delta\setminus R$; these vertices do not join $R$.
\end{itemize}
Only finitely many triangles meet $L_n$, so the procedure stops. Let $D\subset L_n$ be the set of vertices that are then unrevealed, the \emph{hidden region}, and
call the sequence of examined triangles with everything revealed there the \emph{transcript}.
See Figure~\ref{fig:exploration}. \steps{Step 5}
\begin{figure}[tbp]\centering
\includegraphics{fig_exploration.pdf}
\caption{The exploration enters the ball through triangles of spin $-1$ only. An example with $n=4$; the up triangles of $T$ are shaded
lightly, the dash-dotted hexagon is the outer boundary of the ball $L_n$, and $r$ is its centre. A number is the height at a revealed
vertex; all heights off $L_n$ are revealed (one layer is drawn). From outside, a chain of examined triangles with $\sigma=-1$ (dark),
consecutive ones sharing a vertex, enters the ball; their heights are revealed. The hidden region $D$ consists of the unmarked dots and
the diamonds. Two kinds of up triangles bound it: unexamined triangles with vertices both in and off $D$ (dashed outline), whose
heights off $D$ are all at least $1$; and examined triangles with $\sigma=+1$ that meet $D$ (hatched), each with a revealed vertex of height
at most $0$. At a diamond, a hidden vertex of such a triangle, only $|h-\frac12|$ is known: the height is $p$ or $1-p$ with a known
$p\ge1$. No coin is needed for the triangles examined here.}\label{fig:exploration}
\end{figure}

The reason for revealing $|h(v)-\frac12|$ in the second case is that afterwards only two heights, $p$ and $1-p$, are possible at $v$, and these two
are compared in Lemma~\ref{spi:lem:key}. Such pairs $\{p,1-p\}$ are the ``embedded Ising spins'' of the reflection at the level $\frac12$ in the sense of \cite[Section~2]{CP20}; for an exploration of heights with fair coins on the edges see \cite[proof of Lemma~5.8]{Lam20}. The next lemma describes what is known at the end.

\begin{lemma}[The hidden region]\label{spi:lem:hidden}
Let $V$ be a potential satisfying \eqref{spi:eq:C1} and \eqref{spi:eq:C2} and $\mu$ a good measure. Almost surely on $\{D\ne\emptyset\}$ the conditional law of $h|_D$, given the
heights off $L_n$ and the transcript, is proportional to
\[
F(u)=\prod_{\Delta\cap D\ne\emptyset}G_\Delta\bigl(u|_{\Delta\cap D}\bigr),\qquad u\in\Z^D,
\]
where every $G_\Delta$ is of one of the types \textup{(i)}, \textup{(ii)}, \textup{(iii)} of Lemma~\ref{spi:lem:triangle}, with $A=\Delta\cap D$. Consequently $F$
satisfies \eqref{spi:eq:R}.
\steps{Step 5}
\end{lemma}
\begin{proof}
We first identify the conditional law and then check the boundary of $D$ triangle by triangle.

Given the heights off $L_n$, the law of the remaining heights and of the coins is $\gamma_{L_n}(\cdot\,|\,h)$ times the law of the coins,
because $\mu$ is a Gibbs measure and the coins are independent of $h$. Given these heights the transcript takes countably many values. Every
decision of the procedure depends only on what has been revealed before, so the event that the transcript takes a given value is the
event that all answers are the prescribed ones. We sum over the coins. By \eqref{spi:eq:Psigma} an examined triangle with
spin $+1$ contributes a factor $s(h|_\Delta)$, and an unexamined triangle contributes the factor $1$. An examined triangle with spin $-1$ has all its
vertices revealed and does not meet $D$. So, by the factorisation of the weight over up triangles, the conditional law of $h|_D$ is proportional to a product of
factors $G_\Delta$ over the up triangles that meet $D$, where the vertices of $\Delta\setminus D$ carry their revealed heights.

Let $\Delta$ meet $D$ and be unexamined. Then $G_\Delta=W$. As the procedure has stopped, no vertex of $\Delta\setminus D$ has a height $\le0$: all
fixed heights are at least $1$ (and there are none if $\Delta\subset D$). This is type (i).

Let $\Delta$ meet $D$ and be examined. Then $\sigma(\Delta)=+1$. When $\Delta$ was examined it had a revealed vertex $x$ with $h(x)\le0$, and every
$v\in\Delta\cap D$ was unrevealed at that time, since it is so at the end. Hence $|h(v)-\frac12|=p_v-\frac12$ is known for these $v$, with an integer $p_v\ge1$, and
\[
G_\Delta=W\,s\,\mathbf 1\bigl\{h(v)\in\{p_v,1-p_v\}\text{ for all } v\in\Delta\cap D\bigr\}.
\]
Here $\Delta\cap D$ has one or two elements, as $x\notin D$. If it has two, $G_\Delta$ is of type (iii). If it has one, the third vertex $y$ of
$\Delta$ is revealed, no matter when; it is fixed at its height $e$, and $w(h(x)-e)>0$ because $h$ is admissible. This is type (ii). The information on $|h-\frac12|$ at
vertices that were revealed later is a constraint on revealed heights only and does not affect the law on $D$.

A hidden vertex may lie in several examined triangles, and also in unexamined ones. Each examined triangle carries the indicators of its own hidden vertices. The indicators that occur at one vertex in several triangles are the same function, so that repeating them does not change the product, and an unexamined triangle carries none.

By Lemma~\ref{spi:lem:triangle} every factor satisfies \eqref{spi:eq:R}, hence so does the product.
\steps{Step 5}
\end{proof}

It remains to turn the inequality \eqref{spi:eq:R} for $F$ into a statement on the mean. If a law prefers its reflection upwards, then its mean should be at
least the centre of the reflection. We derive this from the four functions theorem of Ahlswede and Daykin~\cite[Theorem~1 and Corollary]{AD78}: if $\alpha,\beta,\gamma,\delta$ are
non-negative functions on a finite distributive lattice $Q$ and $\alpha(v)\,\beta(u)\le\gamma(u\vee v)\,\delta(u\wedge v)$ for all $u,v\in Q$, then
\[
\sum_Q\alpha\ \sum_Q\beta\ \le\ \sum_Q\gamma\ \sum_Q\delta .
\]

\begin{lemma}[A hidden height has mean at least $\frac12$]\label{spi:lem:mean}
In the situation of Lemma~\ref{spi:lem:hidden}, almost surely on $\{r\in D\}$ the conditional mean of $h(r)$, given the heights off $L_n$ and the
transcript, is at least $\frac12$.
\steps{Step 5}
\end{lemma}
\begin{proof}
We compare $F$ with its reflection on a finite box and let the box grow. For an integer $M\ge1$ let
\[
Q_M=\{-M+1,\dots,M\}^D .
\]
With coordinatewise maximum and minimum this is a finite distributive lattice, and it is mapped onto itself by $u\mapsto1-u$; this is why the box is not centred at $0$. Put
$F'(u)=F(1-u)$ and $g(u)=u_r+M$. The function $g$ is non-decreasing, and positive on $Q_M$. By \eqref{spi:eq:R}, for $u,v\in Q_M$,
\[
g(v)\,F'(v)\,F(u)\ \le\ g(v)\,F(u\vee v)\,F'(u\wedge v)\ \le\ g(u\vee v)\,F(u\vee v)\,F'(u\wedge v).
\]
The four functions theorem with $\alpha=gF'$, $\beta=F$, $\gamma=gF$, $\delta=F'$ gives
\[
\sum_{Q_M}gF'\ \sum_{Q_M}F\ \le\ \sum_{Q_M}gF\ \sum_{Q_M}F' .
\]
The reflection $u\mapsto1-u$ of $Q_M$ shows that $\sum_{Q_M}F'=\sum_{Q_M}F$, and this number is positive for large $M$. Dividing by it, and using the
reflection once more on the left side, we get
\[
\sum_{Q_M}(1-u_r+M)\,F(u)\le\sum_{Q_M}(u_r+M)\,F(u),\qquad\text{that is}\qquad
\sum_{Q_M}\bigl(u_r-\tfrac12\bigr)F(u)\ge0 .
\]
Since $h(r)$ is integrable under $\mu$, it is integrable under almost every one of the conditional laws. So we may let $M\to\infty$, and the sum over $\Z^D$ is non-negative
as well. This is the claim.
\steps{Step 5}
\end{proof}

\subsection{The mean is at least one half}\label{spi:ssec:half}

We can now draw the conclusion on the mean height. Nothing is assumed about the other sign, and no uniqueness of clusters is needed.

\begin{proposition}[Mean height without percolation of one sign]\label{prop:halfmean}
Let $V$ be a potential satisfying \eqref{spi:eq:C1} and \eqref{spi:eq:C2}, let $\mu$ be a good measure, $m=\E_\mu h(r)$, and let $\sigma$ be the spins built from
$h$ with law $\mu$ and independent fair coins.
\begin{enumerate}
\item[(a)] If $\{\sigma=-1\}$ has almost surely no infinite cluster, then $m\ge\frac12$.
\item[(b)] If $\{\sigma=+1\}$ has almost surely no infinite cluster, then $m\le-\frac12$.
\end{enumerate}
\steps{Step 5, Step 6}
\end{proposition}
\begin{proof}
(a) Run the exploration in $L_n$ and let $D_n$ be its hidden region. By Lemma~\ref{spi:lem:mean},
\begin{equation}\label{spi:eq:hidden}
\E\bigl[(h(r)-\tfrac12)\,\mathbf 1\{r\in D_n\}\bigr]\ge0 .
\end{equation}
We show that $r$ is hidden with probability tending to $1$. If $r\notin D_n$, then $r$ was revealed because of an examined
triangle $\Delta_1\ni r$ with $\sigma(\Delta_1)=-1$. This triangle was examined because it contained a vertex that was already revealed; that vertex
lies outside $L_n$, or it was itself revealed by an examined triangle $\Delta_2$ with $\sigma(\Delta_2)=-1$, which shares it with $\Delta_1$. Continuing in this way we obtain a path in $U$ of
triangles with spin $-1$, from a triangle containing $r$ to one that contains a vertex outside $L_n$. As $\{\sigma=-1\}$ has almost surely no
infinite cluster, the probability that there is such a path tends to $0$ as $n\to\infty$. So $\PP(r\notin D_n)\to0$, and since $h(r)$ is integrable, dominated convergence and
\eqref{spi:eq:hidden} give
\[
m-\tfrac12=\E\bigl[(h(r)-\tfrac12)\mathbf 1\{r\in D_n\}\bigr]+\E\bigl[(h(r)-\tfrac12)\mathbf 1\{r\notin D_n\}\bigr]
\ge\E\bigl[(h(r)-\tfrac12)\mathbf 1\{r\notin D_n\}\bigr]\longrightarrow0 .
\]

(b) The image of $\mu$ under $h\mapsto-h$ is good by Lemma~\ref{lem:images}, and the coins $-c$ have the law of $c$ and are independent of $-h$. The spins built from $(-h,-c)$ are
$-\sigma$. So part (a) applies to $(-h,-c)$ and gives $-m\ge\frac12$.
\steps{Step 5, Step 6}
\end{proof}

By vertical shifts the proposition also applies at other levels: the image of $\mu$ under $h\mapsto h-k$ is good and has mean $m-k$. What is missing is the
information that at least one of the two signs does not percolate; this is the subject of the following sections, with Proposition~\ref{prop:noncoex} as the main step.
\annot{(Steps 1-2, Step 9.)}
\space%
\section{Only one colour can percolate, and the end of the proof}\label{ncx:sec:noncoex}

The previous sections turned a percolation statement into a statement on the mean height: if one of the two colours of the spins has no
infinite cluster, the mean $m$ of a good measure satisfies $|m|\ge\frac12$ (Proposition~\ref{prop:halfmean}). This section supplies the
percolation statement, that the two colours cannot both have an infinite cluster, and draws the conclusion. The one idea is planarity:
on a triangular lattice an infinite cluster of one colour separates the plane for the other colour, and a theorem of Duminil-Copin,
Raoufi and Tassion makes this precise for every translation-invariant law with the FKG inequality, provided that the infinite cluster of
each colour is \emph{unique}. The difficulty is this uniqueness. The classical argument of Burton and Keane~\cite{BK89} asks that every finite
recolouring keep a positive probability (finite energy; for a single site this is Hypothesis~C of Newman and Schulman~\cite{NS81}), which we do not verify
 here. We replace the recolouring by raising the heights inside a large ball.

Applied to $h-k$ for every integer $k$, non-coexistence excludes every $m$ which is not a half-integer. Half-integers are excluded by a second, simpler percolation argument on the level sets of $h$, which is the subject of
Section~\ref{ncx:sec:reflection}. The stages are as follows.

\begin{center}
\begin{tabular}{@{}p{0.27\textwidth}p{0.21\textwidth}p{0.44\textwidth}@{}}
\toprule
stage & where & purpose\\
\midrule
the surgery & Lemma~\ref{ncx:lem:surgery} & raise the heights in a ball at positive probability\\
the count & Lemmas~\ref{ncx:lem:count}, \ref{ncx:lem:trif} & an infinite cluster does not branch at a positive density of places\\
uniqueness & Proposition~\ref{ncx:prop:unique} & at most one infinite cluster of each colour\\
duality & Lemma~\ref{ncx:lem:dual} & clusters of the second colour are dual components\\
non-coexistence & Proposition~\ref{prop:noncoex} & not both colours have an infinite cluster\\
windows around integers & Proposition~\ref{ncx:prop:window} & $m\notin(k-\frac12,k+\frac12)$\\
windows between integers & Proposition~\ref{prop:meaninterval} & $m\notin(k,k+1)$ (next section)\\
conclusion & Section~\ref{ncx:ssec:end} & no good measure exists, so the model is delocalised\\
\bottomrule
\end{tabular}
\end{center}

Throughout, $w=e^{-V}$ is the weight of Definition~\ref{def:setting}, where $V$ may take the value $\infty$, and $\mu$ is a good measure
(Definition~\ref{def:good}): a shift-invariant, ergodic Gibbs measure with the FKG inequality for all increasing events and with
$\E_\mu|h(x)|<\infty$. By shift-invariance the mean $m=\E_\mu h(x)$ does not depend on the vertex $x$, and we take $x=0$, the vertex $(0,0)$ of the
triangular lattice $T$. As before $c$ is the family of fair coins, independent of $h$, $\PP$ is the joint law of $(h,c)$, $U$ is the
set of up triangles, and $\sigma(\Delta)$, $\Delta\in U$, are the spins. We write $d$ for the graph distance of $T$ and
\[
L_n=\{x:d(0,x)\le n\},\qquad \partial L_n=\{x:d(0,x)=n+1\}.
\]
Since $d(0,(i,j))=\max(|i|,|j|,|i+j|)$, the set $\partial L_n$ is the boundary of a lattice hexagon with six sides of $n+1$ steps each, and
has $6(n+1)$ points. A \emph{cluster} of a set of vertices is a connected component of the subgraph that the set induces.
\steps{Section 1, Section 2, Step 7, Step 10.0}

Two up triangles $\Delta(i,j)$ and $\Delta(i',j')$ share a vertex if and only if $(i'-i,j'-j)$ is one of $0$, $\pm(1,0)$, $\pm(0,1)$, $\pm(1,-1)$. So $U$, with
triangles adjacent when they share a vertex, is again a triangular lattice, a copy of $T$ by $\Delta(i,j)\leftrightarrow(i,j)$, and shifts of
$T$ act on it as shifts. What we show below for sets of vertices of $T$ therefore applies to sets of up triangles. \steps{Section 4}

\subsection{Raising the heights in a ball}

The following lemma is the substitute for recolouring. It places a cone of slope one over a large ball, with its rim at the lowest
height found on the boundary of the ball, and replaces $h$ by the larger of $h$ and the cone. Gradients of the new function are no
steeper than before, or are at most one; this is why only $w(1)>0$ is needed. The centre of the ball ends up high, because by the finite mean the
boundary heights are small compared with $n$. The cone, its rim value and the maximum are the construction of Lammers \cite[proof of Lemma~5.6]{Lam20}, made there for parity potentials on planar graphs of maximum degree three (he refers to~\cite{Lam21} for a similar one); where that proof controls the boundary heights by log-concavity, we use only
the finite first moment of $h(0)$. In Section~\ref{mea:sec} a variant of this surgery is used for one of two height functions, with a cone built from the distance to the boundary (Lemma~\ref{mea:lem:cone}).
\begin{figure}[tbp]\centering
\includegraphics{fig_ncx-surgery.pdf}
\caption{A cross-section of the surgery along a lattice line through the centre of the ball $L_n$
($n=10$). Thin: a height function $h$. Dashed: the cone $\psi_n$ of slope $1$, which takes the value $a_n=\min_{\partial L_n}h$ on
$\partial L_n$ (the minimum is over all of $\partial L_n$, not only the two points of the cross-section). Bold: $h^n$, the maximum of
$h$ and $\psi_n$ on $L_n\cup\partial L_n$, and $h$ elsewhere. On the central ball $L_k$ ($k=3$) one has $h^n\ge\psi_n\ge a_n+n+1-k\ge1$.}
\label{fig:ncx-surgery}
\end{figure}
See Figure~\ref{fig:ncx-surgery}.

\begin{lemma}[The surgery]\label{ncx:lem:surgery}
Let $w(1)>0$ and let $\mu$ be a good measure. For $n\ge1$ and an admissible $h$ put $a_n=\min_{\partial L_n}h$ and
\[
\psi_n(x)=a_n+n+1-d(0,x),\quad h^n(x)=\max(h(x),\psi_n(x))\qquad (x\in L_n\cup\partial L_n),
\]
and $h^n(x)=h(x)$ elsewhere.
\begin{enumerate}
\item[(a)] $h^n=h$ off $L_n$, $h^n\ge h$, and $h^n$ is admissible.
\item[(b)] Let $E$ be an event of pairs $(h,c)$ with $h$ admissible, and $E^n=\{(h^n,c):(h,c)\in E\}$. Then $E^n$ is an event, and $\PP(E)>0$
implies $\PP(E^n)>0$.
\item[(c)] For every fixed $k$, $\mu(h^n\ge1\text{ on }L_k)\to1$ as $n\to\infty$.
\end{enumerate}
\steps{Step 7, Step 10.1}
\end{lemma}
\begin{proof}
(a) On $\partial L_n$ we have $\psi_n=a_n\le h$, so $h^n=h$ there. An edge that meets $L_n$ has both ends in $L_n\cup\partial L_n$, and for such an edge $xy$
\[
|h^n(x)-h^n(y)|\le\max\bigl(|h(x)-h(y)|,\,|\psi_n(x)-\psi_n(y)|\bigr)\le\max\bigl(|h(x)-h(y)|,\,1\bigr),
\]
because $d(0,\cdot)$ changes by at most one along an edge. The weight $w$ is non-increasing in the absolute value, $w(h(x)-h(y))>0$ and
$w(1)>0$; so $w(h^n(x)-h^n(y))>0$. On the other edges nothing has changed.

(b) Write $h=(\eta,\xi)$, with $\eta$ the heights on $L_n$ and $\xi$ those off $L_n$. Then $h^n=(S(\eta,\xi),\xi)$ with a measurable map $S$. The
set $E^n$ is the union over the countably many pairs $(\eta,\eta')$ of the sets $\{\eta'\}\times\{(\xi,c):(\eta,\xi,c)\in E,\ S(\eta,\xi)=\eta'\}$, so it is an
event. Let $\PP(E)>0$. Since $\mu$ is a Gibbs measure and $c$ is independent of $h$, the conditional law of $\eta$ given $(\xi,c)$ is $\gamma_{L_n}(\cdot\,|\,\xi)$,
and for a set of $(\xi,c)$ of positive probability there is an $\eta$ with $(\eta,\xi,c)\in E$. For such $(\xi,c)$ the configuration
$(S(\eta,\xi),\xi)$ is admissible by (a), so all factors of its weight are positive, and it has positive probability under
$\gamma_{L_n}(\cdot\,|\,\xi)$. Integrating over $(\xi,c)$ gives $\PP(E^n)>0$. The map $h\mapsto h^n$ need not be injective, and this was not used.

(c) By the union bound and shift-invariance $\mu(a_n<-n/4)\le6(n+1)\,\mu(|h(0)|>n/4)$, and
\[
n\,\mu(|h(0)|>n/4)\le4\,\E_\mu\bigl[|h(0)|\,;\,|h(0)|>n/4\bigr]\longrightarrow0,
\]
as $\E_\mu|h(0)|<\infty$. If $a_n\ge-n/4$, then on $L_k$ we have $h^n\ge\psi_n\ge a_n+n+1-k\ge\frac{3n}4+1-k\ge1$ as soon as $n\ge4k/3$.
\steps{Step 7, Step 10.1}
\end{proof}

Part (c) needs $\#\partial L_n=O(n)$, because only a first moment of the heights is assumed. \steps{Step 10.7}

\subsection{An infinite cluster does not branch too often}

Suppose that infinitely many infinite clusters existed. The surgery would then join three of them inside a ball, and by shift-invariance
such branchings would occur at a positive density of places. Burton and Keane showed that this is impossible, since each branching needs its own
point on the boundary of a box. Their combinatorial lemma is about finite sets.
Partitions $P=\{P_1,P_2,P_3\}$ and $Q=\{Q_1,Q_2,Q_3\}$ of a set $Y$ into three non-empty subsets are \emph{compatible} if they can be ordered such
that $P_1\supseteq Q_2\cup Q_3$.

\begin{lemma}[Burton and Keane {\cite[final Lemma]{BK89}}]\label{ncx:lem:BK}
Let $Y$ be a finite set with at least three elements. A collection of pairwise compatible partitions of $Y$ into three non-empty subsets
has at most $\#Y-2$ members.
\steps{Step 7, Step 10.2}
\end{lemma}

Our surgery controls the configuration in the middle of the ball only, so the place where three infinite pieces meet is not a point, as
in \cite{BK89}, but a finite connected set; Sheffield uses trifurcation boxes of the same kind \cite[proof of Lemma~8.5.6]{She05}. Connectedness is
essential. If $C$ consists of three rays from a common point, the sets formed by the three points at distance $i$ from it, $i=1,2,\dots$, are pairwise disjoint
and the removal of each leaves three infinite components, so without connectedness their number is not bounded by the size of a boundary.

For a finite set $\Lambda$ of vertices let $\partial\Lambda$ be the set of vertices outside $\Lambda$ adjacent to $\Lambda$.

\begin{lemma}[The counting claim]\label{ncx:lem:count}
Let $\Lambda$ be a finite set of vertices of $T$, $C$ an infinite connected set of vertices and $Y=C\cap\partial\Lambda$. Let $A_1,\dots,A_j$, $j\ge1$, be pairwise
disjoint non-empty connected subsets of $C\cap\Lambda$ such that each $C\setminus A_i$ has at least three infinite components. Then $j\le\#Y-2$.
\steps{Step 7, Step 10.2}
\end{lemma}
The proof is in Appendix~\ref{ncx:app:count}. Each $A_i$ cuts $Y$ into three non-empty parts: the components of $C\setminus A_i$ are put into three classes, two infinite components alone and all the others together, and $Y$ is divided according to the class in which a point lies. The partitions
obtained from different $A_i$ are compatible and distinct, and Lemma~\ref{ncx:lem:BK} applies. Lemma~\ref{mea:lem:count} is a bound of the same kind for clusters of open edges; its proof counts the leaves of a tree instead and would serve here too.

\begin{lemma}[No trifurcations]\label{ncx:lem:trif}
Let $\mathcal S$ be a random set of vertices of $T$ whose law is shift-invariant. Then almost surely there is no pair $(C,A)$ of an infinite cluster $C$ of $\mathcal S$ and a
finite non-empty connected $A\subset C$ such that $C\setminus A$ has at least three infinite components.
\steps{Step 7, Step 10.3}
\end{lemma}
\begin{proof}
Call a finite set $B$ of vertices a \emph{trifurcation box} if it contains a set $A$ as in the statement. This is an event, since there are
countably many finite $A$ and the condition on each is expressed by countably many connection events. Suppose that such a pair exists
with positive probability. The centred boxes $B_R=\{(i,j):|i|,|j|\le R\}$ increase to the whole lattice, so for some $R$ the number
$p:=\PP(B_R\text{ is a trifurcation box})$ is positive.

Let $\Lambda=\{(i,j):0\le i,j<M\}$. The translates $v+B_R$, $v\in(2R+1)\Z^2$, that are contained in $\Lambda$ are pairwise disjoint, and for large $M$
there are at least $bM^2$ of them, with $b=b(R)>0$. By shift-invariance the expected number of trifurcation boxes among them is at least $pbM^2$. On the other
hand, choose in each trifurcation box one set $A$ and its cluster $C$. The chosen sets are disjoint; by Lemma~\ref{ncx:lem:count} those that belong to one cluster $C$ number at most
$\#(C\cap\partial\Lambda)-2$; and different clusters are disjoint. So there are never more than $\#\partial\Lambda$ trifurcation boxes. The set $\partial\Lambda$ consists of
the sites $(-1,j)$, $0\le j\le M$, and $(M,j)$, $-1\le j\le M-1$, which are $M+1$ each, and of the sites $(i,-1)$ and $(i,M)$, $0\le i\le M-1$, which are
$M$ each; so $\#\partial\Lambda=4M+2$. For large $M$ this is less than $pbM^2$, a contradiction.
\steps{Step 7, Step 10.3}
\end{proof}

\subsection{Each colour has at most one infinite cluster}

Two facts are used here and in the next section.
\begin{enumerate}
\item[(F1)] If $C$ is an infinite connected set of vertices of $T$ and $G$ is finite, then $C\setminus G$ has an infinite component. For $C\setminus G$ is
infinite, and it has finitely many components, because each of them has a vertex adjacent to $G$, or is $C$.
\item[(F2)] For $k\ge1$ the up triangles contained in $L_k$ form a connected subset of $U$. They are the $\Delta(i,j)$ with $-k\le i,\,j,\,i+j\le k-1$. From such a triangle with $(i,j)\ne(0,0)$ one gets
to $\Delta(0,0)$ by lowering the absolute value of one non-zero coordinate as long as $i,j$ have the same sign or one of them is $0$, and by a step $\pm(1,-1)$ towards zero if the signs are
opposite; the constraints are kept.
\end{enumerate}
\steps{Step 7, Step 10.3}

\begin{proposition}[Uniqueness]\label{ncx:prop:unique}
Let $w(1)>0$ and let $\mu$ be a good measure. Each of the sets $\{\sigma=+1\}$ and $\{\sigma=-1\}$ has $\PP$-almost surely at most one infinite cluster.
\steps{Step 7}
\end{proposition}

The proof assumes several infinite clusters of colour $+1$ and applies the surgery. In the middle of the ball all heights become positive, hence all spins $+1$, and the
clusters are joined there. If their number was finite, it has changed at positive probability, against ergodicity; if it was
infinite, a trifurcation has been produced.

\begin{proof}
The pair $(-h,-c)$ consists of a height function with a good law (Lemma~\ref{lem:images}) and independent fair coins, and its spins are $-\sigma$. So it
suffices to treat the colour $+1$. By Lemma~\ref{lem:aux3} heights and coins together are ergodic, so the number $N$ of infinite clusters of $\{\sigma=+1\}$ is
almost surely constant.

Let $\sigma^n$ be the spins of $(h^n,c)$ and $\Phi_n$ the finite set of up triangles that meet $L_n$. The spins are non-decreasing functions of $(h,c)$, and a triangle with three
positive heights has spin $+1$, since the median and the sum are positive. Hence $\sigma^n\ge\sigma$; $\sigma^n=\sigma$ off $\Phi_n$; and if $h^n\ge1$ on $L_k$,
then $\sigma^n=+1$ on all up triangles contained in $L_k$, which form a connected set by (F2).

\emph{Finitely many, but more than one.} Suppose that $N=N_0$ almost surely with $2\le N_0<\infty$. For some $k$ it has positive probability that all infinite clusters contain triangles inside
$L_k$, and by Lemma~\ref{ncx:lem:surgery}(c) for some $n>k$ the intersection $E$ of this event with $\{h^n\ge1\text{ on }L_k\}$ has positive probability. For $(h,c)\in E$ all infinite clusters of
$\{\sigma=+1\}$ lie in one cluster $C$ of $\{\sigma^n=+1\}$. No other infinite cluster has arisen: if $C'$ is an infinite cluster of $\{\sigma^n=+1\}$, then $C'\setminus\Phi_n$ has an infinite component by (F1); it is a
connected subset of $\{\sigma=+1\}$, so it lies in an infinite cluster of $\{\sigma=+1\}$, hence in $C$, and $C'=C$. So $N=1$ on $E^n$, and $\PP(E^n)>0$ by Lemma~\ref{ncx:lem:surgery}(b). This contradicts $N=N_0$.

\emph{Infinitely many.} Suppose that $N=\infty$ almost surely. For some $k$ and some $n>k$ it has positive probability that at least three infinite clusters of $\{\sigma=+1\}$ contain triangles inside $L_k$ and
that $h^n\ge1$ on $L_k$. Call this event $E$, let $(h,c)\in E$, and let $C_1,C_2,C_3$ be three such clusters. They lie in one cluster $C$ of $\{\sigma^n=+1\}$. Off $\Phi_n$ nothing has changed, so a connected subset of
$C\setminus\Phi_n$ lies in one cluster of $\{\sigma=+1\}$. By (F1) each $C_i\setminus\Phi_n$ has an infinite component. The components $D_1,D_2,D_3$ of $C\setminus\Phi_n$ that contain these are infinite, and they are
distinct because they lie in distinct clusters of $\{\sigma=+1\}$.

The set $C\cap\Phi_n$ need not be connected, as $\sigma^n=+1$ is known only on the triangles inside $L_k$. So we choose a finite connected $A\subset C$ that
contains it, by joining its points by paths in $C$; it is not empty, since $C$ contains the triangles inside $L_k$. Then $C\setminus A\subset C\setminus\Phi_n$; each $D_i\setminus A$ has an infinite component by (F1); and for $i=1,2,3$ these lie in different components of
$C\setminus A$. So $C\setminus A$ has at least three infinite components. This holds for every configuration in $E^n$, and $\PP(E^n)>0$, against Lemma~\ref{ncx:lem:trif} applied to the
set $\{\sigma=+1\}$ in $U$, whose law is shift-invariant.
\steps{Step 7}
\end{proof}

\subsection{Both colours cannot have an infinite cluster}

Let $G$ be a planar graph, $G^*$ its dual and $e^*$ the dual edge that crosses $e$. For a bond configuration $\omega\in\{0,1\}^{E(G)}$ the dual configuration is $\omega^*_{e^*}=1-\omega_e$. The input is the following printed theorem; as its authors say, the result was proved in
Sheffield's work \cite{She05}, and their paper has its own proof.

\begin{theorem}[Duminil-Copin, Raoufi and Tassion {\cite[Theorem~1.5]{DRT17}}]\label{ncx:thm:DRT}
Let $G$ be a planar, locally finite, doubly periodic graph. There is no translation-invariant probability measure on bond configurations $\omega$ of $G$ which satisfies the
FKG inequality for all increasing events and under which almost surely $\omega$ and $\omega^*$ both have a unique infinite connected component.
\steps{Step 8, Step 10.4}
\end{theorem}

We use this theorem as printed, here and, for another graph, in Section~\ref{pla:ssec:coex}. A version for random subsets of $\Z^2$ is proved in Appendix~\ref{pla:app:self} (Theorem~\ref{pla:thm:nopair}); we have not carried out the reduction of the present case to it.

To use it we translate two complementary sets of sites into a bond configuration and its dual. This is possible on the triangular lattice because every face is a triangle, so
that any two sites of a face are adjacent.
\begin{figure}[tbp]\centering
\includegraphics{fig_ncx-dual.pdf}
\caption{A piece of the triangular lattice with the sites of $S$ black and the others white. Thick black: the open edges of $\omega$, with
both ends in $S$. Coloured: the open dual edges of $\omega^*$, which form the hexagons $H_v$ around the white sites $v$. The hexagons of
two adjacent white sites share an edge, so they lie in one component of $\omega^*$. The dual vertex of a face with three black sites
(one is marked) has no open dual edge.}\label{fig:ncx-dual}
\end{figure}
See Figure~\ref{fig:ncx-dual}.

\begin{lemma}[Sites and dual bonds]\label{ncx:lem:dual}
Let $S$ be a set of vertices of $T$, $S^c$ its complement, and put $\omega_e=1$ if both ends of the edge $e$ lie in $S$, and $\omega_e=0$ otherwise. Then the infinite components of $\omega$ are the
infinite clusters of $S$, and the infinite components of $\omega^*$ correspond one-to-one to the infinite clusters of $S^c$.
\steps{Step 8, Step 10.4}
\end{lemma}
\begin{proof}
Draw $T$ with vertex set $\Z^2$ and straight edges. The edges in the directions $(1,0)$ and $(0,1)$ bound the unit squares, and each unit square is cut by the one edge from $x+(1,0)$ to $x+(0,1)$. So the drawing
is planar and invariant under $\Z^2$, its faces are triangles, every edge borders exactly two faces, and the dual $T^*$ is the hexagonal lattice.

Two vertices are joined by open edges of $\omega$ if and only if they are in one cluster of $S$; this is the first claim. For the second, note that $e^*$ is open if and only if at least one end of $e$ is in $S^c$. For $v\in S^c$ the duals of the six edges at $v$ are
open and form the hexagon $H_v$ around $v$. An open $e^*$ lies in $H_v$ for each end $v$ of $e$ in $S^c$, and if both ends are in $S^c$ they are adjacent; so $e^*$ determines one cluster $\mathrm{cl}(e^*)$ of $S^c$. If two open dual edges $e^*,f^*$ share a dual vertex, that is a face
$\{a,b,c\}$ of $T$, then $e$ and $f$ are sides of this triangle, and their ends in $S^c$ are all among $a,b,c$, hence equal or adjacent. So $\mathrm{cl}(e^*)=\mathrm{cl}(f^*)$, and $\mathrm{cl}$ is constant on the components of $\omega^*$. Conversely, for a cluster $Q$ of $S^c$ the union
of the hexagons $H_v$, $v\in Q$, is connected, because $H_v$ and $H_{v'}$ share the edge $(vv')^*$ if $v,v'$ are adjacent. So the components of $\omega^*$ that have an edge correspond one-to-one to the clusters of $S^c$. As a hexagon has six edges and an edge is in at most two hexagons,
infinite components correspond to infinite clusters. A dual vertex whose face has its three sites in $S$ is a component without edges; it is finite and plays no role.
\steps{Step 8, Step 10.4}
\end{proof}

\begin{proposition}[Non-coexistence]\label{prop:noncoex}
Let $w(1)>0$ and let $\mu$ be a good measure. Then $\PP$-almost surely $\{\sigma=+1\}$ and $\{\sigma=-1\}$ do not both have an infinite cluster.
\steps{Step 8}
\end{proposition}
\begin{proof}
Suppose that both have an infinite cluster with positive probability. By ergodicity of heights and coins together (Lemma~\ref{lem:aux3}) this then happens almost surely, and by Proposition~\ref{ncx:prop:unique} each infinite cluster is unique. Apply Lemma~\ref{ncx:lem:dual} in
the triangular lattice $U$ to $S=\{\sigma=+1\}$: almost surely $\omega$ and $\omega^*$ both have a unique infinite component. The law of $\omega$ is translation-invariant. It satisfies the FKG inequality for all increasing events: $\mu$ does so because it is good, hence so does the joint law of heights and coins by
Lemma~\ref{lem:aux2}, and $\omega$ is a non-decreasing function of $(h,c)$. This contradicts Theorem~\ref{ncx:thm:DRT}.
\steps{Step 8}
\end{proof}

\subsection{The mean is a half-integer}

\begin{proposition}[Windows around the integers]\label{ncx:prop:window}
Assume (C1) and (C2), and let $\mu$ be a good measure with mean $m=\E_\mu h(0)$. Then $m\notin(k-\frac12,k+\frac12)$ for every integer $k$.
\steps{Step 9}
\end{proposition}
\begin{proof}
The law of $h-k$ is good by Lemma~\ref{lem:images}, and its mean is $m-k$. Consider the spins of $(h-k,c)$. By Proposition~\ref{prop:noncoex} the two colours do not both have an infinite cluster, and by Lemma~\ref{lem:aux3} the existence of an infinite
cluster of a given colour has probability $0$ or $1$. So one of the two colours has almost surely no infinite cluster. By Proposition~\ref{prop:halfmean}, $m-k\ge\frac12$ if this colour is $-1$, and $m-k\le-\frac12$ if it is $+1$.
\steps{Step 9}
\end{proof}

After the exploration, condition (C2) and the constant $\frac12$ in (C1) enter only here, through Proposition~\ref{prop:halfmean}. Apart from that, (C1) serves only through
its consequence $w(1)>0$: of the two conditions, the uniqueness and the non-coexistence use nothing else. %

\subsection{Conclusion}\label{ncx:ssec:end}

The windows $(k-\frac12,k+\frac12)$ leave only the half-integers, and a half-integer is the midpoint of a window $(k,k+1)$ between two consecutive integers:
\[
\R\;=\;\bigcup_{k\in\Z}\bigl(k-\tfrac12,\,k+\tfrac12\bigr)\ \cup\ \bigcup_{k\in\Z}(k,\,k+1).
\]
That the second family is excluded too is Proposition~\ref{prop:meaninterval}, which is
shown in Section~\ref{ncx:sec:reflection} without any use of the present section's conclusions on the spins.

\begin{proposition}[There is no good measure]\label{ncx:prop:nogood}
Under (C1) and (C2) no good measure exists.
\steps{Step 11}
\end{proposition}
\begin{proof}
The mean $m$ of a good measure would be a real number. By Proposition~\ref{ncx:prop:window} it could only be a half-integer, and Proposition~\ref{prop:meaninterval} excludes the half-integers.
\steps{Step 11}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:deloc}]
Suppose that the model is not delocalised, that is, $\sup_D\E_D|h(x)|<\infty$ for some vertex $x$, the supremum over all finite $D$ and the boundary heights equal to $0$. This is the localisation hypothesis~\eqref{hyp:local}. The other hypotheses of
Theorem~\ref{thm:measure} hold: $V$ is even and convex with values in $[0,\infty]$, $V(0)=0$, $\sum_kw(k)<\infty$, and $w(1)>0$ because $2w(1)^2\ge1$ by (C1). So there is a good measure, against
Proposition~\ref{ncx:prop:nogood}. Hence $\sup_D\E_D|h(x)|=\infty$ for every $x$.
\steps{Section 1, Step 11}
\end{proof}

\subsection{Instances}\label{ncx:ssec:instances}

We now check the two conditions for the weights named most often. The conditions ask that
\[
\text{(C1)}\ \ 2w(1)^2\ge1,\qquad \text{(C2)}\ \ 2w(k-1)w(k+1)\ge w(k)^2\ \text{ for every }k\ge1\text{ with }w(2k)>0 .
\]
If the inequality in (C2) holds for \emph{every} $k\ge1$, together with (C1), then all second differences $V(k+1)-2V(k)+V(k-1)$, $k\ge0$, are at most $\log2$. In that case $w>0$ everywhere: (C1) gives $w(1)>0$, and if $k\ge1$ were the largest integer with $w(k)>0$, the inequality at
$k$ would read $0\ge w(k)^2$. The restriction to $w(2k)>0$ is what admits hard walls. \steps{Section 0, Section 5}

\begin{proposition}[Instances]\label{prop:instances}
The following weights satisfy the hypotheses of Theorem~\ref{thm:deloc}, so the corresponding height functions on the triangular lattice are delocalised.
\begin{enumerate}
\item[(i)] (Solid-on-solid.) $w(k)=e^{-b|k|}$ with $0<b\le(\log2)/2$.
\item[(ii)] (Gaussian.) $w(k)=e^{-bk^2}$ with $0<b\le(\log2)/2$.
\item[(iii)] (Bessel.) $w(k)=I_k(K)/I_0(K)$, $I_k$ the modified Bessel functions, with $K\ge K_0$, where $K_0=2.05821539590835\ldots$ is the root of
$2\,(I_1(K)/I_0(K))^2=1$.
\item[(iv)] (Hard wall.) $w(k)=1$ for $|k|\le M$ and $w(k)=0$ for $|k|>M$, for every integer $M\ge1$.
\item[(v)] (Range one.) $w(0)=1$, $w(\pm1)=t$ and $w(k)=0$ for $|k|\ge2$, with $\frac12\le t^2\le1$. This instance is due to Glazman and Lammers \cite[Theorems~1 and~2]{GL23}, who also obtain the
logarithmic rate. The two end points are earlier work: $t^2=\frac12$ is contained in \cite[Theorem~1]{DGPS21}, in the language of the loop $O(2)$ model, and $t=1$, the uniform Lipschitz function, in \cite[Theorem~1.1]{GM21}, with logarithmic variance. See also \cite[Theorem~2]{GHZ25}, by which for $\frac12\le t^2\le1$ every translation-invariant Gibbs measure of the loop $O(2)$ model has infinitely many loops around every face.
\end{enumerate}
\steps{Section 0, Section 5, Section 7}
\end{proposition}
Instance (v) is listed to show how the known case fits in; its case $t=1$ is also the case $M=1$ of (iv). We obtain no rate.
The value $K_0$ is certified in interval (ball) arithmetic, with the Arb part~\cite{Joh17} of FLINT~\cite{FLINT} through python-flint~\cite{pyflint}. The inequality $2(I_1(a)/I_0(a))^2\ge1$ at $a=2.0582154$ was also certified in~\cite[Lemma~3.7]{Q17}, where $a$ is the coupling on one of the two kinds of edges of a decorated lattice. \steps{Section 6, Section 7}

\begin{proof}
All five weights are even with $w(0)=1$ and have a finite sum; convexity is clear in (i), (ii), (iv) and (v), where in (v) it uses $t\le1$, that is $V(1)\ge0$.

In (i) the second difference of $V$ is $2b$ at $k=0$ and $0$ at $k\ge1$; in (ii) it is $2b$ at every $k\ge0$. %
So all second differences are at most $\log2$, which gives (C1) and (C2). In (v), (C2) is void since $w(2)=0$, and (C1) is $t^2\ge\frac12$. In (iv), (C1) reads $2\ge1$. If $w(2k)>0$, then $2k\le M$ and $k+1\le2k\le M$, so $w(k-1)=w(k)=w(k+1)=1$ and (C2) reads $2\ge1$.

Now (iii). If $X,Y$ are independent Poisson variables of mean $K/2$, then $e^{-K}I_k(K)$ is the probability that $X-Y=k$. Poisson laws are log-concave and convolution preserves log-concavity, so $I_k(K)$ is log-concave in $k$; it is also even and positive.
Hence $V=-\log w$ is convex and even with $V(0)=0$, and $\sum_kw(k)=e^K/I_0(K)<\infty$.

For (C2) put $r_k=I_{k+1}(K)/I_k(K)$, $k\ge0$, which is non-increasing in $k$ by log-concavity. The recurrence $I_{k-1}-I_{k+1}=(2k/K)I_k$ gives $1/r_{k-1}=2k/K+r_k$. Using it at $k+1$,
\[
1=r_k\Bigl(\frac{2(k+1)}K+r_{k+1}\Bigr)\le r_k^2+\frac{2(k+1)}K\,r_k .
\]
So $r_k\ge\rho$, where $\rho=K/\bigl(k+1+\sqrt{(k+1)^2+K^2}\bigr)$ is the positive root of $\rho^2+2(k+1)\rho/K=1$. For $k\ge1$ this gives
\[
\frac{w(k+1)w(k-1)}{w(k)^2}=\frac{r_k}{r_{k-1}}=r_k\Bigl(\frac{2k}K+r_k\Bigr)\ge\rho^2+\frac{2k}K\rho=1-\frac{2\rho}K\ge1-\frac1{k+1}=\frac k{k+1}\ge\frac12 .
\]
The inequality $w(k+1)w(k-1)/w(k)^2\ge k/(k+1)$ obtained here is one of Thiruvenkatachar and Nanjundiah \cite[(1.9)]{TN51}, and $r_k\ge\rho$ is the lower bound in \cite[(11)]{Amo74}; we include a short proof.
So (C2) holds for every $K>0$, and only (C1) restricts the coupling. Here $w(1)=r_0=I_1(K)/I_0(K)$ is the mean of $\cos\theta$ under the law proportional to $e^{K\cos\theta}\,d\theta$. Its derivative in $K$ is the variance of $\cos\theta$, which is positive, and
$r_0\to0$ as $K\to0$, $r_0\to1$ as $K\to\infty$. So (C1), which is $2r_0^2\ge1$, holds exactly for $K\ge K_0$.
\steps{Section 0, Section 5, Section 7}
\end{proof}
\space%
\section{The mean cannot lie between two consecutive integers}\label{ncx:sec:reflection}

This section shows that the mean height of a good measure is not in an open interval $(k,k+1)$. The idea is to compare the two sets
$\{h\ge1\}$ and $\{h\le0\}$, which together fill the lattice. By planarity only one of them can have an infinite cluster. If $\{h\le0\}$ has none, then the origin is enclosed,
in a large ball, by a contour of vertices of height at least $1$, and inside such a contour the law of the heights is tilted upwards from the level $1$; so the mean is at least $1$. In the other case the mean is at most $0$ by symmetry. The
difficulty is again that each of the two sets must be shown to have at most one infinite cluster without finite energy, and the surgery of
Lemma~\ref{ncx:lem:surgery} serves here as well.

The argument is simpler than the one for the spins. The two sets are functions of $h$ alone, so there are no coins, and the potential enters only through convexity, symmetry, $V(0)=0$, the summability of $w$ and $w(1)>0$. Neither (C2) nor the value $\frac12$ in (C1) plays a role. The statement
is the analogue, for good measures on the triangular lattice, of Lammers \cite[Lemmas~5.5 and~5.7]{Lam20}. His paper is about planar graphs of maximum degree three, but he notes that Lemma~5.5 holds for every convex symmetric potential, every locally finite graph and every Gibbs measure. We include a proof in the form we use.

\begin{proposition}[Windows between the integers]\label{prop:meaninterval}
Let $V:\Z\to[0,\infty]$ be even and convex with $V(0)=0$, $w=e^{-V}$, $\sum_kw(k)<\infty$ and $w(1)>0$. Let $\mu$ be a good measure and $m=\E_\mu h(0)$. Then $m\notin(k,k+1)$ for every integer $k$.
\steps{Step 10}
\end{proposition}

\begin{center}
\begin{tabular}{@{}p{0.27\textwidth}p{0.21\textwidth}p{0.44\textwidth}@{}}
\toprule
stage & where & purpose\\
\midrule
reduction & Section~\ref{ncx:ssec:red} & only the window $(0,1)$ has to be treated\\
uniqueness & Lemma~\ref{ncx:lem:levunique} & $\{h\ge1\}$ and $\{h\le0\}$ have at most one infinite cluster each\\
non-coexistence & Lemma~\ref{ncx:lem:levnoncoex} & one of the two has no infinite cluster\\
the enclosed domain & Lemma~\ref{ncx:lem:domain} & a domain around $0$ with boundary heights at least $1$\\
the reflection step & Lemmas~\ref{ncx:lem:reflect}, \ref{ncx:lem:tilt} & in such a domain the mean is at least $1$\\
the bound on the mean & Lemma~\ref{ncx:lem:mean1} & no infinite cluster of $\{h\le0\}$ implies $m\ge1$\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Reduction to one window}\label{ncx:ssec:red}

The law of $h-k$ is good by Lemma~\ref{lem:images}, with mean $m-k$; so it suffices to show $m\notin(0,1)$. Put
\[
X=\{x:h(x)\ge1\},\qquad X^c=\{x:h(x)\le0\};
\]
these are complementary because heights are integers. The two sets are exchanged by a symmetry. The law $\mu'$ of $1-h$ is good (Lemma~\ref{lem:images}), its mean is $1-m$, and the map $h\mapsto1-h$ exchanges $X$ and $X^c$. So whatever is shown for $X$ under every
good measure holds for $X^c$. Finally, $X$ is a function of $h$ that commutes with the shifts, so every shift-invariant event defined through $X$ has probability $0$ or $1$ by ergodicity of $\mu$. \steps{Step 10.0}

\subsection{One of the two level sets has no infinite cluster}

\begin{lemma}[Uniqueness for level sets]\label{ncx:lem:levunique}
Under the hypotheses of Proposition~\ref{prop:meaninterval}, $\mu$-almost surely $X$ has at most one infinite cluster, and so has $X^c$.
\steps{Step 10.3}
\end{lemma}
The proof, in Appendix~\ref{ncx:app:levunique}, follows that of Proposition~\ref{ncx:prop:unique}. The surgery raises all heights on a ball $L_k$ to at least $1$, so that $L_k\subset X(h^n)$ and all infinite clusters of $X$ that meet $L_k$ are joined. As the set changes on $L_n$ only, no
infinite cluster is created, and several infinite clusters lead to a contradiction with ergodicity or with Lemma~\ref{ncx:lem:trif}. The theorem of Burton and Keane cannot be quoted instead of this. It asks that every recolouring of finitely many
sites keep a positive probability, which is not known for $X$. \steps{Step 10.2, Step 10.3}

\begin{lemma}[Non-coexistence for level sets]\label{ncx:lem:levnoncoex}
Under the hypotheses of Proposition~\ref{prop:meaninterval}, $\mu$-almost surely $X$ and $X^c$ do not both have an infinite cluster. Consequently, almost surely $X$ has no infinite cluster, or almost surely $X^c$ has none.
\steps{Step 10.4}
\end{lemma}
\begin{proof}
The events that $X$, respectively $X^c$, has an infinite cluster are shift-invariant and have probability $0$ or $1$. If both had an infinite cluster with positive probability, both events would have probability $1$, and by Lemma~\ref{ncx:lem:levunique} each set would almost surely
have exactly one infinite cluster. Let $\omega$ be the bond configuration of Lemma~\ref{ncx:lem:dual} for $S=X$. Then almost surely $\omega$ and $\omega^*$ each have a unique infinite component. The law of $\omega$ is translation-invariant.
It has the FKG inequality for all increasing events, also those that depend on infinitely many edges, because raising $h$ enlarges $X$ and $\mu$ has this inequality for all increasing events of heights. This contradicts Theorem~\ref{ncx:thm:DRT}. The last claim follows, since both events
have probability $0$ or $1$ and not both have probability $1$.
\steps{Step 10.4}
\end{proof}

The hypotheses of the printed theorems used in this section are checked one by one in Appendix~\ref{ncx:app:inputs}. Planarity enters in Lemma~\ref{ncx:lem:levnoncoex} only. \steps{Step 10.7}

\subsection{The enclosed domain}

Suppose now that $X^c=\{h\le0\}$ has almost surely no infinite cluster. We reveal the heights from outside: first those off $L_n$, then, again and again, those of the neighbours of any revealed vertex of height at most $0$. When this stops, the revealed
vertices next to the unrevealed domain all have height at least $1$. Let $\mathcal R_n=\mathcal R_n(h)$ be the smallest set of vertices that contains the complement of $L_n$ and contains with every vertex $x$ of height $h(x)\le0$ also all neighbours of $x$. Let $D_n=D_n(h)$ be its
complement, a random subset of the finite set $L_n$. \steps{Step 10.5}

\begin{lemma}[The enclosed domain]\label{ncx:lem:domain}
Let $\mu$ be a good measure and $n\ge1$.
\begin{enumerate}
\item[(a)] Every vertex outside $D_n$ that is adjacent to $D_n$ has height at least $1$.
\item[(b)] For every fixed $D\subset L_n$ the event $\{D_n=D\}$ depends on the heights off $D$ only.
\item[(c)] If $D$ is non-empty and $\mu(D_n=D)>0$, then on the event $\{D_n=D\}$ the conditional law of the heights on $D$ given those off $D$ is $\gamma_D(\cdot\,|\,h)$.
\item[(d)] If $\{h\le0\}$ has $\mu$-almost surely no infinite cluster, then $\mu(0\notin D_n)\to0$ as $n\to\infty$.
\end{enumerate}
\steps{Step 10.5}
\end{lemma}
\begin{proof}
(a) If such a vertex had height at most $0$, its neighbour in $D_n$ would be in $\mathcal R_n$.

(b) Let $D_n(h)=D$ and let $g$ be the restriction of $h$ to the complement of $D$. This complement contains the complement of $L_n$ and is closed under the rule, for $g$ as for $h$; so $\mathcal R_n$ computed from $g$ is contained in it. On the other hand, when $\mathcal R_n(h)$ is built up step by step,
only heights at vertices off $D$ are consulted, so each step is also valid for $g$, and $\mathcal R_n$ computed from $g$ contains the complement of $D$. So $D$ is determined by $g$.

(c) This is the Gibbs property $\mu\gamma_D=\mu$ together with (b).

(d) Let $0\notin D_n$. As $0\in L_n$, the origin entered $\mathcal R_n$ as a neighbour of some $v_1\in\mathcal R_n$ with $h(v_1)\le0$. Either $v_1$ is outside $L_n$, or it entered before $0$ in the same way through some $v_2$, and so on. The chain ends after finitely many steps, and it is a path in $X^c$ from a neighbour of $0$ to a vertex outside
$L_n$. (Nothing is said of $h(0)$ itself.) So one of the six neighbours of $0$ lies in a cluster of $X^c$ that leaves $L_n$. These events decrease in $n$, and on their intersection one of the six neighbours lies in a cluster of $X^c$ that leaves every $L_n$, which is infinite. By hypothesis this has probability $0$.
\steps{Step 10.5}
\end{proof}

\subsection{The reflection step}

It remains to see that in a domain whose boundary heights are at least $1$ the mean height is at least $1$. The reason is a reflection. The map $u\mapsto2-u$ reverses the order and fixes the level $1$. A configuration $u$ and its mirror image have the same interactions inside the domain,
but the boundary, being at height at least $1$, favours the higher one of the two. %
 The next lemma puts this in a form to which the four functions theorem of Ahlswede and Daykin applies. We write $u\vee v$ and $u\wedge v$ for the coordinatewise maximum and minimum, and $2-v$ for the configuration with the heights $2-v(x)$. We recall that convexity of $V$ gives
\begin{equation}\label{ncx:eq:LC}
w(a)w(b)\le w(c)w(d)\qquad\text{whenever }a\le c,d\le b\text{ are integers with }a+b=c+d .
\end{equation}
\steps{Section 0, Step 10.5}

\begin{lemma}[The reflection inequality]\label{ncx:lem:reflect}
Let $D$ be a finite non-empty set of vertices, with a height at least $1$ prescribed at every vertex off $D$ adjacent to $D$. For $u\in\Z^D$ let $F(u)=\prod_{xy}w(u(x)-u(y))$, the product over the edges that meet $D$, with $u$ equal to the prescribed heights off $D$. Then
\[
F(u\vee v)\,F(2-(u\wedge v))\ \ge\ F(u)\,F(2-v)\qquad\text{for all }u,v\in\Z^D .
\]
\steps{Step 10.5}
\end{lemma}
\begin{proof}
$F$ is a product of non-negative factors over edges, so it suffices to show the inequality for each factor $f$ in place of $F$.

\emph{Both ends $x,y$ in $D$.} Here $f(u)=w(u(x)-u(y))$, and $f(2-v)=f(v)$ since $w$ is even. So the claim is $f(u\vee v)f(u\wedge v)\ge f(u)f(v)$. If the pairs $(u(x),u(y))$ and $(v(x),v(y))$ are ordered coordinatewise, there is equality. Otherwise we may assume $u(x)\ge v(x)$ and $u(y)\le v(y)$, the claim being
symmetric in $u$ and $v$. The differences for the maximum and the minimum, $u(x)-v(y)$ and $v(x)-u(y)$, lie between $v(x)-v(y)$ and $u(x)-u(y)$, and the two pairs have equal sums. This is \eqref{ncx:eq:LC}.

\emph{One end $x$ in $D$, the other of height $b\ge1$.} Here $f(u)=w(u(x)-b)$; write $u,v$ for $u(x),v(x)$. If $u\ge v$, both sides equal $f(u)f(2-v)$. If $u<v$, the claim is $w(v-b)\,w(2-u-b)\ge w(u-b)\,w(2-v-b)$, which, as $w$ is even, reads
\[
w(v-b)\,w(u+b-2)\ \ge\ w(u-b)\,w(v+b-2).
\]
The arguments on the two sides have equal sums, and $u-b$ is the smallest and $v+b-2$ the largest of the four: $u-b\le v-b$ and $u+b-2\le v+b-2$ because $u<v$, and $u-b\le u+b-2$ and $v-b\le v+b-2$ because $b\ge1$. So this is \eqref{ncx:eq:LC} again.
\steps{Step 10.5}
\end{proof}
The second case is where the hypothesis on the boundary heights is used. Values $V=\infty$ do no harm, since all inequalities hold with zero factors.

\begin{lemma}[Ahlswede and Daykin {\cite[Corollary]{AD78}}]\label{ncx:lem:AD}
Let $\alpha,\beta,\gamma,\delta$ be non-negative functions on a finite distributive lattice $Q$ with $\alpha(a)\beta(b)\le\gamma(a\vee b)\delta(a\wedge b)$ for all $a,b\in Q$. Then
$\sum_Q\alpha\,\sum_Q\beta\le\sum_Q\gamma\,\sum_Q\delta$.
\steps{Step 10.5, Step 10.7}
\end{lemma}

\begin{lemma}[The upward tilt]\label{ncx:lem:tilt}
In the setting of Lemma~\ref{ncx:lem:reflect} let $0\in D$ and $0<\sum_uF(u)<\infty$, and suppose that $u(0)$ is integrable under the probability law on $\Z^D$ proportional to $F$. Then its mean is at least $1$.
\steps{Step 10.5}
\end{lemma}
\begin{proof}
For $M\ge2$ let $Q_M=\{-M+2,\dots,M\}^D$. This box is chosen so that $u\mapsto2-u$ maps it onto itself. It is a product of finite chains, hence a finite distributive lattice under the coordinatewise order. Put $F'(u)=F(2-u)$ and $g(u)=u(0)+M$, which is non-decreasing and at least $2$ on $Q_M$. By Lemma~\ref{ncx:lem:reflect} and
$g(v)\le g(u\vee v)$,
\[
g(v)F'(v)\cdot F(u)\ \le\ g(u\vee v)F(u\vee v)\cdot F'(u\wedge v)\qquad(u,v\in Q_M).
\]
Lemma~\ref{ncx:lem:AD} with $\alpha=gF'$, $\beta=F$, $\gamma=gF$, $\delta=F'$ gives
\[
\sum_{Q_M}gF'\,\sum_{Q_M}F\ \le\ \sum_{Q_M}gF\,\sum_{Q_M}F' .
\]
The substitution $u\mapsto2-u$ shows that $\sum F'=\sum F$ and $\sum gF'=\sum(2-u(0)+M)F(u)$. For large $M$ we have $\sum_{Q_M}F>0$, and dividing by it we get $\sum(2-u(0))F(u)\le\sum u(0)F(u)$, that is
\[
\sum_{u\in Q_M}(u(0)-1)F(u)\ \ge\ 0 .
\]
Divide by the sum of $F$ over $\Z^D$ and let $M\to\infty$; the limit is justified by dominated convergence.
\steps{Step 10.5}
\end{proof}

There is a shorter way to this lemma, that of the proof of \cite[Lemma~5.5]{Lam20}. Under $\gamma_D(\cdot\,|\,\psi)$ the configuration $2-h$ has the law $\gamma_D(\cdot\,|\,2-\psi)$. If $\psi\ge1$ next to $D$, then $2-\psi\le\psi$ there, and the mean of $h(0)$ is monotone in the boundary values, by the lattice condition of Section~\ref{mea:sec}; so it is at least $2$ minus itself. We have
given the direct proof because it runs parallel to that of Lemma~\ref{spi:lem:mean}.

\begin{lemma}[The bound on the mean]\label{ncx:lem:mean1}
Under the hypotheses of Proposition~\ref{prop:meaninterval}, suppose that $\{h\le0\}$ has $\mu$-almost surely no infinite cluster. Then $m\ge1$.
\steps{Step 10.5}
\end{lemma}
\begin{proof}
Fix $n\ge1$ and a set $D\subset L_n$ with $0\in D$ and $\mu(D_n=D)>0$. On the event $\{D_n=D\}$ the conditional law of the heights on $D$ given those off $D$ is proportional to the function $F$ of Lemma~\ref{ncx:lem:reflect} with the prescribed heights $h$, which are at least $1$ next to $D$; this is
Lemma~\ref{ncx:lem:domain}(a), (c). The sum of $F$ is positive and finite, $\mu$-almost surely, as $\gamma_D(\cdot\,|\,h)$ is a normalised law with this weight, and $h(0)$ is almost surely integrable under the conditional law because $\E_\mu|h(0)|<\infty$. So Lemma~\ref{ncx:lem:tilt} gives $\E_\mu[h(0)\,|\,h\text{ off }D]\ge1$ on $\{D_n=D\}$.
This event depends on the heights off $D$ only. We multiply by its indicator, integrate, and add over the finitely many $D$:
\[
\E_\mu\bigl[(h(0)-1)\,\mathbf 1\{0\in D_n\}\bigr]\ \ge\ 0 .
\]
Therefore
\[
m-1\ \ge\ \E_\mu\bigl[(h(0)-1)\,\mathbf 1\{0\notin D_n\}\bigr]\ \longrightarrow\ 0\qquad(n\to\infty),
\]
by Lemma~\ref{ncx:lem:domain}(d) and dominated convergence, as $h(0)$ is integrable.
\steps{Step 10.5}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:meaninterval}]
By the reduction we have to show $m\notin(0,1)$. By Lemma~\ref{ncx:lem:levnoncoex} one of two cases holds. If $X^c=\{h\le0\}$ has almost surely no infinite cluster, then $m\ge1$ by Lemma~\ref{ncx:lem:mean1}. If $X=\{h\ge1\}$ has almost surely no infinite cluster, we apply Lemma~\ref{ncx:lem:mean1} to the law $\mu'$ of $1-h$. It is good,
its set of heights at most $0$ is $X$, and its mean is $1-m$. So $1-m\ge1$, that is $m\le0$.
\steps{Step 10.0, Step 10.6}
\end{proof}
\space%
\section{From bounded means to a good measure}\label{mea:sec}

The proof of delocalisation is by contradiction: one assumes that the mean heights stay bounded in all finite volumes and studies an
infinite-volume measure that this assumption provides. This section constructs that measure. The one idea is to take two independent
copies of the field and to exchange them on large random regions at no cost in energy; if the measure were not extremal, the
exchange would produce a law of minimal free energy that is a Gibbs measure and has, with positive probability, two infinite clusters of one kind.
An ergodic component of this law is a shift-invariant, ergodic Gibbs measure for the two height functions and the reserves, with finite means. Such a measure cannot have two or more clusters of this kind. The difficulty lies in the last two of the properties we need. An invariant Gibbs measure
with finite mean comes from the bounded means by averaging over shifts and passing to a limit, and an ergodic one by decomposing it;
but the FKG inequality, which holds in every finite volume, is not simply inherited along this way.
It is inherited by an \emph{extremal} measure, and most of the section is devoted to extremality.

The method is Sheffield's \emph{cluster swapping} \cite{She05}, and the main steps have their counterparts there: we say at each of them
which. A short version of arguments of this kind for uniform graph homomorphisms from $\Z^d$ to $\Z$ is in Chandgotia, Peled, Sheffield and Tassy~\cite[Section~4]{CPST21}. We write the argument out in full for heights (not only their gradients) of finite mean, for potentials that may take the
value infinity, and for the graphs described next.
The longer proofs and most of the measure-theoretic bookkeeping are in Appendix~\ref{mea:app}.

\subsection{Setting and statement}\label{mea:ssec:setting}

The construction does not use that the lattice is triangular, nor that it is planar, and we state it in the generality in which the proof runs. It
extends the setting of Definition~\ref{def:setting}.

\emph{The graph.} Let $m\ge2$ and let $d_1,\dots,d_m$ be nonzero vectors of $\Z^2$ with $d_i\ne\pm d_j$ for $i\ne j$ that generate
$\Z^2$ as a group. The graph $T$ has vertex set $\Z^2$, and $x$ is adjacent to $x\pm d_i$, $i=1,\dots,m$. An edge between $x$ and $x\pm d_i$
is \emph{of class $i$}; shifts, that is translations by $\Z^2$, preserve the classes. Each vertex has $2m$ neighbours, and $T$ is connected because the $d_i$ generate $\Z^2$. We write $d(x,y)$ for the graph distance and
$\kappa\ge1$ for the largest modulus of a coordinate of $d_1,\dots,d_m$, so that an edge changes each coordinate by at most $\kappa$.
For a finite set $D$ of vertices, $\partial D$ is the set of vertices off $D$ adjacent to $D$, $E(D)$ is the set of edges with at least one end in
$D$, and $I(D)$ the set of edges with both ends in $D$. Two families of finite sets are used, the balls and the boxes
\[
L_n=\{x:d(0,x)\le n\},\qquad B_N=\{0,\dots,N-1\}^2 .
\]
\steps{D.0}

\emph{The potentials.} For each class $i$ let $V_i:\Z\to[0,\infty]$ be even and convex with $V_i(0)=0$, where convexity means
$V_i(s)\le\lambda V_i(p)+(1-\lambda)V_i(q)$ for all integers $p\le s\le q$, $s=\lambda p+(1-\lambda)q$. Put $w_i=e^{-V_i}$ and assume
\begin{equation}\label{mea:eq:pot}
w_i(1)>0,\qquad \sum_{k\in\Z}w_i(k)<\infty\qquad(i=1,\dots,m).
\end{equation}
The value $V_i=\infty$, that is $w_i=0$, is allowed: heights may be subject to a hard wall. The first condition in \eqref{mea:eq:pot}
says that neighbouring heights may differ by one. It is used in two places: for potentials that take the value infinity, in the proof that an open edge stays open when the higher copy is raised (Lemma~\ref{mea:lem:raise}), and
when a configuration is raised to a cone of slope one (Lemma~\ref{mea:lem:cone}). No relation between the different $V_i$ is assumed. For an edge $e=xy$ of class $i$ we write
$V_e=V_i$, $w_e=w_i$, and we put $\Sigma=\max_i\sum_kw_i(k)\ge1$. \steps{D.0, D.29, D.41}

\emph{The measures.} Let $\Omega=\Z^{\Z^2}$ with the product $\sigma$-algebra. A height function $h\in\Omega$ is \emph{admissible} if
$V_e(h(x)-h(y))<\infty$ on every edge $e=xy$. For finite $D$ and $\psi\in\Omega$ let
\[
Z_D(\psi)=\sum_{h}\ \prod_{e=xy\in E(D)}w_e(h(x)-h(y)),
\]
the sum over the $h$ with $h=\psi$ off $D$; if $Z_D(\psi)>0$, let $\gamma_D(\cdot|\psi)$ be the law on these $h$ with the normalised weights (if $Z_D(\psi)=0$, it is by convention the point mass at $\psi$; this never happens
with positive probability below). A \emph{Gibbs measure} is a probability measure $\mu$ on $\Omega$ that gives probability one to the admissible
height functions and satisfies $\mu\gamma_D=\mu$ for every finite $D$. We write $\E_D$ for the mean under $\gamma_D(\cdot|0)$, the
boundary value being $0$. Shifts act by $(\theta_vh)(x)=h(x+v)$, $v\in\Z^2$; a law is \emph{shift-invariant} if all $\theta_v$ preserve it, and a
shift-invariant law is \emph{ergodic} if every event $A$ with $\theta_v^{-1}A=A$ for all $v$ has probability $0$ or $1$. Finally let
$\mathcal O_D$ be the $\sigma$-algebra generated by the heights off $D$, and $\mathrm{TAIL}=\bigcap_n\mathcal O_{L_n}$ the tail
$\sigma$-algebra; a law is \emph{extremal} if it is trivial on $\mathrm{TAIL}$. An event $A$ is \emph{increasing} if $h\in A$ and
$h\le h'$ at every vertex imply $h'\in A$. \steps{D.0, D.59, D.61}

The \emph{localisation hypothesis} is
\begin{equation*}\tag{H}\label{hyp:local}
C:=\sup_{D}\ \E_D|h(x)|<\infty\quad\text{for some vertex }x,\ \text{the supremum over all finite sets }D\text{ of vertices}.
\end{equation*}
Since the family of all finite sets is shift-invariant, the same $C$ then serves every $x$. \steps{D.0}

\begin{theorem}[A good measure under localisation]\label{thm:measure}
Let $d_1,\dots,d_m$ be nonzero vectors that generate $\Z^2$, $d_i\ne\pm d_j$ for $i\ne j$, and let $T$ be the graph on $\Z^2$ with the
edges $\{x,x\pm d_i\}$. For $i=1,\dots,m$ let $V_i:\Z\to[0,\infty]$ be even and convex with $V_i(0)=0$, $w_i=e^{-V_i}$, $w_i(1)>0$ and
$\sum_kw_i(k)<\infty$; let $V_i$ act on the edges $\{x,x\pm d_i\}$. Assume \eqref{hyp:local}. Then there is a probability measure $\nu$ on $\Z^{\Z^2}$
with the following properties.
\begin{enumerate}
\item[(1)] $\nu$ is shift-invariant.
\item[(2)] $\nu$ is a Gibbs measure; in particular it is concentrated on admissible heights.
\item[(3)] $\nu$ is ergodic.
\item[(4)] $\E_\nu|h(x)|=\E_\nu|h(0)|<\infty$ for every $x$.
\item[(5)] $\nu$ satisfies the FKG inequality: $\nu(A\cap B)\ge\nu(A)\nu(B)$ for all increasing events $A$, $B$, not only for those depending on finitely many heights.
\item[(6)] $\nu$ is extremal.
\end{enumerate}
The images of $\nu$ under the maps $h\mapsto h-k$ $(k\in\Z)$ and $h\mapsto-h$, and under their compositions, have the properties (1)--(6) as well.

In particular, if $T$ is the triangular lattice, with one potential $V$ on all edges, then under \eqref{hyp:local} there is a good measure in the sense of
Definition~\ref{def:good}.
\steps{D.61}
\end{theorem}

For convex nearest-neighbour potentials on $\Z^2$, Sheffield proves that for every slope $u\in U_\Phi$ (in his notation) there is a unique minimal gradient phase, and that it is extremal \cite[Theorem~9.1.1]{She05}. Theorem~\ref{thm:measure} is a statement of this kind for the heights themselves, obtained from~\eqref{hyp:local}, and on the graphs described above.

\begin{remark}[Three graphs]\label{mea:rem:cases}
The \emph{triangular lattice} is the case $m=3$, $d_1=(1,0)$, $d_2=(0,1)$, $d_3=(1,-1)$; the theorem holds there with one potential, or
with a different potential for each of the three directions. The \emph{square lattice} with a horizontal potential $V_h$ and a vertical potential $V_v$ is the case $m=2$,
$d_1=(1,0)$, $d_2=(0,1)$. Adding $d_3=(1,-1)$ and $d_4=(1,1)$ to the latter gives the graph of the king's moves, $m=4$. In all three cases $\kappa=1$. The
last graph is not planar: the points of $\{0,\dots,4\}^2$ span a subgraph with $25$ vertices and $20+20+16+16=72$ edges, while a simple planar graph with $25$
vertices has at most $3\cdot25-6=69$. On the triangular and on the square lattice the sphere $\partial L_n$ has $6(n+1)$ and $4(n+1)$ points; in
general it has at most a constant times $n+1$ points (Lemma~\ref{mea:lem:spheres}), and this is all that the proof needs. \steps{D.61, D.64}
\end{remark}

Hypothesis \eqref{hyp:local} is used in the second stage below and nowhere else; a weaker form suffices, see Remark~\ref{box:rem:weaker}. The theorem makes no assumption on the size of
$V_i(1)$ or of the second differences of $V_i$: the threshold $\log2$ of the delocalisation theorem plays no part here.

\subsection{The stages of the construction}\label{mea:ssec:route}

The proof has seven stages. Free energy, that is energy minus entropy, per site, is the tool of the first three and of the fifth: it is minimal, with value $\ell$, for the
measure $\nu$ that the first three stages construct, and a law of minimal free energy has to be a Gibbs measure.

\begin{center}
\begin{tabular}{p{3.5cm}p{8.7cm}p{2.7cm}}
\toprule
stage & purpose & where\\
\midrule
the floor & no shift-invariant law of finite mean has free energy per site below the limit free energy $\ell$ & Prop.~\ref{mea:prop:floor}\\
averaging & \eqref{hyp:local} gives a shift-invariant Gibbs measure that attains $\ell$ & Prop.~\ref{mea:prop:average}\\
an ergodic component & an ergodic one, $\nu$, still attains $\ell$ & Prop.~\ref{mea:prop:ergodic}\\
the exchange & two independent copies of $\nu$ can be exchanged on suitable random regions without changing the total energy & Section~\ref{mea:ssec:exchange}\\
non-coexistence & the infinite clusters on which one copy is above, and those on which it is below the other, do not both occur & Prop.~\ref{mea:prop:coex}\\
extremality & hence the extremal components of $\nu$ are ordered; as their means agree, they are equal & Prop.~\ref{mea:prop:extremal}\\
the FKG inequality & it holds in finite volume and passes to the extremal measure $\nu$ & Prop.~\ref{mea:prop:fkg}\\
\bottomrule
\end{tabular}
\end{center}
\steps{D.16, D.21, D.24, D.28, D.48, D.57, D.60}

Two facts about convex potentials are used throughout.

\begin{lemma}[Convex pairs]\label{mea:lem:V}
Let $V=V_i$ and $w=w_i$ for some $i$. \textup{(a)} If $p\le s,t\le q$ are integers with $s+t=p+q$, then
\begin{equation}\label{mea:eq:pairs}
V(s)+V(t)\le V(p)+V(q),\qquad\text{equivalently}\qquad w(p)w(q)\le w(s)w(t).
\end{equation}
\textup{(b)} There are $c_0>0$ and $c_1<\infty$, the same for all $i$, with $V(k)\ge c_0|k|-c_1$ for all $k$; so $V(k)\to\infty$ as $|k|\to\infty$ and
$\sum_kw(k)^{1/2}<\infty$. \textup{(c)} $V$ is non-decreasing on $k\ge0$.
\steps{D.1}
\end{lemma}
\begin{proof}
(a) If the right side is infinite there is nothing to prove, and if $p=q$ it is trivial. Otherwise $V$ is finite on the integers of $[p,q]$, and $s=\lambda p+(1-\lambda)q$,
$t=(1-\lambda)p+\lambda q$ with $\lambda\in[0,1]$; add the two convexity inequalities. (c) For $0\le j\le k$ the point $j$ lies in $[-k,k]$, so $V(j)\le\max(V(-k),V(k))=V(k)$.
(b) As the weights are summable, $V(k_0)>0$ for some $k_0\ge1$. If $V(k_0)=\infty$, then $V=\infty$ for $|k|\ge k_0$ by (c), and any $c_0$ works with $c_1=c_0k_0$. If
$V(k_0)<\infty$, convexity on $[0,k]$ and $V(0)=0$ give $V(k)\ge kV(k_0)/k_0$ for $k\ge k_0$, and $V\ge0$ for the other $k\geq 0$; so $c_0=V(k_0)/k_0$, $c_1=V(k_0)$ will do. The
smallest $c_0$ and the largest $c_1$ over $i=1,\dots,m$ serve all $i$.
\steps{D.1}
\end{proof}

\begin{lemma}[Partition functions]\label{mea:lem:Z}
For finite $D$: $Z_D(\psi)\le\Sigma^{|D|}$ for every $\psi$; $Z_D(0)\ge1$; and $Z_D(\psi)>0$ if $\psi$ is admissible.
If $B$ is a finite connected set and $x_0\in B$, the sum of $\prod_{e=xy\in I(B)}w_e(h(x)-h(y))$ over the $h\in\Z^B$ with $h(x_0)=0$ is at most $\Sigma^{|B|-1}$.
\steps{D.2}
\end{lemma}
\begin{proof}
Since $T$ is infinite and connected and $D$ is finite, there is a forest of $|D|$ edges of $E(D)$ in which each vertex of $D$ has one edge towards a root off $D$. Bound the
weights of all other edges by $1$ and sum over the vertices of $D$ from the leaves to the roots; each sum is at most $\Sigma$. The configuration $h=0$ has weight $1$ for
$\psi=0$, and $h=\psi$ has positive weight if $\psi$ is admissible.
For the last claim do the same with a spanning tree of $B$ rooted at $x_0$.
\steps{D.2}
\end{proof}

\subsection{Free energy: the floor}\label{mea:ssec:floor}

For a finite set $B$ let $H_B(h)=\sum_{e=xy\in I(B)}V_e(h(x)-h(y))$ be the energy inside $B$. For a law $\rho$ on $\Z^B$ with finite means $\E_\rho|h(x)|$ its Shannon
entropy $S(\rho)=-\sum_a\rho(a)\log\rho(a)$ is finite (Lemma~\ref{mea:lem:shannon}), and we put
\[
F_B(\rho)=\E_\rho H_B-S(\rho)\in(-\infty,\infty].
\]
For a law on $\Omega$, $F_B$ and $S$ on $B$ refer to its marginal on $\Z^B$. We need a lower bound of $F_{B_N}$ over \emph{all} laws, whatever boundary
values they favour. It rests on the fact that zero boundary values are the best ones. \steps{D.0, D.8}

\begin{lemma}[Zero boundary values maximise the partition function]\label{mea:lem:zero}
$Z_D(\psi)\le Z_D(0)$ for every finite $D$ and every $\psi\in\Omega$.
\steps{D.12}
\end{lemma}
\begin{proof}
The idea is to average two height functions with opposite boundary values. For $x\in\Z^D$ let $W_\psi(x)$ be the summand of $Z_D(\psi)$ at $h=x$. For
$x,y\in\Z^D$ let $\underline u=\lfloor(x+y)/2\rfloor$ and $\overline u=\lceil(x+y)/2\rceil$, coordinate by coordinate. We claim that
\begin{equation}\label{mea:eq:mid}
W_\psi(x)\,W_{-\psi}(y)\le W_0(\underline u)\,W_0(\overline u).
\end{equation}
Extend $x$ by $\psi$, $y$ by $-\psi$ and $\underline u,\overline u$ by $0$ off $D$; as $(\psi+(-\psi))/2=0$, the rounding formulas hold off $D$ too. Let $pq$ be an edge of $E(D)$, and let
$\alpha=x_p-x_q$, $\beta=y_p-y_q$, $s=\underline u_p-\underline u_q$, $t=\overline u_p-\overline u_q$. Then $s+t=\alpha+\beta$, and $|s-(\alpha+\beta)/2|\le1/2$ because rounding down lowers each
of the two values by $0$ or $1/2$. If $\alpha+\beta$ is even, this forces $s=t=(\alpha+\beta)/2$; if it is odd, then $\alpha\ne\beta$ and $s,t$ are the two integers next to $(\alpha+\beta)/2$. In both cases $s$ and $t$
lie between $\alpha$ and $\beta$, so $w_{pq}(\alpha)w_{pq}(\beta)\le w_{pq}(s)w_{pq}(t)$ by \eqref{mea:eq:pairs}. Multiplying over $E(D)$ gives \eqref{mea:eq:mid}.

By a theorem of Halikias, Klartag and Slomka \cite[Theorem~1.2]{HKS} (with $\lambda=1/2$; for $n=1$ this case is due to Klartag and Lehec \cite[Theorem~1.4]{KL19}), a pointwise inequality of the form \eqref{mea:eq:mid} between non-negative functions on $\Z^n$ implies the same inequality between
their sums. So $Z_D(\psi)Z_D(-\psi)\le Z_D(0)^2$. (For $\psi=0$, \eqref{mea:eq:mid} is discrete midpoint convexity of $-\log W_0$. For functions with values in $\Z\cup\{\infty\}$ this property characterises the $L^\natural$-convex functions by a theorem of Fujishige and Murota \cite[Theorems~3 and~4]{FM00}; for values in $\R\cup\{\infty\}$ see \cite[Section~1 and Theorem~2.8]{MMTT}.) The substitution $x\mapsto-x$ and evenness give $Z_D(-\psi)=Z_D(\psi)$; all numbers are finite by Lemma~\ref{mea:lem:Z}, and we take square roots.
\steps{D.12}
\end{proof}

The same averaging of two configurations, applied to opposite gradients on one edge, bounds the law of the height difference on an edge, uniformly in the finite set. We state it for general graphs, because it will also be used outside the setting of this section.

\begin{lemma}[Gradients are bounded uniformly in the finite set]\label{grd:lem:gradient}
Let $G$ be a connected, locally finite, infinite graph. Let every edge $e$ carry an even convex function $V_e:\Z\to[0,\infty]$ with $V_e(0)=0$ and $\sum_ke^{-V_e(k)}<\infty$; no invariance is assumed, and the value $\infty$ is allowed. For a finite set $D$ of vertices let $\PP_D$ be the law of the heights that are $0$ off $D$, with the weight $\prod_{e=xy}e^{-V_e(h(x)-h(y))}$ over the edges with at least one end in $D$, and $\E_D$ its mean.
\begin{enumerate}
\item[(a)] For every finite $D$, every edge $e=ab$ and every $k\in\Z$
\begin{equation}\label{grd:eq:gradient}
\PP_D\bigl(h(a)-h(b)=k\bigr)\ \le\ e^{-V_e(k)}\,\PP_D\bigl(h(a)-h(b)=0\bigr).
\end{equation}
\item[(b)] Let $c_e=\sum_{k\in\Z}|k|e^{-V_e(k)}$. Then $c_e<\infty$, and $\E_D|h(a)-h(b)|\le c_e$ for every finite $D$.
\item[(c)] For a path $\pi$ in $G$ let $c(\pi)$ be the sum of the $c_e$ over its edges. If $\pi$ joins $x$ to $y$, then for every finite $D$
\[
\bigl|\E_D|h(x)|-\E_D|h(y)|\bigr|\le c(\pi),\qquad\text{and}\qquad \E_D|h(x)|\le c(\pi)\ \text{ if } y\notin D .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $a,b\notin D$, the difference is $0$ and the inequality is trivial. Let $e$ have an end in $D$. For $u\in\Z^D$, extended by $0$ off $D$, let $W_0(u)$ be its weight, as in the proof of Lemma~\ref{mea:lem:zero}. The sum of $W_0$ is finite, by summation along a forest rooted off $D$, and at least $W_0(0)=1$. Let $u,u'\in\Z^D$ with $u(a)-u(b)=k$ and $u'(a)-u'(b)=-k$, and let $\underline u=\lfloor(u+u')/2\rfloor$, $\overline u=\lceil(u+u')/2\rceil$, coordinate by coordinate. Then $u(a)+u'(a)=u(b)+u'(b)$. So the two ends of $e$ are rounded in the same way, and
\[
\underline u(a)-\underline u(b)=\overline u(a)-\overline u(b)=0 .
\]
For the edges other than $e$ the proof of \eqref{mea:eq:mid} with $\psi=0$ applies as it stands: it treats each edge by itself and uses only that the potential of the edge is even and convex. The edge $e$ contributes $e^{-2V_e(k)}$ to $W_0(u)W_0(u')$ and $1$ to $W_0(\underline u)W_0(\overline u)$. Hence
\[
W_0(u)\,W_0(u')\ \le\ e^{-2V_e(k)}\,W_0(\underline u)\,W_0(\overline u).
\]
Let $f_j$ be the product of $W_0$ with the indicator of $\{u(a)-u(b)=j\}$. We have shown that $f_k(u)f_{-k}(u')\le e^{-2V_e(k)}f_0(\underline u)f_0(\overline u)$ for all $u,u'\in\Z^D$; where the left side does not vanish this is the last display, and elsewhere it is trivial. By \cite[Theorem~1.2]{HKS} with $\lambda=\frac12$ the same inequality holds for the sums over $\Z^D$. After division by the square of the total weight, and with $p(j)=\PP_D(h(a)-h(b)=j)$, it reads
\[
p(k)\,p(-k)\ \le\ e^{-2V_e(k)}\,p(0)^2 .
\]
The substitution $h\mapsto-h$ preserves $\PP_D$, so $p(-k)=p(k)$. Take square roots.

(b) The proof of Lemma~\ref{mea:lem:V}(b) uses only that the potential is even, convex and summable. It gives $V_e(k)\ge c_0|k|-c_1$ with $c_0>0$, hence $c_e<\infty$. Multiply \eqref{grd:eq:gradient} by $|k|$ and sum.

(c) By the triangle inequality $\bigl||h(x)|-|h(y)|\bigr|$ is at most the sum of $|h(a)-h(b)|$ over the edges $ab$ of $\pi$, whose mean is at most $c(\pi)$ by (b). If $y\notin D$, then $h(y)=0$, which gives the second inequality; and since $G$ is connected and infinite, such a $y$ exists, so that all means $\E_D|h(x)|$ are finite and the first inequality makes sense.
\end{proof}

The factor in \eqref{grd:eq:gradient} cannot be improved in this generality: if $D=\{a\}$ and $a$ has no edge other than $ab$, there is equality. The bound depends neither on $D$ nor on the other potentials. That the law of a height difference is log-concave, which contains \eqref{grd:eq:gradient} without the factor $e^{-V_e(k)}$, is used for finite tori by Sheffield, who proves log-concavity by cluster swapping \cite[Lemmas~8.2.4 and~8.2.7]{She05}; the factor makes the bound uniform. Inequality \eqref{grd:eq:gradient} does not distinguish delocalised from localised heights.

\begin{corollary}[One vertex and every vertex]\label{grd:cor:every}
Let $G$ and the $V_e$ be as in Lemma~\ref{grd:lem:gradient}.
\begin{enumerate}
\item[(a)] If $(D_n)$ is any sequence of finite sets and $\E_{D_n}|h(x)|\to\infty$ for one vertex $x$, then the same holds for every vertex. If $\sup_D\E_D|h(x)|=\infty$ for one vertex $x$, then the same holds for every vertex.
\item[(b)] If $\sup_D\E_D|h(x)|=\infty$ for some $x$, there are finite sets $D_1\subset D_2\subset\cdots$ with union $V(G)$ such that $\E_{D_n}|h(y)|\to\infty$ for every vertex $y$.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) By Lemma~\ref{grd:lem:gradient}(c) the numbers $\E_D|h(x)|$ and $\E_D|h(y)|$ differ by at most a constant that does not depend on $D$.

(b) Let $D_0=\emptyset$, and let $D_{n-1}$ be chosen. Let $A_n$ be the finite set of the vertices that are in $D_{n-1}$ or at distance at most $n$ from $x$. For each $y\in A_n$ choose a path $\pi_y$ from $x$ to $y$, and let $M_n=\max_{y\in A_n}c(\pi_y)$. Choose a finite $D_n$ with $\E_{D_n}|h(x)|>M_n+n$. By the second inequality in Lemma~\ref{grd:lem:gradient}(c) no $y\in A_n$ lies off $D_n$. So $D_n\supset A_n\supset D_{n-1}$, the union of the $D_n$ is $V(G)$, and $\E_{D_n}|h(x)|\to\infty$. Now use (a).
\end{proof}

Part~(b) says that sets with a large mean at $x$ are necessarily large around $x$. It gives \emph{some} increasing sequence and says nothing about a prescribed one.

Let $Z_N=Z_{B_N}(0)$, and for a shift-invariant law $\rho$ on $\Omega$ with $\E_\rho|h(0)|<\infty$ let
\[
e(\rho)=\sum_{i=1}^m\E_\rho V_i(h(d_i)-h(0))\in[0,\infty]
\]
be its energy per site.

\begin{proposition}[The floor]\label{mea:prop:floor}
\textup{(a)} The limit $\ell=\lim_N-N^{-2}\log Z_N$ exists and lies in $[-\log\Sigma,0]$.

\textup{(b)} Let $N\ge2\kappa+1$ and let $Y=B_N\setminus\{\kappa,\dots,N-1-\kappa\}^2$ be the ring of width $\kappa$ inside $B_N$; it has $4\kappa(N-\kappa)$ points. For every law $\rho$ on $\Z^{B_N}$ with finite means,
\begin{equation}\label{mea:eq:box}
F_{B_N}(\rho)\ \ge\ -\log Z_{N-2\kappa}-|Y|\log3-(\log2)\sum_{y\in Y}\E_\rho|h(y)| .
\end{equation}

\textup{(c)} For every shift-invariant law $\rho$ on $\Omega$ with $\E_\rho|h(0)|<\infty$ the limits $s(\rho)=\lim_NN^{-2}S(\rho\text{ on }B_N)$ and
$f(\rho)=\lim_NN^{-2}F_{B_N}(\rho)$ exist, $0\le s(\rho)<\infty$, $f(\rho)=e(\rho)-s(\rho)\in(-\infty,\infty]$, and
\[
f(\rho)\ge\ell .
\]
\steps{D.13, D.14, D.15, D.16}
\end{proposition}

The proof is in Appendix~\ref{mea:app:floor}. For (b), sum the weight $e^{-H_{B_N}}$ first over the heights in the inner square: by
Lemma~\ref{mea:lem:zero} the inner sum is at most $Z_{N-2\kappa}$, whatever the heights on the ring are. The heights on the ring are not summable by themselves, since $H_{B_N}$ does not change when a constant is added to $h$; so
they are given the extra weight $2^{-|h(y)|}$, and as $\sum_a2^{-|a|}=3$ the total mass is at most $3^{|Y|}Z_{N-2\kappa}$. Inequality \eqref{mea:eq:box} is then
the general lower bound of a relative entropy by minus the logarithm of the mass of the reference measure. The ring has $O(N)$ points, so for a shift-invariant law with finite mean its contribution disappears in the limit $N^{-2}F_{B_N}$. \steps{D.14, D.16, D.21}

\subsection{A minimiser from bounded means}\label{mea:ssec:min}

We now use \eqref{hyp:local}. Let $\nu_N=\gamma_{B_N}(\cdot|0)$, and let $\mu_N$ be the average over $v\in B_N$ of the laws of $\theta_vh$ under $\nu_N$. All means $\E_{\mu_N}|h(x)|$ are at most $C$, so along a subsequence
$\mu_N$ converges on every finite window to a probability measure $\mu$, and the averaging makes $\mu$ shift-invariant. \steps{D.17, D.18}

\begin{proposition}[Averaging]\label{mea:prop:average}
Assume \eqref{hyp:local}. The measure $\mu$ is a shift-invariant Gibbs measure with $\E_\mu|h(x)|\le C$ for all $x$, and $f(\mu)=\ell$.
\steps{D.18, D.19, D.21}
\end{proposition}

That $\mu$ is a shift-invariant Gibbs measure with this mean is shown in Appendix~\ref{mea:app:average}. To average finite-volume laws over shifts and to pass to a limit is a standard construction; Sheffield uses it for gradient measures, with a bound on the free energy of the limit \cite[Lemma~6.1.4]{She05}; see also Georgii~\cite{Geo11}, as quoted there. The point is that it attains the floor. In finite volume one has the exact identity
\begin{equation}\label{mea:eq:identity}
\E_{\nu_N}H^+-S(\nu_N)=-\log Z_N,\qquad H^+=\sum_{e=xy\in E(B_N)}V_e(h(x)-h(y)),
\end{equation}
both terms on the left being finite; and tiling the plane by boxes of a fixed size $k$ turns it into a statement on free energies in small boxes:
\begin{equation}\label{mea:eq:tiling}
\sum_{v\in\mathcal V_N}F_{v+B_k}(\nu_N)\le-k^2\log Z_N,\qquad\mathcal V_N=\{v\in\Z^2:(v+B_k)\cap B_N\ne\emptyset\}.
\end{equation}
Indeed, for each of the $k^2$ positions of the tiling the energies of the tiles add up to at most $H^+$ and their entropies to at least $S(\nu_N)$, by subadditivity. The details for \eqref{mea:eq:identity} and \eqref{mea:eq:tiling} are in
Appendix~\ref{mea:app:average}. \steps{D.17, D.18, D.19, D.20}

\begin{proof}[Proof that $f(\mu)=\ell$]
By Proposition~\ref{mea:prop:floor}(c) only $f(\mu)\le\ell$ is left. Fix $k$ and $\varepsilon>0$, and let $M_\varepsilon$ be the measure on $\Z^{B_k}$ with weights
$e^{-H_{B_k}(h)-\varepsilon\sum_{x\in B_k}|h(x)|}$. It is finite and nonzero, and for laws $\rho$ with finite means
\[
G_\varepsilon(\rho):=\mathcal H(\rho|M_\varepsilon)=F_{B_k}(\rho)+\varepsilon\sum_{x\in B_k}\E_\rho|h(x)|,
\]
where $\mathcal H(\cdot|\cdot)$ is relative entropy. So $G_\varepsilon$ is convex, and lower semicontinuous under convergence of the probabilities of single configurations
(Lemma~\ref{mea:lem:entropy}); the term with $\varepsilon$ serves only to make the reference measure finite. Let $\mu'_N$ be the average of the laws of $\theta_vh$ under $\nu_N$ over $v\in\mathcal V_N$, a set of $(N+k-1)^2$ points that contains
$B_N$. By convexity and \eqref{mea:eq:tiling},
\[
G_\varepsilon(\mu'_N\text{ on }B_k)\le\frac{-k^2\log Z_N}{(N+k-1)^2}+\varepsilon k^2C .
\]
Since $|B_N|/|\mathcal V_N|\to1$, $\mu'_N-\mu_N\to0$ in total variation, so $\mu'_N$ converges to $\mu$ on $B_k$ along the same subsequence. Lower semicontinuity and Proposition~\ref{mea:prop:floor}(a) give
$F_{B_k}(\mu)\le G_\varepsilon(\mu\text{ on }B_k)\le k^2\ell+\varepsilon k^2C$. Let $\varepsilon\to0$, divide by $k^2$ and let $k\to\infty$.
\steps{D.21}
\end{proof}

\begin{proposition}[An ergodic minimiser]\label{mea:prop:ergodic}
Assume \eqref{hyp:local}. There is a measure $\nu$ on $\Omega$ that is shift-invariant, ergodic and Gibbs, with $\E_\nu|h(0)|<\infty$, $e(\nu)<\infty$ and $f(\nu)=\ell$. So $F_{B_N}(\nu)$ is finite for each
$N$ and $F_{B_N}(\nu)=\ell N^2+o(N^2)$.
\steps{D.24}
\end{proposition}
\begin{proof}
Decompose $\mu$ into its ergodic components $\mu^\omega$, $\mu=\int\mu^\omega\,\mu(d\omega)$. Almost every component is shift-invariant, ergodic, of finite mean, and a Gibbs measure
(Lemmas~\ref{mea:lem:components} and~\ref{mea:lem:compgibbs}). The energy is affine, $e(\mu)=\int e(\mu^\omega)\mu(d\omega)$, as all $V_i\ge0$, and it is finite because $e(\mu)=\ell+s(\mu)$. The entropy per site satisfies
\begin{equation}\label{mea:eq:entropycomp}
s(\mu)\le\int s(\mu^\omega)\,\mu(d\omega)<\infty
\end{equation}
(Lemma~\ref{mea:lem:entropycomp}; this inequality is all we need). Hence $\int f(\mu^\omega)\mu(d\omega)\le e(\mu)-s(\mu)=f(\mu)=\ell$, while $f(\mu^\omega)\ge\ell$ for almost every $\omega$ by the floor. So
$f(\mu^\omega)=\ell$ almost surely, and we may take for $\nu$ one component with all these properties. Finiteness of $e(\nu)$ makes $\E_\nu H_{B_N}$ finite.
\steps{D.24}
\end{proof}

From here on $\nu$ is this measure, and \eqref{hyp:local} is not used again.

\subsection{The exchange}\label{mea:ssec:exchange}

Take two independent copies $\varphi^1,\varphi^2$ of $\nu$, and compare $\varphi^2$ with $\varphi^1+c$, where $c$ is an integer. If one exchanges the two height functions $\varphi^1+c$ and $\varphi^2$ on a set $K$ of vertices,
the energy changes only on the edges that leave $K$. The device that makes such exchanges free is to give each edge a random reserve of energy, and to allow an exchange only across edges whose reserve can pay for it. This is Sheffield's cluster
swapping \cite[Section~8.1]{She05}; we include the proofs in the form we use. Exchanging two independent copies on finite clusters of disagreement goes back to van den Berg~\cite{vdB93}; cluster swapping belongs to the family of cluster algorithms that starts with Swendsen and Wang~\cite{SW87}.

\emph{Definitions.} Let $\pi$ be the law of independent exponential variables $r(e)$ of mean one, one for each edge, let $\Omega_3=\Omega\times\Omega\times[0,\infty)^{\{\text{edges}\}}$ be the space of triples
$(h^1,h^2,r)$, and let
\[
Q=\nu\times\nu\times\pi,\qquad\text{with points }(\varphi^1,\varphi^2,r).
\]
For a triple put $a=\varphi^1+c$, $b=\varphi^2$ and $g=b-a$. For an edge $e=xy$ let
\begin{align*}
\mathrm{En}(e)&=V_e(a(x)-a(y))+V_e(b(x)-b(y)),\\
\mathrm{Ex}(e)&=V_e(a(x)-b(y))+V_e(b(x)-a(y)),\\
t(e)&=\mathrm{En}(e)+r(e).
\end{align*}
Here $\mathrm{En}(e)$ is the energy of the two copies on $e$ (it does not depend on $c$), $\mathrm{Ex}(e)$ is the energy after the values of $a$ and $b$ have been exchanged at one end of $e$, and $r(e)$ is the reserve. The edge is \emph{open} if $\mathrm{En}(e)<\infty$ and
$\mathrm{Ex}(e)>t(e)$, and \emph{closed} otherwise. So, where $\mathrm{En}(e)<\infty$, a closed edge is one across which an exchange can be paid for. \emph{Clusters} are the connected components of the graph formed by all vertices and the open edges. Let $\mathcal T_c^+$ be the union of
the infinite clusters on which $g>0$, and $\mathcal T_c^-$ the union of those on which $g<0$. Almost surely under $Q$ both copies are admissible, so $\mathrm{En}(e)<\infty$ for all $e$. The law $Q$ is shift-invariant. The events that a given vertex lies in $\mathcal T_c^+$, that it lies in $\mathcal T_c^-$, and that there are at least $j$ infinite clusters with $g<0$ are measurable; and since $V_{e+v}=V_e$, the states of the edges, the clusters and the regions $\mathcal T_c^\pm$ are
carried along by shifts; see Appendix~\ref{mea:app:measurable}. \steps{D.0, D.25}

As an example consider an edge $xy$ with $a(x)=a(y)=0$ and $b(x)=b(y)=k\ge1$, one copy lying $k$ above the other at both ends. Then $\mathrm{En}=0$ and $\mathrm{Ex}=2V(k)$, so the edge is closed with probability $\PP(r\ge2V(k))=w(k)^2$. For the solid-on-solid
weight $w(k)=e^{-\beta|k|}$ at $\beta=(\log2)/2$ this is $2^{-k}$: at distance one the edge is closed with probability $1/2$. For a potential with a hard wall, $w(0)=1$, $w(1)>0$ and $w(k)=0$ for $|k|\ge2$, it is $w(1)^2$ for $k=1$, and for $k\ge2$ the edge is open whatever the reserve is.
Large differences between the two copies thus produce open edges, and it is this feature that will be used in Section~\ref{mea:ssec:coex}. Figure~\ref{fig:mea-exchange} shows the exchange on a set $K$, along a row of vertices.

\begin{figure}[tbp]\centering
\includegraphics{fig_mea-exchange.pdf}
\caption{The exchange on a set $K$, along a row of vertices. Left: the height functions $a=\varphi^1+c$ (solid) and $b=\varphi^2$
(dashed), the state of each edge, the sign of $g=b-a$, and below each edge a bar of length $t(e)=\mathrm{En}(e)+r(e)$ split into
$\mathrm{En}(e)$ (grey) and $r(e)$ (white). The two edges leaving $K$ are closed. Right: after the exchange of $a$ and $b$ on $K$. The sign
of $g$ is reversed on $K$ and unchanged off $K$, every edge keeps its state, and every bar keeps its length $t(e)$, while its division
into energy and reserve changes on the edges leaving $K$. The values are chosen by hand, with $V(k)=k^2/2$, for which
$\mathrm{Ex}(e)-\mathrm{En}(e)=g(x)g(y)$ on the edge $e=xy$: the edge is open if and only if $r(e)<g(x)g(y)$.}\label{fig:mea-exchange}
\end{figure}
The first lemma says that the two copies cross only at closed edges.

\begin{lemma}[Signs on clusters]\label{mea:lem:sign}
If $g(x)g(y)\le0$, the edge $xy$ is closed. So on a cluster with at least two vertices $g$ has one strict sign.
\steps{D.26}
\end{lemma}
\begin{proof}
We may assume $g(x)\ge0\ge g(y)$, that is $a(x)\le b(x)$ and $a(y)\ge b(y)$. Put $p=a(x)-a(y)$, $q=b(x)-b(y)$, $s=a(x)-b(y)$, $t=b(x)-a(y)$. Then $p\le s,t\le q$ and $s+t=p+q$, so \eqref{mea:eq:pairs} gives $\mathrm{Ex}=V_e(s)+V_e(t)\le V_e(p)+V_e(q)=\mathrm{En}\le t(e)$ for $e=xy$.
\steps{D.26}
\end{proof}

\begin{lemma}[The exchange on a set]\label{mea:lem:exchange}
Let $\mathcal E$ be a set of edges and $K$ a set of vertices, both possibly infinite. Consider a triple with $\mathrm{En}<\infty$ on $\mathcal E$ and such that every edge of $\mathcal E$ with exactly one end in $K$ is closed. Exchange $a$ and $b$ on $K$, that is
$\varphi^1\to\varphi^2-c$ and $\varphi^2\to\varphi^1+c$ on $K$, and replace $r$ by $r'=t-\mathrm{En}'$, where $\mathrm{En}'$ is the new $\mathrm{En}$. Then on $\mathcal E$: \textup{(a)} $\mathrm{En}'<\infty$ and $r'\ge0$; \textup{(b)} $t'=t$; \textup{(c)} every edge keeps its state, open or closed; \textup{(d)} the exchange on
$K$ is again allowed for the new triple, and gives back the old one; \textup{(e)} $g$ changes sign on $K$ and is unchanged off $K$.
\steps{D.27}
\end{lemma}
\begin{proof}
(b) and (e) are clear from the definitions. An edge with no end in $K$ is unchanged. For an edge with both ends in $K$ the two terms of $\mathrm{En}$ change places, and so do those of $\mathrm{Ex}$; so $r'=r$ and the state is kept. For an edge with one end in $K$ we have $\mathrm{En}'=\mathrm{Ex}$ and $\mathrm{Ex}'=\mathrm{En}$. The edge
was closed, so $\mathrm{Ex}\le t<\infty$; hence $\mathrm{En}'<\infty$ and $r'=t-\mathrm{Ex}\ge0$, and $\mathrm{Ex}'=\mathrm{En}\le t=t'$, so it is closed again. Therefore the exchange on $K$ is allowed for the new triple; doing it again restores $a$, $b$ and $r''=t-\mathrm{En}=r$.
\steps{D.27}
\end{proof}

The next lemma is the reason for the exponential law of the reserves: the joint density of heights and reserves is $e^{-\sum t(e)}$, a function of the quantities that the exchange preserves. This is the statement that in \cite[Section~8.1]{She05} is expressed in the coordinates (unordered pair of values, sign, $t$).

\begin{lemma}[The exchange preserves the reference measure]\label{mea:lem:preserve}
Let $A$ be a finite set of vertices, $\mathcal E$ a finite set of edges with ends in $A$ or in a set $A'$ disjoint from $A$ on which $\varphi^1,\varphi^2$ are fixed, and $K\subset A$. Let $M$ be the measure on $(\Z^A)^2\times[0,\infty)^{\mathcal E}$ with density $e^{-\sum_{\mathcal E}t(e)}$ $($to be read as $0$
where some $\mathrm{En}(e)=\infty)$ with respect to counting measure times Lebesgue measure. Let $X_K$ be the set of configurations with $\mathrm{En}<\infty$ on $\mathcal E$ for which all edges of $\mathcal E$ between $K$ and its complement are closed. The exchange on $K$ maps $X_K$ bijectively onto itself and preserves $M$ on $X_K$. The same
holds on every measurable subset of $X_K$ that the exchange maps into itself.
\steps{D.28}
\end{lemma}
\begin{proof}
By Lemma~\ref{mea:lem:exchange} the exchange maps $X_K$ into itself and is an involution, hence a bijection of $X_K$ and of every subset that it maps into itself. It remains to treat the measure, and here potentials with infinite values need care. Write $u$ for a pair of height functions on $A$; there are countably many. Let
$\mathrm{En}_u(e),\mathrm{Ex}_u(e)\in[0,\infty]$ be the energies formed with $u$, and $\mathcal B$ the set of edges of $\mathcal E$ with exactly one end in $K$.

\emph{Sections.} Let $U_K$ be the set of the $u$ with $\mathrm{En}_u<\infty$ on $\mathcal E$ and $\mathrm{Ex}_u<\infty$ on $\mathcal B$. The section $X_u=\{r:(u,r)\in X_K\}$ is empty if $u\notin U_K$, because a closed edge with finite $\mathrm{En}$ has $\mathrm{Ex}\le\mathrm{En}+r<\infty$. For $u\in U_K$ it is the nonempty set of the $r$ with
$r(e)\ge\max(0,\mathrm{Ex}_u(e)-\mathrm{En}_u(e))$ for $e\in\mathcal B$ and $r(e)\ge0$ for the other $e$.

\emph{Heights.} Let $\sigma u$ be $u$ after the exchange of $a$ and $b$ on $K$. For every $u$, as identities in $[0,\infty]$, $\mathrm{En}_{\sigma u}=\mathrm{Ex}_u$ and $\mathrm{Ex}_{\sigma u}=\mathrm{En}_u$ on $\mathcal B$, while $\mathrm{En}$ and $\mathrm{Ex}$ do not change on the other edges. So $\sigma$ maps $U_K$ into itself, and being an
involution it is a bijection of $U_K$. (The larger set of all $u$ with $\mathrm{En}_u<\infty$ on $\mathcal E$ need not be mapped into itself: if $\mathrm{Ex}_u(e)=\infty$ for some $e\in\mathcal B$, then $\mathrm{En}_{\sigma u}(e)=\infty$. This can happen only if some potential takes the value $\infty$.)

\emph{Reserves.} For $u\in U_K$ the exchange takes $(u,r)$ to $(\sigma u,r')$ with $r'(e)=r(e)+\mathrm{En}_u(e)-\mathrm{En}_{\sigma u}(e)$, a difference of finite numbers. For $e\in\mathcal B$ this is the translation by $\mathrm{En}_u(e)-\mathrm{Ex}_u(e)$, which maps the half-line $r(e)\ge\max(0,\mathrm{Ex}_u(e)-\mathrm{En}_u(e))$ onto
$r'(e)\ge\max(0,\mathrm{Ex}_{\sigma u}(e)-\mathrm{En}_{\sigma u}(e))$; for the other $e$ nothing changes. So $r\mapsto r'$ is a translation that maps $X_u$ onto $X_{\sigma u}$ and preserves Lebesgue measure.

\emph{Sum.} The density is the same at $(u,r)$ and $(\sigma u,r')$, since $t'=t$. For a measurable $E\subset X_K$ with image $E'$, integrate the density over the sections and use $u\mapsto\sigma u$ as a change of the summation variable in $U_K$: $M(E')=M(E)$.
\steps{D.28}
\end{proof}

Finally we record how the clusters react when one copy is moved relative to the other. If $\varphi^1+c$ lies above $\varphi^2$ at both ends of an open edge, raising $\varphi^1$ further can only strengthen the edge, as long as the energy of the two copies on it stays finite.

\begin{lemma}[Raising the higher copy]\label{mea:lem:raise}
Let $xy$ be an edge with $g(x)<0$ and $g(y)<0$, and let $\varphi^1$ be replaced at $x$ and $y$ by values not smaller than before, with $\mathrm{En}<\infty$ before and after, $\varphi^2$ and $r$ unchanged. If $xy$ was open, it is open afterwards, and $g<0$ at both ends. The same holds if $g>0$ at $x$ and $y$ and $\varphi^1$ is lowered.
\steps{D.29}
\end{lemma}
\begin{proof}
Write $V=V_e$. The edge is open if and only if $r(e)<\Delta:=\mathrm{Ex}(e)-\mathrm{En}(e)$, a number in $(-\infty,\infty]$; so it suffices that $\Delta$ does not decrease. Let first $V$ be finite. If $a(x)=i$ is raised by one, $\Delta$ changes by
\[
\bigl[V(i+1-b(y))-V(i-b(y))\bigr]-\bigl[V(i+1-a(y))-V(i-a(y))\bigr].
\]
As $a(y)>b(y)$ and the increments of a convex function are non-decreasing, this is $\ge0$. The condition $a>b$ at both ends persists, so one can raise $a(x)$ step by step and then $a(y)$. If $V$ takes the value $\infty$, let $V(k)$, $|k|\le n$, be its finite values, where $n\ge1$ because $w_e(1)>0$, and replace $V$ by the finite, even, convex functions $V_j$ that equal
$V$ on $[-n,n]$ and $V(n)+j(|k|-n)$ for $|k|>n$, $j\ge V(n)-V(n-1)$. The finite case applies to $V_j$; as $j\to\infty$, $\mathrm{Ex}$ formed with $V_j$ tends to $\mathrm{Ex}$, and $\mathrm{En}$ formed with $V_j$ equals $\mathrm{En}$ before and after. So $\Delta$ does not decrease. The last claim is the first one for
$(-\varphi^1,-\varphi^2)$ and $-c$.
\steps{D.29}
\end{proof}

\begin{lemma}[Monotonicity in the offset]\label{mea:lem:mono}
For every triple with $\mathrm{En}<\infty$ on all edges and every integer $c$, $\mathcal T_c^-\subset\mathcal T_{c+1}^-$ and $\mathcal T_{c+1}^+\subset\mathcal T_c^+$.
\steps{D.30}
\end{lemma}
\begin{proof}
Passing from $c$ to $c+1$ raises $a$ by $1$ everywhere and leaves $\mathrm{En}$, $b$ and $r$ unchanged. By Lemma~\ref{mea:lem:raise}, the open edges of an infinite cluster with $g<0$ stay open with $g<0$ at both ends, so the cluster lies in an infinite cluster for $c+1$, on which $g<0$ by Lemma~\ref{mea:lem:sign}. The second
inclusion follows in the same way by lowering $a$.
\steps{D.30}
\end{proof}

\subsection{Non-coexistence of the two regions}\label{mea:ssec:coex}

This is the heart of the construction.

\begin{proposition}[Non-coexistence of the two regions]\label{mea:prop:coex}
For every integer $c$, $Q(\mathcal T_c^+\ne\emptyset\text{ and }\mathcal T_c^-\ne\emptyset)=0$.
\steps{D.48}
\end{proposition}

The proof is by contradiction and occupies this subsection; it follows \cite[Lemma~8.5.6 and Section~8.6]{She05}. Suppose that for some $c$, fixed from now on,
\begin{equation}\label{mea:eq:star}
Q(\mathcal T_c^+\ne\emptyset\text{ and }\mathcal T_c^-\ne\emptyset)>0 .
\end{equation}
Exchange the two copies everywhere off $\mathcal T_c^-$. Where $g$ was positive it becomes negative, while the clusters with $g<0$ and the states of the edges are unchanged (Lemmas~\ref{mea:lem:sign} and~\ref{mea:lem:exchange}); so the exchanged system has, with positive probability, at least two infinite clusters with $g<0$. On the other hand the exchange costs little free energy: in the box $B_N$ the exchanged law stays below $2\ell N^2+o(N^2)$ (Lemma~\ref{mea:lem:label}), and $2\ell N^2$ is to this order the minimum for two copies, while a law that is not a Gibbs measure needs at least $(2\ell+k_0)N^2-o(N^2)$ with some $k_0>0$ (Lemma~\ref{mea:lem:rhogibbs}). So the exchanged system is a Gibbs measure. It then has
an ergodic component, again a shift-invariant Gibbs measure with finite means, in which the number of such clusters is almost surely a constant $\ge2$ or almost surely infinite. A finite number $\ge2$ is impossible, because the clusters could be joined by raising one copy, and an infinite number is excluded by a counting argument. The following table lists the steps.

\begin{center}
\begin{tabular}{p{4.6cm}p{10.4cm}}
\toprule
step & purpose\\
\midrule
the exchanged system (Lemma~\ref{mea:lem:rho}) & define its law $\rho$; inside a box the exchange is determined by a label on the boundary\\
the cost of the label (Lemma~\ref{mea:lem:label}) & the free energy of $\rho$ in a box exceeds the minimum by at most a boundary term\\
Gibbs property (Lemma~\ref{mea:lem:rhogibbs}) & otherwise resampling would gain a volume term\\
the cone (Lemmas~\ref{mea:lem:cone}, \ref{mea:lem:join}) & raising $\psi^1$ to a cone joins the infinite clusters with $g<0$ near the origin\\
counting clusters (Lemmas~\ref{mea:lem:notfinite}, \ref{mea:lem:notinfinite}) & their number is neither a finite number $\ge2$ nor infinite\\
\bottomrule
\end{tabular}
\end{center}
\steps{D.31, D.34, D.38, D.43, D.44, D.47}

\begin{lemma}[The exchanged system]\label{mea:lem:rho}
Let $K$ be the complement of $\mathcal T_c^-$, let $(\psi^1,\psi^2,r')$ be the result of the exchange on $K$, for $Q$-almost every triple, and let $\rho$ be its law.

\textup{(a)} The exchange is allowed; $\psi^1$ and $\psi^2$ are almost surely admissible; $\rho$ is shift-invariant; and $\E_\rho|\psi^i(0)|<\infty$, $i=1,2$.

\textup{(b)} Let $B$ be a finite box and $\partial^{\mathrm{in}}B$ the set of vertices of $B$ with a neighbour off $B$. For $F_0\subset\partial^{\mathrm{in}}B$ let $\mathcal C(F_0)$ be the set of vertices of $B$ that are joined to $F_0$ by an open path inside $B$, $F_0$ included, and let $R_{F_0}$ be the exchange on $B\setminus\mathcal C(F_0)$, with the edge set
$I(B)$. With the random label $F=\mathcal T_c^-\cap\partial^{\mathrm{in}}B$ one has, almost surely, $\mathcal T_c^-\cap B=\mathcal C(F)$, and the restriction of $(\psi^1,\psi^2,r')$ to $B$ is $R_F$ applied to the restriction of $(\varphi^1,\varphi^2,r)$ to $B$.

\textup{(c)} For each fixed $F_0$, $R_{F_0}$ is an involution of the set of configurations on $B$ with $\mathrm{En}<\infty$ on $I(B)$; it leaves $\mathcal C(F_0)$ unchanged; and it preserves the measure $M_B$ on $(\Z^B)^2\times[0,\infty)^{I(B)}$ with density $e^{-\sum_{I(B)}t(e)}$.
\steps{D.31, D.32, D.33}
\end{lemma}
\begin{proof}
(a) An open edge with one end in $\mathcal T_c^-$ has its other end in the same cluster; so all edges between $K$ and $\mathcal T_c^-$ are closed, and Lemma~\ref{mea:lem:exchange} applies with all edges. It gives $\mathrm{En}'<\infty$ on every edge. The map is measurable, because the events $\{x\in\mathcal T_c^-\}$ are measurable
(Appendix~\ref{mea:app:measurable}) and the new heights at $x$ and the new reserve of an edge $xy$ are measurable functions of the old heights at $x$ and $y$, of $r(xy)$ and of the indicators of $\{x\in\mathcal T_c^-\}$ and $\{y\in\mathcal T_c^-\}$. It commutes with shifts, because $\mathcal T_c^-$, $g$, $\mathrm{En}$ and $t$ are carried along by shifts and $c$ is fixed; as $Q$ is
shift-invariant, so is $\rho$. Finally $|\psi^i(0)|\le|\varphi^1(0)|+|\varphi^2(0)|+|c|$.

(b) $\mathcal C(F)\subset\mathcal T_c^-$ since $\mathcal T_c^-$ is a union of clusters. Conversely let $x\in\mathcal T_c^-\cap B$. Its cluster is infinite and $B$ is finite, so an open path leads from $x$ to a vertex off $B$; the last vertex before the path first leaves $B$ is in $F$, and the path up to it lies in $B$. The exchange acts on the heights in $B$ and on the edges
of $I(B)$ only through $K\cap B=B\setminus\mathcal C(F)$.

(c) By definition no open edge of $I(B)$ joins $\mathcal C(F_0)$ to $B\setminus\mathcal C(F_0)$, so the exchange is allowed. States are kept, so $\mathcal C(F_0)$ is unchanged, and applying $R_{F_0}$ again gives back the old configuration. For each $C_0\subset B$ the set $\{\mathcal C(F_0)=C_0\}$ is mapped into itself by the exchange on $B\setminus C_0$, which preserves
$M_B$ there by Lemma~\ref{mea:lem:preserve}; there are finitely many $C_0$.
\steps{D.31, D.32, D.33}
\end{proof}

We compare free energies. Let $B=B_N$ with $N\ge2\kappa+1$, and let $Y$ be the ring of Proposition~\ref{mea:prop:floor}. Let
\[
\widehat M_B=\Bigl(\prod_{y\in Y}2^{-|h^1(y)|-|h^2(y)|}\Bigr)M_B ,
\]
a finite measure: the reserves integrate to one, and by the bound that gave \eqref{mea:eq:box} its mass is at most $(3^{|Y|}Z_{N-2\kappa})^2$. For a law $\tau$ on $\Omega_3$ under which all $h^1(x),h^2(x)$ have finite means, let $\tau_B$ be its marginal on $B$ (heights on $B$ and reserves on $I(B)$) and
\begin{equation}\label{mea:eq:Ftriple}
F_B(\tau)=\mathcal H(\tau_B|\widehat M_B)-(\log2)\sum_{y\in Y}\E_\tau\bigl(|h^1(y)|+|h^2(y)|\bigr).
\end{equation}
If $\tau_B$ has a density $q$ with respect to $M_B$ and $\log q$ is $\tau_B$-integrable, this is simply $F_B(\tau)=\E\log q$. For $Q$ the density is $\nu(\varphi^1)\nu(\varphi^2)e^{H_B(\varphi^1)+H_B(\varphi^2)}$, where $\nu(\cdot)$ denotes the probability of the configuration on $B$; $\log q$ is integrable, because the entropy of $\nu$ on $B$ is finite (Lemma~\ref{mea:lem:shannon}) and so is $\E_\nu H_B$ (Proposition~\ref{mea:prop:ergodic}). Hence
$F_B(Q)=2F_B(\nu)$. \steps{D.34}

\begin{lemma}[The cost of the label]\label{mea:lem:label}
$F_B(\rho)\le F_B(Q)+|\partial^{\mathrm{in}}B|\log2<\infty$ for $B=B_N$, $N\ge2\kappa+1$. Consequently
\begin{equation}\label{mea:eq:rhoupper}
F_{B_N}(\rho)\le2\ell N^2+o(N^2).
\end{equation}
\steps{D.34, D.35}
\end{lemma}

If the exchange inside $B$ were one measure-preserving bijection, the free energies would be equal. It is one of several bijections, selected by the label $F$, and a label with at most $2^{|\partial^{\mathrm{in}}B|}$ values carries an entropy of at most $|\partial^{\mathrm{in}}B|\log2$.

\begin{proof}
Let $X$ and $X'$ be the restrictions to $B$ of $(\varphi^1,\varphi^2,r)$ and of $(\psi^1,\psi^2,r')$, so that $X'=R_F(X)$. The law of the pair $(X,F)$ has the density $k(x,F_0)=q(x)\,Q(F=F_0|X=x)$ with respect to $M_B$ times counting measure on the subsets of $\partial^{\mathrm{in}}B$. The map $(x,F_0)\mapsto(R_{F_0}x,F_0)$ is a bijection that preserves this
product measure, by Lemma~\ref{mea:lem:rho}(c). So $(X',F)$ has the density $k'(x',F_0)=k(R_{F_0}x',F_0)$, and $k'(X',F)=k(X,F)$ pointwise. Hence $X'$ has a density $q'$ with respect to $M_B$, and, writing $P(F|X)$ and $P(F|X')$ for the conditional probabilities of the value that $F$ takes,
\[
\log q(X)+\log P(F|X)=\log q'(X')+\log P(F|X')\qquad\text{a.s.}
\]
The numbers $-\E\log P(F|X)$ and $-\E\log P(F|X')$ are conditional entropies of a variable with at most $2^{|\partial^{\mathrm{in}}B|}$ values, so they lie in $[0,|\partial^{\mathrm{in}}B|\log2]$. Therefore $\log q'(X')$ is integrable and $F_B(\rho)=\E\log q'(X')\le F_B(Q)+|\partial^{\mathrm{in}}B|\log2$. (The label is only carried along; we do not claim
that it can be read off from $X$ or from $X'$.) For the consequence, all neighbours of the inner square lie in $B_N$, so $\partial^{\mathrm{in}}B_N\subset Y$ and $|\partial^{\mathrm{in}}B_N|\le4\kappa N$; and $F_{B_N}(Q)=2F_{B_N}(\nu)=2\ell N^2+o(N^2)$ by Proposition~\ref{mea:prop:ergodic}.
\steps{D.34, D.35}
\end{proof}

For finite $D$ let $\Gamma_D$ be the kernel on triples that resamples independently $h^1$ on $D$ by $\gamma_D(\cdot|h^1)$, $h^2$ on $D$ by $\gamma_D(\cdot|h^2)$, and the reserves on $E(D)$ by independent exponentials of mean one, leaving everything else. A \emph{Gibbs measure for triples} is a probability measure $\tau$ on $\Omega_3$ under which $h^1$ and $h^2$ are almost surely
admissible and $\tau\Gamma_D=\tau$ for all finite $D$. \steps{D.0}

\begin{lemma}[The exchanged system is Gibbs]\label{mea:lem:rhogibbs}
$\rho$ is a Gibbs measure for triples.
\steps{D.36, D.37, D.38}
\end{lemma}

This is an instance of the principle that a law of minimal free energy is a Gibbs measure, in the form of \cite[Theorem~2.5.2]{She05}; for shift-invariant measures that are not gradient measures Sheffield refers to Georgii \cite[Chapters~14 and~15]{Geo11}, as quoted in \cite[Chapter~2]{She05}. We give the argument in outline and the entropy computation in Appendix~\ref{mea:app:rhogibbs}. Suppose $\rho\Gamma_D\ne\rho$ for some finite $D$. The two laws then differ in a finite window $W$, by a positive relative entropy $j$ (replaced by $1$ if it is larger). A box $B_N$
contains at least a constant times $N^2$ disjoint translates of $W$, none of which meets the ring $Y$. Resample $\rho$ in all the corresponding translates of $D$, and call the result $\rho'$. By the chain rule, applied to the product of the kernels of the disjoint windows (Appendix~\ref{mea:app:rhogibbs}), each window contributes at least $j$, so
\begin{equation}\label{mea:eq:gain}
\mathcal H(\rho_{B_N}|\widehat M_{B_N})\ \ge\ \mathcal H(\rho'|\widehat M_{B_N})+k_0N^2,\qquad k_0>0,
\end{equation}
for all large $N$. Any relative entropy is at least minus the logarithm of the mass of its reference measure, so
\[
\mathcal H(\rho'|\widehat M_{B_N})\ge-2\log Z_{N-2\kappa}-2|Y|\log3=2\ell N^2+o(N^2).
\]
The means in \eqref{mea:eq:Ftriple} contribute only $O(N)$ for the shift-invariant law $\rho$, and we get $F_{B_N}(\rho)\ge(2\ell+k_0)N^2-o(N^2)$, against \eqref{mea:eq:rhoupper}. \steps{D.36, D.37, D.38}

\medskip
We have reached a Gibbs measure for triples with two infinite clusters of the same sign. Indeed, states of edges, hence clusters, are the same before and after the exchange. If $\mathcal T_c^-\ne\emptyset$, it contains an infinite cluster with $g<0$, on which nothing was exchanged. If $\mathcal T_c^+\ne\emptyset$, it contains an infinite cluster with $g>0$, which lies in $K$; there the new $g$ is
negative. So by \eqref{mea:eq:star}, with positive $\rho$-probability there are at least two infinite clusters with $\psi^2-\psi^1-c<0$. \steps{D.39}

\begin{lemma}[An ergodic system with several clusters]\label{mea:lem:tau}
Under \eqref{mea:eq:star} there is a shift-invariant, ergodic Gibbs measure $\tau$ for triples with $\E_\tau|\psi^1(0)|<\infty$ and $\E_\tau|\psi^2(0)|<\infty$ for which the number $\mathcal N$ of infinite clusters with $g<0$ is almost surely equal to a constant in $\{2,3,\dots\}$ or almost surely infinite.
\steps{D.40}
\end{lemma}
\begin{proof}
Almost every ergodic component of $\rho$ is shift-invariant, ergodic, a Gibbs measure for triples, and has finite means (Lemmas~\ref{mea:lem:components} and~\ref{mea:lem:compgibbs}). A set of components of positive measure gives $\{\mathcal N\ge2\}$ positive probability. Take one such component; $\mathcal N$ is a shift-invariant function, so it is almost surely constant.
\steps{D.40}
\end{proof}

We now show that $\tau$ cannot exist. To join clusters with $g<0$, on which $\psi^1+c$ lies above $\psi^2$, the copy $\psi^1$ is raised in a large ball to a cone of slope one. This keeps the heights admissible, because a step of size one is always allowed. The cone is that of Lammers \cite[proof of Lemma~5.6]{Lam20}, who remarks that it is similar to a construction in~\cite{Lam21}.

\begin{lemma}[The cone]\label{mea:lem:cone}
For a triple and $n\ge1$ let $\lambda_n=\min_{\partial L_n}\psi^1$ and
\[
z_n(x)=\lambda_n+d(x,\partial L_n),\qquad\psi^{1,n}(x)=\max(\psi^1(x),z_n(x))\qquad(x\in L_n\cup\partial L_n),
\]
and $\psi^{1,n}=\psi^1$ elsewhere. Let $\Theta_n(\psi^1,\psi^2,r)=(\psi^{1,n},\psi^2,r)$.
\begin{enumerate}
\item[(a)] $\psi^{1,n}=\psi^1$ off $L_n$, and $\psi^{1,n}\ge\psi^1$.
\item[(b)] $V_e(\psi^{1,n}(x)-\psi^{1,n}(y))\le\max\bigl(V_e(\psi^1(x)-\psi^1(y)),V_e(1)\bigr)$ on every edge $e=xy$; so $\psi^{1,n}$ is admissible if $\psi^1$ is.
\item[(c)] If $\lambda_n\ge-n/4$, then $\psi^{1,n}\ge3n/4-k$ on $L_k$ for $k\le n$.
\item[(d)] $\tau(\lambda_n<-n/4)\to0$ as $n\to\infty$.
\item[(e)] If $E$ is an event with $\tau(E)>0$, then $\Theta_n(E\cap\{\psi^1,\psi^2\text{ admissible}\})$ is an event with positive $\tau$-probability.
\end{enumerate}
\steps{D.41, D.42}
\end{lemma}
\begin{proof}
(a) On $\partial L_n$, $z_n=\lambda_n\le\psi^1$. (b) An edge meeting $L_n$ has both ends in $L_n\cup\partial L_n$, where $z_n$ changes by at most $1$ along an edge. As $|\max(p,q)-\max(p',q')|\le\max(|p-p'|,|q-q'|)$ and $V_e$ is even and non-decreasing in $|k|$, the inequality follows; an edge not meeting $L_n$ is unchanged. And $V_e(1)<\infty$. (c) For $x\in L_k$,
$d(x,\partial L_n)\ge n+1-k$. (d) $\partial L_n$ has at most $c_T(n+1)$ points, with $c_T$ independent of $n$ (Lemma~\ref{mea:lem:spheres}). So the probability is at most
\[
c_T(n+1)\,\tau(|\psi^1(0)|>n/4)\le c_T(n+1)\,\frac4n\,\E_\tau\bigl(|\psi^1(0)|;|\psi^1(0)|>n/4\bigr)\longrightarrow0,
\]
because the mean is finite. (e) The reason is that, given all else, the conditional law of $\psi^1$ on $L_n$ gives positive probability to each admissible configuration, and there are countably many of them. In detail: let $\mathcal K_n$ be the kernel that resamples $\psi^1$ on $L_n$ by $\gamma_{L_n}(\cdot|\psi^1)$ and leaves all else. Under $\Gamma_{L_n}$ the
heights $\psi^1$ on $L_n$ are independent of $\psi^2$ on $L_n$ and of the reserves, so $\Gamma_{L_n}\mathcal K_n=\Gamma_{L_n}$ and $\tau\mathcal K_n=\tau$. Replace $E$ by $E\cap\{\psi^1,\psi^2\text{ admissible}\}$, which has the same probability, and for $u\in\Z^{L_n}$ let $o_u$ be the triple $o$ with $\psi^1$ replaced by $u$ on $L_n$. As $\lambda_n$ and $\psi^1$ off $L_n$ do not depend on $\psi^1$ on $L_n$, the image $E'=\Theta_n(E)$ is the
union over the countably many $u$ of the sets $\{o:o_u\in E,\ o=\Theta_n(o_u)\}$, hence measurable. For $o\in E$, $\Theta_n(o)$ is in $E'$, differs from $o$ only in $\psi^1$ on $L_n$, and is admissible by (b); so $\mathcal K_n(o,E')>0$, and $\tau(E')=\int\mathcal K_n(o,E')\,\tau(do)>0$.
\steps{D.41, D.42}
\end{proof}

Note that only heights are changed here; no edge is opened or closed by hand. The effect on the clusters is the following. \steps{D.42}

\begin{lemma}[Joining clusters]\label{mea:lem:join}
Call the infinite clusters with $g<0$ of a triple $o$ $($with $\mathrm{En}<\infty$ everywhere$)$ \emph{old} and those of $\Theta_n(o)$ \emph{new}.
\begin{enumerate}
\item[(a)] Each old one is contained in a new one.
\item[(b)] Each new one contains an old one. More precisely, a connected set of vertices off $L_n$ joined by edges that are open for $\Theta_n(o)$ with $g<0$ is contained in one cluster of $o$.
\item[(c)] Let $U_{n,k}$ be the event that for $\Theta_n(o)$ all edges of $I(L_k)$ are open and $g<0$ on $L_k$. For each $k$, $\tau(U_{n,k})\to1$ as $n\to\infty$.
\item[(d)] If $o\in U_{n,k}$, all old clusters that meet $L_k$ are contained in one and the same new cluster.
\end{enumerate}
\steps{D.43}
\end{lemma}
\begin{proof}
(a) By Lemma~\ref{mea:lem:cone}(a),(b), $\Theta_n$ does not lower $\psi^1$ and $\mathrm{En}$ remains finite; so by Lemma~\ref{mea:lem:raise} open edges with $g<0$ at both ends stay so. (b) An edge with both ends off $L_n$ has the same heights and the same reserve in $o$ and in $\Theta_n(o)$; this is the second sentence. If $\mathcal C$ is new, $\mathcal C\setminus L_n$ has an infinite component, because removing a finite set from an infinite, connected, locally finite graph leaves finitely many
components. By the second sentence this component lies in an old cluster, which by (a) lies in a new one, and this is $\mathcal C$. (c) Let $e=xy\in I(L_k)$. By Lemma~\ref{mea:lem:cone}(b) the new $\mathrm{En}(e)$ is at most
\[
\overline{\mathrm{En}}(e)=\max\bigl(V_e(\psi^1(x)-\psi^1(y)),V_e(1)\bigr)+V_e(\psi^2(x)-\psi^2(y)),
\]
a finite random variable that does not depend on $n$, and the reserve $r(e)$ does not change. On $\{\lambda_n\ge-n/4\}$ the new $a=\psi^{1,n}+c$ is at least $3n/4-k+c$ on
$L_k$ by Lemma~\ref{mea:lem:cone}(c), while $b=\psi^2$ stays the same; and the probability of this event tends to one by Lemma~\ref{mea:lem:cone}(d). So by Lemma~\ref{mea:lem:V}(b),(c) the new $\mathrm{Ex}(e)$ tends to infinity in probability, and the new $g$ is negative on $L_k$ with probability tending to one. As there are finitely many edges in $I(L_k)$, with probability tending to one the new $\mathrm{Ex}(e)$ exceeds $\overline{\mathrm{En}}(e)+r(e)$ for all of them, and then all of them are open. (d) $L_k$ is connected by edges of $I(L_k)$, since shortest paths from $0$ stay in it; so for $o\in U_{n,k}$ it lies in one cluster of $\Theta_n(o)$. By (a) each
old cluster that meets $L_k$ lies in a new one, which meets $L_k$ and so is this cluster.
\steps{D.0, D.43}
\end{proof}

\begin{lemma}[The number of clusters is not finite]\label{mea:lem:notfinite}
$\mathcal N=\infty$ $\tau$-almost surely.
\steps{D.44}
\end{lemma}
\begin{proof}
Suppose that the constant value satisfies $2\le\mathcal N<\infty$. Fix $k$ such that all $\mathcal N$ clusters meet $L_k$ with probability $>1/2$, and then $n>k$ with $\tau(U_{n,k})>1/2$. The intersection $E$ of the two events has positive probability. For $o\in E$ all old clusters lie in one new cluster, by (d) of Lemma~\ref{mea:lem:join}, and by (b) there is no other new cluster. So
$\mathcal N=1$ on $\Theta_n(E)$, which has positive probability by Lemma~\ref{mea:lem:cone}(e): a contradiction.
\steps{D.44}
\end{proof}

\begin{lemma}[The number of clusters is not infinite]\label{mea:lem:notinfinite}
$\mathcal N=\infty$ $\tau$-almost surely is impossible.
\steps{D.47}
\end{lemma}

The argument is that of Burton and Keane \cite{BK89}. That under finite energy the number of infinite clusters is $0$, $1$ or infinite goes back to Newman and Schulman~\cite[Theorem~1]{NS81}. For independent, translation-invariant, irreducible percolation in every dimension uniqueness is due to Aizenman, Kesten and Newman \cite[Proposition~1.1]{AKN87}; before that, they write, ``[u]niqueness was known for $d=2$ and any $p>p_c$'' \cite[p.~512]{AKN87}, with reference to Harris and Fisher, and in higher dimensions only for $p$ above a second threshold. Harris \cite[Section~9]{Har60} shows it for bond percolation on the square lattice, by circuits of open edges around every box. Fisher \cite[Section~4 and Appendices~A and~B]{Fis61} carries Harris's arguments over to site percolation and to pairs of dual lattices in the plane, for lattices with two orthogonal axes of symmetry; he uses them for bounds on the critical probabilities and does not state uniqueness. If there are infinitely many clusters, three of them meet a fixed ball with positive probability, and the cone joins them near the origin without changing them far away. So, as Lemma~\ref{mea:lem:branch} states and Appendix~\ref{mea:app:branching} shows, with positive probability a fixed box is a place where one infinite cluster splits into at least three infinite pieces. We call a finite set $\Lambda$ of vertices \emph{branching}
for a triple if there are an infinite cluster $\mathcal C$ with $g<0$ and a finite, nonempty set $K\subset\mathcal C\cap\Lambda$, connected by open edges between its own points, such that $\mathcal C\setminus K$ has at least three infinite components. Two statements, proved in Appendix~\ref{mea:app:branching}, complete the proof. \steps{D.45, D.46}

\begin{lemma}[Branching boxes occur]\label{mea:lem:branch}
If $\mathcal N=\infty$ $\tau$-almost surely, there is $R$ such that the box $\{-R,\dots,R\}^2$ is branching with positive $\tau$-probability.
\steps{D.45}
\end{lemma}

\begin{lemma}[Counting branchings]\label{mea:lem:count}
Let $\mathcal C$ be an infinite connected graph whose vertices are vertices of $T$ and whose edges are edges of $T$; let $\Lambda$ be a finite set of vertices; and let $K_1,\dots,K_j$, $j\ge1$, be pairwise disjoint, nonempty subsets of $\mathcal C\cap\Lambda$, each connected by edges of $\mathcal C$ between its own points, such that each $\mathcal C\setminus K_i$ has at least three infinite components. Then
$|\mathcal C\cap\partial\Lambda|\ge j+2$.
\steps{D.46}
\end{lemma}

The second statement replaces the lemma of Burton and Keane \cite{BK89} on compatible partitions; its proof counts the leaves of a finite tree. A tree with $j$ branching nodes has at least $j+2$ leaves, and each leaf is an infinite piece that has to cross $\partial\Lambda$. \steps{D.46}

\begin{proof}[Proof of Lemma~\ref{mea:lem:notinfinite}]
Let $R$ be as in Lemma~\ref{mea:lem:branch}, $p>0$ the probability there, and $q=2R+1$. For $M\ge q$ the square $\Lambda_M=\{0,\dots,M-1\}^2$ contains at least $c'M^2$ disjoint translates of $\{-R,\dots,R\}^2$, $c'=1/(4q^2)$, and the expected number of branching ones is at least $pc'M^2$. Choose in each branching translate a set $K$ as in the definition. These sets are disjoint; those in one cluster $\mathcal C$ number at most
$|\mathcal C\cap\partial\Lambda_M|$ by Lemma~\ref{mea:lem:count}; and different clusters are disjoint. So there are never more than $|\partial\Lambda_M|\le(M+2\kappa)^2-M^2=4\kappa M+4\kappa^2$ branching translates. For large $M$ this contradicts the lower bound $pc'M^2$ for their mean number.
\steps{D.47}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{mea:prop:coex}]
Assumption \eqref{mea:eq:star} led to the measure $\tau$ of Lemma~\ref{mea:lem:tau}, for which Lemmas~\ref{mea:lem:notfinite} and~\ref{mea:lem:notinfinite} contradict each other. So \eqref{mea:eq:star} is false for every $c$.
\steps{D.48}
\end{proof}

\subsection{Extremality}\label{mea:ssec:extremal}

\begin{proposition}[Extremality]\label{mea:prop:extremal}
$\nu(J)\in\{0,1\}$ for every tail event $J$.
\steps{D.57}
\end{proposition}

The idea is to show that any two extremal components of $\nu$ are equal. Non-coexistence orders them up to an additive integer; ergodicity of $\nu$ gives them the same mean height at every vertex; and two ordered laws with equal means are equal. The coupling argument is that of \cite[Lemmas~8.2.1 and~8.5.3]{She05}; for graph homomorphisms compare \cite[Corollary~4.7 and Section~5]{CPST21}.

For $\phi\in\Omega$ let $\nu^\phi$ be the conditional law of $\nu$ given $\mathrm{TAIL}$, evaluated at $\phi$, so that $\nu=\int\nu^\phi\,\nu(d\phi)$. \steps{D.3, D.49}

That the conditional laws of a Gibbs measure given the tail are extremal Gibbs measures is standard, see \cite[Lemma~3.2.4]{She05} and also Georgii \cite[Theorem~7.26]{Geo11}, as quoted there; we include a proof, since here the potentials may take the value infinity.

\begin{lemma}[Extremal components]\label{mea:lem:tailcomp}
For $\nu$-almost every $\phi$, $\nu^\phi$ is a Gibbs measure, it is extremal, and all heights have finite means under it. Moreover, for every event $A$, $\gamma_{L_n}(A|\cdot)\to\nu(A|\mathrm{TAIL})$ in $L^2(\nu)$ as $n\to\infty$.
\steps{D.49, D.50}
\end{lemma}

For $\phi^1,\phi^2\in\Omega$ write $\nu_1=\nu^{\phi^1}$, $\nu_2=\nu^{\phi^2}$ and $P=\nu_1\times\nu_2\times\pi$, a law of triples $(h^1,h^2,r)$ in which clusters and regions $\mathcal T_c^\pm$ are defined as before. \steps{D.51}

\begin{lemma}[One region is empty]\label{mea:lem:oneempty}
For $\nu\times\nu$-almost every $(\phi^1,\phi^2)$ and every integer $c$, each of $P(\mathcal T_c^+=\emptyset)$ and $P(\mathcal T_c^-=\emptyset)$ is $0$ or $1$, and at least one of them is $1$.
\steps{D.51}
\end{lemma}

Both proofs are in Appendix~\ref{mea:app:tail}. Whether $\mathcal T_c^+$ is empty does not depend on what happens in a finite region, because an infinite cluster stays infinite in part when a finite set is removed; with the triviality of the tail events of each component, shown in the appendix, this gives the first claim of Lemma~\ref{mea:lem:oneempty}, and Proposition~\ref{mea:prop:coex}, written as an average over $(\phi^1,\phi^2)$, gives the second. \steps{D.51}

\begin{lemma}[The coin coupling]\label{mea:lem:coin}
Let $\nu_1,\nu_2$ be Gibbs measures on $\Omega$, $P=\nu_1\times\nu_2\times\pi$, $c$ an integer and $n\ge1$. There is a coupling $(\alpha,\beta)$ of $\nu_1$ and $\nu_2$, defined on an extension of $(\Omega_3,P)$, such that at every vertex $x$ either $\alpha(x)+c=\beta(x)$, or $\alpha(x)=h^1(x)$, $\beta(x)=h^2(x)$ and the cluster of $x$ is not contained in $L_n$.
\steps{D.52}
\end{lemma}
\begin{proof}
$P$ is a Gibbs measure for triples: $h^1$ and $h^2$ are almost surely admissible, because $\nu_1$ and $\nu_2$ are Gibbs measures; and $\Gamma_D$ acts independently on $h^1$, $h^2$ and $r$ by kernels that preserve $\nu_1$, $\nu_2$ and $\pi$, so $P\Gamma_D$ and $P$ agree on products of events and hence on all events. Given everything outside, that is given $h^1,h^2$ off $L_n$ and the reserves off $E(L_n)$, the heights on $L_n$ and the reserves on $E(L_n)$ have, up to normalisation, the density $e^{-\sum_{E(L_n)}t(e)}$ of Lemma~\ref{mea:lem:preserve} with $A=L_n$, $A'=\partial L_n$, $\mathcal E=E(L_n)$. Let $K_1,\dots,K_j$ be the clusters contained in $L_n$, numbered by a fixed rule from the
sets themselves; all edges between $K_i$ and its complement are closed and belong to $E(L_n)$. For $\epsilon\in\{0,1\}^j$ let $G_\epsilon$ be the exchange on the union of the $K_i$ with $\epsilon_i=1$. States are kept, so the list $K_1,\dots,K_j$ is unchanged, and on the set of configurations with a given list $G_\epsilon$ preserves the conditional law given the outside, by Lemma~\ref{mea:lem:preserve}.

Now toss a fair coin $\epsilon_i$ for each $K_i$, independently given the triple $X=(h^1,h^2,r)$. Then $G_\epsilon X$ has law $P$, and so has $G_{\epsilon'}X$, where $\epsilon'_i=1-\epsilon_i$. Let $\alpha$ be the \emph{first} height function of $G_\epsilon X$ and $\beta$ the \emph{second} height function of $G_{\epsilon'}X$; they have the laws $\nu_1$ and $\nu_2$. If $\epsilon_i=0$, then on $K_i$ we have
$\alpha=h^1$ and $\beta=h^1+c$; if $\epsilon_i=1$, then $\alpha=h^2-c$ and $\beta=h^2$. So $\alpha+c=\beta$ on every $K_i$. A vertex in none of the $K_i$ has a cluster not contained in $L_n$, and nothing is exchanged there.
\steps{D.52}
\end{proof}

\begin{lemma}[Order from an empty region]\label{mea:lem:order}
Let $\nu_1,\nu_2,P$ be as in Lemma~\ref{mea:lem:coin}. If $P(\mathcal T_c^+=\emptyset)=1$, there is a coupling of $\nu_1$ and $\nu_2$ with $h^2\le h^1+c$ everywhere, almost surely. If $P(\mathcal T_c^-=\emptyset)=1$, there is one with $h^2\ge h^1+c$ everywhere, almost surely.
\steps{D.53}
\end{lemma}
\begin{proof}
Let $(\alpha_n,\beta_n)$ be the coin coupling for $L_n$. If $\beta_n(x)>\alpha_n(x)+c$, then the cluster of $x$ is not contained in $L_n$ and $g(x)=h^2(x)-h^1(x)-c>0$. As $n\to\infty$ these events decrease to the event that $x$ lies in an infinite cluster with $g>0$ (for large $n$ the cluster has at least two vertices, so $g$ has one sign on it), that is $x\in\mathcal T_c^+$, which has probability $0$.
So $P(\beta_n(x)>\alpha_n(x)+c)\to0$ for every $x$. The marginals of $(\alpha_n,\beta_n)$ are fixed, so its laws are tight on finite windows, and a subsequence converges on all finite windows to a coupling of $\nu_1$ and $\nu_2$ with the first property. The second claim is proved in the same way with $g<0$ and $\mathcal T_c^-$.
\steps{D.53}
\end{proof}

\begin{lemma}[The offset of two components]\label{mea:lem:offset}
For $\nu\times\nu$-almost every $(\phi^1,\phi^2)$ there is an integer $b=b(\phi^1,\phi^2)$ such that $P(\mathcal T_c^+=\emptyset)=1$ if and only if $c\ge b$, and there are couplings of $\nu_1$ and $\nu_2$ with $h^2\le h^1+b$, respectively $h^2\ge h^1+b-1$, everywhere almost surely.
\steps{D.54}
\end{lemma}
\begin{proof}
Let $J_*$ be the set of integers $c$ with $P(\mathcal T_c^+=\emptyset)=1$. By Lemma~\ref{mea:lem:mono}, $c\in J_*$ implies $c+1\in J_*$. If $J_*=\Z$, then Lemma~\ref{mea:lem:order} gives $\nu_2(h(0)\ge k)\le\nu_1(h(0)\ge k-c)$ for all $c$, and $c\to-\infty$ gives $\nu_2(h(0)\ge k)=0$ for every $k$, which is impossible. If $J_*=\emptyset$, then by Lemma~\ref{mea:lem:oneempty} $P(\mathcal T_c^-=\emptyset)=1$ for all $c$, so
$\nu_2(h(0)\ge k)\ge\nu_1(h(0)\ge k-c)$ for all $c$, and $c\to\infty$ gives $\nu_2(h(0)\ge k)=1$ for every $k$, which is impossible too. So $J_*=\{b,b+1,\dots\}$. As $b\in J_*$, Lemma~\ref{mea:lem:order} with $c=b$ gives the first coupling. As $b-1\notin J_*$, $\mathcal T_{b-1}^-$ is almost surely empty by Lemma~\ref{mea:lem:oneempty}, and Lemma~\ref{mea:lem:order} with $c=b-1$ gives the second.
\steps{D.54}
\end{proof}

Let $\bar h(\phi;x)$ be the mean of $h(x)$ under $\nu^\phi$. The conditional laws $\nu^\phi$ are carried along by shifts, and so are the means and the offset:
\begin{equation}\label{mea:eq:equiv}
\bar h(\theta_v\phi;x)=\bar h(\phi;x+v),\qquad b(\theta_v\phi^1,\theta_v\phi^2)=b(\phi^1,\phi^2)
\end{equation}
for all $v,x$, almost surely; $b$ is measurable, and $\bar h(\cdot;x)$ is $\nu$-integrable with mean $\E_\nu h(0)$ (Appendix~\ref{mea:app:tail}). \steps{D.55}

\begin{lemma}[The means agree]\label{mea:lem:means}
For $\nu\times\nu$-almost every $(\phi^1,\phi^2)$, $b(\phi^1,\phi^2)$ is $0$ or $1$ and $\bar h(\phi^1;x)=\bar h(\phi^2;x)$ for all $x$.
\steps{D.56}
\end{lemma}
\begin{proof}
Let $\bar g(x)=\bar h(\phi^2;x)-\bar h(\phi^1;x)$. By Lemma~\ref{mea:lem:offset} and the finite means, $b-1\le \bar g(x)\le b$. Fix an
integer $j$ for which $E=\{b=j\}$ has positive $\nu\times\nu$-probability. By \eqref{mea:eq:equiv} the event $E$ is, up to a null set,
invariant under simultaneous shifts, and so is $\nu\times\nu$. So under $\nu\times\nu$ conditioned on $E$ the law of $\phi^i$,
$i=1,2$, is shift-invariant. It has a bounded density with respect to $\nu$, and this density is invariant, hence constant by the
ergodicity of $\nu$. So the law of $\phi^i$ given $E$ is $\nu$, and
\[
\E\bigl[\bar g(x)\,\big|\,E\bigr]=\E_\nu h(0)-\E_\nu h(0)=0 .
\]
If $j\ge2$, then $\bar g(x)\ge1$ on $E$, and if $j\le-1$, then $\bar g(x)\le-1$ on $E$; both are impossible, so $b$ is $0$ or $1$
almost surely. On $\{b=1\}$ we have $\bar g(x)\ge0$ and on $\{b=0\}$ we have $\bar g(x)\le0$, and the mean on each of these events is
$0$; so $\bar g(x)=0$ almost surely. (Only the ergodicity of $\nu$ is used; that of $\nu\times\nu$ is neither claimed nor needed.)
\steps{D.56}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{mea:prop:extremal}]
For almost every $(\phi^1,\phi^2)$ the offset is $0$ or $1$. If $b=1$, Lemma~\ref{mea:lem:offset} gives a coupling of $\nu_1$ and $\nu_2$ with $h^2\ge h^1$; if $b=0$, one with $h^2\le h^1$. In this coupling $h^1(x)-h^2(x)$ has one sign, and its mean is $0$ by Lemma~\ref{mea:lem:means}. So $h^1=h^2$ almost surely, and $\nu_1=\nu_2$. By Fubini's theorem there is a $\phi^1$ with $\nu^{\phi^1}$ extremal such that
$\nu^{\phi^2}=\nu^{\phi^1}$ for $\nu$-almost every $\phi^2$. Hence $\nu=\int\nu^\phi\,\nu(d\phi)=\nu^{\phi^1}$ is extremal.
\steps{D.57}
\end{proof}

\subsection{The FKG inequality and the end of the proof}\label{mea:ssec:fkg}

In finite volume, convexity gives the lattice condition for arbitrary boundary values, and the four functions theorem of Ahlswede and Daykin turns it into the FKG inequality. Extremality carries the inequality over to $\nu$, as in \cite[Lemma~9.2.1]{She05}.

\begin{proposition}[The FKG inequality]\label{mea:prop:fkg}
Let $A,B$ be increasing events of $\Omega$. \textup{(a)} For every finite $D$ and every $\psi$ with $Z_D(\psi)>0$, $\gamma_D(A\cap B|\psi)\ge\gamma_D(A|\psi)\gamma_D(B|\psi)$. \textup{(b)} $\nu(A\cap B)\ge\nu(A)\nu(B)$.
\steps{D.58, D.59, D.60}
\end{proposition}
\begin{proof}
(a) For $u\in\Z^D$, extended by $\psi$ off $D$, let $W(u)=\prod_{e=xy\in E(D)}w_e(u(x)-u(y))$. We claim that, with coordinatewise minimum and maximum,
\begin{equation}\label{mea:eq:lattice}
W(u)W(v)\le W(u\wedge v)W(u\vee v)\qquad(u,v\in\Z^D).
\end{equation}
It suffices to prove this for each edge $xy$. If $u\ge v$ at both ends or $u\le v$ at both ends (this includes the edges with an end off $D$, where $u=v$), the two sides are equal. Otherwise say $u(x)\ge v(x)$ and $u(y)\le v(y)$, and put $p=v(x)-v(y)$, $q=u(x)-u(y)$. The differences for maximum and minimum are $s=u(x)-v(y)$ and $t=v(x)-u(y)$; then $p\le s,t\le q$ and $s+t=p+q$, and \eqref{mea:eq:pairs} applies. The remaining
case exchanges $u$ and $v$.

Let $A'$ be the set of the $u\in\Z^D$ whose extension by $\psi$ lies in $A$, and define $B'$ likewise; both are increasing. If $u\in A'$ and $v\in B'$, then $u\vee v\in A'\cap B'$. So by \eqref{mea:eq:lattice} the functions $W1_{A'}$, $W1_{B'}$, $W$ and $W1_{A'\cap B'}$ satisfy the hypothesis of the four functions theorem \cite{AD78}, in the form \cite[Theorem~1.1]{HKS} for sums over $\Z^n$, and
$W(A')W(B')\le W(\Z^D)W(A'\cap B')$, where $W(\cdot)$ of a set is the sum over the set. All sums are finite; divide by $Z_D(\psi)^2$.

(b) By Lemma~\ref{mea:lem:tailcomp} and Proposition~\ref{mea:prop:extremal}, $\gamma_{L_n}(A|\cdot)\to\nu(A|\mathrm{TAIL})=\nu(A)$ in $L^2(\nu)$, and the same holds for $B$ and $A\cap B$. Along a subsequence all three converge $\nu$-almost surely. Admissible $\psi$ have $Z_{L_n}(\psi)>0$, so (a) holds for $\nu$-almost every $\psi$ and all $n$; pass to the limit at one such $\psi$.
\steps{D.58, D.59, D.60}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:measure}]
Properties (1)--(4) are Proposition~\ref{mea:prop:ergodic}, (5) is Proposition~\ref{mea:prop:fkg}(b), and (6) is Proposition~\ref{mea:prop:extremal}. The maps $h\mapsto h-k$ and $h\mapsto-h$ commute with shifts and preserve the kernels $\gamma_D$ (carrying the boundary values along), because all $V_i$ are even; they also preserve the tail events, the shift-invariant events and the finiteness of means. The first preserves the order. The second
reverses it, and for decreasing events (5) follows by taking complements. For the triangular lattice with one potential, (1)--(5) are the properties in Definition~\ref{def:good}.
\steps{D.61}
\end{proof}

Property (6) is not needed for Theorem~\ref{thm:deloc}, but it has a consequence from which the proof for the square lattice starts (Section~\ref{sqr:ssec:measure}). For $v\in\Z^2$ let $|v|$ be the maximum norm.

\begin{corollary}[Mixing]\label{mea:cor:mixing}
Let $\mu$ be a shift-invariant probability measure on $\Omega$ that is extremal $($it need not be a Gibbs measure$)$. Then $\mu(A\cap\theta_v^{-1}B)\to\mu(A)\mu(B)$ as $|v|\to\infty$, for all events $A,B$ (that tail triviality is equivalent to a property of asymptotic independence is standard, see \cite[Section~2.7]{GHM}, where Georgii~\cite{Geo11} is named for a detailed exposition). In particular, under the hypotheses of Theorem~\ref{thm:measure} there is a shift-invariant Gibbs measure that is mixing under shifts and satisfies the FKG inequality: the measure $\nu$ and its images under $h\mapsto h-k$, $k\in\Z$, and $h\mapsto-h$ are such measures.
\steps{D.62, D.63}
\end{corollary}
\begin{proof}
Let $a_n=\mu(A|\mathcal O_{L_n})$. In $L^2(\mu)$ these are the projections of $1_A$ on decreasing closed subspaces, whose intersection consists of the functions with a $\mathrm{TAIL}$-measurable version (Appendix~\ref{mea:app:tail}), that is of the constants, since $\mu$ is extremal. So $\varepsilon_n:=\E_\mu|a_n-\mu(A)|\to0$. Let first $B$ depend only on the heights in a finite set $W$. For $|v|$ large, $W+v$ is disjoint from $L_n$, so $\theta_v^{-1}B\in\mathcal O_{L_n}$ and
\[
|\mu(A\cap\theta_v^{-1}B)-\mu(A)\mu(B)|=\bigl|\E_\mu\bigl[1_{\theta_v^{-1}B}(a_n-\mu(A))\bigr]\bigr|\le\varepsilon_n .
\]
Let $|v|\to\infty$ and then $n\to\infty$. A general event $B$ is approximated in probability by an event $B_0$ depending on finitely many heights; by shift-invariance the error in both terms is at most $\mu(B\,\triangle\,B_0)$, uniformly in $v$. The second claim follows from properties (1), (2), (5) and (6) in Theorem~\ref{thm:measure}.
\steps{D.62, D.63}
\end{proof}
\space%
\section{Planar graphs cut into small blocks}\label{blk:sec}

We now leave the triangular lattice and turn to doubly periodic planar graphs whose edges can be grouped into triangles and single edges in
such a way that no vertex belongs to more than three groups. The groups are called blocks. This section states the delocalisation theorem
for such graphs, describes the measure from which its proof starts, and studies a single block. The one idea is to describe the weight of a
block by random ties. If only the distances of the heights from $\frac12$ are known, the weight of a block can be written as a mixture
of terms, each of which says that certain vertices of the block are tied, that is, lie on the same side of $\frac12$, and says nothing else
about the sides. The ties between vertices of height at most $0$ form one random region of the plane; the same construction applied to $-h$
gives a second one. The difficulty is to choose the mixture for a triangle so that three things hold at once: the ties react monotonically
to the heights, the ties of one block are positively correlated, and the two kinds of ties compete for the block. The last property is
the place where the number $\log2$ enters.

\subsection{The graph, the blocks and the theorem}\label{blk:ssec:setting}

\begin{definition}[Graph, blocks, potentials]\label{def:blocks}
\emph{The graph.} $G$ is a simple, connected, locally finite, infinite graph with vertex set $V(G)$ and edge set $E(G)$. It is drawn in the
plane without crossings, its edges are drawn as polygonal arcs, and every face is bounded by a cycle of $G$. $\Lambda_G$ is a group of
translations of the plane, of rank two, that maps the drawing to itself and has finitely many orbits on $V(G)$. After a linear change of
coordinates we take $\Lambda_G=\Z^2$, generated by the two unit translations; $|v|$ is the maximum norm of $v\in\Lambda_G$. The graph
distance is $d(\cdot,\cdot)$, a vertex $o$ is fixed, and $\mathrm{ball}(o,r)$ is the set of vertices at distance at most $r$ from $o$; balls
are connected. For a finite set $D$ of vertices, $\partial D$ is the set of vertices off $D$ with a neighbour in $D$, and $E(D)$ is the set
of edges with at least one end in $D$.

\emph{The blocks.} $E(G)$ is partitioned, invariantly under $\Lambda_G$, into the edge sets of \emph{triangle blocks} and of \emph{edge
blocks}. A triangle block is a face bounded by a cycle of three edges, and its edge set consists of these three edges; an edge block is a
single edge. A block is also regarded as the set of its three or two vertices. So every edge lies in exactly one block. We assume the
\emph{three-block condition}
\begin{equation*}\tag{B3}\label{blk:eq:three}
\text{every vertex of } G \text{ is in at most three blocks.}
\end{equation*}

\emph{The potentials.} Each block $B$ carries a function $V_B:\Z\to\R$, even and convex, with $V_B(0)=0$, strictly increasing on
$\{0,1,2,\dots\}$, with $\sum_ke^{-V_B(k)}<\infty$, and $V_{B+v}=V_B$ for $v\in\Lambda_G$. It acts on every edge of $B$, so that every edge
$e$ has a potential $V_e$ and a weight $w_e=e^{-V_e}$, both invariant under $\Lambda_G$. The index $B$ is dropped when a single block is
considered. We write
\[
V'(k)=V(k+1)-V(k),\qquad V''(k)=V'(k)-V'(k-1)=V(k+1)-2V(k)+V(k-1)\qquad(k\in\Z).
\]
By convexity $V'$ is non-decreasing and $V''\ge0$; moreover $V'(k)>0$ for $k\ge0$, and, $V$ being even with $V(0)=0$, $V'(-1)=-V(1)$ and
$V''(0)=2V(1)$. The \emph{small-curvature condition} is
\begin{equation*}\tag{B}\label{blk:eq:curv}
V_B(1)\le\log2\ \text{ on edge blocks},\qquad V_B''(k)\le\log2\ \text{ for all } k\ge0\ \text{ on triangle blocks.}
\end{equation*}

\emph{The model.} For a finite set $D$ of vertices and $\psi\in\Z^{V(G)}$, $\gamma_D(\cdot\,|\,\psi)$ is the law of the height function
$h:V(G)\to\Z$ that equals $\psi$ off $D$ and has probability proportional to
\[
\prod_{e=xy\in E(D)}w_e\bigl(h(x)-h(y)\bigr).
\]
We write $\mu_D=\gamma_D(\cdot\,|\,0)$. A \emph{Gibbs measure} is a probability measure $\nu$ on $\Z^{V(G)}$ with
$\nu(f)=\nu(\gamma_Df)$ for all finite $D$ and all bounded functions $f$ of finitely many heights, where
$\gamma_Df(\psi)=\int f\,d\gamma_D(\cdot\,|\,\psi)$.
\steps{AV I.0}
\end{definition}

The normalising sum of $\gamma_D(\cdot\,|\,\psi)$ is finite and positive for the reason given after Definition~\ref{def:setting}: a finite
set $D$ is not all of $V(G)$, and one sums along a forest rooted outside $D$. The potentials of Definition~\ref{def:blocks} are potentials in the sense of
Definition~\ref{def:setting} with two further properties: they are finite and strictly increasing on $\{0,1,2,\dots\}$. As they are finite, every height function has
positive weight, and there is no question of admissibility. \steps{AV I.0, AV I.10}

Three simple facts will be used without mention. First, a translation other than the identity fixes no non-empty bounded set, and if it
fixed a face, it would fix the cycle that bounds it. So $\Lambda_G$ acts freely on vertices, edges and faces and on non-empty finite sets of vertices: no element other than the identity fixes any of these.
Secondly, every edge has an end in one of the finitely many orbits of vertices, and the degrees are finite, so there are finitely many orbits
of edges; and a bounded set of the plane meets only finitely many vertices and edges, because for a bounded set $K$ it meets $K+v$ for
finitely many $v$ only. Thirdly, every edge $e$ is on the boundary of exactly two faces. For $e$ has a face on each side. If both were the
same face $f$, then $e$ would lie on the cycle $C$ that bounds $f$, and $f$ would be contained in the inside or in the outside of the Jordan
polygon $C$, while near an interior point of $e$ one side of $e$ belongs to the inside and the other to the outside. As every face has an
edge on its boundary, there are finitely many orbits of faces.
\steps{AV I.0}

The triangular lattice of Definition~\ref{def:setting} is an example: its up triangles are triangle blocks, every edge lies in exactly one
of them and every vertex in exactly three. The square lattice is not: it has no triangles, so that every edge would be a block by itself, and
every vertex has four edges. \steps{AV I.0, AV X.6}

Besides the condition on the potentials the theorem has a hypothesis on correlations. It concerns the absolute value of the heights in finite
volume with boundary value $0$.

\begin{definition}[Association of the absolute value]\label{blk:def:afa}
The model has \emph{associated absolute values} if
\begin{equation*}\tag{AF}\label{hyp:afa}
\begin{aligned}
&\text{for every finite } D \text{ the law of } |h|=(|h(x)|)_{x\in D} \text{ under } \mu_D \text{ satisfies } \E[FG]\ge\E[F]\,\E[G]\\
&\text{for all bounded coordinatewise non-decreasing functions } F,G .
\end{aligned}
\end{equation*}
\steps{AV I.0}
\end{definition}

\begin{definition}[Super-Gaussian potential]\label{blk:def:supergauss}
A potential $V$ is \emph{super-Gaussian} if it is finite, even and convex, with $\sum_ke^{-V(k)}<\infty$, and if its second
difference $V''(k)=V(k+1)-2V(k)+V(k-1)$ is non-increasing on $\{0,1,2,\dots\}$. The name and the condition on the second difference are those of Lammers and Ott \cite[Definition~2.3]{LO24}.
\steps{AV X.4}
\end{definition}

Such a $V$ is strictly increasing on $\{0,1,2,\dots\}$. By convexity it is so if $V(1)>V(0)$. If $V(1)=V(0)$, then $V''(0)=0$, so the non-negative and non-increasing $V''$ vanishes and $V$ is constant, against the summability.

For example, $V(k)=b|k|$ with $b>0$ is super-Gaussian, since $V''$ takes the values $2b,0,0,\dots$ on $\{0,1,2,\dots\}$, and so is $V(k)=\lambda k^2/2$ with $\lambda>0$, where $V''$
is the constant $\lambda$.

\begin{theorem}[Delocalisation on planar graphs with small blocks]\label{thm:blocks}
Let $G$ be a simple, connected, locally finite, infinite graph drawn in the plane without crossings, with edges drawn as polygonal arcs and
every face bounded by a cycle of $G$. Let $\Lambda_G$ be a group of translations of the plane, of rank two, that maps the drawing to itself,
with finitely many vertex orbits. Let the edges be partitioned, invariantly under $\Lambda_G$, into edge sets of triangle blocks (faces
bounded by a cycle of three edges) and edge blocks (single edges), every vertex being in at most three blocks. Let each block $B$ carry,
invariantly under $\Lambda_G$, one potential $V_B:\Z\to\R$, even, convex, with $V_B(0)=0$, strictly increasing on $\{0,1,2,\dots\}$ and with
$\sum_ke^{-V_B(k)}<\infty$, such that $V_B(1)\le\log2$ on edge blocks and $V_B''(k)\le\log2$ for all $k\ge0$ on triangle blocks. Assume
\eqref{hyp:afa}. Then
\[
\sup_D\,\E_{\mu_D}|h(x)|=\infty\qquad\text{for every vertex }x ,
\]
the supremum over all finite sets $D$ of vertices.

Hypothesis \eqref{hyp:afa} holds if all $V_B$ are super-Gaussian (Definition~\ref{blk:def:supergauss}); this is due to Lammers and Ott \cite[Theorem~2.8]{LO24}, and a proof that
follows theirs is given with Theorem~\ref{thm:absassoc}.
\steps{AV IX.1, AV I.0, AV X.4}
\end{theorem}

The proof of the first statement is completed in the section that contains Lemma~\ref{cen:lem:coupling}, after the preparations made here and
in between; that one vertex gives every vertex is Corollary~\ref{grd:cor:every}(a). The second statement is the case of Theorem~\ref{thm:absassoc} in which the graph is $G$ and the potentials are the $V_e$.
\steps{AV IX.1, AV X.4}

The hypotheses play separate parts. The small-curvature condition \eqref{blk:eq:curv} is used only through the exclusion inequality,
Lemma~\ref{blk:lem:exclusion}. The three-block condition \eqref{blk:eq:three} is used only at the end, where an infinite cluster of ties of one
kind has to leave room for an infinite cluster in the complement of the ties of the other kind. Hypothesis \eqref{hyp:afa} is used only to construct
the measure from which the proof starts. Although the three-block condition is part of Definition~\ref{def:blocks}, no other statement of this section, and none of Section~\ref{pla:sec:planar},
depends on it, on the small-curvature condition or on \eqref{hyp:afa}, unless it says so.
\steps{AV III.1, AV I.7, AV VIII.2, AV II.18, SQ L6a}

If all blocks are edge blocks, the three-block condition says that every vertex has at most three neighbours, and $V(1)\le\log2$ is the condition
that defines the excited potentials of Lammers \cite[Definition~2.4]{Lam20}: convex symmetric potentials with $V(1)\le V(0)+\log2$. For an excited potential on a
shift-invariant planar graph of maximum degree three he proves \cite[Theorem~2.5]{Lam20}, without a hypothesis of the kind \eqref{hyp:afa} and
without strict increase, that no shift-invariant Gibbs measure exists. The triangle blocks are the case that is not covered there. An example with several orbits of vertices is the kagome lattice, with its triangles as blocks, two at every vertex (Corollary~\ref{cons:cor:kagome}).

\subsection{The measure from which the proof starts}\label{blk:ssec:mixing}

The proof is by contradiction. Suppose that the conclusion fails for some vertex. By Corollary~\ref{grd:cor:every}(a) it then fails for every vertex, that is,
\begin{equation}\label{blk:eq:local}
\sup_D\,\E_{\mu_D}|h(x)|<\infty\qquad\text{for every } x\in V(G),
\end{equation}
the supremum over all finite sets $D$ of vertices. This is the \emph{localisation hypothesis} for the graph $G$. It asks at every vertex what \eqref{hyp:local} asks at
one. If all vertices are equivalent under shifts, as in $T$ and in $\Z^2$, the two forms agree, because the family of all finite sets $D$ is invariant under
shifts and the supremum has the same value at every vertex; here there may be several orbits of vertices, and we ask the condition at each of them (by Corollary~\ref{grd:cor:every}(a) the condition at one vertex implies it at all). From it, together with
\eqref{hyp:afa}, one obtains a measure on the heights of the whole graph, whose properties
we now list. \steps{AV I.0, AV IX.1}

We need some words. On a product of partially ordered countable sets the order is coordinatewise, and \emph{increasing} means non-decreasing.
A \emph{cylinder} event or function depends on finitely many coordinates. A probability measure on a partially ordered set is
\emph{associated} if $\E[FG]\ge\E[F]\,\E[G]$ for all bounded increasing measurable $F,G$; passing to $-F,-G$ one sees that this is the same
as the inequality for all bounded decreasing ones. A probability measure $m$ \emph{dominates} $m'$ if $m(F)\ge m'(F)$ for all bounded
increasing measurable $F$.
\steps{AV I.0}

Shifts act on heights by $(\theta_vh)(x)=h(x+v)$, $v\in\Lambda_G$. More generally, let $\Lambda_G$ act on a probability space by measurable
maps $\theta_v$ that preserve the probability $m$; we call this a \emph{system}. Then $m$ is \emph{mixing} if
\[
m(A\cap\theta_v^{-1}B)\longrightarrow m(A)\,m(B)\qquad(|v|\to\infty)\qquad\text{for all events } A,B .
\]
\steps{AV II.7}

\begin{definition}[Mixing measure]\label{def:mixgood}
A \emph{mixing measure} is a probability measure $\mu$ on $\Z^{V(G)}$ with the following properties.
\begin{enumerate}
\item[(M1)] $\mu$ is a Gibbs measure and is invariant under the shifts $\theta_v$, $v\in\Lambda_G$.
\item[(M2)] $\mu$ is mixing under these shifts.
\item[(M3)] $\mu(A\cap B)\ge\mu(A)\,\mu(B)$ for all increasing cylinder events $A,B$.
\end{enumerate}
\steps{AV II.18}
\end{definition}

That a mixing measure exists under \eqref{hyp:afa} and the localisation hypothesis is Proposition~\ref{prop:mixgood}. On the triangular and on the square lattice, with
potentials that are invariant under all shifts of $\Z^2$, Corollary~\ref{mea:cor:mixing} gives one under the localisation hypothesis alone. That corollary is about graphs on which the shifts act with a single orbit of
vertices, and it does not cover the graphs of Definition~\ref{def:blocks} with several orbits. The definition should
not be confused with that of a good measure (Definition~\ref{def:good}). A good measure lives on the triangular lattice, has a finite mean
height, is only required to be ergodic, and satisfies the inequality in (M3) for all increasing events. A mixing measure is mixing, which
implies ergodic; but (M3) is asked only for events that depend on finitely many heights, and nothing is said about the mean. The two notions
meet in Corollary~\ref{mea:cor:mixing}: the measure constructed there has the properties (M1)--(M3). \steps{AV II.7, AV II.18, Section 1, D.63}

The mixing property is used through the following general facts. Short proofs are in
Appendix~\ref{blk:app:mixing}.

\begin{lemma}[Mixing]\label{blk:lem:mixing}
Let $m$ be the probability of a system.
\begin{enumerate}
\item[(a)] If the convergence in the definition of mixing holds for all $A,B$ in an algebra that generates the events, then $m$ is mixing.
\item[(b)] The product of two mixing systems, with $\Lambda_G$ acting on both components, is mixing.
\item[(c)] Let $S$ be a countable set or $[0,1]$, and let $I$ be a countable set on which $\Lambda_G$ acts freely. Then every product measure
on $S^I$ with equal factors is mixing.
\item[(d)] If $m$ is mixing and the measurable map $f$ commutes with the actions, then the image of $m$ under $f$ is mixing.
\item[(e)] If $m$ is mixing, it is ergodic: every invariant event has probability $0$ or $1$.
\item[(f)] If $m$ is mixing and $f$ is a bounded measurable function, then $(2n+1)^{-2}\sum_{|v|\le n}f\circ\theta_v$ converges to $\E_mf$ in
$L^2(m)$ as $n\to\infty$.
\end{enumerate}
\steps{AV II.7}
\end{lemma}

The Gibbs property is defined with functions of finitely many heights and involves heights only. In the sequel we resample the heights in a
finite set when all heights outside are known, and together with them random states attached to the blocks. The next lemma says that this is
allowed. It holds for every Gibbs measure and uses neither \eqref{hyp:afa} nor the localisation hypothesis. For $c\in\Z^D$ and
$\psi\in\Z^{V(G)}$ we write $(c,\psi)$ for the configuration equal to $c$ on $D$ and to $\psi$ off $D$, and $\mathcal O_D$ for the
$\sigma$-algebra generated by the heights off $D$.

\begin{lemma}[Resampling given the whole outside]\label{blk:lem:gibbs}
Let $\nu$ be a Gibbs measure on $\Z^{V(G)}$ and $D$ a finite set of vertices.
\begin{enumerate}
\item[(a)] For every bounded measurable $\Phi:\Z^{V(G)}\to\R$, which may depend on any number of heights, the function
$\gamma_D\Phi(\psi)=\sum_{c\in\Z^D}\gamma_D(h_D=c\,|\,\psi)\,\Phi(c,\psi)$ is $\mathcal O_D$-measurable, and
$\nu(k\,\Phi)=\nu(k\,\gamma_D\Phi)$ for every bounded $\mathcal O_D$-measurable $k$. That is, $\gamma_D\Phi$ is a version of
$\nu(\Phi\,|\,\mathcal O_D)$.
\item[(b)] Let $E(G)$ be partitioned into finite sets, called pieces; a piece $B$ is also regarded as the set of the ends of its edges. For
each piece $B$ let $\mathcal J_B$ be a finite set, and for each $h$ let $p_B(\cdot\,|\,h)$ be a probability on $\mathcal J_B$ that depends on
$h$ only through the heights on $B$. Let $h$ have the law $\nu$ and, given $h$, let the $j_B$ be independent with the laws
$p_B(\cdot\,|\,h)$. The set $\mathcal B_D$ of the pieces that have a vertex in $D$ is finite. Let
\[
\mathrm{out}=\bigl((h(x))_{x\notin D},\,(j_B)_{B\notin\mathcal B_D}\bigr)
\]
be the outside, and $\widehat{\mathcal O}_D$ the $\sigma$-algebra that it generates. Then the inside $(h_D,(j_B)_{B\in\mathcal B_D})$, which
has countably many values, has given $\widehat{\mathcal O}_D$ the conditional law
\begin{equation}\label{blk:eq:inside}
q_D\bigl(c,(i_B)\,\big|\,\mathrm{out}\bigr)=\gamma_D(h_D=c\,|\,h \text{ off } D)\prod_{B\in\mathcal B_D}p_B\bigl(i_B\,\big|\,(c,h\text{ off }D)\bigr).
\end{equation}
Explicitly, $\E[k\,\mathbf 1\{h_D=c,\ j_B=i_B\text{ for }B\in\mathcal B_D\}]=\E[k\,q_D(c,(i_B)|\mathrm{out})]$ for all bounded
$\widehat{\mathcal O}_D$-measurable $k$, and therefore
$\E[kf]=\E\bigl[k\sum_{c,(i_B)}q_D(c,(i_B)|\mathrm{out})\,f(c,(i_B),\mathrm{out})\bigr]$ for all bounded measurable functions $f$ of the inside
and the outside.
\end{enumerate}
\steps{AV II.19}
\end{lemma}

The proof, an extension from cylinder functions by the usual $\pi$-$\lambda$ argument, is in Appendix~\ref{blk:app:gibbs}.

\paragraph{What is done with the measure.} A mixing measure $\mu$ is fixed, each block receives a random state given the heights, and the
states define two random regions of the plane, the lower region for heights at most $0$ and the upper region for heights at least $0$. The proof of
Theorem~\ref{thm:blocks} then rests on four statements. The lower region and its complement have at most one infinite cluster each
(Proposition~\ref{prop:onecluster}). Two disjoint infinite clusters that move in opposite directions when the heights are raised cannot
coexist (Proposition~\ref{prop:nopair}). After a vertical shift of the heights both regions have an infinite cluster
(Proposition~\ref{prop:bothkinds}). Finally, by the exclusion inequality proved below, the states can be coupled so that no block is used by
both regions (Lemma~\ref{cen:lem:coupling}); an infinite cluster of the upper region then forces one in the complement of the lower region, and this
contradicts the second statement. The properties of a single block on which this relies are the subject of the rest of the section;
Table~\ref{blk:tab:stages} lists them.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}p{3.9cm}p{2.6cm}p{8.3cm}@{}}
\toprule
statement & where & purpose\\
\midrule
the law of a block & Lemma~\ref{blk:lem:reflect} & writes the weight of a block as a mixture over ties; defines the lower states $X_B$ and
the upper states $Y_B$\\[2pt]
monotonicity & Lemma~\ref{blk:lem:monotone} & raising heights lowers $X_B$; needed for the correlation inequality of heights and states and
for changing them in finite sets\\[2pt]
association & Lemma~\ref{blk:lem:assoc} & the ties of one block are positively correlated; needed for the same correlation inequality\\[2pt]
the exclusion inequality & Lemma~\ref{blk:lem:exclusion} & $X_B$ and $Y_B$ compete for the block; the only use of \eqref{blk:eq:curv}\\[2pt]
strict positivity & Lemma~\ref{blk:lem:positive} & vertices that are low enough are tied with positive probability; needed for the uniqueness of the infinite cluster\\[2pt]
clusters are chains of blocks & Lemma~\ref{blk:lem:clusters} & translates between regions of the plane and ties of vertices\\
\bottomrule
\end{tabular}
\caption{The properties of a single block and what they are used for.}\label{blk:tab:stages}
\end{table}

Random-cluster models in which one object can tie more than two sites are defined by Grimmett \cite[Section~2]{Gri94}, on a hypergraph and jointly with the corresponding Potts models. Chayes and Machta \cite[Section~2]{CM98}, who mention triangles and plaquettes as examples, refer, among others, to this work.

\subsection{The law of the ties in a block}\label{blk:ssec:law}

\paragraph{A single edge first.} Let an edge $xy$ be a block by itself. Its lower state $X$ is either $0$ or ties $x$ and $y$, and so is its upper state $Y$. A height $0$ counts as low for $X$ and as high for $Y$. The laws defined below give, with $w=e^{-V}$,
\begin{center}\small
\begin{tabular}{@{}lcc@{}}
\toprule
heights of $x$ and $y$ & probability of $X\ne0$ & probability of $Y\ne0$\\
\midrule
$0,\ 0$ & $1-w(1)$ & $1-w(1)$\\
$0,\ -1$ & $1-w(2)/w(1)$ & $0$\\
$0,\ 1$ & $0$ & $1-w(2)/w(1)$\\
\bottomrule
\end{tabular}
\end{center}
Only if both heights are $0$ can each of the two states occur. Then they can be realised so that at most one of them is present if and only if $2(1-w(1))\le1$, that is $V(1)\le\log2$.

\paragraph{The gap of an edge.} Let a height $h$ be described by its \emph{sign} and its \emph{depth}: the sign is $-1$ and the depth is
$a=-h$ if $h\le0$; the sign is $+1$ and the depth is $a=h-1$ if $h\ge1$. In both cases $|h-\frac12|=a+\frac12$, so the depth tells the
distance from $\frac12$ and the sign tells the side. For two heights with depths $a,b$ the modulus of the difference is $|a-b|$ if the signs
agree and $a+b+1$ if they differ. What an edge pays for different signs is therefore measured, for integers $a,b\ge0$, by
\[
\mathrm{gap}(a,b)=V(a+b+1)-V(|a-b|),\qquad \chi(a,b)=e^{-\mathrm{gap}(a,b)}=\frac{w(a+b+1)}{w(a-b)} .
\]
\steps{AV I.2, AV I.4}

\begin{lemma}[Monotonicity of the gap]\label{blk:lem:gap}
Let $V$ be the potential of a block, and let $a,b,c\ge0$ be integers.
\begin{enumerate}
\item[(i)] $\mathrm{gap}(a,b)>0$, so $\chi(a,b)\in(0,1)$, and $\mathrm{gap}$ is non-decreasing in $a$ and in $b$.
\item[(ii)] If $b\ge c$, then $\mathrm{gap}(a,b)-\mathrm{gap}(a,c)$ is non-decreasing in $a$.
\item[(iii)] $V(a+b)-V(|a-b|)$ is at least $0$; it is $0$ if $ab=0$ and positive if $a,b\ge1$; and it is non-decreasing in $a$ and in $b$.
\end{enumerate}
\steps{AV I.2}
\end{lemma}
\begin{proof}
(i) Since $|a-b|<a+b+1$ and $V$ is strictly increasing on $\{0,1,2,\dots\}$, the gap is positive. As $V$ is even, $V(|n|)=V(n)$, and
\begin{equation}\label{blk:eq:gapstep}
\mathrm{gap}(a+1,b)-\mathrm{gap}(a,b)=V'(a+b+1)-V'(a-b)\ge0,
\end{equation}
because $a+b+1\ge a-b$ and $V'$ is non-decreasing. The gap is symmetric in $a$ and $b$, so the same holds for $b$.

(ii) The middle term of \eqref{blk:eq:gapstep} is non-decreasing in $b$, again because $V'$ is non-decreasing. So
$\mathrm{gap}(a+1,b)-\mathrm{gap}(a,b)\ge\mathrm{gap}(a+1,c)-\mathrm{gap}(a,c)$ for $b\ge c$, which is the claim.

(iii) We have $|a-b|\le a+b$ with equality if and only if $ab=0$, and $V$ is strictly increasing on $\{0,1,2,\dots\}$; this gives the claims
on the sign. The increment in $a$ is $V'(a+b)-V'(a-b)\ge0$, and the expression is symmetric.
\steps{AV I.2}
\end{proof}

\paragraph{The numbers of a triangle.} In a triangle three gaps interact. When all three signs agree the weight is that of the depths alone;
when one vertex has the odd sign, the two edges at this vertex pay. The following elementary identity distributes the weight accordingly. It is
also where positive correlation comes from, in the form of inequality \eqref{blk:eq:twotone}.

\begin{lemma}[Three numbers]\label{blk:lem:three}
Let $x_1,x_2,x_3\in(0,1)$, let $x_{\max}\ge x_{\mathrm{mid}}\ge x_{\min}$ be these numbers in decreasing order, and put
\[
f_1=x_2x_3,\qquad f_2=x_1x_3,\qquad f_3=x_1x_2,
\]
\[
a_0=\min(f_1,f_2,f_3),\qquad a_k=f_k-a_0\quad(k=1,2,3),\qquad a_*=1-f_1-f_2-f_3+2a_0 .
\]
Then $a_0=x_{\mathrm{mid}}x_{\min}>0$ and $a_*\ge(1-x_{\mathrm{mid}})(1-x_{\min})>0$; the numbers $a_1,a_2,a_3$ are at least $0$ and at least
one of them is $0$; further
\begin{equation}\label{blk:eq:sumone}
a_0+a_1+a_2+a_3+a_*=1,
\end{equation}
\begin{equation}\label{blk:eq:twotone}
a_i\,a_j\le a_0\,a_*\qquad\text{for } i\ne j \text{ in } \{1,2,3\}.
\end{equation}
\steps{AV I.3}
\end{lemma}
\begin{proof}
The $f_k$ are the products $x_{\max}x_{\mathrm{mid}}\ge x_{\max}x_{\min}\ge x_{\mathrm{mid}}x_{\min}$. So $a_0=x_{\mathrm{mid}}x_{\min}$, and
the $a_k$ are, in some order, $x_{\mathrm{mid}}(x_{\max}-x_{\min})$, $x_{\min}(x_{\max}-x_{\mathrm{mid}})$ and $0$. Next,
\begin{align*}
a_*&=1-x_{\max}x_{\mathrm{mid}}-x_{\max}x_{\min}+x_{\mathrm{mid}}x_{\min}\\
&=(1-x_{\mathrm{mid}})(1-x_{\min})+(1-x_{\max})(x_{\mathrm{mid}}+x_{\min})\ \ge\ (1-x_{\mathrm{mid}})(1-x_{\min}).
\end{align*}
The sum in \eqref{blk:eq:sumone} is $(f_1+f_2+f_3-3a_0)+a_0+a_*=1$. If one of $a_i,a_j$ is $0$, \eqref{blk:eq:twotone} is clear. Otherwise
$a_ia_j=x_{\mathrm{mid}}x_{\min}(x_{\max}-x_{\min})(x_{\max}-x_{\mathrm{mid}})$, and
\begin{align*}
a_0a_*-a_ia_j&=x_{\mathrm{mid}}x_{\min}\bigl[1-x_{\max}x_{\mathrm{mid}}-x_{\max}x_{\min}+x_{\mathrm{mid}}x_{\min}
-(x_{\max}-x_{\min})(x_{\max}-x_{\mathrm{mid}})\bigr]\\
&=x_{\mathrm{mid}}x_{\min}\,(1-x_{\max}^2)\ \ge\ 0 .
\end{align*}
\steps{AV I.3}
\end{proof}

\paragraph{The states.} Let $B$ be a block and $h$ a height function. A \emph{state} $j$ of $B$ comes with a \emph{joined set}, the set of
vertices it ties together, and with a number $g_B(j)\ge0$ that depends on the depths only.

\emph{Edge block with depths $a,b$.} There are two states: the state $0$, with empty joined set and number $g_B(0)=w(a+b+1)$, and the state
``all'', whose joined set consists of both ends, with number $g_B(\text{all})=w(a-b)-w(a+b+1)$.

\emph{Triangle block with vertices $1,2,3$.} Let $x_k$ be the value of $\chi$ at the depths of the two vertices other than $k$, let $\Pi$
be the product, over the three edges, of the weight $w$ of the difference of the two depths, and let $a_0,a_1,a_2,a_3,a_*$ be the numbers of
Lemma~\ref{blk:lem:three}. There are five states:
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
state & joined set & number\\
\midrule
$0$ & empty & $\Pi\,a_0$\\
the pair opposite $k$, for $k=1,2,3$ & the two vertices other than $k$ & $\Pi\,a_k$\\
all & $\{1,2,3\}$ & $\Pi\,a_*$\\
\bottomrule
\end{tabular}
\end{center}
The states are ordered by $0<\text{each pair}<\text{all}$; different pairs are incomparable. The finite ordered set of the states of $B$ is
denoted by $\mathcal J_B$.
\steps{AV I.4, AV III.1}

\begin{lemma}[The law of a block]\label{blk:lem:reflect}
Let $W_B(h)=\prod_{xy}w(h(x)-h(y))$, the product over the edges $xy$ of $B$.
\begin{enumerate}
\item[(a)] All numbers $g_B(j)$ are at least $0$, $g_B(0)>0$, in an edge block also $g_B(\text{all})>0$, and
\begin{equation}\label{blk:eq:mixture}
W_B(h)=\sum_{j\in\mathcal J_B}g_B(j)\,\mathbf 1\{\text{the signs of } h \text{ on the joined set of } j \text{ agree}\}.
\end{equation}
Hence $p_B(j\,|\,h)=g_B(j)\,\mathbf 1\{\text{the signs on the joined set of } j\text{ agree}\}/W_B(h)$ defines a probability on
$\mathcal J_B$. Given $h$, let the states $J_B$ be independent over the blocks with these laws, and let $X_B=J_B$ if $J_B\ne0$ and the
vertices of its joined set have sign $-1$, and $X_B=0$ otherwise.
\item[(b)] If $X_B\ne0$, then $h\le0$ on its joined set.
\item[(c)] The laws are covariant under $\Lambda_G$: for $v\in\Lambda_G$ the law of $J_{B+v}$ given $h$ is that of $J_B$ given $\theta_vh$,
the states of $B+v$ being identified with those of $B$ by the translation; and likewise for $X_B$.
\end{enumerate}
\steps{AV I.4}
\end{lemma}
\begin{proof}
(a) By Lemma~\ref{blk:lem:gap}(i) the numbers $x_1,x_2,x_3$ lie in $(0,1)$ and $w(a-b)>w(a+b+1)$; as $V$ is finite, $w(a+b+1)>0$ and $\Pi>0$.
So the claims on the signs of the $g_B(j)$ follow from Lemma~\ref{blk:lem:three}. For \eqref{blk:eq:mixture} recall that $|h(x)-h(y)|$ is
$|a-b|$ if the signs of $x$ and $y$ agree and $a+b+1$ if not, and that $w(a+b+1)=w(a-b)\,\chi(a,b)$.

Let $B$ be an edge. If the signs agree, both states are allowed and their numbers add up to $w(a-b)=W_B(h)$. If not, only the state $0$ is
allowed, with the number $w(a+b+1)=W_B(h)$.

Let $B$ be a triangle. If all signs are equal, then $W_B(h)=\Pi$, all states are allowed, and their numbers add up to $\Pi$ by
\eqref{blk:eq:sumone}. If the vertex $k$ has the odd sign and $i,j$ are the other two, then the two edges at $k$ pay the factors $x_j$ and
$x_i$, since the edge between $k$ and $j$ is opposite $i$. So $W_B(h)=\Pi\,x_ix_j=\Pi f_k=\Pi(a_0+a_k)$, and the allowed states are precisely
$0$ and the pair opposite $k$.

(b) holds by definition, since sign $-1$ means $h\le0$, and (c) because $V_{B+v}=V_B$.
\steps{AV I.4}
\end{proof}

The law of $X_B$ given $h$ is denoted by $p^X_B(\cdot\,|\,h)$. The second kind of state is obtained by turning the heights upside down: $Y_B$
is a random state whose law given $h$ is
\[
p^Y_B(\cdot\,|\,h)=p^X_B(\cdot\,|\,-h),
\]
independently over the blocks. If $Y_B\ne0$, then $-h\le0$, that is $h\ge0$, on its joined set. We call $X_B$ the \emph{lower state} and
$Y_B$ the \emph{upper state} of the block: $X_B$
joins vertices of height at most $0$, and $Y_B$ joins vertices of height at least $0$. Note that $Y_B$ is not the part of $J_B$ with sign
$+1$: that part would live on the heights at least $1$. Both $X_B$ and $Y_B$ may join vertices of height $0$, and this is why it is a question
whether they can be kept apart. \steps{AV I.4, AV VII.1, AV VIII.1}

\paragraph{One vertex on the other side.} For later use we write out the law of $X_B$ in a triangle with exactly one height above $0$. Let the
vertices $1,2,3$ have the heights $-a,-b,1+c$ with $a,b,c\ge0$. The states whose joined sets have agreeing signs are $0$ and the pair opposite
$3$, so $W_B(h)=\Pi(a_0+a_3)=\Pi f_3$, and the pair has the probability $a_3/f_3=1-\min(f_1,f_2,f_3)/f_3$. Here $f_1/f_3=x_3/x_1$ and
$f_2/f_3=x_3/x_2$ with $x_3=\chi(a,b)$, $x_1=\chi(b,c)$, $x_2=\chi(a,c)$. Therefore $X_B$ is $0$ or the pair $\{1,2\}$, and
\begin{equation}\label{blk:eq:onepair}
p^X_B(X_B\ne0\,|\,h)=\max\Bigl(0,\ 1-\frac{\chi(a,b)}{\chi(a,c)},\ 1-\frac{\chi(a,b)}{\chi(b,c)}\Bigr).
\end{equation}
\steps{AV I.7, AV I.5}

\subsection{Monotonicity and association}\label{blk:ssec:monotone}

Raising the heights destroys ties between vertices of height at most $0$. This holds for the law of the whole state, in the sense of
domination, and not for the probability of each state by itself, as the example below shows.

\begin{lemma}[Monotonicity]\label{blk:lem:monotone}
Let $h\le h'$ on $B$. Then $p^X_B(\cdot\,|\,h)$ dominates $p^X_B(\cdot\,|\,h')$.
\steps{AV I.5}
\end{lemma}

The proof is in Appendix~\ref{blk:app:monotone}. It raises one height by one at a time. The delicate moment is the passage of a height from
$0$ to $1$: the vertex changes its sign without changing its depth, the states in which it is joined are lost, and the remaining probability is
redistributed. That the pair of the two other vertices does not gain too much follows from inequality \eqref{blk:eq:twotone} and from the fact that at
least one of $a_1,a_2,a_3$ is $0$.

An example shows what happens. Let $w(k)=2^{-|k|/2}$ on a triangle with heights $0,-1,-2$ at the vertices $1,2,3$. The depths are $0,1,2$, so
$x_1=2^{-3/2}$ and $x_2=x_3=2^{-1/2}$. Then $f_1=\frac12$ and $f_2=f_3=\frac14$, hence $a_0=\frac14$, $a_1=\frac14$, $a_2=a_3=0$ and
$a_*=\frac12$: the state $X_B$ is $0$ with probability $\frac14$, joins only the vertices $2$ and $3$ with probability $\frac14$, and joins all
three with probability $\frac12$. When the height at the vertex $1$ is raised from $0$ to $1$, the depths stay the same, and $X_B$ is now
either $0$ or the pair $\{2,3\}$, each with probability $\frac12$, since $a_1/(a_0+a_1)=\frac12$. The state ``pair'' has become more likely,
but the probability that $2$ and $3$ are joined has dropped from $\frac34$ to $\frac12$. \steps{AV I.3, AV I.4, AV I.5}

\begin{lemma}[Association]\label{blk:lem:assoc}
For every $h$ the law $p^X_B(\cdot\,|\,h)$ on the ordered set $\mathcal J_B$ is associated.
\steps{AV I.6}
\end{lemma}
\begin{proof}
A bounded increasing function on a finite ordered set is a constant plus a combination, with coefficients at least $0$, of indicators of
up-sets. So it suffices to show $P(\mathcal U\cap\mathcal U')\ge P(\mathcal U)P(\mathcal U')$ for up-sets $\mathcal U,\mathcal U'$, where
$P=p^X_B(\cdot\,|\,h)$. If $B$ is an edge, or if some height is at least $1$, then $X_B$ has at most two values, $0$ and one state above it. On
these values one of any two up-sets contains the other, and the claim is clear.

Let $B$ be a triangle with all heights at most $0$. Apart from the empty and the full set, for which the claim is clear, the up-sets are
\begin{equation}\label{blk:eq:upsets}
\mathcal U_K=\{\text{all}\}\cup\{\text{the pair opposite }k:\ k\in K\},\qquad K\subset\{1,2,3\}.
\end{equation}
Let $\mathcal U=\mathcal U_K$, $\mathcal U'=\mathcal U_{K'}$, and put
\[
u=a_*+\sum_{k\in K\cap K'}a_k,\qquad s=\sum_{k\in K\setminus K'}a_k,\qquad t=\sum_{k\in K'\setminus K}a_k .
\]
Since all signs are $-1$, the states $0$, the pairs and ``all'' have the probabilities $a_0$, $a_k$ and $a_*$. So
$P(\mathcal U\cap\mathcal U')=u$, $P(\mathcal U)=u+s$, $P(\mathcal U')=u+t$, and
\[
u-(u+s)(u+t)=u\,(1-u-s-t)-st .
\]
Here $1-u-s-t\ge a_0$ by \eqref{blk:eq:sumone}, and $u\ge a_*$. The sets $K\setminus K'$ and $K'\setminus K$ are disjoint, and at most two of
$a_1,a_2,a_3$ are different from $0$, so $st$ is $0$ or a single product $a_ia_j$ with $i\ne j$. By \eqref{blk:eq:twotone} the difference is
at least $a_0a_*-a_0a_*=0$.
\steps{AV I.6}
\end{proof}

\subsection{The exclusion inequality}\label{blk:ssec:exclusion}

We come to the point where the hypothesis on the potentials is used. In a block both $X_B\ne0$ and $Y_B\ne0$ may be possible: this requires
two vertices of height at most $0$ and two of height at least $0$. We need that the two probabilities add up to at most $1$, so that the two
states can be realised together without both being different from $0$.

\begin{lemma}[Exclusion]\label{blk:lem:exclusion}
Assume the small-curvature condition \eqref{blk:eq:curv}. Then for every block $B$ and every $h$
\begin{equation}\label{blk:eq:exclusion}
p^X_B(X_B\ne0\,|\,h)+p^Y_B(Y_B\ne0\,|\,h)\le1 .
\end{equation}
\steps{AV I.7}
\end{lemma}

The proof goes through the configurations in which both states are possible. In a triangle the middle one of the three heights must then be
$0$, so that after sorting the heights are $-k,0,n$ with $k,n\ge0$. If $k\ne n$, at most one of the two probabilities is positive; if $k=n$,
both are equal to $1-e^{-V''(k)}$. So the inequality amounts to $e^{-V''(k)}\ge\frac12$, and this is where $\log2$ comes from.

\begin{proof}
If one of the two probabilities is $0$, there is nothing to show. By Lemma~\ref{blk:lem:reflect}(b), $X_B\ne0$ needs two vertices with
$h\le0$, and $Y_B\ne0$ needs two vertices with $h\ge0$.

\emph{Edge blocks.} Both are possible only for the heights $(0,0)$. Then each of the two probabilities is $1-\chi(0,0)=1-w(1)$, and this
is at most $\frac12$ because $V(1)\le\log2$.

\emph{Triangle blocks.} If both are possible, the middle one of the three heights is at most $0$ and at least $0$, so it is $0$. Let
$k,n\ge1$.

\emph{Heights $(0,0,0)$.} Here $x_1=x_2=x_3=\chi(0,0)=w(1)$ and all states are allowed, so
\[
p^X_B(X_B\ne0\,|\,h)=1-a_0=1-w(1)^2=1-e^{-V''(0)}\le\tfrac12 ,
\]
and the same holds for $Y_B$, because $-h=h$.

\emph{Heights $(0,0,n)$ and $(0,0,-n)$.} In the first case \eqref{blk:eq:onepair} applies with $a=b=0$, $c=n-1$. As
$\mathrm{gap}(0,0)\le\mathrm{gap}(0,n-1)$ by Lemma~\ref{blk:lem:gap}(i), it gives $0$, so $X_B=0$. In the second case $Y_B=0$, by the
reflection $h\mapsto-h$.

\emph{Heights $(-k,0,n)$.} For $X_B$ we use \eqref{blk:eq:onepair} with $a=k$, $b=0$, $c=n-1$. We have
\[
\mathrm{gap}(k,0)=V(k+1)-V(k)=V'(k),\qquad \mathrm{gap}(0,n-1)=V(n)-V(n-1)=V'(n-1),
\]
and $\mathrm{gap}(k,0)\le\mathrm{gap}(k,n-1)$, so that the term with $\chi(a,c)$ in \eqref{blk:eq:onepair} is at most $0$. Hence
\[
p^X_B(X_B\ne0\,|\,h)=\max\bigl(0,\,1-e^{-(V'(k)-V'(n-1))}\bigr).
\]
Applying this to $-h$, whose heights are $-n,0,k$, we obtain
\[
p^Y_B(Y_B\ne0\,|\,h)=\max\bigl(0,\,1-e^{-(V'(n)-V'(k-1))}\bigr).
\]
The first is positive only if $V'(k)>V'(n-1)$, which forces $k>n-1$ since $V'$ is non-decreasing; the second only if $n>k-1$. If both are
positive, then $k=n$, and both are equal to $1-e^{-V''(k)}\le\frac12$.
\steps{AV I.7}
\end{proof}

\paragraph{Equality.} Let $w(1)=1/\sqrt2$ on a triangle block, that is $V''(0)=2V(1)=\log2$, and let all three heights be $0$. Then
$x_1=x_2=x_3=1/\sqrt2$, so $f_1=f_2=f_3=\frac12$, and $a_0=a_*=\frac12$, $a_1=a_2=a_3=0$. The state $X_B$ is $0$ or ``all'', each with
probability $\frac12$; the same holds for $Y_B$, and \eqref{blk:eq:exclusion} is an equality. There is thus exactly room for the two states side
by side: a fair coin can decide which of them occupies the block. With any smaller value of $w(1)$ the inequality fails at this configuration,
its left side being $2(1-w(1)^2)$. For the weight $w(k)=2^{-k^2/2}$, where $V''(k)=\log2$ for every $k$, equality holds at all the heights
$(-k,0,k)$. For edge blocks the case of equality is $w(1)=\frac12$ with both heights $0$. \steps{AV I.3, AV I.4, AV I.7}

Two more facts about the block law are needed when heights in a finite set are changed in order to connect clusters. They say that
vertices that are low enough are tied with positive probability.

\begin{lemma}[Strict positivity]\label{blk:lem:positive}
\begin{enumerate}
\item[(a)] In a triangle block with all heights at most $0$, $p^X_B(\text{all}\,|\,h)=a_*>0$; in an edge block with both heights at most $0$,
$p^X_B(\text{all}\,|\,h)>0$.
\item[(b)] If a triangle block has two heights equal to $-m$ and the third height equal to $1+c$ with $0\le c<m$, then the state that joins
exactly the two vertices of height $-m$ has positive probability under $p^X_B(\cdot\,|\,h)$.
\end{enumerate}
\steps{AV I.8}
\end{lemma}
\begin{proof}
(a) For the triangle $W_B(h)=\Pi$, so the state ``all'' has probability $a_*$, which is positive by Lemma~\ref{blk:lem:three}. For the edge the
probability is $1-\chi(a,b)>0$.

(b) Formula \eqref{blk:eq:onepair}, with $m$ in the place of $a$ and $b$, shows that the probability is at least
$1-\chi(m,m)/\chi(m,c)$. This is positive, because
\[
\mathrm{gap}(m,m)-\mathrm{gap}(m,c)=\bigl[V(2m+1)-V(m+c+1)\bigr]+\bigl[V(m-c)-V(0)\bigr]>0 :
\]
we have $2m+1>m+c+1$ and $m-c>0$, and $V$ is strictly increasing on $\{0,1,2,\dots\}$.
\steps{AV I.8}
\end{proof}

\subsection{The regions formed by the ties}\label{blk:ssec:regions}

The states of the blocks are now turned into subsets of the plane, so that arguments of planar percolation apply. As triangles, edges and
vertices all play a role, we use a graph that has all of them as vertices.

\emph{The graph of vertices, edges and faces}, denoted by $\widehat G$, has as its vertices the vertices, the edges and the faces of $G$. An
edge $e$ of $G$ is adjacent in $\widehat G$ to its two ends and to the two faces beside it, and a vertex $x$ of $G$ is adjacent to every face
that has $x$ on its boundary. There are no other adjacencies. We write $V(\widehat G)$ for its vertex set. Figure~\ref{fig:blk-cycle} shows the cycle of a vertex $x$ for $G$ the triangular lattice. \steps{AV I.1}
\begin{figure}[tbp]\centering
\includegraphics{fig_blk-cycle.pdf}
\caption{The cycle of a vertex $x$, for $G$ the triangular lattice, where $x$ has the $d=6$ neighbours $y_1,\dots,y_6$. Each edge and
each face of $G$ is drawn as a point of $\widehat G$ inside it. The edges and faces at $x$ form in cyclic order a cycle of length $2d=12$ in
$\widehat G$ (thick). Dashed: the adjacencies of $\widehat G$ from $x$ to the members of this cycle; further adjacencies of $\widehat G$ are not
drawn. The three shaded triangles are the up triangles at $x$, its three blocks.}\label{fig:blk-cycle}
\end{figure}

\begin{lemma}[The graph of vertices, edges and faces]\label{blk:lem:graph}
\begin{enumerate}
\item[(a)] Let $x$ be a vertex of $G$ with the neighbours $y_1,\dots,y_d$ in cyclic order. Then $d\ge2$, the $d$ angular sectors at $x$ lie in
$d$ different faces, and the edges and faces at $x$ form in cyclic order a cycle of length $2d$ in $\widehat G$. We call it the \emph{cycle of
$x$}.
\item[(b)] $\widehat G$ is simple, connected and locally finite. It can be drawn in the plane without crossings and invariantly under
$\Lambda_G$, and $\Lambda_G$ acts freely on its vertices, with finitely many orbits.
\end{enumerate}
\steps{AV I.1}
\end{lemma}
\begin{proof}
(a) A sector at $x$ lies in some face, which then has $x$ on its boundary. This boundary is a cycle of $G$, so $d\ge2$. Suppose that two
different sectors at $x$ lie in the same face $f$, bounded by the cycle $C$. The edges beside a sector in $f$ are on the boundary of $f$, so
they belong to $C$, and $C$ has exactly two edges at $x$. If $d\ge3$, two different sectors have together at least three edges beside them,
which is impossible. If $d=2$, the two sectors are the two sides of $C$ at $x$, one inside and one outside $C$, so they are not both in $f$.
Hence the $d$ faces are different. In the cyclic sequence of an edge, the face of the next sector, the next edge, and so on, consecutive
elements are adjacent in $\widehat G$, and all $2d$ elements are different. Every edge at $x$ and every face with $x$ on its boundary occurs:
such a face contains points near $x$, so it is the face of a sector.

(b) The proof is in Appendix~\ref{blk:app:graph}. Only the drawing needs an argument: one places a point in each edge and each face, joins them
inside the faces, and makes the choices for one edge and one face in every orbit.
\steps{AV I.1}
\end{proof}

A \emph{subgraph} of a graph is a set of its vertices together with a set of \emph{open} edges that have both ends in this set. A set of
vertices is regarded as the subgraph with all edges of the graph between its vertices, and a set of open edges as the subgraph with all
vertices. The \emph{clusters} of a subgraph are its connected components, and the subgraph \emph{percolates} if it has an infinite cluster.
\steps{AV I.0}

For a state $j$ of a block $B$ let $|j|$ be the following set of vertices of $\widehat G$. It is empty for $j=0$. For a pair $\{x,y\}$ in a
triangle it is $\{x,\,y,\,xy\}$, where $xy$ is the edge. For ``all'' in a triangle it consists of the face $B$, its three edges and its three
corners. For ``all'' in an edge block it consists of the edge and its two ends. The \emph{lower region} and the \emph{upper region} are
\[
\mathcal R_X=\bigcup_B|X_B|,\qquad \mathcal R_Y=\bigcup_B|Y_B|,
\]
and the complement $\mathcal R_X^c=V(\widehat G)\setminus\mathcal R_X$ is the \emph{free region}. All three are regarded as subgraphs of
$\widehat G$. Figure~\ref{fig:blk-states} shows the states $j$ of a block and the sets $|j|$. \steps{AV I.9}

\begin{figure}[tbp]\centering
\includegraphics{fig_blk-states.pdf}
\caption{The states $j$ of a block and the sets $|j|$. Top: a triangle block with vertices $1,2,3$. The seven dots are its three vertices,
its three edges (at the midpoints of the sides) and its face (at the centre); the dots in $|j|$ are filled. The thick lines mark the
adjacencies of $\widehat G$ between a vertex and an edge of $|j|$ on the boundary; for the state ``all'' the face is shaded. Below each
state is its number $g_B(j)$. Bottom: the two states of an edge block with depths $a,b$, and their numbers. The order is
$0<{}$each pair${}<{}$all.}\label{fig:blk-states}
\end{figure}

\begin{lemma}[Clusters are chains of blocks]\label{blk:lem:clusters}
\begin{enumerate}
\item[(a)] For every state $j$ of $B$ the set $|j|$ is connected in $\widehat G$, the empty set being counted as connected. A vertex of $G$ is
in $|j|$ if and only if it is in the joined set of $j$. If an edge of $G$ is in $|j|$, it is an edge of $B$ and its ends are in $|j|$. If a
face is in $|j|$, it is $B$, $j$ is the state ``all'', and its corners are in $|j|$.
\item[(b)] Let $j,j'$ be states of two different blocks. If an element of $|j|$ and an element of $|j'|$ are equal or adjacent in
$\widehat G$, then $|j|$ and $|j'|$ have a common vertex of $G$.
\item[(c)] Link two blocks $B,B'$ with $X_B,X_{B'}\ne0$ if the joined sets of $X_B$ and $X_{B'}$ have a common vertex, and consider the classes
of the relation generated by these links. The clusters of $\mathcal R_X$ are the unions of $|X_B|$ over these classes. In particular, the sets
of vertices of $G$ in the clusters of $\mathcal R_X$ are the classes of the vertices in joined sets under the relation generated by ``in the
joined set of the same $X_B$''. The same holds for $\mathcal R_Y$ and the $Y_B$.
\item[(d)] If $j\le j'$ are states of the same block, then $|j|\subset|j'|$.
\end{enumerate}
\steps{AV I.9}
\end{lemma}
\begin{proof}
(a) is seen by inspection. (d) The order has only the relations $0\le j$, $j\le j$ and pair $\le$ all. The set $|0|$ is empty, and for a pair
$\{x,y\}$ of a triangle, $x$ and $y$ are two of the corners and $xy$ is one of the three edges in $|\text{all}|$. The proofs of (b) and (c),
which use only (a) and that the blocks partition the edges, are in Appendix~\ref{blk:app:clusters}.
\steps{AV I.9}
\end{proof}

By (d) and Lemma~\ref{blk:lem:monotone}, raising the heights tends to shrink the lower region and to enlarge the free region. With this the
study of a single block is complete, and from now on the blocks are looked at together.
\space%
\section{Clusters of blocks: uniqueness and non-coexistence}\label{pla:sec:planar}

This section contains the percolation part of the argument for planar graphs. It shows two things about a random configuration of heights
and block states. First, each of the random sets that matter, the level sets of the heights, the lower region $\mathcal R_X$ covered by
the lower states and the free region $\mathcal R_X^c$ left by them, has at most one infinite cluster. Second, two disjoint infinite
connected sets cannot be present together if one of them grows and the other one shrinks when the configuration is increased. The one idea of the
second part is planarity: two complementary infinite connected sets are separated by an interface, and such an interface is incompatible
with positive association and periodicity. This is the theorem of Duminil-Copin, Raoufi and Tassion, which was used on the triangular lattice already. The difficulty lies in the hypotheses.
Nothing is independent here; all that is known is that the heights have a mixing measure in the sense of Definition~\ref{def:mixgood}, whose
association concerns only events depending on finitely many heights, whereas ``belonging to the infinite cluster'' depends on all of them.

The stages are as follows.

\begin{center}
\begin{tabular}{@{}p{0.27\textwidth}p{0.23\textwidth}p{0.42\textwidth}@{}}
\toprule
stage & where & purpose\\
\midrule
trifurcations have density zero & Lemma~\ref{pla:lem:density} & an infinite cluster does not branch at a positive density of places\\[2pt]
uniqueness of the infinite cluster & Proposition~\ref{pla:prop:unique} & a random set that can be enlarged locally at positive probability has at most one infinite cluster\\[2pt]
the joint law of heights and block states & Lemmas~\ref{pla:lem:joint}--\ref{pla:lem:fkg} & the joint law is mixing, can be modified locally, and is
associated, also for events depending on infinitely many coordinates\\[2pt]
at most one infinite cluster & Proposition~\ref{prop:onecluster} & uniqueness for the level sets, for $\mathcal R_X$ and for the free region\\[2pt]
sites and dual bonds & Lemmas~\ref{pla:lem:triang}, \ref{pla:lem:dual} & $\widehat G$ is a triangulation, so that a set of its vertices and the complement give a bond configuration and its dual\\[2pt]
no coexistence & Proposition~\ref{prop:nopair} & two disjoint infinite connected sets, one increasing and one decreasing in the configuration, cannot both be present\\
\bottomrule
\end{tabular}
\end{center}

The graph $G$, its shift group $\Lambda_G$, the blocks $B$ and their potentials $V_B$ are those of Definition~\ref{def:blocks}, and coordinates are chosen such that
$\Lambda_G=\Z^2$. A shift $v\in\Lambda_G$ acts on vertices, edges, faces and blocks by $u\mapsto u+v$ and on configurations by $(\theta_vh)(x)=h(x+v)$. A random set or a map
$A$ from configurations to sets is \emph{covariant} if $A(\theta_vz)=A(z)-v$. The distance $|v|$ of a shift is the maximum norm on $\Z^2$. We write $\widehat G$ for the
graph of vertices, edges and faces of $G$, and $\mathrm{ball}(o,r)$ for the closed ball of radius $r$ about the vertex $o$ in the graph distance; balls are connected.
Of the hypotheses on the blocks, neither the bound on the number of blocks at a vertex nor the small-curvature condition is used in this section, and neither is positive association of
$|h|$ or the localisation hypothesis. From Section~\ref{pla:ssec:joint} on we work with a mixing measure, and it does not matter how it was obtained:
only the properties in Definition~\ref{def:mixgood} are used. \annot{(AV III, head of the section; SQ L6a.)}

\subsection{An infinite cluster does not branch at positive density}\label{pla:ssec:unique}

We need one uniqueness statement that serves several random sets, so it is formulated for an abstract graph. A \emph{subgraph} $\mathcal W$ of a graph $\Gamma$ is
a set of vertices together with a set of \emph{open} edges having both ends in it. A set of vertices is regarded as the subgraph with all edges of $\Gamma$ between
its elements, and a set of open edges as the subgraph with all vertices. The \emph{clusters} of $\mathcal W$ are its connected components. Throughout this subsection
\begin{equation}\label{pla:eq:graph}
\begin{aligned}
&\Gamma\text{ is a connected, locally finite graph on which }\Lambda_G=\Z^2\text{ acts freely by automorphisms},\\
&\text{with finitely many orbits of vertices.}
\end{aligned}
\end{equation}
It will be $G$ or $\widehat G$. \steps{AV I.0, AV II.9}

A place where three infinite pieces of a cluster meet is, in our applications, not a vertex but a finite connected set, since the modifications we can make control a whole ball at once. The following lemma
says that such places do not exist. The idea is that of Burton and Keane~\cite{BK89}, who treat single points of $\Z^d$: disjoint branching places of an infinite cluster need different
places on the boundary of a box, and the boundary is too small. Sheffield~\cite[proof of Lemma~8.5.6]{She05} uses boxes in the place of points. Instead of the combinatorial lemma of \cite{BK89} on partitions
we count edges in a forest of bi-infinite paths.

\begin{lemma}[Trifurcations have density zero]\label{pla:lem:density}
Let $\Gamma$ be as in \eqref{pla:eq:graph}, and let $\mathcal W$ be a random subgraph of $\Gamma$ whose law is invariant under $\Lambda_G$. Almost surely there is no finite
non-empty set $J$ of vertices of $\mathcal W$, connected in $\mathcal W$, such that $\mathcal K\setminus J$ has at least three infinite components, where $\mathcal K$ is the cluster of $\mathcal W$ that contains $J$.
\steps{AV II.9}
\end{lemma}

The proof is in Appendix~\ref{pla:app:density}. In short: if such sets occurred, then by invariance there would be of order $R^2$ disjoint ones in a box of side $R$.
Contract each of them to a point. The bi-infinite paths in spanning trees of the infinite clusters form a forest in which every vertex has degree at least $2$ and the contracted points have degree at least $3$; in such a forest
the number of edges leaving the box exceeds the number of contracted points. But only of order $R$ edges leave the box.

Uniqueness follows once infinite clusters can be joined at positive probability. In \cite[Theorem~2]{BK89} the hypothesis for this is finite energy: every local change keeps a positive probability. We ask for less,
namely for \emph{one} change, which enlarges the set and connects what was to be connected.

\begin{proposition}[Uniqueness of the infinite cluster]\label{pla:prop:unique}
Let $\Gamma$ be as in \eqref{pla:eq:graph}, let $(\Omega,\mathrm P)$ be a probability space with an ergodic $\mathrm P$-preserving action of $\Lambda_G$, and let $\mathcal W$ be a measurable
covariant random subgraph of $\Gamma$. Assume the following \emph{condition of enlarging modifications}: for every finite set $S$ of vertices of $\Gamma$ and every event $\mathcal E$ with
$\mathrm P(\mathcal E)>0$ there is an event $\mathcal E'$ with $\mathrm P(\mathcal E')>0$ such that for each $z'\in\mathcal E'$ there are $z\in\mathcal E$ and a finite non-empty set $\Theta\subset V(\Gamma)$ with
\begin{enumerate}
\item[(a)] $\mathcal W(z)\subset\mathcal W(z')$, for the vertices and for the open edges, and the difference $\mathcal W(z')\setminus\mathcal W(z)$ is finite;
\item[(b)] $\Theta$ is connected in $\mathcal W(z')$;
\item[(c)] every infinite cluster of $\mathcal W(z)$ that meets $S$ meets $\Theta$.
\end{enumerate}
Then $\mathcal W$ has almost surely at most one infinite cluster.
\steps{AV II.10}
\end{proposition}

The set $\Theta$ is the hub at which the old clusters are joined. If there were finitely many infinite clusters, but more than one, joining all of them would change a number that is almost surely constant; if there were infinitely
many, joining three of them would create a branching place of the kind excluded by Lemma~\ref{pla:lem:density}. The same two cases occur in the proof of \cite[Theorem~2]{BK89}, which refers to earlier work
for the first one (that of Newman and Schulman \cite[Theorem~1]{NS81}) and argues the second; for independent percolation in every dimension uniqueness is due to Aizenman, Kesten and Newman \cite[Proposition~1.1]{AKN87}.

\begin{proof}
The number $n$ of infinite clusters is invariant, so it is almost surely equal to a constant $n_0$. Let $\Omega_1$ be the event $\{n=n_0\}$, and let $S_1\subset S_2\subset\dots$ be finite sets that increase to the countable
set $V(\Gamma)$.

For $z'$, $z$ and $\Theta$ as in the condition let $F$ be the finite set of all vertices of $\mathcal W(z')\setminus\mathcal W(z)$ and all ends of open edges of $\mathcal W(z')\setminus\mathcal W(z)$. A connected piece of $\mathcal W(z')$ that avoids
$F$ is a connected piece of $\mathcal W(z)$, since its vertices and its open edges belong to $\mathcal W(z)$.

\emph{Finitely many, but more than one.} Suppose that $2\le n_0<\infty$. On $\Omega_1$ one vertex from each of the $n_0$ infinite clusters gives a finite set, which is contained in $S_i$ for large $i$. So the events
$\Omega_1\cap\{\text{all infinite clusters of }\mathcal W\text{ meet }S_i\}$ increase to $\Omega_1$, and for some $S=S_i$ the event $\mathcal E$ of this form has positive probability. Take $\mathcal E'$ from the condition, $z'\in\mathcal E'\cap\Omega_1$, and $z$, $\Theta$, $F$ as above.
Let $\mathcal K'$ be an infinite cluster of $\mathcal W(z')$. The set $\mathcal K'\setminus F$ has finitely many components, since each of them is $\mathcal K'$ or contains a neighbour of $F$; so one of them is infinite. It lies in an infinite cluster $\mathcal C$ of $\mathcal W(z)$, and $\mathcal C$ meets $S$, hence $\Theta$. Now $\mathcal C$
is connected in $\mathcal W(z')$, so $\mathcal C\subset\mathcal K'$, and as $\Theta$ is connected in $\mathcal W(z')$ also $\Theta\subset\mathcal K'$. Thus every infinite cluster of $\mathcal W(z')$ contains $\Theta$, and there is at most one of them. This contradicts $z'\in\Omega_1$.

\emph{Infinitely many.} Suppose that $n_0=\infty$. On $\Omega_1$ there are three infinite clusters, and $S_i$ contains a vertex of each of them for large $i$. So for some $S=S_i$ the event $\mathcal E$ that at least three infinite clusters of $\mathcal W$ meet $S$ has positive probability. Let $z'\in\mathcal E'$, let $z$, $\Theta$, $F$ be as above, and let
$\mathcal C_1,\mathcal C_2,\mathcal C_3$ be infinite clusters of $\mathcal W(z)$ that meet $S$. They meet $\Theta$, so they lie in one cluster $\mathcal K$ of $\mathcal W(z')$. Choose a finite set $J\subset\mathcal K$, connected in $\mathcal W(z')$, that contains $\Theta$ and $F\cap\mathcal K$. Each $\mathcal C_i\setminus J$ has an infinite component $D_i$, because $\mathcal C_i$ is
infinite, connected and locally finite and $J$ is finite. For $i\ne j$ the sets $D_i$ and $D_j$ lie in different components of $\mathcal K\setminus J$: a path in $\mathcal W(z')$ from $D_i$ to $D_j$ that avoids $J$ would avoid $F$, so it would be a path in $\mathcal W(z)$, and $\mathcal C_i=\mathcal C_j$. So $\mathcal K\setminus J$ has at least three infinite components. This happens for every
$z'\in\mathcal E'$, against Lemma~\ref{pla:lem:density}, which applies because the law of $\mathcal W$ is invariant.
\steps{AV II.10}
\end{proof}

\subsection{The joint law of heights and block states}\label{pla:ssec:joint}

From now on $\mu$ is a mixing measure in the sense of Definition~\ref{def:mixgood}: a $\Lambda_G$-invariant Gibbs measure on the height functions, mixing under $\Lambda_G$, and associated on increasing events that
depend on finitely many heights. We attach to the heights the lower states $X_B$ of the previous section and study heights and states together.

We recall what is needed about the states. The states of a block $B$ form a finite ordered set $\mathcal J_B$ with the smallest element $0$. Given $h$, the law of $X_B$, for which we write $\mathrm p_B(\,\cdot\,|\,h)$, depends on $h$ only through the heights on $B$; it gives positive probability to the state $0$; if $X_B\ne0$, then $h\le0$ on
the vertices joined by $X_B$; and the laws for different blocks of one $\Lambda_G$-orbit are translates of each other (Lemma~\ref{blk:lem:reflect}). \steps{AV I.4}

\begin{lemma}[The joint law]\label{pla:lem:joint}
Let $\mathcal Z=\Z^{V(G)}\times\prod_B\mathcal J_B$, and let $\PP$ be the law on $\mathcal Z$ of the pair $(h,X)$, $X=(X_B)_B$, in which $h$ has law $\mu$ and, given $h$, the states $X_B$ are independent with the laws $\mathrm p_B(\,\cdot\,|\,h)$. Then $\PP$ is
invariant and mixing, and therefore ergodic, under $\Lambda_G$: every $\Lambda_G$-invariant event has $\PP$-probability $0$ or $1$.
\steps{AV III.1}
\end{lemma}
\begin{proof}
We write $X$ as a covariant function of the heights and of independent uniform variables. Choose one block in every $\Lambda_G$-orbit and enumerate its states. For $u\in[0,1]$ let $\Phi_B(h_B,u)$ be the state whose cumulative interval, for the law $\mathrm p_B(\,\cdot\,|\,h)$ in this enumeration, contains $u$, and carry
$\Phi_B$ to the other blocks of the orbit by shifts. This is unambiguous, since $\Lambda_G$ acts freely on the blocks, and covariant, since the potentials are invariant. Let $(u_B)_B$ be independent, uniform on $[0,1]$ and independent of $h$. Then $X_B=\Phi_B(h_B,u_B)$ has the required law. By Lemma~\ref{blk:lem:mixing} a family of independent, identically distributed variables indexed by a
countable set with a free action is mixing, the product of two mixing systems is mixing, the image of a mixing system under a map that commutes with the shifts is mixing, and mixing implies ergodicity. Since $\mu$ is mixing, so are the law of $(h,(u_B)_B)$ and its image $\PP$.
\steps{AV III.1}
\end{proof}

\paragraph{The order.} We order $\mathcal Z$ by
\begin{equation}\label{pla:eq:order}
(h,X)\le(h',X')\quad\Longleftrightarrow\quad h\le h'\ \text{ at every vertex and }\ X_B\ge X'_B\ \text{ for every block }B .
\end{equation}
The reader should note that the order is \emph{reversed in the states}. The reason is Lemma~\ref{blk:lem:monotone}: raising the heights makes the lower states $X_B$ smaller in law. With this order larger heights and smaller states go together. An event or function on $\mathcal Z$ is
\emph{increasing} if it is so for \eqref{pla:eq:order}; in particular the lower region $\mathcal R_X$ decreases and the free region $\mathcal R_X^c$ increases. In short:
\begin{center}\small
\begin{tabular}{@{}lccccc@{}}
\toprule
& lower states $X_B$ & lower region $\mathcal R_X$ & free region $\mathcal R_X^c$ & upper states $Y_B$ & upper region $\mathcal R_Y$\\
\midrule
heights $h$ up & down & down & up & up & up\\
\bottomrule
\end{tabular}
\end{center}
For the states this is meant in law, given the heights. The last two columns follow from the others, because $Y_B$ given $h$ has the law of $X_B$ given $-h$. \steps{AV III.1, AV I.5, AV I.9}

The next lemma is the tool for local changes. It says that a rule which changes the configuration near a finite set, and which only prescribes states that are possible for the new heights, does not lead from positive probability to probability zero.

\begin{lemma}[Finite modifications]\label{pla:lem:modify}
Let $D$ be a finite set of vertices and $\mathcal B_D$ the finite set of the blocks that have a vertex in $D$. Let $\mathcal E$ be an event with $\PP(\mathcal E)>0$, and let $f:\mathcal E\to\mathcal Z$ be measurable, such that $f(h,X)=(h',X')$ agrees with $(h,X)$ in the heights off $D$ and in the states of the blocks not in $\mathcal B_D$, and such that
\[
\mathrm p_B(X'_B\,|\,h')>0\qquad\text{for all }B\in\mathcal B_D .
\]
Then there is an event $\mathcal E'\subset f(\mathcal E)$ with $\PP(\mathcal E')>0$.
\steps{AV III.2}
\end{lemma}
\begin{proof}
Call $c=(h_D,(X_B)_{B\in\mathcal B_D})$ the inside of a configuration and $\omega=((h(x))_{x\notin D},(X_B)_{B\notin\mathcal B_D})$ its outside. By Lemma~\ref{blk:lem:gibbs}, applied with the blocks as pieces, the conditional probability of an inside $c'=(h'_D,(X'_B)_{B\in\mathcal B_D})$, given the \emph{whole} outside $\omega$, is
\begin{equation}\label{pla:eq:inside}
q(c'\,|\,\omega)=\gamma_D(h'_D\,|\,h\text{ off }D)\prod_{B\in\mathcal B_D}\mathrm p_B(X'_B\,|\,h'),
\end{equation}
where $h'$ is $h'_D$ on $D$ and $h$ off $D$. The first factor is positive for every $h'_D$, because the potentials are finite and all weights are therefore positive.

There are countably many pairs $(c,c')$ of insides. So for some pair the event of those $z\in\mathcal E$ for which $z$ has the inside $c$ and $f(z)$ the inside $c'$ has positive probability. This event has the form $\{\text{inside}=c\}\cap\{\omega\in A\}$ with an event $A$ of outsides, and $\PP(\omega\in A)>0$. Put $\mathcal E'=\{\text{inside}=c'\}\cap\{\omega\in A\}$. Every
element $(c',\omega)$ of $\mathcal E'$ is $f((c,\omega))$, so $\mathcal E'\subset f(\mathcal E)$. By \eqref{pla:eq:inside}, $\PP(\mathcal E')=\E\bigl[1_{\{\omega\in A\}}\,q(c'\,|\,\omega)\bigr]$, and this is positive, since $q(c'\,|\,\omega)>0$ for $\omega\in A$ by the hypothesis on $f$.
\steps{AV III.2}
\end{proof}

The last property of the joint law is positive association. For functions of finitely many coordinates it follows from the association of the heights and of each single block. We need it for events which depend on infinitely many
coordinates and which, moreover, are monotone only as long as one stays in a set of full measure, for instance where the infinite cluster is unique. For an event $\mathcal Z_0$ with $\PP(\mathcal Z_0)=1$ we say that an event $\mathcal A$ is \emph{increasing on $\mathcal Z_0$} if
$z\in\mathcal A\cap\mathcal Z_0$, $z\le z'$ and $z'\in\mathcal Z_0$ imply $z'\in\mathcal A$, and \emph{decreasing on $\mathcal Z_0$} if its complement is increasing on $\mathcal Z_0$.

\begin{lemma}[Association of the joint law]\label{pla:lem:fkg}
\begin{enumerate}
\item[(a)] Let $F$ and $F'$ be bounded functions on $\mathcal Z$ that depend on finitely many coordinates and are increasing in the order \eqref{pla:eq:order}. Then under $\PP$ we have $\E[FF']\ge\E[F]\,\E[F']$.
\item[(b)] Let $\mathcal Z_0$ be an event with $\PP(\mathcal Z_0)=1$. If $\mathcal A$ and $\mathcal A'$ are both increasing on $\mathcal Z_0$, or both decreasing on $\mathcal Z_0$, then $\PP(\mathcal A\cap\mathcal A')\ge\PP(\mathcal A)\,\PP(\mathcal A')$.
\end{enumerate}
\steps{AV III.3, AV III.4}
\end{lemma}
\begin{proof}[Proof of (a)]
\emph{Products.} If $Z_1,Z_2$ are independent with associated laws on countable ordered sets, then $(Z_1,Z_2)$ is associated (for random vectors this is property~(P$_2$) of Esary, Proschan and Walkup \cite[Section~2]{EPW67}, with the proof that follows): for bounded increasing $F,F'$ the conditional means given $Z_2=\zeta$ are increasing in $\zeta$, and
\[
\E[FF']=\E\bigl[\E[FF'|Z_2]\bigr]\ge\E\bigl[\E[F|Z_2]\,\E[F'|Z_2]\bigr]\ge\E[F]\,\E[F'].
\]
Likewise, if the law of $Z_i$ dominates that of $Z'_i$ for $i=1,2$, then the product law dominates the product law, as one sees by changing one factor at a time. By induction both statements hold for finitely many factors.

\emph{Given the heights.} For fixed $h$ the functions $F$ and $F'$ are decreasing in the finitely many states $X_B$ on which they depend. These are independent, and the law of each is associated by Lemma~\ref{blk:lem:assoc}. So
$\E[FF'|h]\ge F_1(h)F'_1(h)$ with $F_1=\E[F|h]$ and $F'_1=\E[F'|h]$.

\emph{The conditional means are increasing.} Let $h\le h'$. Then
\[
\E[F(h,X)\,|\,h]\le\E[F(h',X)\,|\,h]\le\E[F(h',X)\,|\,h'] .
\]
In the first step only the first argument of $F$ is raised, and the law of $X$ is still the one given $h$. In the second, $F(h',\,\cdot\,)$ is decreasing in the states, and the law of the states given $h$ dominates the law given $h'$ by Lemma~\ref{blk:lem:monotone} and the remark on products. So $F_1$ is increasing. It depends on finitely many heights: those on which $F$ depends
directly, and those on the finitely many blocks whose states enter $F$. The same holds for $F'_1$.

\emph{Association of the heights.} After adding constants we may assume $F_1,F'_1\ge0$. Then $\E[F_1F'_1]=\int_0^\infty\!\int_0^\infty\mu(F_1>s,\,F'_1>t)\,ds\,dt$, and the events in the integral are increasing and depend on finitely many heights. The association of $\mu$ (Definition~\ref{def:mixgood}) gives $\E[F_1F'_1]\ge\E[F_1]\,\E[F'_1]$, and with the second paragraph the claim.
\steps{AV III.3}
\end{proof}

Part (b) is proved in Appendix~\ref{pla:app:fkg}. An event is approximated from inside by a compact set $\mathcal K$, and the configurations that lie above an element of $\mathcal K$ in the first $n$ coordinates form an increasing event of finitely many coordinates, to which (a) applies. Compactness ensures that nothing is
gained in the limit $n\to\infty$, except possibly configurations outside $\mathcal Z_0$.

\subsection{At most one infinite cluster}\label{pla:ssec:one}

We now verify the condition of enlarging modifications for the sets we are interested in. Recall that $\mathcal R_X\subset V(\widehat G)$ is the union over the blocks of the sets $|X_B|$ of vertices, edges and faces occupied by the states, and that $\mathcal R_X^c$ is its complement in $V(\widehat G)$.

\begin{proposition}[At most one infinite cluster]\label{prop:onecluster}
\begin{enumerate}
\item[(a)] For every integer $m$, $\PP$-almost surely each of the sets $\{h\ge m\}$ and $\{h\le m\}$ has at most one infinite cluster in $G$.
\item[(b)] $\PP$-almost surely $\mathcal R_X$ has at most one infinite cluster in $\widehat G$.
\item[(c)] $\PP$-almost surely the free region $\mathcal R_X^c$ has at most one infinite cluster in $\widehat G$.
\end{enumerate}
\steps{AV IV.1, AV IV.2, AV IV.3}
\end{proposition}

In each case the change consists in making the heights in a ball constant, or at least of one sign, and in choosing the states of the blocks near the ball accordingly. For the level sets the states can simply be set to $0$. For $\mathcal R_X$ and its complement they must move in the right direction: a state that was
present must not be lost, or must not be created. This is possible because the law of a block is monotone in the heights (Lemma~\ref{blk:lem:monotone}): whatever is possible before the change is possible, up to something larger or smaller, after it.

\begin{proof}
By Lemma~\ref{pla:lem:joint} the action of $\Lambda_G$ on $(\mathcal Z,\PP)$ is ergodic, so Proposition~\ref{pla:prop:unique} applies as soon as its condition is verified. Let a finite set $S$ and an event $\mathcal E$ with $\PP(\mathcal E)>0$ be given. In each case we define a map $f$ on $\mathcal E$ as in Lemma~\ref{pla:lem:modify}, $f(h,X)=(h',X')$, for a ball $D$ of $G$; the states $X'_B$ are chosen by a
fixed enumeration of the finitely many possibilities, so that $f$ is measurable. The lemma provides $\mathcal E'\subset f(\mathcal E)$ of positive probability, and for $z'\in\mathcal E'$ we take $z\in\mathcal E$ with $z'=f(z)$. For (b) and (c) we first restrict $\mathcal E$ to those $z=(h,X)$ for which every state $X_B$ has positive probability given $h$; this does not change its probability.

\emph{(a)} Let $\Gamma=G$ and $\mathcal W=\{h\ge m\}$, let $D$ be a ball that contains $S$, and put $h'=m$ on $D$ and $X'_B=0$ for $B\in\mathcal B_D$; the state $0$ always has positive probability. Take $\Theta=D$. The set $\{h'\ge m\}$ contains $\{h\ge m\}$; the vertices of the difference are in $D$ and its edges have an end in $D$, so it is finite. The ball $D$ is connected and contained in $\{h'\ge m\}$, and it
contains $S$. The same choice works for $\{h\le m\}$.

\emph{(b)} Let $\Gamma=\widehat G$ and $\mathcal W=\mathcal R_X$. Let $D$ be a ball of $G$ with at least two vertices that contains the vertices of $G$ in $S$, the ends of the edges in $S$ and the corners of the faces in $S$. For $z=(h,X)$ let $m\ge1$ be an integer with $m>|h|$ on $D\cup\partial D$, where $\partial D$ is the set of the vertices off $D$ with a neighbour in $D$. All vertices of the
blocks in $\mathcal B_D$ belong to $D\cup\partial D$. Put $h'=-m$ on $D$ and $h'=h$ off $D$, so that $h'\le h$. For $B\in\mathcal B_D$ we choose a state $X'_B\ge X_B$ that has positive probability given $h'$, as follows.
\begin{enumerate}
\item[(i)] \emph{$B$ has exactly one vertex in $D$.} By Lemma~\ref{blk:lem:monotone} the probability of the event $\{\text{state}\ge X_B\}$ given $h'$ is at least its probability given $h$, which is positive. So there is such a state.
\item[(ii)] \emph{All vertices of $B$ lie in $D$, or $B$ is a triangle block with two vertices in $D$ and height $\le0$ at the third.} Then $h'\le0$ on $B$, and the largest state ``all'' has positive probability by Lemma~\ref{blk:lem:positive}. We take $X'_B=\text{``all''}$.
\item[(iii)] \emph{$B$ is a triangle block with two vertices in $D$ and height $1+c\ge1$ at the third.} Then $c<m$ by the choice of $m$, and $X_B$ is $0$ or the pair of the two vertices in $D$, because a state joins only vertices of height $\le0$. By Lemma~\ref{blk:lem:positive} this pair has positive probability given $h'$: the two vertices have the height $-m$, and $0\le c<m$. We take $X'_B$ to be this pair.
\end{enumerate}
Since $X'_B\ge X_B$, we have $|X_B|\subset|X'_B|$ for all blocks (Lemma~\ref{blk:lem:clusters}), so $\mathcal R_X(z)\subset\mathcal R_X(z')$, with a finite difference. Let $\Theta$ be the union of the sets $|X'_B|$ over the blocks with at least two vertices in $D$. An edge $xy$ of $G$ with both ends in $D$ belongs to exactly one block, which is of type (ii) or (iii), and $x$ and $y$ both belong to the
connected set $|X'_B|$. As $D$ is connected and has at least two vertices, $\Theta$ is connected in $\mathcal R_X(z')$ and contains $D$. Finally, let an infinite cluster of $\mathcal R_X(z)$ meet $S$. If a set $|X_B|$ contains an edge or a face, it contains the ends or the corners (Lemma~\ref{blk:lem:clusters}). So the cluster contains a vertex of $D$, hence a point of $\Theta$.

\emph{(c)} Let $\Gamma=\widehat G$ and $\mathcal W=\mathcal R_X^c$. Let $D$ be a ball of $G$ such that every element of $S$ is a vertex in $D$, or an edge or face with an end or corner in $D$. Put $h'=\max(h,1)$ on $D$ and $h'=h$ off $D$, so that $h'\ge h$. For $B\in\mathcal B_D$ we choose a state $X'_B\le X_B$ that has positive probability given $h'$. This is possible: the complement of
$\{\text{state}\le X_B\}$ is an up-set, so by Lemma~\ref{blk:lem:monotone} the probability of $\{\text{state}\le X_B\}$ given $h'$ is at least its probability given $h$, which is positive. Then $|X'_B|\subset|X_B|$, so $\mathcal R_X^c(z)\subset\mathcal R_X^c(z')$, with a finite difference. As $h'\ge1$ on $D$, no vertex of $D$ is joined by a state $X'_B$; and since a set $|X'_B|$ that contains an edge or a face contains its ends or corners,
no vertex of $D$, no edge with an end in $D$ and no face with a corner in $D$ belongs to $\mathcal R_X(z')$. Let $\Theta$ be the set of all these vertices, edges and faces. It is contained in $\mathcal R_X^c(z')$ and contains $S$. It is connected in $\widehat G$, because $D$ is connected in $G$ through edges with ends in $D$, and every other element of $\Theta$ is adjacent to a vertex of $D$.
\steps{AV IV.1, AV IV.2, AV IV.3}
\end{proof}

\subsection{Two infinite clusters cannot coexist}\label{pla:ssec:coex}

The last step is about two disjoint infinite connected sets of which one grows and the other one shrinks when the configuration is increased. The tool is the theorem of Duminil-Copin, Raoufi and Tassion, Theorem~\ref{ncx:thm:DRT}, which was used on the triangular lattice in Section~\ref{ncx:sec:noncoex}. Two things have to be arranged. The sets we meet, for instance the infinite clusters of $\mathcal R_X$ and of the free region, are disjoint but not complementary, because there are finite clusters as well; this is repaired by filling holes. And they are sets of sites, whereas the theorem is about bonds and dual bonds. On the triangular lattice the one was translated into the other because every face is a triangle (Lemma~\ref{ncx:lem:dual}). The graph $\widehat G$ has the same property, whatever the faces of $G$ are.

\begin{lemma}[$\widehat G$ is a triangulation]\label{pla:lem:triang}
In the drawing constructed in Appendix~\ref{blk:app:graph}, $\widehat G$ is a planar, locally finite, doubly periodic graph, and its faces are triangles: there is one for each face $f$ of $G$, corner $x$ of $f$ and edge $e$ of $f$ with end $x$, and its three corners $x,e,f$ are pairwise adjacent in $\widehat G$. Every edge of $\widehat G$ borders two different faces.
\end{lemma}
\begin{proof}
By Lemma~\ref{blk:lem:graph}(b) the drawing is without crossings and invariant under $\Lambda_G$, and $\widehat G$ is locally finite. In the drawing the point of a face $f$ is joined by disjoint arcs in $f$ to its corners and to the points of its edges, which alternate along the boundary of $f$. These arcs cut $f$ into triangles, one for each pair of a corner $x$ of $f$ and an edge $e$ of $f$ with end $x$, and $x,e,f$ are pairwise adjacent in $\widehat G$. An edge of $\widehat G$ inside $f$ lies between two consecutive ones of these triangles, which belong to different pairs. An edge of $\widehat G$ between a vertex $x$ and an edge $e$ of $G$ is one half of the arc $e$, and the arc $e$ has different faces of $G$ on its two sides, as was shown after Definition~\ref{def:blocks}.
\end{proof}

\begin{lemma}[Sites and dual bonds in $\widehat G$]\label{pla:lem:dual}
For a set $S\subset V(\widehat G)$ with complement $S^c$ let an edge $e$ of $\widehat G$ be open in $\omega$, $\omega_e=1$, if both its ends lie in $S$, and let $\omega_e=0$ otherwise. Then the infinite components of $\omega$ are the infinite clusters of $S$, and the infinite components of $\omega^*$ correspond one-to-one to the infinite clusters of $S^c$.
\end{lemma}
\begin{proof}
The proof is that of Lemma~\ref{ncx:lem:dual}. Two vertices are joined by open edges of $\omega$ if and only if they are in one cluster of $S$; this is the first claim. For the second, a dual edge $e^*$ is open if and only if $e$ has an end in $S^c$. The duals of the edges at a vertex $u\in S^c$ are open and form a finite cycle $H_u$ around $u$, and $H_u$, $H_{u'}$ have the edge $(uu')^*$ in common if $u,u'$ are adjacent. An open $e^*$ lies in $H_u$ for each end $u$ of $e$ in $S^c$, and if both ends are in $S^c$, they are adjacent; so $e^*$ determines one cluster of $S^c$. If two open dual edges have a common end, which is a triangle by Lemma~\ref{pla:lem:triang}, then their primal edges are sides of this triangle, and the ends of these in $S^c$ are equal or adjacent; so the two dual edges determine the same cluster. Hence the components of $\omega^*$ that have an edge are the unions of the $H_u$ over the clusters of $S^c$. The cycles are finite and a dual edge lies in at most two of them, so infinite components correspond to infinite clusters. A dual vertex that is a triangle with all corners in $S$ is a component without edges; it is finite and plays no role.
\end{proof}

\begin{proposition}[No monotone pair of infinite connected sets]\label{prop:nopair}
Let $\mathcal Z_0$ be a $\Lambda_G$-invariant event with $\PP(\mathcal Z_0)=1$. There are no two maps $A$, $A'$ from $\mathcal Z_0$ to the subsets of $V(\widehat G)$, measurable and covariant, with the following two properties:
\begin{enumerate}
\item[(a)] for every $z\in\mathcal Z_0$ the sets $A(z)$ and $A'(z)$ are disjoint, infinite and connected in $\widehat G$;
\item[(b)] if $z\le z'$ in the order \eqref{pla:eq:order} and $z,z'\in\mathcal Z_0$, then $A(z)\subset A(z')$ and $A'(z')\subset A'(z)$.
\end{enumerate}
\steps{AV V.7}
\end{proposition}
\begin{proof}
Suppose that there are such maps. In this proof connectedness of sets of vertices refers to $\widehat G$.

\emph{Filling the holes.} For $z\in\mathcal Z_0$ let $K(z)$ be the component of $V(\widehat G)\setminus A(z)$ that contains the connected set $A'(z)$, and let $\widehat A(z)=V(\widehat G)\setminus K(z)$. The set $\widehat A(z)$ is the union of $A(z)$ and of the other components of $V(\widehat G)\setminus A(z)$, each of which is adjacent to $A(z)$ because $\widehat G$ is connected. So $\widehat A(z)$ and $K(z)$ are complementary, connected and
infinite. Both are covariant, as $A$ and $A'$ are. They are also measurable: $u\in K(z)$ holds if and only if some finite path of $\widehat G$ that starts at $u$, and may consist of $u$ alone, avoids $A(z)$ and ends in $A'(z)$; and $\widehat G$, being connected and locally finite, has countably many finite paths.

\emph{Monotonicity survives.} Let $z\le z'$ in $\mathcal Z_0$. The set $K(z')$ is connected and disjoint from $A(z')$, hence from $A(z)$. It contains $A'(z')$, a non-empty subset of $A'(z)$, which is contained in $K(z)$. So $K(z')$ is a connected subset of $V(\widehat G)\setminus A(z)$ that meets the component $K(z)$, and therefore $K(z')\subset K(z)$, that is, $\widehat A(z)\subset\widehat A(z')$.

\emph{Passage to bonds.} Take $S=\widehat A(z)$ in Lemma~\ref{pla:lem:dual}, so that $S^c=K(z)$. Both sets are connected and infinite, so $\omega$ and $\omega^*$ each have exactly one infinite component. The law of $\omega$ is invariant under $\Lambda_G$, since $\widehat A$ is covariant and $\PP$ is invariant. Since $\widehat A(z)\subset\widehat A(z')$ for $z\le z'$ in $\mathcal Z_0$, every increasing event of $\omega$ is increasing on $\mathcal Z_0$ as an event of $z$, and
Lemma~\ref{pla:lem:fkg}(b) gives the FKG inequality for all increasing events of $\omega$. By Lemma~\ref{pla:lem:triang} the graph $\widehat G$ is planar, locally finite and doubly periodic. This contradicts Theorem~\ref{ncx:thm:DRT}.
\steps{AV V.7}
\end{proof}

For the regions $\mathcal R_X^c$ and $\mathcal R_X$ no holes have to be filled: when each has exactly one infinite cluster, one can take $S=\mathcal R_X^c$ in Lemma~\ref{pla:lem:dual} directly. In the application to the level sets of the heights the two sets consist of the vertices of an infinite cluster and of the edges of $G$ between them; they are not complementary, since the faces of $G$, for instance, belong to neither, and so the holes are filled.

\begin{remark}[A proof without the printed theorem]\label{pla:rem:drt}
Theorem~\ref{ncx:thm:DRT} is used here as it is stated, for planar, locally finite, doubly periodic graphs, with a graph $\widehat G$ that depends on $G$. Its printed proof is written in the coordinates of $\Z^2$. Appendix~\ref{pla:app:self} gives a proof of Proposition~\ref{prop:nopair} for the graphs used here, through a theorem on random subsets of $\Z^2$ (Theorem~\ref{pla:thm:nopair}) that is proved there. So Theorems~\ref{thm:blocks} and~\ref{thm:square} can also be read without Theorem~\ref{ncx:thm:DRT}.
\end{remark}

The proposition is applied to two kinds of pairs: to the infinite clusters of two complementary level sets of the heights, and to the infinite clusters of $\mathcal R_X$ and of the free region. In both cases Proposition~\ref{prop:onecluster} says that almost surely there is at most one infinite cluster of each kind; that there is one is shown, or assumed for a contradiction, at the place of the application. So there is an invariant event $\mathcal Z_0$ of probability $1$ on which each of the two clusters exists and is unique, and uniqueness makes them monotone in the configuration.
\annot{(AV VI.3, AV IX.1.)}
\space%
\section{Centring, and the proof for small blocks}\label{cen:sec}

This section proves Theorem~\ref{thm:blocks}. The proof is by contradiction. If the mean absolute heights stayed bounded, there would be a mixing measure
$\mu$ (Proposition~\ref{prop:mixgood}). The one idea is to look at $\mu$ from the height at which it is symmetric. Seen from there, the lower states $X_B$, which join vertices
of height $\le0$, and the upper states $Y_B$, which join vertices of height $\ge0$, both form an infinite cluster. The conditions on the potentials allow us to
realise the two families so that no block carries both, and planarity then turns the infinite cluster of the $Y_B$ into an infinite cluster of the \emph{free region}
$\mathcal R_X^c$, the part of the plane graph that the $X_B$ leave uncovered. So $\mathcal R_X$ and its complement both have an infinite cluster, and
Proposition~\ref{prop:nopair} forbids this. There are two difficulties. The measure $\mu$ comes without any symmetry, so the right height has to be found; and at a vertex of height exactly $0$ both kinds of states are possible, so
that one has to see how the free region gets past such a vertex. The second point is the only place where the number of blocks at a vertex matters.

The outline has a printed model. For planar graphs of maximum degree three Lammers \cite[Section~3]{Lam20} normalises the height at an integer, shows that infinite clusters of both signs would have to occur, and uses the bound on the degree to exclude them by planarity. There the mean height does the work that symmetry does here, and signs on edges take the place of the block states.

\begin{center}
\begin{tabular}{@{}p{0.25\textwidth}p{0.26\textwidth}p{0.41\textwidth}@{}}
\toprule
stage & where & purpose\\
\midrule
fair signs & Lemma~\ref{cen:lem:fair} & given the distances to a level, the signs of the finite sign clusters are independent fair coins\\[2pt]
the reflection step for a level & Lemma~\ref{cen:lem:reflect} & if the heights below a level form no infinite cluster, larger heights are favoured\\[2pt]
centring & Lemmas~\ref{cen:lem:levels}, \ref{cen:lem:centre} & after adding an integer, $h$ and $-h$ have the same law\\[2pt]
both signs percolate & Proposition~\ref{prop:bothkinds} & $\mathcal R_X$ and $\mathcal R_Y$ each have an infinite cluster\\[2pt]
the exclusive coupling & Lemma~\ref{cen:lem:coupling} & no block carries both a lower and an upper state; the number $\log2$ enters here\\[2pt]
the free region percolates & Lemma~\ref{cen:lem:free} & the infinite cluster of $\mathcal R_Y$ is accompanied by one of $\mathcal R_X^c$\\[2pt]
the contradiction & Section~\ref{cen:ssec:end} & two monotone infinite clusters that cannot coexist\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Conventions.} The graph $G$, its shift group $\Lambda_G$, the blocks $B$ and the potentials $V_B$ are as in Definition~\ref{def:blocks}; $w_e=e^{-V_e}$ is the weight of the edge $e$, and $\widehat G$ is the graph
of vertices, edges and faces of $G$. A set of vertices \emph{percolates} if it has an infinite cluster, in $G$ for sets of vertices of $G$ and in $\widehat G$ for subsets of $V(\widehat G)$. The lower states $X_B$ and the upper states $Y_B$, the sets $|X_B|$, $|Y_B|$ of vertices, edges and faces that they occupy, the lower region
$\mathcal R_X=\bigcup_B|X_B|$ and the upper region $\mathcal R_Y=\bigcup_B|Y_B|$ are those of Section~\ref{blk:sec}. We recall that, given $h$, the states $Y_B$ have the law of the states $X_B$ given $-h$ (we call this the \emph{$Y$-law}), so that $h\le0$ on the vertices joined by an $X_B$, and $h\ge0$ on the vertices joined by a $Y_B$. From Section~\ref{cen:ssec:centre} on, $\mu$ is a mixing measure
(Definition~\ref{def:mixgood}), and $\PP$ is the joint law of $h$ and $X=(X_B)_B$ on the space $\mathcal Z$ of Lemma~\ref{pla:lem:joint}. The letter $m$ stands for an integer level, not for a mean.
\steps{AV I.0, AV I.4, AV I.9, AV III.1}

The condition that a vertex is in at most three blocks is used in the proof of Lemma~\ref{cen:lem:free} only, and the condition on the size of the potentials only through Lemma~\ref{blk:lem:exclusion}, in the proof of Lemma~\ref{cen:lem:coupling}. Everything up to and
including Proposition~\ref{prop:bothkinds} is free of both. It does not use hypothesis~\eqref{hyp:afa} either, but only the properties of a mixing measure, and Section~\ref{sqr:sec} will use it on the square lattice, where every vertex is in four blocks and \eqref{hyp:afa} is not assumed.
Table~\ref{cen:tab:uses} collects this.
\steps{AV VI.1, AV VI.2, AV VI.3, AV VI.4, AV VII.1, AV VIII.1, AV VIII.2, SQ L6a}
\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}p{0.37\textwidth}cccp{0.26\textwidth}@{}}
\toprule
statement & \eqref{hyp:afa} & \eqref{blk:eq:three} & \eqref{blk:eq:curv} & on the square lattice\\
\midrule
a mixing measure exists, Prop.~\ref{prop:mixgood} & used & -- & -- & replaced by Lemma~\ref{sqr:lem:measure}\\[2pt]
one infinite cluster, no monotone pair, Prop.~\ref{prop:onecluster}, \ref{prop:nopair} & -- & -- & -- & the same\\[2pt]
fair signs, centring, both signs percolate, Lemmas~\ref{cen:lem:fair}--\ref{cen:lem:centre}, Prop.~\ref{prop:bothkinds} & -- & -- & -- & the same\\[2pt]
the exclusive coupling, Lemmas~\ref{blk:lem:exclusion}, \ref{cen:lem:coupling} & -- & -- & used & replaced by Lemmas~\ref{sqr:lem:excl}, \ref{sqr:lem:coupling}\\[2pt]
the free region percolates, Lemma~\ref{cen:lem:free} & -- & used & -- & replaced by Lemma~\ref{sqr:lem:free}\\
\bottomrule
\end{tabular}
\caption{Where the three special hypotheses of Theorem~\ref{thm:blocks} are used: association of the absolute values, the three-block condition and the small-curvature condition.}\label{cen:tab:uses}
\end{table}

\subsection{Fair signs}\label{cen:ssec:fair}

Fix a level $\ell$, which is an integer or $\frac12$, and describe a height by its distance to the level and by the side on which it lies:
\[
\delta(x)=|h(x)-\ell|,\qquad \varepsilon(x)=\operatorname{sign}(h(x)-\ell)\in\{-1,0,1\},\qquad h=\ell+\varepsilon\,\delta .
\]
The first lemma says that, once the distances and suitable auxiliary states are known, the signs are as random as they can be: they are constant on clusters, and the finite clusters carry independent fair coins. This is the mechanism of the random-cluster representation of the Ising model, in the form of a joint law given by Edwards and Sokal~\cite{ES88}; what is needed is that the weight of each piece of the
graph is a sum over states, each of which merely asks some signs to agree. For heights and their reflection at an integer or half-integer level, with single edges as pieces, this is the reflection form of the Edwards--Sokal coupling of Cohen-Alloro and Peled \cite[Section~2]{CP20}, stated there for finite graphs; it goes back to the cluster algorithms of Swendsen and Wang~\cite{SW87} and Wolff~\cite{Wol89} and, for integer-valued heights, of Evertz, Hasenbusch, Marcu, Pinn and Solomon~\cite{EHLMPS91}.

\begin{lemma}[Fair signs]\label{cen:lem:fair}
Let $\nu$ be a Gibbs measure on $\Z^{V(G)}$ and let $\ell$ be an integer or $\frac12$. Let the edge set $E(G)$ be partitioned into finite sets, called pieces; a piece $B$ is also regarded as the set of the ends of its edges, and $W_B(h)$ is the product of the weights $w_e(h(x)-h(y))$ over
the edges $e=xy$ of $B$. Given $h$, let $j_B$ be independent random states in finite sets such that
\begin{equation}\label{cen:eq:pieces}
W_B(h)\,\mathrm P(j_B=j\,|\,h)=g_B\bigl(j;(\delta(x))_{x\in B}\bigr)\,1\{\varepsilon\text{ is constant and not }0\text{ on }I_B(j)\}
\end{equation}
with functions $g_B$ and sets $I_B(j)\subset B$, which may be empty. Call two vertices joined if both lie in $I_B(j_B)$ for some $B$, and let the \emph{sign clusters} be the classes of the equivalence relation on $V(G)$ generated by this. Then $\varepsilon$ is almost surely constant on every sign cluster. Moreover, given $\delta$, all $j_B$, and the signs of the infinite sign clusters, the signs of the
finite sign clusters on which $\delta$ is not $0$ are independent and fair.
\steps{AV VI.1}
\end{lemma}

The proof freezes everything outside a finite set $D$ and reverses the signs on sign clusters inside $D$. By \eqref{cen:eq:pieces} this changes no weight. Then $D$ grows.

\begin{proof}
The first claim is contained in \eqref{cen:eq:pieces}. For the second let $D$ be a finite set of vertices. Since $W_B>0$, equation \eqref{cen:eq:pieces} shows that the law of $j_B$ given $h$ depends on $h$ only through the heights on $B$. So Lemma~\ref{blk:lem:gibbs} applies: given the outside $\omega$, which consists of $h$ off $D$ and of the $j_B$ for the pieces $B$ that do not meet $D$,
the conditional probability of the inside, that is of $h$ on $D$ together with the $j_B$ for the pieces that meet $D$, is proportional to
\[
\prod_{B\cap D\ne\emptyset}W_B(h)\,\mathrm P(j_B\,|\,h).
\]
Indeed the pieces that meet $D$ contain all edges with an end in $D$, and the weights of their other edges are constants. By \eqref{cen:eq:pieces} this product is the product of the numbers $g_B(j_B;\delta)$ times the indicator that $\varepsilon$ is constant and not $0$ on each of the sets $I_B(j_B)$.

Now fix $\omega$, $\delta$ and all $j_B$. Each set $I_B(j_B)$ lies in one sign cluster. Let $K_1,\dots,K_q$ be the sign clusters that are contained in $D$ and on which $\delta$ is not $0$. Reversing the signs on any of them, with everything else fixed, respects the constraints and does not change the weight; and it changes $h$ only in $D$, where $h=\ell+\varepsilon\delta$ remains an integer. Let
$\mathcal G_D$ be the $\sigma$-algebra generated by $\delta$, all $j_B$, and the signs $\varepsilon(y)$ for all $y\notin K_1\cup\dots\cup K_q$; these data consist of $\omega$ and of a function of the inside with countably many values. We have shown that, given $\mathcal G_D$, the signs of $K_1,\dots,K_q$ are independent and fair.

Finally let $x_1,\dots,x_p$ be vertices. Consider the event that all finite sign clusters containing one of them are contained in $D$; it is a function of the $j_B$. On this event the signs of those of these clusters on which $\delta\ne0$ are independent and fair given $\mathcal G_D$, and hence also given $\delta$, all $j_B$ and the signs of the infinite sign clusters, which are functions of the data
generating $\mathcal G_D$. As $D$ increases to $V(G)$ the probability of the event tends to $1$.
\steps{AV VI.1}
\end{proof}

We use the lemma twice, with different pieces: for an integer level with single edges as pieces, and for the level $\frac12$ with the blocks as pieces. The first use compares the heights above and below an integer.

\begin{lemma}[The reflection step for a level]\label{cen:lem:reflect}
Let $\nu$ be a $\Lambda_G$-invariant Gibbs measure on $\Z^{V(G)}$ and let $m$ be an integer.
\begin{enumerate}
\item[(a)] If $\{h\le m-1\}$ $\nu$-almost surely does not percolate, then $\nu(h(x)\ge m+1)\ge\nu(h(x)\le m-1)$ for all $x$.
\item[(b)] If $\{h\ge m+1\}$ $\nu$-almost surely does not percolate, then $\nu(h(x)\le m-1)\ge\nu(h(x)\ge m+1)$ for all $x$.
\item[(c)] If neither of the two sets percolates, then $h-m$ and $m-h$ have the same law.
\end{enumerate}
\steps{AV VI.2}
\end{lemma}
\begin{proof}
We apply Lemma~\ref{cen:lem:fair} with $\ell=m$ and with the single edges $e=xy$ as pieces. Each edge has two states, $0$ and $1$, with $I_e(0)=\emptyset$ and $I_e(1)=\{x,y\}$, and
\[
g_e(0)=w_e(\delta(x)+\delta(y)),\qquad g_e(1)=w_e(\delta(x)-\delta(y))-w_e(\delta(x)+\delta(y)).
\]
As $|\delta(x)-\delta(y)|\le\delta(x)+\delta(y)$, with equality exactly if $\delta(x)\delta(y)=0$, and as $V_e$ is strictly increasing on $\{0,1,2,\dots\}$, we have $g_e(1)\ge0$, and $g_e(1)=0$ if one of the two distances is $0$. The number $|h(x)-h(y)|$ is $|\delta(x)-\delta(y)|$ if the signs agree or one of them is $0$, and it is $\delta(x)+\delta(y)$ otherwise; if one of the signs is $0$ the two expressions are equal. Therefore
\[
w_e(h(x)-h(y))=g_e(0)+g_e(1)\,1\{\varepsilon(x)=\varepsilon(y)\ne0\},
\]
and $\mathrm P(j_e=1\,|\,h)=g_e(1)\,1\{\varepsilon(x)=\varepsilon(y)\ne0\}/w_e(h(x)-h(y))$ defines states that satisfy \eqref{cen:eq:pieces}. A sign cluster on which $\delta\ne0$ is connected in $G$, through edges with $j_e=1$, and has one sign. If the sign is $-1$, it is contained in a cluster of $\{h\le m-1\}$; if it is $+1$, in a cluster of $\{h\ge m+1\}$.

(a) By hypothesis all infinite sign clusters have the sign $+1$. On the event that $x$ is in a finite sign cluster and $\delta(x)\ne0$, the two signs of $x$ are equally likely by Lemma~\ref{cen:lem:fair}. So $\nu(h(x)\ge m+1)-\nu(h(x)\le m-1)$ is the probability that $x$ is in an infinite sign cluster, and this is not negative. Part (b) is proved in the same way.

(c) Now all sign clusters are finite. Given $\delta$ and all $j_e$, the signs of the sign clusters on which $\delta\ne0$ are independent and fair, $\varepsilon$ is constant on each of them, and $\varepsilon=0$ at all other vertices. So the conditional law of $\varepsilon$ is invariant under $\varepsilon\mapsto-\varepsilon$. Since $h-m=\varepsilon\delta$, the claim follows.
\steps{AV VI.2}
\end{proof}

\subsection{Centring}\label{cen:ssec:centre}

Let $\mu$ be a mixing measure. We look for an integer $m$ for which part (c) of the last lemma applies. For every $m$ at least one of the two sets $\{h\ge m\}$ and $\{h\le m-1\}$ is small:

\begin{lemma}[Level sets do not coexist]\label{cen:lem:levels}
There is no integer $m$ for which $\{h\ge m\}$ and $\{h\le m-1\}$ both percolate with positive $\PP$-probability.
\steps{AV VI.3}
\end{lemma}
\begin{proof}
That both sets percolate is a $\Lambda_G$-invariant event; if its probability is positive, it is $1$ by Lemma~\ref{pla:lem:joint}. Suppose this is so. By Proposition~\ref{prop:onecluster} there is a $\Lambda_G$-invariant event $\mathcal Z_0$ of probability $1$ on which $\{h\ge m\}$ has exactly one infinite cluster $\mathcal C(h)$ and $\{h\le m-1\}$ exactly one, $\mathcal C'(h)$. For $z=(h,X)\in\mathcal Z_0$ let $\mathcal A(z)$ consist of the
vertices of $\mathcal C(h)$ and the edges of $G$ with both ends in $\mathcal C(h)$, and let $\mathcal A'(z)$ be formed in the same way from $\mathcal C'(h)$. These subsets of $V(\widehat G)$ are disjoint, infinite, connected in $\widehat G$, and covariant. They are measurable functions of $z$: the graph $G$ is connected and locally finite and the infinite cluster is unique, so $x\in\mathcal C(h)$ if and only if for every $n$ one of the countably many finite
paths of $G$ that start at $x$ lies in $\{h\ge m\}$ and reaches distance at least $n$ from $x$, and similarly for $\mathcal C'(h)$.

Let $z=(h,X)\le z'=(h',X')$ in $\mathcal Z_0$, in the order of the joint law; in particular $h\le h'$. Then $\{h\ge m\}\subset\{h'\ge m\}$, so $\mathcal C(h)$ is contained in an infinite cluster of $\{h'\ge m\}$, that is in $\mathcal C(h')$. In the same way $\mathcal C'(h')\subset\mathcal C'(h)$. So $\mathcal A(z)\subset\mathcal A(z')$ and $\mathcal A'(z')\subset\mathcal A'(z)$. Proposition~\ref{prop:nopair} says that such a pair of maps does not exist.
\steps{AV VI.3}
\end{proof}

\begin{lemma}[Centring]\label{cen:lem:centre}
One can add a constant integer to $h$ in such a way that the new $\mu$ is again a mixing measure, that $\mu$-almost surely neither $\{h\ge1\}$ nor $\{h\le-1\}$ percolates, and that $h$ and $-h$ have the same law under $\mu$.
\steps{AV VI.4}
\end{lemma}
\begin{proof}
Adding an integer to $h$ does not affect the properties of a mixing measure: the weights depend only on differences of heights, the operation commutes with all shifts, and it maps increasing events that depend on finitely many heights to events of the same kind. So the results above, and those of Section~\ref{pla:sec:planar}, apply to the new measure and to the joint law formed from it.

Let $\mathcal M$ be the set of the integers $m$ for which $\{h\ge m\}$ percolates almost surely. For the other integers it almost surely does not percolate, by Lemma~\ref{pla:lem:joint}. With $m$ the set $\mathcal M$ contains all smaller integers. We show that $\mathcal M$ is neither $\Z$ nor empty.

If $\mathcal M=\Z$, then by Lemma~\ref{cen:lem:levels} no set $\{h\le m-1\}$ percolates, and Lemma~\ref{cen:lem:reflect}(a) gives $\mu(h(x)\ge m+1)\ge\mu(h(x)\le m-1)$ for all $m$. As $m\to\infty$ the left side tends to $0$ and the right side to $1$, which is impossible. If $\mathcal M$ is empty, then no set $\{h\ge m+1\}$ percolates, and Lemma~\ref{cen:lem:reflect}(b) gives $\mu(h(x)\le m-1)\ge\mu(h(x)\ge m+1)$ for all $m$. As
$m\to-\infty$ the left side tends to $0$ and the right side to $1$, which is again impossible.

So $\mathcal M$ has a largest element. We subtract it from $h$. Now $\{h\ge0\}$ percolates and $\{h\ge1\}$ does not, and $\{h\le-1\}$ does not percolate by Lemma~\ref{cen:lem:levels} with $m=0$. Lemma~\ref{cen:lem:reflect}(c) with $m=0$ shows that $h$ and $-h$ have the same law.
\steps{AV VI.4}
\end{proof}

\subsection{Both signs percolate}\label{cen:ssec:both}

For the centred measure the heights $\le0$ and the heights $\ge0$ play the same role. We now show that not only these sets of vertices, but also the lower region $\mathcal R_X$ and the upper region $\mathcal R_Y$ have infinite clusters. The reason is a reflection about the level $\frac12$, which exchanges the heights $k\ge1$ with the heights $1-k\le0$. If the sign $-$ had only finite clusters, the reflection would favour $k$ over $1-k$; together with the symmetry about $0$ this
makes the probabilities of the heights $0,1,2,\dots$ non-decreasing, which is absurd.

\begin{proposition}[Both signs percolate]\label{prop:bothkinds}
Let $G$, the blocks and the potentials be as in Definition~\ref{def:blocks}, except that neither the bound on the number of blocks at a vertex nor the small-curvature condition is needed, and let $\mu$ be a mixing measure. After a constant integer has been added to $h$ as in Lemma~\ref{cen:lem:centre}, $\mu$ is a mixing measure under which $h$ and $-h$ have the same law and neither $\{h\ge1\}$ nor $\{h\le-1\}$ percolates, and the following holds. Let $\PP$ be the joint law formed from this
$\mu$. Then $\PP$-almost surely $\mathcal R_X$ percolates. If $Y=(Y_B)_B$ has, given $h$, the $Y$-law, independently over the blocks, then almost surely $\mathcal R_Y$ percolates.
\steps{AV VI.4, AV VII.1}
\end{proposition}
\begin{proof}
The first part is Lemma~\ref{cen:lem:centre}. Given $h$, the family $Y$ has the law of $X$ given $-h$, and $h$ and $-h$ have the same law. So $(-h,Y)$ has the law $\PP$ of $(h,X)$, and $\mathcal R_Y$ has the law of $\mathcal R_X$. It suffices to consider $\mathcal R_X$, which percolates with probability $0$ or $1$ by Lemma~\ref{pla:lem:joint}. Suppose that the probability is $0$.

We apply Lemma~\ref{cen:lem:fair} with $\nu=\mu$, $\ell=\frac12$, the blocks as pieces, and the full block states $J_B$ of Section~\ref{blk:sec}, before the restriction to one sign. The decomposition of the weight of a block in Lemma~\ref{blk:lem:reflect} is of the form \eqref{cen:eq:pieces}: the numbers attached to the states depend only on $\delta=|h-\frac12|$, the set $I_B(j)$ is the set of vertices joined by $j$, and $\varepsilon$ is never $0$. The
state $X_B$ is the function of $J_B$ and $h$ that equals $J_B$ if the joined vertices have the sign $-1$, and $0$ otherwise. A sign cluster with sign $-1$ and at least two vertices consists of vertices joined by states $X_B$ and linked through common blocks, so by Lemma~\ref{blk:lem:clusters} it is contained in a cluster of $\mathcal R_X$. By assumption these are finite. So all infinite sign clusters have the sign $+1$.

Let $k\ge1$. If $x$ is in a finite sign cluster, then given $\delta$ and all $J_B$ the values $h(x)=\frac12+\delta(x)$ and $h(x)=\frac12-\delta(x)$ are equally likely; if $x$ is in an infinite one, then $h(x)\ge1$. Hence
\[
\mu(h(x)=k)\ \ge\ \mu(h(x)=1-k)\ =\ \mu(h(x)=k-1)\qquad(k\ge1),
\]
the equality by the symmetry of $\mu$. So $k\mapsto\mu(h(x)=k)$ is non-decreasing on $\{0,1,2,\dots\}$. Its sum is finite, so it is $0$ for all $k\ge0$, and by symmetry for all $k$. This is impossible.
\steps{AV VII.1}
\end{proof}

From now on $\mu$ is centred as in Proposition~\ref{prop:bothkinds}, and $\PP$ is formed from it.

\subsection{If the upper region percolates, so does the free region}\label{cen:ssec:free}

So far $X$ and $Y$ have not been considered together. Their joint law given $h$ is ours to choose, since only the two separate laws enter Proposition~\ref{prop:bothkinds}. We choose it so that the two kinds of states avoid each other. This is possible because of the exclusion inequality of Lemma~\ref{blk:lem:exclusion}: given $h$, the probabilities that $X_B\ne0$ and that $Y_B\ne0$ have a sum of at most $1$. Here the
number $\log2$ enters: for equal heights $0$ the two probabilities are the same, so each may be at most $\frac12$. For an edge block the condition $V_B(1)\le\log2$ is the one under which Lammers \cite[Section~5.1]{Lam20} breaks the symmetry of an edge of constant height (his excited potentials).

\begin{lemma}[The exclusive coupling]\label{cen:lem:coupling}
Let $G$, the blocks and the potentials be as in Definition~\ref{def:blocks}, with the small-curvature condition. There is a probability space with $(h,X,Y)$ such that $(h,X)$ has the law $\PP$, the states $Y_B$ have given $h$ the $Y$-law, independently over the blocks, and almost surely there is no block $B$ with both $X_B\ne0$ and $Y_B\ne0$.
\steps{AV VIII.1}
\end{lemma}
\begin{proof}
Let $h$ have the law $\mu$, and let $u_B$ be independent and uniform on $[0,1)$, independent of $h$. Let $q_X$ and $q_Y$ be the probabilities, given $h$, that $X_B\ne0$ and that $Y_B\ne0$. By Lemma~\ref{blk:lem:exclusion} $q_X+q_Y\le1$. Let $X_B\ne0$ if and only if $u_B<q_X$, and divide $[0,q_X)$ into consecutive intervals whose lengths are the probabilities of the different states, in a fixed enumeration. Let $Y_B\ne0$ if and only if $u_B\ge1-q_Y$, and divide
$[1-q_Y,1)$ in the same way. Then $X$ and $Y$ have the right conditional laws, the pairs $(X_B,Y_B)$ are independent over the blocks given $h$, and since $[0,q_X)$ and $[1-q_Y,1)$ are disjoint, $X_B$ and $Y_B$ are never both different from $0$.
\steps{AV VIII.1}
\end{proof}

No invariance of the coupling is claimed, and none is needed below. The next lemma is the geometric part. Every non-trivial state $Y_B$ occupies an edge or a face which, by the exclusion, lies in the free region. We follow a chain of such states and check that the free region is not interrupted between two consecutive ones. This has to be checked at the common vertex $v$. If $h(v)\ge1$, then $v$ itself is free. If $h(v)=0$, a third block may cover $v$ by a lower state; but since there are at
most three blocks at $v$, it covers only one arc of the edges and faces around $v$, and the way round the other side is open.
Figure~\ref{cen:fig:cycle} shows the cycle of a vertex $v$ with $h(v)=0$ on the triangular lattice.
\steps{AV VIII.2}

\begin{figure}[htbp]\centering\includegraphics{fig_cycle.pdf}
\caption{The cycle of a vertex $v$ with $h(v)=0$ on the triangular lattice: its edges (small squares) and faces (small circles) in
cyclic order; the shaded triangles are the three blocks at $v$. The upper states of $B$ and $B'$ join all three vertices, and their
cores are the two faces (large blue discs). A third block $B''$ with lower state ``all'' covers $v$ and one arc of the cycle (red,
dashed). The two cores stay connected in the free region along the rest of the cycle (thick blue).}
\label{cen:fig:cycle}\end{figure}

\begin{lemma}[The free region percolates]\label{cen:lem:free}
Let every vertex be in at most three blocks. In the situation of Lemma~\ref{cen:lem:coupling}, almost surely, if $\mathcal R_Y$ percolates, then so does the free region $\mathcal R_X^c$.
\steps{AV VIII.2}
\end{lemma}
\begin{proof}
For a block $B$ with $Y_B\ne0$ let the \emph{core} of $B$ be the face $B$, if $B$ is a triangle block and all its vertices are joined by $Y_B$, and otherwise the edge between the two vertices joined by $Y_B$. The core is an element of $|Y_B|$; it is an edge of $B$ or the face $B$, and different blocks have different cores.

\emph{Every core lies in the free region.} Suppose that the core of $B$ is in $|X_{B'}|$ for some block $B'$. By Lemma~\ref{blk:lem:clusters} an edge in $|X_{B'}|$ is an edge of $B'$, and a face in $|X_{B'}|$ is $B'$ itself. So $B'=B$. But $X_B=0$, because $Y_B\ne0$.

\emph{Linked blocks.} Let $B\ne B'$ be blocks with $Y_B\ne0$ and $Y_{B'}\ne0$ and let $v$ be a vertex joined by both. We show that their cores lie in one cluster of $\mathcal R_X^c$. We have $h(v)\ge0$ and $X_B=X_{B'}=0$. In $\widehat G$ the edges with end $v$ and the faces with corner $v$ form, in their cyclic order around $v$, a cycle, the \emph{cycle of $v$} (Lemma~\ref{blk:lem:graph}(a)), and $v$ is adjacent to all its elements. Both cores are elements of this cycle.

If $h(v)\ge1$, then $v$ is not joined by any state $X_{B''}$, so $v\in\mathcal R_X^c$ by Lemma~\ref{blk:lem:clusters}, and $v$ is adjacent to both cores.

Let $h(v)=0$. If an element of the cycle of $v$ lies in $|X_{B''}|$, then by Lemma~\ref{blk:lem:clusters} it is an edge of $B''$ with end $v$, or it is the face $B''$ with corner $v$. So $v$ is a vertex of $B''$, and $B''$ is neither $B$ nor $B'$, as $X_{B''}\ne0$. Since $v$ is in at most three blocks, there is at most one such block $B''$. The elements of the cycle of $v$ in $|X_{B''}|$ are the following: for an edge block its edge; for a triangle block with all vertices joined the
face $B''$ and the two edges of $B''$ at $v$, which are the neighbours of this face in the cycle; for a pair of joined vertices containing $v$ one edge; for the pair not containing $v$ none. In each case they are consecutive elements of the cycle, or there are none. The rest of the cycle is therefore connected; it is contained in $\mathcal R_X^c$, and it contains both cores, since both are elements of the cycle and, as shown above, every core lies in the free region.

\emph{Conclusion.} Let $\mathcal R_Y$ have an infinite cluster. By Lemma~\ref{blk:lem:clusters} it is the union of the sets $|Y_B|$ over a class of blocks that are linked through common joined vertices. The class is infinite, since each $|Y_B|$ is finite. By the previous step the cores of all its blocks lie in one cluster of $\mathcal R_X^c$, and there are infinitely many of them.
\steps{AV VIII.2}
\end{proof}

\subsection{The contradiction}\label{cen:ssec:end}

\begin{proof}[Proof of Theorem~\ref{thm:blocks}]
Suppose that $\sup_D\E_{\mu_D}|h(x)|<\infty$ for every vertex $x$; this is the localisation hypothesis \eqref{blk:eq:local}. Since positive association of $|h|$ is assumed (hypothesis~\eqref{hyp:afa}), Proposition~\ref{prop:mixgood} provides a mixing measure $\mu$, which we centre as in Proposition~\ref{prop:bothkinds}. By that proposition $\mathcal R_X$ percolates almost surely, and in the coupling of Lemma~\ref{cen:lem:coupling} $\mathcal R_Y$ percolates almost surely. So by
Lemma~\ref{cen:lem:free} the free region $\mathcal R_X^c$ percolates almost surely. This is an event of $(h,X)$, so it has $\PP$-probability $1$.

By Proposition~\ref{prop:onecluster} there is a $\Lambda_G$-invariant event $\mathcal Z_0$ with $\PP(\mathcal Z_0)=1$ on which $\mathcal R_X$ has exactly one infinite cluster $\mathcal A'(z)$, and $\mathcal R_X^c$ exactly one, $\mathcal A(z)$. The two sets are infinite, connected in $\widehat G$, covariant, and disjoint. They are measurable: $\widehat G$ is connected and locally finite, $\mathcal R_X$ is a union over countably many blocks of sets determined by the states, and on
$\mathcal Z_0$ an element $u$ of $V(\widehat G)$ is in $\mathcal A'(z)$ if and only if for every $n$ one of the countably many finite paths of $\widehat G$ that start at $u$ lies in $\mathcal R_X$ and reaches distance at least $n$ from $u$; for $\mathcal A(z)$ the same holds with $\mathcal R_X^c$.

Let $z=(h,X)\le z'=(h',X')$ in $\mathcal Z_0$. The order is reversed in the states, so $X_B\ge X'_B$ for all $B$. Hence $|X'_B|\subset|X_B|$ by Lemma~\ref{blk:lem:clusters}, and
\[
\mathcal R_{X'}\subset\mathcal R_X,\qquad \mathcal R_X^c\subset\mathcal R_{X'}^c .
\]
So $\mathcal A(z)$ is an infinite connected subset of $\mathcal R_{X'}^c$ and lies in $\mathcal A(z')$, and in the same way $\mathcal A'(z')\subset\mathcal A'(z)$. By Proposition~\ref{prop:nopair} there are no such maps $\mathcal A$, $\mathcal A'$. This contradiction shows that $\sup_D\E_{\mu_D}|h(x)|=\infty$ for some vertex $x$, and then for every vertex $x$ by Corollary~\ref{grd:cor:every}(a).

It remains to recall that the hypothesis of positive association holds if all $V_B$ are super-Gaussian. This is Theorem~\ref{thm:absassoc}, applied to $G$ and to every finite set $D$ of vertices; the theorem is due to Lammers and Ott~\cite[Theorem~2.8]{LO24}, and our proof of it follows theirs.
\steps{AV IX.1, AV X.4}
\end{proof}

\begin{corollary}[Every sequence of sets]\label{grd:cor:blocks}
Under the hypotheses of Theorem~\ref{thm:blocks}
\[
\E_{\mu_{D_n}}|h(x)|\to\infty\qquad\text{and}\qquad\E_{\mu_{D_n}}h(x)^2\to\infty
\]
for every vertex $x$ and every sequence $(D_n)$ of finite sets such that each vertex belongs to $D_n$ for all large $n$.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:blocks} we have $\sup_D\E_{\mu_D}|h(x)|=\infty$ for every vertex $x$. Let $D\subset D'$ be finite. The edges that meet $D'$ but not $D$ join vertices off $D$. On the event $\{h=0\text{ on }D'\setminus D\}$, which has positive $\mu_{D'}$-probability, they contribute the factor $1$, so $\mu_D$ is $\mu_{D'}$ conditioned on this event. Its complement is an increasing event of $|h|$. By \eqref{hyp:afa} on $D'$, applied to the indicator of the complement and to $\min(|h(x)|,R)$, we get $\E_{\mu_D}\min(|h(x)|,R)\le\E_{\mu_{D'}}\min(|h(x)|,R)$, as in the proof of Lemma~\ref{gau:lem:boxes}; let $R\to\infty$. So $\E_{\mu_D}|h(x)|$ is non-decreasing in $D$. Given $K$ choose a finite $D$ with $\E_{\mu_D}|h(x)|>K$. For large $n$ we have $D\subset D_n$ and hence $\E_{\mu_{D_n}}|h(x)|>K$. The second moments follow by the Cauchy--Schwarz inequality.
\end{proof}

\space%
\section{The mixing measure from the association of the absolute value}\label{abs:sec}

The proof for planar graphs with small blocks starts from a mixing measure (Definition~\ref{def:mixgood}). This section constructs one, assuming that the
heights are localised and that their absolute values are positively associated. The one idea is to separate the heights into their absolute values and their
signs. The absolute values, together with a random set of open edges that records which signs agree, have a law that grows with the finite volume, so
that the infinite-volume limit exists without passing to subsequences and inherits invariance, association and mixing. The signs are then put
back by tossing one fair coin for each cluster of open edges. The difficulty is an infinite cluster: all its vertices share one coin, and the resulting
measure is not mixing. There is at most one such cluster, and fixing its sign to be $+$ restores mixing; but
then the Gibbs property and the association of the heights, which hold for the measure with a fair coin, have to be proved again.

The section also contains the theorem of Lammers and Ott which says that the absolute values are associated for a large class of potentials
(Theorem~\ref{thm:absassoc}). The longer proofs are in Appendix~\ref{abs:app}.

\subsection{Setting and statement}\label{abs:ssec:setting}

Let $G$, the group $\Lambda_G$ of translations and the potentials be as in Definition~\ref{def:blocks}. The potential of a block acts on each of its edges, so
every edge $e$ of $G$ carries a potential $V_e:\Z\to\R$, which is even and convex, with $V_e(0)=0$, strictly increasing on $\{0,1,2,\dots\}$, with
$\sum_ke^{-V_e(k)}<\infty$; the family is invariant under $\Lambda_G$. We write $w_e=e^{-V_e}$. This section uses neither the condition that every
vertex lies in at most three blocks nor the small-curvature condition.

For a finite set $D$ of vertices, $\partial D$ is the set of vertices off $D$ with a neighbour in $D$, $E(D)$ the set of edges with at least one end in
$D$, and $I(D)$ the set of edges with both ends in $D$. As before, $\gamma_D(\cdot|\psi)$ is the law of the heights with $h=\psi$ off $D$ and
probability proportional to $\prod_{e=xy\in E(D)}w_e(h(x)-h(y))$, and $\mu_D=\gamma_D(\cdot|0)$. A Gibbs measure is a probability measure $\nu$ on
$\Z^{V(G)}$ with $\nu(f)=\nu(\gamma_Df)$ for every finite $D$ and every bounded $f$ that depends on finitely many heights, where
$\gamma_Df(\psi)=\int f\,d\gamma_D(\cdot|\psi)$. For $a\in\Lambda_G$ we write $x+a$ and $e+a$ for the translates of a vertex and of an edge, $|a|$ for the
maximum norm of $a$ in $\Lambda_G\cong\Z^2$, and $(\theta_ah)(x)=h(x+a)$; so $\theta_a^{-1}A=\{h:\theta_ah\in A\}$ for an event $A$, and the same
notation is used for configurations on edges. The ball $\mathrm{ball}(o,n)$ is the set of vertices at graph distance at most $n$ from a fixed vertex $o$. It is connected, by geodesics.

Products of partially ordered countable sets carry the coordinatewise order, and \emph{increasing} means non-decreasing. A \emph{cylinder} event
or function depends on finitely many coordinates. A probability measure is \emph{associated} if $\E[FG]\ge\E[F]\,\E[G]$ for all bounded increasing
measurable $F,G$, and $m$ \emph{dominates} $m'$ if $m(F)\ge m'(F)$ for all bounded increasing $F$. We say that finite sets $D$ \emph{increase to $V(G)$} if they form an
increasing sequence that eventually contains every vertex. \steps{AV I.0}

There are two hypotheses. The first is \eqref{hyp:afa}: for every finite $D$ the law of $|h|=(|h(x)|)_{x\in D}$ under $\mu_D$ is associated. The second is
the localisation hypothesis in the form \eqref{blk:eq:local}: $\sup_D\E_{\mu_D}|h(x)|<\infty$ for every vertex $x$ of $G$, the supremum over all finite sets $D$.

\begin{proposition}[A mixing measure exists]\label{prop:mixgood}
Let $G$, $\Lambda_G$ and the potentials be as in Definition~\ref{def:blocks}, without the condition that every vertex lies in at most three blocks and without
the small-curvature condition. Assume \eqref{hyp:afa} and \eqref{blk:eq:local}. Then there is a mixing measure in the sense of
Definition~\ref{def:mixgood}, that is, a probability measure $\mu$ on $\Z^{V(G)}$ such that
\begin{enumerate}
\item[(M1)] $\mu$ is a $\Lambda_G$-invariant Gibbs measure;
\item[(M2)] $\mu$ is mixing under $\Lambda_G$: $\mu(A\cap\theta_a^{-1}B)\to\mu(A)\mu(B)$ as $|a|\to\infty$, for all events $A,B$;
\item[(M3)] $\mu(A\cap B)\ge\mu(A)\mu(B)$ for all increasing cylinder events $A,B$.
\end{enumerate}
\steps{AV II.18, AV I.0, AV II.7}
\end{proposition}

The stages of the proof are listed in Table~\ref{abs:tab:stages}; it is concluded at the end of Section~\ref{abs:ssec:cases}.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}p{3.9cm}p{3.6cm}p{7.5cm}@{}}
\toprule
stage & where & purpose\\
\midrule
signs on random clusters & Prop.~\ref{abs:prop:joint} & in a finite volume, the signs of the heights are fair coins, one for each cluster of a random set of open edges\\[2pt]
growth with the volume & Lemmas~\ref{abs:lem:assoc}, \ref{abs:lem:volume} & absolute values and open edges are jointly associated, and their law increases with the volume\\[2pt]
the limit & Prop.~\ref{abs:prop:limit}, \ref{abs:prop:mixing} & the joint law converges; the limit is invariant, associated and mixing\\[2pt]
one infinite cluster or none & Prop.~\ref{abs:prop:onecluster} & the number $n_0$ of infinite clusters is almost surely $0$, or almost surely $1$\\[2pt]
the signs put back & Lemma~\ref{abs:lem:signs}, Prop.~\ref{abs:prop:prime} & the laws $\mu_D$ converge to an invariant, associated Gibbs measure $\mu'$\\[2pt]
no infinite cluster & Lemma~\ref{abs:lem:zero} & if $n_0=0$, then $\mu'$ is mixing, and we take $\mu=\mu'$\\[2pt]
an infinite cluster & Prop.~\ref{abs:prop:split}, Lemmas~\ref{abs:lem:plusgibbs}, \ref{abs:lem:plusassoc} & if $n_0=1$, we give the infinite cluster the sign $+$ and
take the resulting measure $\mu^+$\\
\bottomrule
\end{tabular}
\caption{The construction of a mixing measure.}\label{abs:tab:stages}
\end{table}

\paragraph{Sources of the construction.} %
The first five stages follow Lammers and Ott. In the proof of \cite[Lemma~7.1]{LO24}, for super-Gaussian potentials on shift-invariant planar graphs for which a shift-invariant Gibbs measure exists, they decide the signs of
the heights by coins on the clusters of a random-cluster model, note that the joint law of absolute values and open edges is associated and increases with the volume, and that the
limit has at most one infinite cluster by the argument of Burton and Keane~\cite{BK89}. They then identify the limit as the unique ergodic
Gibbs measure of mean $0$ and exclude an infinite cluster, by an argument for planar graphs. We exclude nothing at this point; the last two stages treat both cases. On the honeycomb lattice the whole construction was carried out in \cite[Appendix~C]{Q17}.

\subsection{Two facts on finite volumes}\label{abs:ssec:finite}

The first fact is that the weights can be normalised.

\begin{lemma}[Normalisation]\label{abs:lem:norm}
Let a connected locally finite graph be given, with even convex potentials $V_e:\Z\to\R$ on its edges, $\sum_ke^{-V_e(k)}<\infty$, a finite set $D$ of vertices, not
all, and boundary values $\psi$. Then
$\sum_{h_D}\prod_{e=xy\in E(D)}e^{-V_e(h(x)-h(y))}$, the sum over the $h$ that equal $\psi$ off $D$, is finite and positive.
\steps{AV I.10}
\end{lemma}
\begin{proof}
Every component of the graph induced on $D$ has a vertex with a neighbour off $D$: a path from the component to a vertex off $D$ leaves $D$ for the
first time from a vertex of the component. Choose a spanning tree in each component, rooted at such a vertex. For $x\in D$ let $e_x$ be the edge from $x$ to its parent, and for a root
an edge to a vertex off $D$. Bound the factors of all other edges by $\exp(-\min V_e)$ and sum over the heights one after the other, the leaves first. The sum is at most a constant times
$\prod_{x\in D}\sum_k\exp(-V_{e_x}(k))<\infty$. All terms are positive.
\steps{AV I.10}
\end{proof}

The second fact is that a lattice condition on point probabilities implies association. We write $f\vee g$ and $f\wedge g$ for the coordinatewise maximum and
minimum.

\begin{lemma}[Association and domination from the lattice condition]\label{abs:lem:pairs}
Let $S$ be a finite set, $I=\prod_{x\in S}I_x$ a product of finite or infinite intervals of $\Z$, and $p$ a probability measure on $\Z^S$ that is positive exactly on $I$ and satisfies the \emph{lattice
condition}
\begin{equation}\label{abs:eq:lattice}
p(f\vee g)\,p(f\wedge g)\ \ge\ p(f)\,p(g)\qquad(f,g\in I).
\end{equation}
\begin{enumerate}
\item[(a)] $p$ is associated.
\item[(b)] If $\phi>0$ is bounded and increasing on $I$ and $r=\phi\,p/\mathrm{const}$ is a probability measure, then $r$ dominates $p$.
\item[(c)] If $U:\Z\to\R$ is convex, then $F(s,t)=e^{-U(t-s)}$ satisfies $F(s\vee s',t\vee t')\,F(s\wedge s',t\wedge t')\ge F(s,t)\,F(s',t')$. Consequently, for every finite set $D$ of vertices of $G$, every
$\psi$, every $S\subset D$ and every $\alpha\in\Z^S$, the law of $(h(x))_{x\in D}$ under $\gamma_D(\cdot|\psi)$ is associated, and so is this law
conditioned on the event $\{h\ge\alpha\text{ on }S\}$.
\end{enumerate}
\steps{AV I.11}
\end{lemma}

Part~(a) is the inequality of Fortuin, Kasteleyn and Ginibre~\cite{FKG71}, and the proof of~(b), a coupling of two dynamics that resample one coordinate at a time, follows the idea of
Holley~\cite[Theorem~6]{Hol74}; we include a proof in the form we use, for products of intervals of $\Z$. The conditioned law in~(c) will be needed for a measure in which the infinite
cluster has a fixed sign. The proof is in Appendix~\ref{abs:app:pairs}.

\subsection{The absolute value is associated}\label{abs:ssec:absolute}

For super-Gaussian potentials (Definition~\ref{blk:def:supergauss}) hypothesis \eqref{hyp:afa} is a theorem of Lammers and Ott. It holds on every connected locally finite simple graph, planar or not.

\begin{theorem}[Lammers and Ott {\cite[Theorem~2.8]{LO24}}: association of the absolute value]\label{thm:absassoc}
Let $\Gamma$ be a connected locally finite simple graph, $S$ a finite set of its vertices, not all, and let every edge $e$ carry a function $V_e:\Z\to\R$, even and convex, with $\sum_ke^{-V_e(k)}<\infty$ and $V_e''$
non-increasing on $\{0,1,2,\dots\}$. Let $h$ have the weight
$\exp\bigl(-\sum_{e=xy}V_e(h(x)-h(y))\bigr)$, the sum over the edges with an end in $S$, and $h=0$ off $S$. Then the law of $|h|$ on $\Z_{\ge0}^S$ satisfies the lattice condition~\eqref{abs:eq:lattice} and is associated.
\steps{AV X.4}
\end{theorem}

In particular, taking $\Gamma=G$ and $S=D$, hypothesis \eqref{hyp:afa} holds if all potentials are super-Gaussian. Lammers and Ott allow, more generally, non-negative
boundary values. For uniform graph homomorphisms from a finite bipartite graph into $\Z$, pinned at one vertex, association of the absolute value is due to Benjamini, H\"aggstr\"om and Mossel \cite[Proposition~2.3]{BHM00}. We follow the proof of Lammers and Ott~\cite[Section~6]{LO24} and give it in Appendix~\ref{abs:app:absolute}. The idea is that, given $|h|=\xi$, the
signs of the heights form a ferromagnetic Ising model whose couplings increase with $\xi$. Summing over the signs gives
\begin{equation}\label{abs:eq:threefactors}
\text{weight of }\{|h|=\xi\}\;=\;2^{-z(\xi)}\,f(\xi)\,Z(K(\xi)),
\end{equation}
where $z(\xi)$ is the number of zeros of $\xi$ in $S$, $f$ is a product over the edges, and $Z(K(\xi))$ is the partition function of the Ising model with the couplings
$K_e(\xi)=\frac12\bigl(V_e(\xi(x)+\xi(y))-V_e(\xi(x)-\xi(y))\bigr)$. It is enough to
compare configurations that differ at two sites. There the first factor gives equality; for the second one needs that $V_e''$ is
non-increasing, and for the third the correlation inequalities of Griffiths~\cite{Gri67} and of Kelly and Sherman~\cite{KS68}.
\steps{AV X.4, AV I.0}

\subsection{Signs on random clusters}\label{abs:ssec:clusters}

We now construct the joint law of absolute values and open edges. Consider one edge $e=xy$, absolute values $a=\xi(x)$ and $b=\xi(y)$, and signs $\varepsilon,\varepsilon'\in\{+1,-1\}$. The weight $w_e(\varepsilon a-\varepsilon'b)$ is
$w_e(a-b)$ if the signs agree and $w_e(a+b)$, which is not larger, if they do not. So, with $p=1-w_e(a+b)/w_e(a-b)$,
\begin{equation}\label{abs:eq:oneedge}
w_e(\varepsilon a-\varepsilon'b)=w_e(a-b)\,\bigl[(1-p)+p\,\mathbf 1\{\varepsilon=\varepsilon'\}\bigr].
\end{equation}
We read the bracket as follows: with probability $p$ the edge is \emph{open} and forces the signs to agree, and with probability $1-p$ it is
\emph{closed} and does nothing. This is the representation of Fortuin and Kasteleyn~\cite{FK72} in the form of a joint law given by Edwards and Sokal~\cite{ES88}, used for heights in~\cite[proof of
Lemma~7.1]{LO24}.

Precisely, for finite $D$, for $\xi\in\Z_{\ge0}^{V(G)}$ vanishing off $D$ and for $\omega\in\{0,1\}^{E(G)}$ vanishing off $I(D)$ put
\begin{equation}\label{abs:eq:pe}
p_e(\xi)=1-\exp\bigl(-(V_e(\xi(x)+\xi(y))-V_e(|\xi(x)-\xi(y)|))\bigr)\qquad(e=xy),
\end{equation}
\begin{equation}\label{abs:eq:W}
W_D(\xi,\omega)=\prod_{e=xy\in E(D)}w_e(\xi(x)-\xi(y))\ \prod_{e\in I(D)}p_e(\xi)^{\omega_e}(1-p_e(\xi))^{1-\omega_e}\ \cdot\,2^{k_+(\xi,\omega)} ,
\end{equation}
where $k_+(\xi,\omega)$ is the number of components of the graph with the vertices $\{x\in D:\xi(x)>0\}$ and the open edges ($\omega_e=1$) between them.
For $p\in[0,1)^{I(D)}$ let $\FK_p$ be the \emph{random-cluster law} on $\{0,1\}^{I(D)}$,
\[
\FK_p(\omega)\ \propto\ \prod_{e\in I(D)}p_e^{\omega_e}(1-p_e)^{1-\omega_e}\ 2^{k(\omega)},
\]
with $k(\omega)$ the number of components of the graph with vertex set $D$ and the open edges. Figure~\ref{fig:abs-clusters} shows absolute values, open edges, and one sign for each cluster of open edges.
\begin{figure}[htbp]\centering\includegraphics{fig_abs-clusters.pdf}
\caption{Absolute values and open edges (left); one sign for each cluster of open edges gives the heights (right). Each sign is
decided by its own fair coin; a vertex with $\xi>0$ and no open edge is a cluster of its own. Filled vertices and blue edges carry
the sign $+$, ringed vertices and red edges the sign $-$; vertices with $\xi=0$ are grey. An edge with a zero at one end is never
open. An edge between positive values may be closed even if the signs agree. The configuration is chosen by hand, not sampled.}
\label{fig:abs-clusters}\end{figure}

\begin{proposition}[Signs on random clusters]\label{abs:prop:joint}
\begin{enumerate}
\item[(i)] $p_e(\xi)\in[0,1)$; $p_e(\xi)=0$ if and only if $\xi(x)\xi(y)=0$; and $p_e(\xi)$ is non-decreasing in $\xi$.
\item[(ii)] $0<\sum W_D<\infty$. Let $P_D=W_D/\sum W_D$. If $(\xi,\omega)$ has the law $P_D$ and each component counted by $k_+$ receives an independent fair sign, then the height function $h$ equal to $\xi$ times the sign, and to $0$ where $\xi=0$, has the law
$\mu_D$. So $\xi$ has under $P_D$ the law of $|h|$ under $\mu_D$.
\item[(iii)] $P_D$-almost surely every open edge has both ends in $\{\xi>0\}$; and given $\xi$ the law of $\omega$ is $\FK_{p(\xi)}$.
\end{enumerate}
\steps{AV II.1}
\end{proposition}
\begin{proof}
(i) Let $a,b\ge0$. We have $|a-b|\le a+b$, with equality if and only if $ab=0$, and $V_e$ is strictly increasing on $\{0,1,\dots\}$. This gives the first two claims. If $a$ is raised by $1$, the
difference $V_e(a+b)-V_e(|a-b|)$ changes by $V_e'(a+b)-V_e'(a-b)$, where $V_e'(k)=V_e(k+1)-V_e(k)$ and we used that $V_e$ is even. This is $\ge0$, because $V_e'$ is non-decreasing. The same holds for $b$.

(ii) Equation \eqref{abs:eq:oneedge} holds also for $ab=0$: then $p=0$ and $|\varepsilon a-\varepsilon'b|=|a-b|$. A height function $h$ that vanishes off $D$ is the same thing as $\xi=|h|$ together with a sign at every vertex with $\xi>0$. For an edge
that leaves $D$ one of the heights is $0$ and $p_e=0$. Multiply \eqref{abs:eq:oneedge} over $E(D)$ and expand the product over $I(D)$: the weight of $h$ is
\[
\sum_{\omega}\ \prod_{e=xy\in E(D)}w_e(\xi(x)-\xi(y))\prod_{e\in I(D)}p_e^{\omega_e}(1-p_e)^{1-\omega_e}\,\mathbf 1\{\text{signs equal at the ends of every open edge}\}.
\]
Terms with an open edge at a vertex with $\xi=0$ vanish. For given $(\xi,\omega)$ with a non-zero product there are $2^{k_+(\xi,\omega)}$ choices of the signs that satisfy the indicator. So $\sum W_D$ is the sum of the weights of
all $h$, which is finite and positive by Lemma~\ref{abs:lem:norm}, and the claims on $h$ follow.

(iii) The first claim has just been shown. Where $W_D>0$ we have $k(\omega)=k_+(\xi,\omega)+\#\{x\in D:\xi(x)=0\}$. For fixed $\xi$ the last number and $\prod w_e$ are constant, and $W_D(\xi,\omega)$ and
$\FK_{p(\xi)}(\omega)$ vanish for the same $\omega$, those with an open edge with $p_e=0$. So they are proportional.
\steps{AV II.1, AV I.2}
\end{proof}

For the solid-on-solid potential $V_e(k)=b|k|$ one has $a+b'-|a-b'|=2\min(a,b')$, so an edge with absolute values $a,b'$ is open, before the factor $2^{k_+}$ is taken into account, with probability $1-e^{-2b\min(a,b')}$: the
larger both absolute values are, the more expensive is a change of sign. \steps{AV II.1}

\subsection{Growth with the volume}\label{abs:ssec:growth}

For the random-cluster law we need two well-known properties: association, and monotonicity in $p$ (for a constant $p\in(0,1)$ they are~\cite[Theorems~(3.8) and~(3.21)]{Gri06}). We include the proof, since here $p$ depends on the edge and may vanish.

\begin{lemma}[Random-cluster laws]\label{abs:lem:fk}
On a finite graph with edge set $I$: \textup{(a)} $\FK_p$ is associated on $\{0,1\}^I$ for every $p\in[0,1)^I$. \textup{(b)} If $p\le p'$ in $[0,1)^I$, then $\FK_{p'}$ dominates $\FK_p$.
\steps{AV II.2}
\end{lemma}
\begin{proof}
(a) Edges with $p_e=0$ are closed almost surely; let $I_+$ be the set of the others. On $\{0,1\}^{I_+}$ the law $\FK_p$ is positive. Its product part gives equality in the lattice condition. Regard $\omega$ as a set $A$ of edges. The difference $k(A\cup\{e\})-k(A)$ is $-1$ if the ends of $e$ are not connected in $A$, and $0$ otherwise; so it is non-decreasing in
$A$. Adding the edges of $A'\setminus A$ one after the other to $A\cap A'$ and to $A$ gives $k(A')-k(A\cap A')\le k(A\cup A')-k(A)$. So $2^k$ satisfies the lattice condition, and Lemma~\ref{abs:lem:pairs}(a) applies.

(b) If $I_+$ is the same for $p$ and $p'$, then $\FK_{p'}/\FK_p$ is a constant times
$\prod_{e\in I_+}\bigl(\frac{p'_e(1-p_e)}{p_e(1-p'_e)}\bigr)^{\omega_e}$, which is positive and increasing, and Lemma~\ref{abs:lem:pairs}(b) applies. In general let $\delta>0$ be small, and put $p^\delta_e=\max(p_e,\delta)$ if $p'_e>0$ and $p^\delta_e=0$ if $p'_e=0$; in the second case $p_e=0$ as well. Then $p^\delta\le p'$ with the
same support, and $\FK_{p^\delta}\to\FK_p$ as $\delta\to0$, since there are finitely many configurations and the weights are continuous with a positive sum.
\steps{AV II.2}
\end{proof}

\begin{lemma}[Joint association]\label{abs:lem:assoc}
Assume \eqref{hyp:afa}. For a bounded increasing function $f$ of $(\xi,\omega)$ the conditional mean
$F(\xi)=P_D[f\,|\,\xi]=\FK_{p(\xi)}(f(\xi,\cdot))$ is increasing in $\xi$; and $P_D$ is associated.
\steps{AV II.3}
\end{lemma}
\begin{proof}
If $\xi\le\xi'$, then $\FK_{p(\xi)}(f(\xi,\cdot))\le\FK_{p(\xi)}(f(\xi',\cdot))\le\FK_{p(\xi')}(f(\xi',\cdot))$, because $f$ is increasing in $\xi$, $p(\xi)\le p(\xi')$ by Proposition~\ref{abs:prop:joint}(i), and
Lemma~\ref{abs:lem:fk}(b) applies. For two such functions $f,g$ with conditional means $F,H$, Lemma~\ref{abs:lem:fk}(a) gives $P_D[fg\,|\,\xi]\ge F(\xi)H(\xi)$, and
$P_D[FH]\ge P_D[F]\,P_D[H]$ by \eqref{hyp:afa}, since $\xi$ has the law of $|h|$ under $\mu_D$.
\steps{AV II.3}
\end{proof}

The next lemma uses that $0$ is at the same time the boundary value and the smallest value of $|h|$; compare the first paragraph of the proof of~\cite[Theorem~2.7]{LO24}.

\begin{lemma}[Growth with the volume]\label{abs:lem:volume}
Assume \eqref{hyp:afa}. For finite $D\subset D'$ and bounded increasing $f$, $P_D(f)\le P_{D'}(f)$.
\steps{AV II.4}
\end{lemma}
\begin{proof}
Let $A=\{\xi=0\text{ on }D'\setminus D\}$. For a height function that vanishes on $D'\setminus D$, the weight in $D'$ is the weight in $D$ times factors $w_e(0)=1$ of the edges in $E(D')\setminus E(D)$, whose ends both have height $0$. So the
law of $\xi$ under $P_D$ is its law under $P_{D'}$ given $A$. For $\xi\in A$ the edges of $I(D')$ that are not in $I(D)$ have $p_e=0$, and the vertices of $D'\setminus D$ are single components; so the law of $\omega$ given $\xi$
is the same under both. With $F'(\xi)=P_{D'}[f\,|\,\xi]$ we get $P_D(f)=P_{D'}[F'\,|\,A]$. The functions $F'$ and $\mathbf 1_{A^c}$ are bounded and increasing, by Lemma~\ref{abs:lem:assoc}, so \eqref{hyp:afa} gives
$P_{D'}[F'\mathbf 1_{A^c}]\ge P_{D'}[F']\,P_{D'}(A^c)$, that is, $P_{D'}[F'\mathbf 1_A]\le P_{D'}[F']\,P_{D'}(A)$. Here $P_{D'}(A)>0$, because $(\xi,\omega)=(0,0)$ has positive weight. Dividing by $P_{D'}(A)$ gives $P_D(f)\le P_{D'}(F')=P_{D'}(f)$.
\steps{AV II.4}
\end{proof}

\subsection{The limit, and its infinite cluster}\label{abs:ssec:limit}

Let $\Omega_+=\Z_{\ge0}^{V(G)}\times\{0,1\}^{E(G)}$ be the space of the pairs $(\xi,\omega)$. The probabilities of increasing cylinder events converge because they are monotone in $D$; the localisation hypothesis is needed only to prevent the absolute values from escaping to infinity.

\begin{proposition}[The limit of absolute values and open edges]\label{abs:prop:limit}
Assume \eqref{hyp:afa} and \eqref{blk:eq:local}. There is a unique probability measure $\mathbf P$ on $\Omega_+$ with $P_D(A)\to\mathbf P(A)$ for every cylinder event $A$, as $D$ increases to $V(G)$. For every finite $D$, $\mathbf P(A)\ge P_D(A)$ if $A$ is an increasing cylinder event, and $\mathbf P(A)\le P_D(A)$ if $A$ is a
decreasing one. Moreover $\mathbf P$ is $\Lambda_G$-invariant, $\mathbf P(A\cap A')\ge\mathbf P(A)\mathbf P(A')$ for increasing cylinder events $A,A'$, and $\mathbf P$-almost surely every open edge has both ends in $\{\xi>0\}$.
\steps{AV II.5, AV II.6}
\end{proposition}
\begin{proof}
\emph{Convergence.} For an increasing cylinder event $A$, $P_D(A)$ is non-decreasing in $D$ by Lemma~\ref{abs:lem:volume}, so it converges to $\sup_DP_D(A)$, which is the same along every sequence. For decreasing events take complements. For finite sets $S\subset V(G)$ and $J\subset E(G)$ the indicator of
$\{\xi=\alpha\text{ on }S,\ \omega=\beta\text{ on }J\}$ is
\begin{equation}\label{abs:eq:elementary}
\prod_{x\in S}\bigl(\mathbf 1\{\xi(x)\ge\alpha_x\}-\mathbf 1\{\xi(x)\ge\alpha_x+1\}\bigr)\prod_{e\in J:\,\beta_e=1}\mathbf 1\{\omega_e=1\}\prod_{e\in J:\,\beta_e=0}\bigl(1-\mathbf 1\{\omega_e=1\}\bigr).
\end{equation}
Multiplied out, it is a finite combination with coefficients $\pm1$ of indicators of increasing cylinder events. So its $P_D$-probability converges, say to $\pi(\alpha,\beta)$.

\emph{No loss of mass.} Let $M_x=\sup_D\E_{\mu_D}|h(x)|<\infty$. By Markov's inequality and Proposition~\ref{abs:prop:joint}(ii), $P_D(\xi(x)\ge t)\le M_x/t$ for all $D$. So $P_D(\xi<t\text{ on }S)\ge1-\sum_{x\in S}M_x/t$, and hence $\sum_{\alpha,\beta}\pi(\alpha,\beta)=1$. The laws of $(\xi|_S,\omega|_J)$ thus converge pointwise to a probability on
a countable set, hence in total variation. So the limits are consistent, and $P_D(A)$ converges to the limit law of $A$ for all cylinder events $A$. By Kolmogorov's extension theorem \cite[Theorem~A.3.1]{Dur19} there is a probability measure $\mathbf P$ with these finite-dimensional laws, and it is unique, because the cylinder events are a $\pi$-system that generates all events
\cite[Theorem~2.1.6]{Dur19}. The two inequalities hold because the limits are suprema and infima.

\emph{Invariance and association.} The potentials are invariant, so translating $D$ and the event together does not change the probability. If $D$ increases to $V(G)$, so do its translates; so $\mathbf P(\theta_a^{-1}A)=\mathbf P(A)$ for cylinder events, and then for all events. The association inequality holds for $P_D$ by
Lemma~\ref{abs:lem:assoc} and passes to the limit. Finally, for an end $x$ of an edge $e$, $\{\omega_e=1,\ \xi(x)=0\}$ is a cylinder event with $P_D$-probability $0$ for all $D$, so with $\mathbf P$-probability $0$; and there are countably many such pairs.
\steps{AV II.5, AV II.6}
\end{proof}

\begin{proposition}[The limit is mixing]\label{abs:prop:mixing}
Assume \eqref{hyp:afa} and \eqref{blk:eq:local}. Then $\mathbf P$ is mixing, hence ergodic, under $\Lambda_G$.
\steps{AV II.8}
\end{proposition}

The idea is a comparison from both sides. Two finite sets without an edge between them are independent under $P_D$ when $D$ is their union, and by Proposition~\ref{abs:prop:limit} decreasing events
are at most as likely under $\mathbf P$ as under $P_D$. This bounds the probability of a decreasing event together with a distant translate of another one from above by a product. Association gives the bound from below. The
details are in Appendix~\ref{abs:app:mixing}.
\steps{AV II.8}

\begin{proposition}[One infinite cluster or none]\label{abs:prop:onecluster}
Assume \eqref{hyp:afa} and \eqref{blk:eq:local}. The number of infinite clusters of open edges is $\mathbf P$-almost surely a constant $n_0\in\{0,1\}$.
\steps{AV II.11}
\end{proposition}

Uniqueness comes from Proposition~\ref{pla:prop:unique}, which says that in an ergodic system there is at most one infinite cluster as soon as any finitely many clusters can be joined, with positive probability, by a finite change that only enlarges the
set. Here the change is to give all vertices of a ball one common, large absolute value, and to open every edge that has an end in the ball and whose two ends have positive absolute value. That this has
positive probability uses that $V_e$ is strictly increasing: then $p_e>0$ as soon as both absolute values are positive. The proof is in Appendix~\ref{abs:app:onecluster}.
\steps{AV II.11}

\subsection{The signs put back}\label{abs:ssec:signs}

Let $(\xi,\omega)$ have the law $\mathbf P$, and let the clusters of open edges in $\{\xi>0\}$, finite or infinite, receive independent fair signs; single vertices without an open edge count as clusters. Let $\mu'$ be the law of the height
function $h$ equal to $\xi$ times the sign, and to $0$ where $\xi=0$.

\begin{lemma}[The limit of the heights]\label{abs:lem:signs}
Assume \eqref{hyp:afa} and \eqref{blk:eq:local}. As $D$ increases to $V(G)$, $\mu_D(f)\to\mu'(f)$ for every bounded $f$ that depends on finitely many heights.
\steps{AV II.12}
\end{lemma}
\begin{proof}
Whether two vertices are connected by open edges is not a cylinder event, so convergence needs an argument. We first show it for connections and then pass to the heights.

\emph{Connections.} Let $A_0$ be an increasing cylinder event of $\xi$, let $x_i,y_i$ $(i\le m)$ be vertices, and let $A=A_0\cap\{x_i\text{ is connected to }y_i\text{ by open edges, }i\le m\}$. Let $A_n$ be the same event with paths in $\mathrm{ball}(o,n)$. It is an increasing cylinder event, and
$A_n$ increases to $A$. Under $P_D$ all open edges have both ends in $D$, so for $n$ large, depending on $D$, $P_D(A)=P_D(A_n)\le\mathbf P(A_n)\le\mathbf P(A)$. For fixed $n$, on the other hand, $P_D(A)\ge P_D(A_n)\to\mathbf P(A_n)$. So $P_D(A)\to\mathbf P(A)$.

\emph{Heights.} Let $S$ be a finite set of vertices and $\pi$ the partition of $S\cap\{\xi>0\}$ into classes of connected vertices. The indicator of $\{\xi=\alpha\text{ on }S,\ \pi=\pi_0\}$ is $\mathbf 1\{\xi=\alpha\text{ on }S\}$ times a product of factors $\mathbf 1\{x\text{ connected to }y\}$ and
$1-\mathbf 1\{x\text{ connected to }y\}$ over pairs in $\{\alpha>0\}$. Writing the first factor as in \eqref{abs:eq:elementary} and multiplying out, we get a finite combination with integer coefficients of indicators of events $A$ as above. So the law of $(\xi|_S,\pi)$ under $P_D$ converges pointwise to that under
$\mathbf P$. Given $(\xi,\omega)$, both under $P_D$ by Proposition~\ref{abs:prop:joint}(ii) and in the definition of $\mu'$, the heights on $S$ have the absolute values $\xi|_S$ and independent fair signs on the classes of $\pi$; here we use that open edges have both ends in $\{\xi>0\}$. So the law of $h|_S$ is the same function of
the law of $(\xi|_S,\pi)$ in both cases, and $\mu_D(h|_S=\alpha')\to\mu'(h|_S=\alpha')$ for all $\alpha'\in\Z^S$. Pointwise convergence to a probability on a countable set is convergence in total variation.
\steps{AV II.12}
\end{proof}

\begin{proposition}[Properties of $\mu'$]\label{abs:prop:prime}
Assume \eqref{hyp:afa} and \eqref{blk:eq:local}. Then $\mu'$ is a $\Lambda_G$-invariant Gibbs measure. For increasing cylinder events $A,B$ one has $\mu'(A\cap B)\ge\mu'(A)\mu'(B)$, and the same inequality holds for the conditioned
measure $\mu'(\cdot\,|\,h\ge\alpha\text{ on }S)$, for every finite $S$ and every $\alpha\in\Z^S$ for which the condition has positive probability.
\steps{AV II.13}
\end{proposition}
\begin{proof}
\emph{Gibbs property.} Let $D_0\subset D$ be finite. The weight of $\mu_D$ is the product over $E(D_0)\subset E(D)$ times a function of the heights off $D_0$. So under $\mu_D$ the conditional law of the heights on $D_0$ given those off $D_0$ is $\gamma_{D_0}$, and $\mu_D(f)=\mu_D(\gamma_{D_0}f)$ for bounded $f$ depending on finitely many heights. The function $\gamma_{D_0}f$ is again bounded and depends on finitely many heights. Let
$D$ increase to $V(G)$ and use Lemma~\ref{abs:lem:signs}.

\emph{Invariance.} $\mathbf P$ is invariant, and the construction of $h$ from $(\xi,\omega)$ and the coins commutes with translations.

\emph{Association.} For $D\supset S$ containing the vertices on which $A$ and $B$ depend, both inequalities hold for $\mu_D$ by Lemma~\ref{abs:lem:pairs}(c) with $\psi=0$. They pass to the limit, for the conditioned laws because $\mu_D(h\ge\alpha\text{ on }S)\to\mu'(h\ge\alpha\text{ on }S)>0$.
\steps{AV II.13}
\end{proof}

So $\mu'$ has the properties (M1) and (M3). Only mixing is missing, and it depends on $n_0$.

\subsection{The two cases}\label{abs:ssec:cases}

To see whether the signs destroy mixing, we generate them by coins attached to the vertices. Let $u=(u_x)_{x\in V(G)}$ be independent and uniform on $[0,1]$, let $\varepsilon=(\varepsilon_x)_{x\in V(G)}$ be independent fair signs, and let $u$, $\varepsilon$ and $(\xi,\omega)$ be independent of each
other. Every \emph{finite} cluster in $\{\xi>0\}$ takes the sign $\varepsilon_x$ of its vertex $x$ with the smallest $u_x$, which is almost surely unique. Given $(\xi,\omega)$ and $u$, the signs of different finite clusters are different $\varepsilon_x$, so they are independent and fair. The laws of $u$
and $\varepsilon$ are mixing under $\Lambda_G$, since the group acts freely on the vertices; so is $\mathbf P$, by Proposition~\ref{abs:prop:mixing}. Products of mixing systems, and their images under maps that commute with the translations, are mixing. All three facts are in Lemma~\ref{blk:lem:mixing}.
\steps{AV II.14, AV II.15, AV II.7}

\begin{lemma}[No infinite cluster]\label{abs:lem:zero}
Assume \eqref{hyp:afa}, \eqref{blk:eq:local} and $n_0=0$. Then $\mu'$ is mixing.
\steps{AV II.14}
\end{lemma}
\begin{proof}
Almost surely all clusters are finite, so the rule just described gives a sign to every vertex with $\xi>0$, and the height function so obtained has the law $\mu'$. It is a function of $((\xi,\omega),u,\varepsilon)$ that commutes with the translations, and the law of this triple is mixing.
\steps{AV II.14}
\end{proof}

\begin{proposition}[The infinite cluster splits $\mu'$ into two halves]\label{abs:prop:split}
Assume \eqref{hyp:afa}, \eqref{blk:eq:local} and $n_0=1$. Let $C$ be the infinite cluster of open edges. Let $h^+$ and $h^-$ be equal to $\xi$ times the sign $+1$, respectively $-1$, on $C$, and to $\xi$ times the sign given by the rule above
on the finite clusters; let $\mu^+$ and $\mu^-$ be their laws. Then $\mu'=\frac12(\mu^++\mu^-)$, both $\mu^+$ and $\mu^-$ are $\Lambda_G$-invariant and mixing, and there is a vertex $x_0$ with
\[
q^+>q^-,\qquad\text{where } q^\pm=\mu^\pm(h(x_0)\ge1).
\]
\steps{AV II.15}
\end{proposition}
\begin{proof}
With one more fair sign for $C$, independent of everything, the signs of all clusters are independent and fair, so the law of the heights is $\mu'$. Conditioning on this sign gives $\mu'=\frac12(\mu^++\mu^-)$. The cluster $C$ is determined by $\omega$ in a way that commutes with translations, so $h^+$ and $h^-$ are functions of $((\xi,\omega),u,\varepsilon)$ that commute with
the translations, and their laws are invariant and mixing. Next, $h^+\ge h^-$, and $\xi>0$ on $C$, because every vertex of $C$ has an open edge. The two height functions agree off $C$, so $\{h^+(x)\ge1\}\setminus\{h^-(x)\ge1\}=\{x\in C\}$ for every vertex $x$, and $\mu^+(h(x)\ge1)-\mu^-(h(x)\ge1)=\mathbf P(x\in C)$. As $C$ is not empty and there are
countably many vertices, this is positive for some $x=x_0$.
\steps{AV II.15}
\end{proof}

The measure $\mu'$ itself is not mixing in this case. With $A=\{h(x_0)\ge1\}$, mixing of $\mu^\pm$ gives $\mu'(A\cap\theta_a^{-1}A)\to\frac12\bigl((q^+)^2+(q^-)^2\bigr)$ as $|a|\to\infty$, which exceeds $\mu'(A)^2=\frac14(q^++q^-)^2$ by $\frac14(q^+-q^-)^2>0$. We therefore take $\mu^+$ as our measure and have to show that it is
Gibbs and associated. Both follow from the same circumstance: although $\mu^+$ is defined by means of the clusters, it can be recovered from $\mu'$ by conditioning on what the heights do far away. \steps{AV II.7, AV II.15}

\begin{lemma}[$\mu^+$ is Gibbs]\label{abs:lem:plusgibbs}
In the situation of Proposition~\ref{abs:prop:split}, $\mu^+$ is a Gibbs measure.
\steps{AV II.16}
\end{lemma}

The fraction of translates of $x_0$ with height at least $1$ converges to $q^+$ under $\mu^+$ and to $q^-$ under $\mu^-$. So there is an event $J$ with $\mu^+(J)=1$ and $\mu^-(J)=0$ that is not affected by a change of finitely many heights, and $\mu^+=\mu'(\cdot\,|\,J)$. Conditioning on such an event preserves
the Gibbs property. (Compare \cite[Lemmas~3.2.1 and~3.2.4]{She05}: a Gibbs measure is a mixture of extremal ones, and under these every tail event has probability $0$ or $1$; see also Georgii \cite[Theorem~7.26]{Geo11}, as quoted there.)
\steps{AV II.16}

\begin{lemma}[$\mu^+$ is associated]\label{abs:lem:plusassoc}
In the situation of Proposition~\ref{abs:prop:split}, $\mu^+(A\cap B)\ge\mu^+(A)\mu^+(B)$ for all increasing cylinder events $A,B$.
\steps{AV II.17}
\end{lemma}

The event $J$ is of no use here, since conditioning on it need not preserve association. We condition $\mu'$ instead on the event that the heights at $n$ vertices $x_0+a_1,\dots,x_0+a_n$, far from each other, are all at least $1$. By
Proposition~\ref{abs:prop:prime} the conditioned measure is associated. The event has probability close to $(q^+)^n$ under $\mu^+$ and to $(q^-)^n$ under $\mu^-$; since $q^+>q^-$, the conditioned measure is close to $\mu^+$ when $n$ is
large. The two proofs are in Appendix~\ref{abs:app:plus}.
\steps{AV II.17}

\begin{proof}[Proof of Proposition~\ref{prop:mixgood}]
By Proposition~\ref{abs:prop:onecluster}, $n_0$ is $0$ or $1$. If $n_0=0$, take $\mu=\mu'$: (M1) and (M3) are Proposition~\ref{abs:prop:prime}, and (M2) is Lemma~\ref{abs:lem:zero}. If $n_0=1$, take $\mu=\mu^+$: invariance and (M2) are Proposition~\ref{abs:prop:split}, the Gibbs property is
Lemma~\ref{abs:lem:plusgibbs}, and (M3) is Lemma~\ref{abs:lem:plusassoc}.
\steps{AV II.18}
\end{proof}
\space%
\section{The square lattice}\label{sqr:sec}

This section proves delocalisation on the square lattice for convex potentials whose slopes are not too large. No hypothesis on correlations is made: the measure from which the proof starts comes from Section~\ref{mea:sec}, whose construction applies to the square lattice under the localisation hypothesis alone. From there on the scheme is that of Section~\ref{cen:sec}, with every edge as a block of its own. Two links of it break. The bound on the potential at $1$ that gave the exclusive coupling is not assumed for each of the two potentials; and on the square lattice every vertex lies in four blocks, and Lemma~\ref{cen:lem:free}, which led the free region
around a vertex of height $0$, needs at most three. The one idea is to compare the upper state $Y$ of an edge not with the lower state $X$ of the same edge, but with that of the edge obtained by a shift through half a diagonal of a unit square. The shifted edge separates two faces whose centres are the shifted end points of the original edge. So an infinite cluster of open $Y$-edges, moved by half a diagonal, becomes an infinite cluster of
faces that the free region connects. The price is that the two edges have different ends, except for one, and so see different heights; this is why all slopes of the potential, and not only the first one, have to be bounded.

\subsection{Statements}\label{sqr:ssec:statement}

The horizontal edges of $\Z^2$ carry a potential $V_h$ and the vertical edges a potential $V_v$; the two may be equal or different. We write $V'(k)=V(k+1)-V(k)$ for the slopes. As before, $\mu_D$ is the law of the height function that is $0$ off the finite set $D$ and has weight $\prod_e\exp(-V_e(h(x)-h(y)))$ over the edges $e=xy$ with at least one end in $D$, and $\E_{\mu_D}$ is its mean.
\steps{SQ Section 1}

\begin{theorem}[Delocalisation on the square lattice]\label{thm:square}
Let the horizontal edges of $\Z^2$ carry $V_h$ and the vertical edges $V_v$, each a function $V:\Z\to[0,\infty)$ that is even and convex with $V(0)=0$, strictly increasing on $\{0,1,2,\dots\}$, and satisfies $\sum_k\exp(-V(k))<\infty$. Assume
\begin{equation*}\tag{S}\label{sqr:eq:S}
\exp\Bigl(-\sup_{k\ge0}V_h'(k)\Bigr)+\exp\Bigl(-\sup_{k\ge0}V_v'(k)\Bigr)\ \ge\ 1 .
\end{equation*}
Then $\sup_D\E_{\mu_D}|h(x)|=\infty$ for every $x\in\Z^2$, the supremum over all finite sets $D$. For $V_h=V_v=V$, condition \eqref{sqr:eq:S} says that $V(k+1)-V(k)\le\log2$ for every $k\ge0$. No hypothesis on correlations is made.
\steps{SQ Section 1 (1), SQ L6a, SQ L6}
\end{theorem}

The theorem is not a case of Theorem~\ref{thm:blocks}. On $\Z^2$ every block is a single edge, and a vertex is in four of them, not in at most three. Nor is hypothesis~\eqref{hyp:afa}, which Theorem~\ref{thm:blocks} asks for, needed here. In the proof of Theorem~\ref{thm:blocks} its only
use is to provide a mixing measure. For $\Z^2$ such a measure is provided by Corollary~\ref{mea:cor:mixing}, since all vertices of $\Z^2$ are equivalent under the shifts and $V_h$, $V_v$ are invariant under all of them. A graph in Theorem~\ref{thm:blocks} may have several orbits of vertices; the construction of Section~\ref{mea:sec} is not made for such graphs, and there we use
Proposition~\ref{prop:mixgood}, which rests on \eqref{hyp:afa}.
\steps{SQ L6a, D.63, AV II.18, AV VIII.2}

\begin{corollary}[Solid-on-solid models]\label{cor:sos}
We have $\sup_D\E_{\mu_D}|h(x)|=\infty$ for every $x\in\Z^2$
\begin{enumerate}
\item[(a)] for the solid-on-solid model, $V_h(k)=V_v(k)=b|k|$, for every $0<b\le\log2$;
\item[(b)] for the anisotropic solid-on-solid model, $V_h(k)=b_h|k|$ and $V_v(k)=b_v|k|$ with $b_h,b_v>0$, whenever $\exp(-b_h)+\exp(-b_v)\ge1$.
\end{enumerate}
\steps{SQ Section 1 (2)}
\end{corollary}
\begin{proof}
For $b>0$ the function $V(k)=b|k|$ is even and convex, $0$ at $0$ and strictly increasing on $\{0,1,2,\dots\}$, and $\sum_ke^{-b|k|}<\infty$. All its slopes on $\{0,1,2,\dots\}$ are equal to $b$. So Theorem~\ref{thm:square} applies, and \eqref{sqr:eq:S} reads $2e^{-b}\ge1$ in case (a) and
$e^{-b_h}+e^{-b_v}\ge1$ in case (b).
\steps{SQ Section 1 (2)}
\end{proof}

\paragraph{An earlier range and a conjecture.} For $b\le(\log2)/4$ the absence of a shift-invariant Gibbs measure in case~(a) of Corollary~\ref{cor:sos} is \cite[Theorem~2.5]{LO24}, which is stated for convex symmetric potentials with $|V(k+1)-V(k)|\le1$ on shift-invariant planar graphs of maximum degree $m$ at inverse temperature $0<\beta\le(\log2)/m$; on $\Z^2$ one has $m=4$.

Lammers conjectures that his theorem holds on $\Z^2$ \cite[Section~4.2]{Lam20}. This theorem for planar graphs of maximum degree three is for convex symmetric potentials with $V(\pm1)\le V(0)+\log2$ and asserts that there is no shift-invariant Gibbs measure, and of the square lattice he writes: ``We conjecture that the result holds true on this graph, with the same requirement for $V$.'' Corollary~\ref{cons:cor:gibbs}(a) contains this for the solid-on-solid model and for Gibbs measures of finite mean, in the full range $b\le\log2$ of the conjecture. The conjecture itself is not settled here: it bounds the first slope only, it admits the value $\infty$, and it includes the Gaussian field for $\log2<\lambda\le2\log2$, where at the upper end numerical work speaks against it (Remark~\ref{cons:rem:gibbs}). For the rest the hypotheses compare as follows. Theorem~\ref{thm:square} treats a part of the potentials of the conjecture, with a different conclusion. For $V_h=V_v=V$ its condition is $V(k+1)-V(k)\le\log2$ for every $k\ge0$, which asks more than $V(1)\le V(0)+\log2$ as soon as a later slope exceeds $\log2$; it also asks that $V$ be finite and strictly increasing on $\{0,1,2,\dots\}$, whereas the conjecture admits the value $\infty$, as for uniform Lipschitz height functions. Its conclusion is unboundedness in finite volume, whereas the conjecture is about shift-invariant Gibbs measures, which Theorem~\ref{thm:square} does not mention; for super-Gaussian potentials the two kinds of statement are related by \cite[Theorem~2.7]{LO24} and, for measures of finite mean, by Theorem~\ref{cons:thm:dominate}, from which Corollary~\ref{cons:cor:gibbs}(a) is deduced. For the solid-on-solid model with $0<b\le\log2$ the two requirements on the potential coincide. Uniform Lipschitz height functions, and the discrete Gaussian weight $e^{-bk^2}$ with $(\log2)/2<b\le\log2$, satisfy the requirement of the conjecture and not that of Theorem~\ref{thm:square}; for $b\le(\log2)/2$ the latter weight is treated by another route in Section~\ref{gau:sec} and in Corollary~\ref{cons:cor:gibbs}(b). The anisotropic case~(b) is not part of the conjecture, which has a single potential.

\begin{remark}[A second route for super-Gaussian potentials]\label{sqr:rem:second}
Let $V_h$ and $V_v$ in Theorem~\ref{thm:square} be super-Gaussian (Definition~\ref{blk:def:supergauss}); in Corollary~\ref{cor:sos} they are. Then hypothesis~\eqref{hyp:afa} holds. This is the theorem of Lammers and Ott on the absolute value \cite[Theorem~2.8]{LO24}, our Theorem~\ref{thm:absassoc}, which allows a different potential on every edge; it gives
the lattice condition and with it, by Lemma~\ref{abs:lem:pairs}(a), association. The mixing measure from which the proof starts can then also be taken from Proposition~\ref{prop:mixgood}, and the rest of the proof is unchanged. This second route does not use the construction of Section~\ref{mea:sec}.
\steps{SQ Section 1 (2), AV X.4, AV I.11, AV II.18}
\end{remark}

\begin{remark}[The absolute values need not be associated]\label{sqr:rem:affails}
Hypothesis~\eqref{hyp:afa} does not follow from the hypotheses of Theorem~\ref{thm:square}. Let $e^{-V(0)}=1$ and $e^{-V(k)}=\frac9{10}2^{-(|k|-1)}$ for $k\ne0$. The slopes are $-\log\frac9{10}$ at $k=0$ and $\log2$ at $k\ge1$, so that Theorem~\ref{thm:square} applies. Let $D$ consist of two neighbouring sites $x$, $y$ of $\Z^2$. Each has three edges to the outside, so a pair of heights
$(a,b)$ has the weight $w(a)^3w(b)^3w(a-b)$ with $w=e^{-V}$. Write $a=w(1)$, so that $w(k)=a\,2^{-(|k|-1)}$ for $k\ne0$. The total weight of the pairs in which $h(x)\ne0$ and $h(y)=0$ is
\[
S_1=\sum_{i\ne0}w(i)^4=\frac{2a^4}{1-2^{-4}},
\]
and that of the pairs with both heights nonzero, split into equal values, unequal values of the same sign and values of opposite signs, is
\[
S_2=\frac{2a^6}{1-2^{-6}}\Bigl(1+\frac{2a\,2^{-3}}{1-2^{-4}}\Bigr)+\frac{2a^7\,2^{-1}}{(1-2^{-4})^2}.
\]
The total weight is $Z=1+2S_1+S_2$, and the covariance of the events $\{|h(x)|\ge1\}$ and $\{|h(y)|\ge1\}$ is
$S_2/Z-\bigl((S_1+S_2)/Z\bigr)^2=(S_2-S_1^2)/Z^2$. For $a=\frac9{10}$ it equals
\[
-\,\frac{14208665625000}{6035695545888121}=-0.00235\ldots\,;
\]
the two events have probability $0.57770\ldots$ each and $0.33138\ldots$ together. For the solid-on-solid weight $2^{-|k|}$, that is
$a=\frac12$, the covariance is $\frac{604800}{38402809}=0.01574\ldots$, which is positive.
\end{remark}

\begin{remark}[What the theorem does not cover]\label{sqr:rem:scope}
Condition \eqref{sqr:eq:S} requires bounded slopes. The Gaussian weights $e^{-bk^2}$ have the slopes $b(2k+1)$, so they satisfy it for no $b>0$; the integer Gaussian field on $\Z^2$ is treated by another route in Section~\ref{gau:sec}, for the range of parameters of Theorem~\ref{thm:gauss}. The slopes of the potential $-\log(I_k(K)/I_0(K))$ are unbounded as well, and potentials with the value $\infty$ are outside the setting. If the sum in \eqref{sqr:eq:S} is smaller than $1$, the inequality of Lemma~\ref{sqr:lem:excl} fails, no coupling with exclusion exists for this pairing (Remark~\ref{sqr:rem:necessary}), and we say nothing about the
model. The theorem gives no rate of growth and no bound for a given $D$.
\steps{SQ Section 1 (3)}
\end{remark}

The rest of the section proves Theorem~\ref{thm:square}. The stages are these.

\begin{center}
\begin{tabular}{@{}p{0.27\textwidth}p{0.22\textwidth}p{0.43\textwidth}@{}}
\toprule
stage & where & purpose\\
\midrule
a mixing measure & Lemma~\ref{sqr:lem:measure} & localised heights would give the measure from which the proof starts\\[2pt]
edges as blocks & Section~\ref{sqr:ssec:edges} & the states $X$ and $Y$ become open and closed edges\\[2pt]
the shift by half a diagonal & Lemma~\ref{sqr:lem:shift} & each edge is paired with a perpendicular one that has a common end with it and separates the two shifted end points\\[2pt]
two probabilities & Lemma~\ref{sqr:lem:excl} & an edge is $Y$-open and its shift $X$-open with probabilities whose sum is at most $1$; \eqref{sqr:eq:S} is used here\\[2pt]
the shifted coupling & Lemma~\ref{sqr:lem:coupling} & the two events are made disjoint\\[2pt]
the free region percolates & Lemma~\ref{sqr:lem:free} & an infinite cluster of $Y$-open edges gives an infinite cluster of the free region\\[2pt]
conclusion & Section~\ref{sqr:ssec:end} & the contradiction of Section~\ref{cen:sec}\\
\bottomrule
\end{tabular}
\end{center}

\subsection{The measure from which the proof starts}\label{sqr:ssec:measure}

\begin{lemma}[A mixing measure on the square lattice]\label{sqr:lem:measure}
Let $V_h$ and $V_v$ be as in Theorem~\ref{thm:square}; condition \eqref{sqr:eq:S} is not needed. If $\sup_D\E_{\mu_D}|h(x)|<\infty$ for some $x\in\Z^2$, then there is a mixing measure $\mu$ on $\Z^{\Z^2}$ in the sense of Definition~\ref{def:mixgood}, for $G=\Z^2$ with the shift group $\Z^2$ and with every edge as a block.
\steps{SQ L6a, D.63}
\end{lemma}
\begin{proof}
We apply Theorem~\ref{thm:measure} with $m=2$, $d_1=(1,0)$, $d_2=(0,1)$, $V_1=V_h$ and $V_2=V_v$. The two vectors are nonzero, they are not equal up to sign, and they generate $\Z^2$; the graph is $\Z^2$ with its nearest-neighbour edges, the horizontal ones of class $1$ and the vertical ones of class $2$. Each $V_i$ is even, convex and $0$ at $0$, $\sum_ke^{-V_i(k)}<\infty$, and $e^{-V_i(1)}>0$ because
$V_i(1)$ is finite; since the slopes of $V_i$ are non-decreasing, $V_i$ lies below its chords, which is the form of convexity asked for there. The law $\mu_D$ is $\gamma_D(\cdot|0)$, so our assumption is the localisation hypothesis \eqref{hyp:local}. Corollary~\ref{mea:cor:mixing} gives a shift-invariant Gibbs measure $\mu$ that is mixing under shifts and satisfies the FKG inequality. We compare these properties with Definition~\ref{def:mixgood}.

(M1) As $V_h$ and $V_v$ are finite, every height function is admissible and the weights can be normalised for every boundary value $\psi$ (Lemma~\ref{abs:lem:norm}). Both definitions give the weight $e^{-V_h}$ or $e^{-V_v}$ of every edge with an end in $D$ and fix the heights off $D$ at $\psi$. So $\gamma_D(\cdot|\psi)$ is the same law in Section~\ref{mea:sec} and in Definition~\ref{def:blocks}. That $\mu\gamma_D=\mu$ means $\mu(A)=\mu(\gamma_D\mathbf 1_A)$ for all events $A$. By linearity and uniform approximation by simple functions, $\mu(f)=\mu(\gamma_Df)$ for
all bounded measurable $f$, in particular for those that depend on finitely many heights. The shifts are in both places the maps $(\theta_vh)(x)=h(x+v)$, $v\in\Z^2$.

(M2) The corollary states that $\mu(A\cap\theta_v^{-1}B)\to\mu(A)\mu(B)$ as $|v|\to\infty$, for all events $A,B$, with $|v|$ the maximum norm. This is the definition of mixing in Section~\ref{blk:ssec:mixing}.

(M3) The FKG inequality holds for all increasing events, in particular for those that depend on finitely many heights.
\steps{SQ L6a, D.61, D.63}
\end{proof}

\paragraph{What is used of the measure.} Apart from Lemma~\ref{sqr:lem:measure} we shall use statements on a single block, on the plane graph, and on general random subgraphs and Gibbs measures, which name what they assume, and the statements of Sections~\ref{pla:ssec:joint}, \ref{pla:ssec:one}, \ref{pla:ssec:coex} and~\ref{cen:ssec:fair}--\ref{cen:ssec:both} on a mixing measure. The latter use (M1), (M2), (M3) and nothing else about $\mu$: invariance and mixing make the joint law of heights and
states ergodic (Lemma~\ref{pla:lem:joint}); the Gibbs property allows finite modifications (Lemma~\ref{pla:lem:modify}) and gives the fair signs (Lemma~\ref{cen:lem:fair}); association for increasing cylinder events gives that of the joint law (Lemma~\ref{pla:lem:fkg}); and Propositions~\ref{prop:onecluster}, \ref{prop:nopair} and~\ref{prop:bothkinds} are derived from these. As Table~\ref{cen:tab:uses} shows, none of them assumes hypothesis~\eqref{hyp:afa}, the three-block condition
\eqref{blk:eq:three} or the small-curvature condition \eqref{blk:eq:curv}, and a finite mean of $|h(x)|$ under $\mu$ is not used.
\steps{SQ L6a}

\subsection{Edges as blocks}\label{sqr:ssec:edges}

We use the setting of Definition~\ref{def:blocks} with $G=\Z^2$, drawn with unit segments as edges, with the shift group $\Lambda_G=\Z^2$, and with every single edge as a block. The faces are the unit squares. The requirements on the graph and the potentials are then satisfied, and so are those on the partition except the one that a vertex lies in at most three blocks: there is one orbit of vertices, each face is bounded by a cycle of four edges, and $V_h$, $V_v$ are finite, even, convex, $0$ at $0$, strictly increasing on $\{0,1,2,\dots\}$ and summable. Two hypotheses of
Theorem~\ref{thm:blocks} on the blocks are \emph{not} available. Every vertex is in four blocks, not in at most three; and the bound $V(1)\le\log2$ for edge blocks is not assumed, and can fail for one of the two potentials if they are different. As was said at the beginning of Section~\ref{cen:sec}, these two conditions serve only the exclusive coupling and Lemma~\ref{cen:lem:free}. We replace both. Hypothesis~\eqref{hyp:afa} is not assumed either; it is not needed, because the measure comes from Lemma~\ref{sqr:lem:measure}. Everything else may be used.
\steps{SQ L1, SQ L6, AV I.0}

For single edges the states are simple: the lower state $X_e$ of an edge $e=xy$ is either $0$, and we call $e$ \emph{$X$-closed}, or it joins both ends, and we call $e$ \emph{$X$-open}. Given $h$, the edges are independent, and
\begin{equation}\label{sqr:eq:open}
\PP(e\text{ is }X\text{-open}\,|\,h)=1-\frac{w_e(a+b+1)}{w_e(a-b)}\quad\text{with }a=-h(x),\ b=-h(y),\ \text{if }a,b\ge0,
\end{equation}
and the probability is $0$ otherwise. \emph{$Y$-open} is the same for the upper state, with $-h$ in the place of $h$. So an $X$-open edge has both ends at heights $\le0$, and a $Y$-open edge has both ends at heights $\ge0$. The lower region $\mathcal R_X$ consists of the $X$-open edges and their ends, and the free region $\mathcal R_X^c$ is its complement in the graph $\widehat G$ of vertices, edges and faces. No face belongs to $\mathcal R_X$, because no block is a face (Lemma~\ref{blk:lem:clusters}).
\steps{SQ L1, SQ L5, AV I.4, AV I.9}

What has to be shown is that, for a suitable joint choice of $X$ and $Y$ given $h$, an infinite cluster of $Y$-open edges forces an infinite cluster of the free region.

\subsection{The shift by half a diagonal}\label{sqr:ssec:shift}

Let $e_1=(1,0)$ and $e_2=(0,1)$. An edge of $\Z^2$ is determined by its mid-point. Let $\tau_{1/2}$ map the edge with mid-point $p$ to the edge with mid-point $p+(\frac12,\frac12)$, and for a vertex $u$ let $\mathcal F(u)$ be the face with centre $u+(\frac12,\frac12)$, that is, the unit square with lower left corner $u$. Figure~\ref{sqr:fig:shift} shows an edge of $\mathbb Z^2$, its image under the shift by half a diagonal, and the two faces beside the shifted edge.

\begin{figure}[htbp]\centering\includegraphics{fig_shift.pdf}
\caption{An edge $e=\{u,v\}$ of $\mathbb Z^2$ (blue), its image $\tau_{1/2}(e)$ under the shift by half a diagonal (red, dashed), and
the two faces $\mathcal F(u)$, $\mathcal F(v)$ beside the shifted edge (squares mark their centres). Left: $e$ horizontal. Right: $e$
vertical. The two faces are the ends of $e$, shifted.}
\label{sqr:fig:shift}\end{figure}

\begin{lemma}[The shift by half a diagonal]\label{sqr:lem:shift}
\begin{enumerate}
\item[(a)] $\tau_{1/2}$ is a well-defined bijection of the edge set of $\Z^2$.
\item[(b)] $\tau_{1/2}$ exchanges horizontal and vertical edges, and $e$ and $\tau_{1/2}(e)$ have a common vertex, the right or upper end $v$ of $e$:
\[
\tau_{1/2}\bigl(\{v-e_1,v\}\bigr)=\{v,v+e_2\},\qquad \tau_{1/2}\bigl(\{v-e_2,v\}\bigr)=\{v,v+e_1\}.
\]
\item[(c)] If $e=\{u,v\}$, the two faces beside $\tau_{1/2}(e)$ are $\mathcal F(u)$ and $\mathcal F(v)$.
\end{enumerate}
\steps{SQ L2}
\end{lemma}
\begin{proof}
The mid-points of edges are the points with one coordinate in $\Z$ and the other in $\Z+\frac12$, and the edge is horizontal if and only if the first coordinate is the one in $\Z+\frac12$. The shift by $(\frac12,\frac12)$ maps this set onto itself and exchanges the two kinds. This gives (a) and the first half of (b). The mid-point of $\{v-e_1,v\}$ is $v-(\frac12,0)$; it is moved to $v+(0,\frac12)$, the mid-point of $\{v,v+e_2\}$. The mid-point of $\{v-e_2,v\}$ is $v-(0,\frac12)$; it is moved to $v+(\frac12,0)$, the
mid-point of $\{v,v+e_1\}$. For (c) let $e=\{u,v\}$ have the direction $d\in\{e_1,e_2\}$ and the mid-point $p$, so that $u=p-d/2$ and $v=p+d/2$. The edge $\tau_{1/2}(e)$ is perpendicular to $d$, so the centres of the two faces beside it are $p+(\frac12,\frac12)\pm d/2$, that is $v+(\frac12,\frac12)$ and $u+(\frac12,\frac12)$.
\steps{SQ L2}
\end{proof}

Part (c) is the reason for the choice of the shift: the faces $\mathcal F(u)$ and $\mathcal F(v)$ are the vertices $u$ and $v$ moved by half a diagonal, and the shifted edge lies between them. Part (b) keeps the two edges close enough for their states to exclude each other.

\subsection{The shifted coupling}\label{sqr:ssec:coupling}

\begin{lemma}[Two probabilities]\label{sqr:lem:excl}
Assume \eqref{sqr:eq:S}. For every height function $h$ and every edge $e$,
\[
\PP\bigl(e\text{ is }Y\text{-open}\,|\,h\bigr)+\PP\bigl(\tau_{1/2}(e)\text{ is }X\text{-open}\,|\,h\bigr)\ \le\ 1 .
\]
\steps{SQ L3}
\end{lemma}
\begin{proof}
Let $e=\{u,v\}$ and $\tau_{1/2}(e)=\{v,z\}$ with the common vertex $v$ of Lemma~\ref{sqr:lem:shift}(b). If $h(v)>0$, then $\tau_{1/2}(e)$ is $X$-closed; if $h(v)<0$, then $e$ is $Y$-closed. In both cases one of the two probabilities is $0$. Let $h(v)=0$. The first probability is $0$ unless $p=h(u)\ge0$, and then by \eqref{sqr:eq:open}, with $p$ and $0$ in the place of $a$ and $b$, it is
\[
1-\frac{w_e(p+1)}{w_e(p)}=1-\exp(-V_e'(p)) .
\]
The second is $0$ unless $p'=-h(z)\ge0$, and then it is $1-\exp(-V'_{\tau_{1/2}(e)}(p'))$. One of the edges $e$, $\tau_{1/2}(e)$ is horizontal and the other one is vertical. So the sum is at most
\[
2-\exp\Bigl(-\sup_{k\ge0}V_h'(k)\Bigr)-\exp\Bigl(-\sup_{k\ge0}V_v'(k)\Bigr)\le1
\]
by \eqref{sqr:eq:S}. Both suprema are finite here: if one of them were infinite, \eqref{sqr:eq:S} would require the other exponential to be $1$, but it is at most $\exp(-V(1))<1$ for the potential $V$ in question.
\steps{SQ L3}
\end{proof}

\paragraph{The solid-on-solid model at $b=\log2$.} Here $w(k)=2^{-|k|}$, and all slopes are $\log2$. Let $h(v)=0$, $h(u)=p\ge0$ and $h(z)=-p'\le0$. Then $e$ is $Y$-open with probability $1-w(p+1)/w(p)=\frac12$, whatever $p$ is, and $\tau_{1/2}(e)$ is $X$-open with probability $\frac12$, whatever $p'$ is. The sum is exactly $1$, and the coupling below decides with one fair coin which of the two edges is open. In the anisotropic model with $e^{-b_h}=\frac13$ and $e^{-b_v}=\frac23$ the two
probabilities are $\frac23$ and $\frac13$, in one order or the other. For the solid-on-solid model with $e^{-b}=\frac{49}{100}$, slightly beyond the threshold, each probability is $\frac{51}{100}$; the sum is $\frac{51}{50}$, and the two events cannot be made disjoint.
\steps{SQ L3, SQ L4, SQ Section 4}

\begin{lemma}[The shifted coupling]\label{sqr:lem:coupling}
Assume \eqref{sqr:eq:S}. Let $(u_e)$ be independent uniform variables on $[0,1)$, one for every edge. Given $h$, declare
\begin{align*}
e\text{ to be }Y\text{-open}&\iff u_e<\PP(e\text{ is }Y\text{-open}\,|\,h),\\
\tau_{1/2}(e)\text{ to be }X\text{-open}&\iff u_e\ge1-\PP(\tau_{1/2}(e)\text{ is }X\text{-open}\,|\,h).
\end{align*}
Then, given $h$, the $X$-open edges have the law \eqref{sqr:eq:open}, independently over the edges, and the $Y$-open edges have the $Y$-law, independently over the edges. The rule is a fixed measurable function of $h$ and $(u_e)$. There is no edge $e$ for which $e$ is $Y$-open and $\tau_{1/2}(e)$ is $X$-open.
\steps{SQ L4}
\end{lemma}
\begin{proof}
Since $\tau_{1/2}$ is a bijection, the rule decides for every edge exactly once whether it is $X$-open. The $Y$-state of $e$ and the $X$-state of $\tau_{1/2}(e)$ are functions of $h$ and of $u_e$ alone, and $\tau_{1/2}$ is injective. So each of the two families is independent over the edges given $h$, and the probabilities are the right ones. By Lemma~\ref{sqr:lem:excl} the intervals $[0,\PP(e\text{ is }Y\text{-open}|h))$ and $[1-\PP(\tau_{1/2}(e)\text{ is }X\text{-open}|h),1)$ are
disjoint.
\steps{SQ L4}
\end{proof}

\begin{remark}[For this pairing the condition cannot be weakened]\label{sqr:rem:necessary}
Let $V_h$, $V_v$ be as in Theorem~\ref{thm:square}, suppose that \eqref{sqr:eq:S} fails, and let $h$ have the law of any Gibbs measure
for these potentials. Then there are no random families of $X$-open and $Y$-open edges, defined together with $h$, such that given $h$
each edge is $X$-open with the probability \eqref{sqr:eq:open} and $Y$-open with the corresponding probability for $-h$, and such that
almost surely no edge $e$ is $Y$-open with $\tau_{1/2}(e)$ $X$-open. Indeed the slopes are non-decreasing, so there are integers
$p,q\ge0$ with $e^{-V_h'(p)}+e^{-V_v'(q)}<1$. Let $e=\{u,v\}$ be horizontal with right end $v$, so that $\tau_{1/2}(e)=\{v,z\}$ with
$z=v+e_2$. The event $\{h(u)=p,\ h(v)=0,\ h(z)=-q\}$ has positive probability, because the potentials are finite: every finite
configuration has positive probability given the heights around it. On this event the two probabilities are $1-e^{-V_h'(p)}$ and
$1-e^{-V_v'(q)}$, with a sum larger than $1$; so both edges are open with positive probability, whatever the joint law.
This concerns the construction only and says nothing about the model where \eqref{sqr:eq:S} fails.
\end{remark}

\begin{lemma}[The free region percolates]\label{sqr:lem:free}
In the coupling of Lemma~\ref{sqr:lem:coupling}, for every $h$ and every value of $(u_e)$: if the $Y$-open edges have an infinite cluster, then the free region $\mathcal R_X^c$ has an infinite cluster in $\widehat G$.
\steps{SQ L5}
\end{lemma}
\begin{proof}
Let $e=\{u,v\}$ be $Y$-open. Then $\tau_{1/2}(e)$ is $X$-closed. An edge lies in $\mathcal R_X$ only if it is itself $X$-open, because every block is a single edge (Lemma~\ref{blk:lem:clusters}). So $\tau_{1/2}(e)$ belongs to the free region, and so do the faces $\mathcal F(u)$ and $\mathcal F(v)$, as all faces do. By Lemma~\ref{sqr:lem:shift}(c) these are the two faces beside $\tau_{1/2}(e)$, and in $\widehat G$ an edge is adjacent to the faces beside it. Hence $\mathcal F(u)$ and $\mathcal F(v)$ are
in one cluster of the free region.

Following $Y$-open edges we see that $\mathcal F(u)$ and $\mathcal F(u')$ are in one cluster of $\mathcal R_X^c$ whenever $u$ and $u'$ are in one cluster of $Y$-open edges. Since $\mathcal F$ is injective, an infinite cluster of $Y$-open edges gives a cluster of $\mathcal R_X^c$ with infinitely many faces.
\steps{SQ L5}
\end{proof}

\subsection{Conclusion}\label{sqr:ssec:end}

\begin{proof}[Proof of Theorem~\ref{thm:square}]
Suppose that $\sup_D\E_{\mu_D}|h(x)|<\infty$ for some $x$. The law $\mu_{D+a}$ is the translate of $\mu_D$ by $a\in\Z^2$, so the supremum is the same at every vertex and the localisation hypothesis \eqref{blk:eq:local} holds.

\emph{The mixing measure.} By Lemma~\ref{sqr:lem:measure} there is a mixing measure $\mu$. This is the only place in the proof where a measure is obtained from the localisation hypothesis.

\emph{Both regions percolate.} We centre $\mu$ as in Proposition~\ref{prop:bothkinds} and form the joint law $\PP$ of Lemma~\ref{pla:lem:joint}. All results on clusters of blocks that we are about to use hold without a bound on the number of blocks at a vertex and
without the small-curvature condition.

Let $h$ have the law $\mu$, let $(u_e)$ be independent of $h$, and take $X$ and $Y$ from Lemma~\ref{sqr:lem:coupling}. Then $(h,X)$ has the law $\PP$, and given $h$ the family $Y$ has the $Y$-law, independently over the edges. By Proposition~\ref{prop:bothkinds} almost surely $\mathcal R_X$ percolates and almost surely $\mathcal R_Y$ percolates. By Lemma~\ref{blk:lem:clusters} an infinite cluster of $\mathcal R_Y$ is the union of finite sets $|Y_e|$ over a class of edges linked through common ends; the class is infinite, so
the $Y$-open edges have an infinite cluster. By Lemma~\ref{sqr:lem:free} the free region $\mathcal R_X^c$ percolates almost surely. This is an event of $(h,X)$, so it has $\PP$-probability $1$.

\emph{The contradiction.} The end is that of the proof of Theorem~\ref{thm:blocks}. Almost surely each of $\mathcal R_X$ and $\mathcal R_X^c$ has an infinite cluster, as was just shown, and by Proposition~\ref{prop:onecluster} each has at most one. So the event $\mathcal Z_0$ that $\mathcal R_X$ has exactly one infinite cluster $\mathcal A'(z)$ and $\mathcal R_X^c$ exactly one, $\mathcal A(z)$, has probability $1$, and it is invariant under $\Z^2$. The two sets are infinite, connected in $\widehat G$, covariant and disjoint. They are measurable, since an element of $\widehat G$ is in $\mathcal A'(z)$ if and only if for every $n$ one of the countably many
finite paths of $\widehat G$ from it lies in $\mathcal R_X$ and reaches distance $n$, and likewise for $\mathcal A(z)$ and $\mathcal R_X^c$. If $z=(h,X)\le z'=(h',X')$ in $\mathcal Z_0$, then $X_e\ge X'_e$ for all edges, so $\mathcal R_{X'}\subset\mathcal R_X$ and $\mathcal R_X^c\subset\mathcal R_{X'}^c$, by Lemma~\ref{blk:lem:clusters}. So $\mathcal A'(z')$, a connected infinite subset of $\mathcal R_X$, lies in $\mathcal A'(z)$, and $\mathcal A(z)\subset\mathcal A(z')$ in the same way. By
Proposition~\ref{prop:nopair} such maps do not exist. So $\sup_D\E_{\mu_D}|h(x)|=\infty$ for every $x$.
\steps{SQ L6a, SQ L6}
\end{proof}
\space%
\section{The integer Gaussian field on the square lattice}\label{gau:sec}

This section shows that the variance of the integer-valued Gaussian field on $\Z^2$ diverges as long as the coefficient $\lambda$ in the weight $e^{-\lambda k^2/2}$ is at most $\log2$. Theorem~\ref{thm:square} does not help, since the slopes of a quadratic potential are unbounded. The one idea is to compare the field on $\Z^2$ with the same field on the triangular lattice, where it is the second difference that counts, and this is the constant $\lambda$. In the coordinates of Definition~\ref{def:setting} the triangular lattice is the square lattice with one diagonal added in every unit square. For Gaussian weights additional edges can only lower the variance, by an inequality of Regev and Stephens-Davidowitz. What needs care is the passage between two kinds of statement: Theorem~\ref{thm:deloc} speaks of a supremum over all finite sets, whereas the comparison is made in a given box.

\begin{theorem}[The integer Gaussian field on $\Z^2$]\label{thm:gauss}
Let $0<\lambda\le\log2$. Let $h$ be the integer-valued Gaussian field on $\Z^2$ with $h=0$ outside the box $[-(n-1),n-1]^2$ and weight $\exp(-\lambda k^2/2)$, $k=h(x)-h(y)$, on each edge $xy$ of $\Z^2$ meeting the box, and let $V_n(\lambda)$ be its variance of $h(0)$. Then $V_n(\lambda)\to\infty$ as $n\to\infty$. No rate is given.
\steps{GF L.5}
\end{theorem}

For $\lambda\le\frac23\log2$ this is \cite[Theorem~1.2]{AHPS}. The normalisation is the same, as their weight is $\exp\bigl(-\frac\lambda2\sum(h(x)-h(y))^2\bigr)$, their theorem states delocalisation at $\lambda=\frac23\log2$, and the variance is monotone in $\lambda$.

In Proposition~\ref{prop:instances} the Gaussian weight is written $e^{-bk^2}$; the parameters are related by $\lambda=2b$, and both limits, $b\le\frac12\log2$ and $\lambda\le\log2$, say that the second difference of the potential is at most $\log2$.

The proof has two parts: delocalisation along \emph{some} finite sets implies delocalisation along the given ones (Lemma~\ref{gau:lem:boxes}); and removing the diagonals of the triangular lattice raises the variance (Section~\ref{gau:ssec:merge}). The second part does not need equal coefficients on the edges, and Corollary~\ref{gau:cor:inhom} states what it gives when they vary. The triangular lattice $T$ is that of Definition~\ref{def:setting}: its vertex set is $\Z^2$, and its edges are the edges of $\Z^2$ and the \emph{diagonals} $\{x,x+(1,-1)\}$, $x\in\Z^2$.

\subsection{From finite sets to boxes}\label{gau:ssec:boxes}

Theorem~\ref{thm:deloc} says that the mean absolute height at a vertex is unbounded if the finite set $D$ may be chosen freely. We need it for a prescribed sequence of sets. For this the mean has to grow with the set, and here positive association of the absolute value is used.

\begin{lemma}[From finite sets to boxes]\label{gau:lem:boxes}
Let $V:\Z\to\R$ be even and convex with $V(0)=0$ and $\sum_ke^{-V(k)}<\infty$, placed on every edge of $T$, and for a finite set $D$ of vertices of $T$ let $\mu_D$ be the law of the heights that are $0$ off $D$, with weight $\prod\exp(-V(h(x)-h(y)))$ over the edges of $T$ meeting $D$, and $\E_D$ its mean. Suppose that hypothesis~\eqref{hyp:afa} holds: for every finite $D$ the law of $|h|$ under $\mu_D$ is positively associated for bounded coordinatewise non-decreasing functions. Suppose further that
$\sup_D\E_D|h(x_0)|=\infty$ for some vertex $x_0$. Then $\E_{D_n}|h(x)|\to\infty$ for every vertex $x$ and every sequence of finite sets $D_n$ such that each vertex of $T$ belongs to $D_n$ for all large $n$.
\steps{GF L.1}
\end{lemma}
\begin{proof}
\emph{The mean grows with the set} (compare the first paragraph of the proof of \cite[Theorem~2.7]{LO24}). Let $D\subset D'$ be finite. The edges that meet $D'$ but not $D$ join vertices off $D$, so on the event that $h=0$ on $D'\setminus D$ they contribute a constant. Hence $\mu_D=\mu_{D'}(\,\cdot\,|\,h=0\text{ on }D'\setminus D)$, and the condition has positive probability. Let $\mathcal N$ be the event that $|h|$ is not identically $0$ on $D'\setminus D$, whose indicator is non-decreasing in $|h|$, and let $F=\min(|h(x)|,R)$ with $R\ge1$. By \eqref{hyp:afa} on $D'$,
$\E_{D'}[F1_{\mathcal N}]\ge\E_{D'}[F]\,\mu_{D'}(\mathcal N)$. Therefore $\E_{D'}[F\,|\,\mathcal N^c]\le\E_{D'}[F]$, that is $\E_D[F]\le\E_{D'}[F]$. Let $R\to\infty$.

\emph{All vertices and all sequences.} A shift of $T$ that maps $x_0$ to $x$ maps $\mu_D$ to the law for the shifted set, so $\sup_D\E_D|h(x)|=\infty$ as well. Given $K$, choose a finite $D$ with $\E_D|h(x)|>K$. For all large $n$ we have $D\subset D_n$, and by the first part $\E_{D_n}|h(x)|\ge\E_D|h(x)|>K$.
\steps{GF L.1, CH C.2}
\end{proof}

\subsection{Comparison of the two lattices}\label{gau:ssec:merge}

The comparison rests on the following inequality. Let $A$ and $A'$ be real symmetric positive definite matrices of the same size $k$ with $A'\ge A$, that is, $A'-A$ is positive semidefinite, and let $\E_A$ be the mean for the law on $\Z^k$ with weight $\exp(-\frac12\langle h,Ah\rangle)$. Then
\begin{equation}\label{gau:eq:RSD}
\E_{A'}\,e^{\langle v,h\rangle}\ \le\ \E_A\,e^{\langle v,h\rangle}\qquad(v\in\R^k).
\end{equation}
This is Proposition~2.2 of Aizenman, Harel, Peled and Shapiro~\cite{AHPS}, who derive it in their Appendix~C from Theorem~2.1 of Regev and Stephens-Davidowitz~\cite{RSD17}; a related monotonicity in the quadratic form, for the quotient of the Gaussian sums over a shifted lattice and over the lattice, is \cite[Proposition~4.2]{RSD17}. So a stronger quadratic coupling makes the integer field less spread out.

We write it for edges with different coefficients. Let every edge $e$ of $T$ carry a number $\lambda_e\ge0$, positive if $e$ is an edge of $\Z^2$; diagonals may have $\lambda_e=0$, and if all of them do, we have a field on the square lattice. For a finite non-empty set $D\subset\Z^2$ and $h\in\R^D$, extended by $0$ to $\Z^2$, let
\begin{equation}\label{gau:eq:form}
\langle h,A_{\lambda,D}h\rangle=\sum_{e=xy,\ e\cap D\ne\emptyset}\lambda_e\,(h(x)-h(y))^2 ,
\end{equation}
the sum over the edges of $T$ with at least one end in $D$, those that leave $D$ included. This form is positive definite: if it vanishes, $h$ is constant along the edges of $\Z^2$ that meet $D$, and a path in $\Z^2$ joins every vertex of $D$ to a vertex off $D$, where $h=0$. Let $\E_{\lambda,D}$ be the mean for the weight $\exp(-\frac12\langle h,A_{\lambda,D}h\rangle)$ on $\Z^D$, that is, for the height law on $D$ with boundary value $0$ and the potentials $\lambda_ek^2/2$.

\begin{lemma}[Larger coefficients, smaller variance]\label{gau:lem:compare}
Let $(\lambda_e)$ and $(\lambda'_e)$ be two such families with $\lambda_e\le\lambda'_e$ for every edge $e$ of $T$ that meets $D$. Then $\E_{\lambda',D}\,h(x)^2\le\E_{\lambda,D}\,h(x)^2$ for every $x\in D$.
\end{lemma}
\begin{proof}
By \eqref{gau:eq:form}, $\langle h,(A_{\lambda',D}-A_{\lambda,D})h\rangle=\sum_{e\cap D\ne\emptyset}(\lambda'_e-\lambda_e)(h(x)-h(y))^2\ge0$ for $h\in\R^D$. Both matrices are positive definite and act on the same space $\R^D$, so \eqref{gau:eq:RSD} with $v=t\mathbf 1_x$ gives $M'(t)\le M(t)$ for all real $t$, where $M(t)=\E_{\lambda,D}e^{th(x)}$ and $M'(t)=\E_{\lambda',D}e^{th(x)}$. Since the forms are positive definite, both functions are finite for all $t$ and can be differentiated twice under the sum. The laws are invariant under $h\mapsto-h$, so that
$M(t)=1+\frac{t^2}2\E_{\lambda,D}h(x)^2+o(t^2)$ as $t\to0$, and likewise for $M'$. Subtract $1$, divide by $t^2/2$ and let $t\to0$.
\end{proof}

The lemma is known: it is Corollary~C.4 of~\cite{AHPS}, which says that for the Gaussian field on any graph the variances decrease as the coupling matrix grows; diagonals with the coefficient $0$ are covered, since for a finite set $D$ with the boundary value $0$ the coupling matrix remains positive definite without them. In \cite[Theorem~4.4]{DEG26} it is stated for conductances $1/\lambda_e$ that vary from edge to edge, and further references are given; the conductances there are finite, so that $\lambda_e=0$ is a limit case.

The coefficients need not be ordered edge by edge. Every edge of $T$ lies in exactly one up triangle $\Delta=\{x,x+(1,0),x+(0,1)\}$. For a family $(\lambda_e)$ let $\lambda_{\rm h}(\Delta)$, $\lambda_{\rm v}(\Delta)$ and $\lambda_{\rm d}(\Delta)$ be the numbers on the horizontal edge, the vertical edge and the diagonal of $\Delta$; we omit $\Delta$ where no confusion can arise.

\begin{lemma}[Comparison triangle by triangle]\label{gau:lem:local}
Let $(\lambda_e)$ and $(\lambda'_e)$ be two families of non-negative numbers on the edges of $T$, positive on the edges of $\Z^2$, and let $D\subset\Z^2$ be finite and non-empty. Put $\rho_{\rm h}=\lambda'_{\rm h}-\lambda_{\rm h}$, $\rho_{\rm v}=\lambda'_{\rm v}-\lambda_{\rm v}$, $\rho_{\rm d}=\lambda'_{\rm d}-\lambda_{\rm d}$, and suppose that for every up triangle that meets $D$
\begin{equation}\label{gau:eq:local}
\begin{pmatrix}\rho_{\rm h}+\rho_{\rm d}&-\rho_{\rm d}\\-\rho_{\rm d}&\rho_{\rm v}+\rho_{\rm d}\end{pmatrix}\ \text{ is positive semidefinite.}
\end{equation}
Then $\langle h,A_{\lambda,D}h\rangle\le\langle h,A_{\lambda',D}h\rangle$ for all $h\in\R^D$, and $\E_{\lambda',D}\,h(x)^2\le\E_{\lambda,D}\,h(x)^2$ for every $x\in D$.
\end{lemma}
\begin{proof}
Let $h\in\R^D$, extended by $0$ to $\Z^2$. An edge that does not meet $D$ contributes $0$ to \eqref{gau:eq:form}, so we may sum over all edges of $T$, and we group them by the up triangles. Only triangles that meet $D$ contribute; some of their vertices may lie off $D$, where $h=0$. For $\Delta=\{x,x+(1,0),x+(0,1)\}$ let $u=h(x+(1,0))-h(x)$ and $v=h(x+(0,1))-h(x)$. The increment along the diagonal is $u-v$, so the contribution of $\Delta$ to $\langle h,(A_{\lambda',D}-A_{\lambda,D})h\rangle$ is
\[
\rho_{\rm h}u^2+\rho_{\rm v}v^2+\rho_{\rm d}(u-v)^2=(\rho_{\rm h}+\rho_{\rm d})u^2-2\rho_{\rm d}uv+(\rho_{\rm v}+\rho_{\rm d})v^2\ \ge\ 0
\]
by \eqref{gau:eq:local}. Both forms are positive definite on $\R^D$, and the second assertion follows from \eqref{gau:eq:RSD} as in the proof of Lemma~\ref{gau:lem:compare}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gauss}]
\emph{Delocalisation on $T$.} The potential $V(k)=\lambda k^2/2$ is finite, even and convex, with $V(0)=0<V(1)$ and $\sum_ke^{-V(k)}<\infty$. Its second differences are all equal to $\lambda$; at $k=0$ this is $2V(1)=\lambda$. So they are at most $\log2$ exactly when $\lambda\le\log2$.
Therefore Corollary~\ref{cor:seconddiff} gives $\sup_D\E_D|h(x)|=\infty$ for every vertex $x$ of $T$, where $\E_D$ is the mean for this potential on $T$. The corollary does not assume hypothesis~\eqref{hyp:afa}, but the passage to
given sets in Lemma~\ref{gau:lem:boxes} does. The second difference is constant, so the potential is super-Gaussian (Definition~\ref{blk:def:supergauss}), and \eqref{hyp:afa} holds for every finite set $D$ of vertices of $T$ by Theorem~\ref{thm:absassoc}, which is due to Lammers and Ott \cite[Theorem~2.8]{LO24}. Lemma~\ref{gau:lem:boxes} gives
\begin{equation}\label{gau:eq:T}
\E_{D_n}|h(x)|\to\infty\qquad(n\to\infty)
\end{equation}
for every vertex $x$ and every sequence of finite sets $D_n$ such that each vertex belongs to $D_n$ for all large $n$.

\emph{Removal of the diagonals.} Let $\lambda'_e=\lambda$ for all edges $e$ of $T$, let $\lambda_e=\lambda$ for the edges of $\Z^2$ and $\lambda_e=0$ for the diagonals. For $D=[-(n-1),n-1]^2\cap\Z^2$ the mean $\E_{\lambda,D}$ is that of Theorem~\ref{thm:gauss}, and $\E_{\lambda',D}$ is the mean $\E_D$ on $T$, for the same set $D$. The mean of $h(0)$ is $0$ by the symmetry $h\mapsto-h$. With Lemma~\ref{gau:lem:compare} and the Cauchy--Schwarz inequality
\[
V_n(\lambda)=\E_{\lambda,D}\,h(0)^2\ \ge\ \E_D\,h(0)^2\ \ge\ \bigl(\E_D|h(0)|\bigr)^2 ,
\]
and the right side tends to infinity by \eqref{gau:eq:T}.
\end{proof}

The boxes and the vertex $0$ play no role in this proof. Equal coefficients are needed only for the field on $T$ with which one compares.

\begin{corollary}[Coefficients that vary from edge to edge]\label{gau:cor:inhom}
Let every edge $e$ of $T$ carry a number $\lambda_e$, with $\lambda_e>0$ on the edges of $\Z^2$ and $\lambda_e\ge0$ on the diagonals, and suppose that on every up triangle $\lambda_{\rm h}+\lambda_{\rm d}\le2\log2$, $\lambda_{\rm v}+\lambda_{\rm d}\le2\log2$ and
\begin{equation}\label{gau:eq:region}
(\log2-\lambda_{\rm d})^2\ \le\ (2\log2-\lambda_{\rm h}-\lambda_{\rm d})\,(2\log2-\lambda_{\rm v}-\lambda_{\rm d}).
\end{equation}
No periodicity and no common positive lower bound is assumed. For finite $D$ let $\E_D$ be the mean of the height law that is $0$ off $D$ and has the weight $\exp(-\lambda_e(h(x)-h(y))^2/2)$ on each edge $e=xy$ of $T$ that meets $D$. Then $\E_{D_n}h(x)^2\to\infty$ for every vertex $x$ and every sequence of finite sets $D_n$ such that each vertex belongs to $D_n$ for all large $n$. In particular this holds
\begin{enumerate}
\item[(a)] on the square lattice and on the triangular lattice, if $0<\lambda_e\le\log2$ for every edge;
\item[(b)] on the square lattice, if $\lambda_{\rm h},\lambda_{\rm v}\in(0,2\log2)$ and $(2\log2-\lambda_{\rm h})(2\log2-\lambda_{\rm v})\ge(\log2)^2$ whenever $\lambda_{\rm h}$, $\lambda_{\rm v}$ are the numbers on the edges from a vertex $x$ to $x+(1,0)$ and to $x+(0,1)$.
\end{enumerate}
\end{corollary}
\begin{proof}
Compare with $\lambda'_e=\log2$ on all edges of $T$. The matrix in \eqref{gau:eq:local} has the diagonal entries $2\log2-\lambda_{\rm h}-\lambda_{\rm d}$ and $2\log2-\lambda_{\rm v}-\lambda_{\rm d}$ and the entry $\lambda_{\rm d}-\log2$ off the diagonal, and it is positive semidefinite by hypothesis. Lemma~\ref{gau:lem:local} and the Cauchy--Schwarz inequality give $\E_{D_n}h(x)^2\ge(\E_{\lambda',D_n}|h(x)|)^2$ as soon as $x\in D_n$, and the right side tends to infinity by \eqref{gau:eq:T} for $\lambda=\log2$. The square lattice is the case $\lambda_{\rm d}=0$, which gives (b). In (a) the numbers $\rho_{\rm h},\rho_{\rm v},\rho_{\rm d}$ are non-negative, and $\rho_{\rm h}u^2+\rho_{\rm v}v^2+\rho_{\rm d}(u-v)^2\ge0$ for all $u,v$.
\end{proof}

By (b) the coefficient in one direction may exceed $\log2$ if the other one is smaller. An example is $\lambda_{\rm h}=\frac43\log2=0.9241\ldots$ and $\lambda_{\rm v}=\frac12\log2$, where equality holds in \eqref{gau:eq:region} and the contribution of a triangle in the proof of Lemma~\ref{gau:lem:local} is $\frac16(\log2)(2u-3v)^2$. In (b) each coefficient is less than $\frac32\log2$, and $\lambda_{\rm h}=\lambda_{\rm v}$ is possible only up to $\log2$, so the range of Theorem~\ref{thm:gauss} is not enlarged. For $\lambda_{\rm h}\ne\lambda_{\rm v}$, constant on the horizontal and on the vertical edges, \cite[Theorem~1.2, Corollary~C.4]{AHPS} give divergence if both are at most $\frac23\log2$. Their construction, described below, gives more if the horizontal and the vertical edges are split differently. Let both coefficients be less than $2\log2$, and split an edge with the coefficient $\lambda_i$, where $i$ is ${\rm h}$ or ${\rm v}$, by a new site into two edges in series: the right or upper one with the coefficient $2\log2$, the left or lower one with $a_i=2\log2\,\lambda_i/(2\log2-\lambda_i)$, so that $1/\lambda_i=1/(2\log2)+1/a_i$. When the new sites to the east and to the north of each vertex are merged, the two edges between them and this vertex become one with the coefficient $a_{\rm h}+a_{\rm v}$, and the graph has degree three. The theorem of Lammers \cite[Theorem~2.5]{Lam20}, which allows potentials that differ from edge to edge in a periodic way, applies if no coefficient exceeds $2\log2$, that is, if $a_{\rm h}+a_{\rm v}\le2\log2$. By our evaluation this is the condition $\frac{\lambda_{\rm h}}{2\log2-\lambda_{\rm h}}+\frac{\lambda_{\rm v}}{2\log2-\lambda_{\rm v}}\le1$, under which both are less than $\log2$. We have not found a condition like \eqref{gau:eq:region} in the works cited.

The corollary contains every realisation of random coefficients in $(0,\log2]$. For disordered integer-valued Gaussian fields of another kind, on the square lattice, where the heights at the ends of randomly chosen edges are forced to agree, Dario, van Engelenburg and Garban prove a logarithmic lower bound for the variance averaged over the disorder, at large parameter, if the edges are chosen independently with a probability less than $\frac12$ \cite[Theorem~1.6]{DEG26}. The argument is confined to quadratic potentials.

Aizenman, Harel, Peled and Shapiro use the same theory to prove their Theorem~1.2 \cite[Section~2]{AHPS}, in another way. They split every edge of $\Z^2$ by an additional site, whose variable is at first real and is then restricted to the integers, and merge pairs of the new sites, which leads to a planar graph of degree three with the coupling $3\lambda$; to this graph they apply the theorem of Lammers~\cite{Lam20}, whose bound is $2\log2$. Here nothing is split or merged, and the coupling stays the same. A related surgery on the spin side, from $\Z^2$ to a graph whose dual has degree three, is used by van Engelenburg and Lis \cite[Section~5]{vEL23}.
\space%
\section{Consequences: Gibbs measures, rates, and spin models}\label{cons:sec}

The theorems of this paper speak of finite volumes and give no rate. For super-Gaussian potentials (Definition~\ref{blk:def:supergauss}) they have three consequences. The first is a statement on Gibbs measures: a shift-invariant Gibbs measure of finite mean, that is, with $\E|h(x)|<\infty$ for every vertex $x$, would bound the finite volumes, and so there is none.
It is proved here, with the help of the association of the absolute value (Theorem~\ref{thm:absassoc}). For all shift-invariant Gibbs measures, with or without a mean, it is contained in the equivalence of Lammers and Ott~\cite[Theorem~2.7]{LO24} as stated (Remark~\ref{cons:rem:scope}). The second consequence is a logarithmic lower bound on the square lattice. It follows from the dichotomy of Lammers~\cite[Theorem~4]{Lam22}, which is used as stated. For Gaussian fields a comparison extends it to coefficients that vary from edge to edge and to a part of the range on the triangular lattice. The third is a statement on the Villain model, which follows from a theorem of Aizenman, Harel, Peled and Shapiro~\cite[Theorem~1.4]{AHPS}, used as stated (Section~\ref{cons:ssec:villain}). Section~\ref{cons:ssec:xy} adds a statement on the XY model with the cosine interaction. It rests on theorems of van Engelenburg and Lis~\cite{vEL23}, used as stated.

A super-Gaussian potential $V$ with $V(0)=0$ satisfies $V(1)>0$. Otherwise $V''(0)=2V(1)=0$; since $V''$ is non-negative and non-increasing on $\{0,1,2,\dots\}$ it would vanish there, and $V$ would be identically $0$, against $\sum_ke^{-V(k)}<\infty$. By convexity $V$ is then strictly
increasing on $\{0,1,2,\dots\}$, with $V(k)\ge V(1)|k|$.

\begin{lemma}[The second moment grows with the set]\label{cons:lem:growth}
Let $G$ be a connected, locally finite, infinite simple graph, and let every edge $e$ carry a super-Gaussian potential $V_e$ with $V_e(0)=0$. For a finite set $D$ of vertices let $\E_D$ be the mean of the height law that is $0$ off $D$ and has the weight
$\prod_{e=xy}e^{-V_e(h(x)-h(y))}$, the product over the edges with at least one end in $D$. Let $x$ be a vertex.
\begin{enumerate}
\item[(a)] If $D\subset D'$ are finite, then $\E_Dh(x)^2\le\E_{D'}h(x)^2$.
\item[(b)] If $\sup_D\E_D|h(x)|=\infty$ or $\sup_D\E_Dh(x)^2=\infty$, then $\E_{D_n}h(x)^2\to\infty$ for every sequence $(D_n)$ of finite sets such that each vertex belongs to $D_n$ for all large $n$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $x\notin D$, the left side is $0$. Let $x\in D$. An edge that meets $D'$ but not $D$ has both ends off $D$. On the event $A=\{h=0\text{ on }D'\setminus D\}$ both ends have height $0$, and the edge contributes the factor $e^{-V_e(0)}=1$. So the law on $D$ is the law on $D'$ conditioned on
$A$, and $A$ has positive probability, since the configuration $h=0$ has positive weight. By Theorem~\ref{thm:absassoc}, which is \cite[Theorem~2.8]{LO24} for the boundary value $0$, the law of $|h|$ on $D'$ is associated. For $R\ge1$ the functions $F=\min(h(x)^2,R)$ and $\mathbf 1_{A^c}$ are bounded and
non-decreasing in $|h|$. Hence $\E_{D'}[F\mathbf 1_{A^c}]\ge\E_{D'}[F]\,\PP_{D'}(A^c)$, that is $\E_{D'}[F\mathbf 1_A]\le\E_{D'}[F]\,\PP_{D'}(A)$. Division by $\PP_{D'}(A)$ gives $\E_D[F]\le\E_{D'}[F]$. Let $R\to\infty$ and use monotone convergence.

(b) By the Cauchy--Schwarz inequality $\E_Dh(x)^2\ge(\E_D|h(x)|)^2$, so in both cases the second moments are unbounded. Given $K$, choose a finite set $D$ with $\E_Dh(x)^2>K$. Since $D$ is finite, $D\subset D_n$ for all large $n$, and then $\E_{D_n}h(x)^2>K$ by~(a).
\end{proof}

Part~(a) is stated by Lammers and Ott in the proof of their Theorem~2.7, without a number of its own; the argument is written out here.

\subsection{Invariant Gibbs measures bound the finite volumes}\label{cons:ssec:dominate}

\begin{theorem}[An invariant Gibbs measure bounds the finite volumes]\label{cons:thm:dominate}
Let $G$ be a connected, locally finite, infinite simple graph and $\mathcal L\cong\Z^2$ a group of automorphisms of $G$ that acts freely on the vertices, with finitely many orbits. Let every edge $e$ carry a super-Gaussian potential $V_e$ with $V_e(0)=0$, invariantly under $\mathcal L$. Let $\mu$ be an $\mathcal L$-invariant Gibbs measure with
$\E_\mu|h(x)|<\infty$ for every vertex $x$. Let $O$ be a set with exactly one vertex from each orbit. Then for every finite set $D_0$ of vertices and every $m\ge1$
\begin{equation}\label{cons:eq:dominate}
\sum_{o\in O}\PP_{D_0}(|h(o)|\ge m)\ \le\ \sum_{o\in O}\mu(|h(o)|\ge m),
\end{equation}
where $\PP_{D_0}$ is the height law that is $0$ off $D_0$. Consequently $\sup_{D}\E_{D}|h(x)|<\infty$ for every vertex $x$, the supremum over all finite sets $D$.
\end{theorem}

The idea is this. By the Gibbs property $\mu$ has, in a large box and up to a boundary term, no more free energy than the law with boundary value $0$. A small penalty on large values of $|h|$ then cannot cost the law with boundary value $0$ more than it costs $\mu$, up to a boundary term; and for super-Gaussian potentials the absolute height grows with the set, so that what holds on average in a large box holds in $D_0$.

\begin{proof}
\emph{Notation.} The laws $\gamma_D(\cdot|\psi)$ and Gibbs measures are defined as in Definition~\ref{def:blocks}, and under a Gibbs measure $\gamma_D(\cdot|\psi)$ is the conditional law of $h$ given that $h=\psi$ off $D$; this is Lemma~\ref{blk:lem:gibbs}(a), whose proof holds on $G$. Identify $\mathcal L$ with $\Z^2$, so that every vertex is $o+v$ with unique $o\in O$, $v\in\Z^2$. There is $\kappa\ge1$ such that $|v-v'|\le\kappa$ (maximum norm) whenever $o+v$ and $o'+v'$ are adjacent: a translation carries the edge to one with an end in $O$ and does not change $v-v'$, and the finitely many vertices of $O$ have finitely many neighbours. For the same reason there are finitely many orbits of edges. Let $D=D_N=\{o+v:o\in O,\ v\in\{0,\dots,N-1\}^2\}$; $E(D)$ is the set of edges with an end in $D$, and $\partial D$ the set of vertices off $D$ with a neighbour in $D$. Let $d(x)$ be the graph distance of $x$ from the complement of $D$;
it is $0$ off $D$, at least $1$ on $D$, and changes by at most $1$ along an edge. $C$ denotes constants that do not depend on $N$, nor on $\delta$ below; they may depend on $\mu$. We have $|D|=|O|N^2$ and
\begin{equation}\label{cons:eq:layer}
|\{x\in D:d(x)\le a\}|\le C(a+1)N\qquad(a\ge0),
\end{equation}
since a path of $a$ edges changes $v$ by at most $\kappa a$. As the degrees are bounded, $|E(D)|\le CN^2$, and $|\partial D|\le CN$ by \eqref{cons:eq:layer} with $a=1$. For $\psi\in\Z^{V(G)}$ let $H_D(h)=\sum_{e=xy\in E(D)}V_e(h(x)-h(y))$ for the $h$ that equal $\psi$ off $D$, let $Z_D(\psi)=\sum_he^{-H_D(h)}$, the sum over these $h$, and let $\E_\psi$ be the mean under $\gamma_D(\cdot|\psi)=e^{-H_D}/Z_D(\psi)$. Let $\Sigma=\max_e\sum_ke^{-V_e(k)}\ge1$, $v_0=\min_eV_e(1)>0$ and $v_1=\max_eV_e(1)$; the extrema are over finitely many orbits.
The configuration $h=0$ gives $Z_D(0)\ge1$. Summation along a forest rooted off $D$, as in the proof of Lemma~\ref{abs:lem:norm}, gives $0<Z_D(\psi)\le\Sigma^{|D|}$. $S$ denotes the Shannon entropy. The mean of $H_D$ under $\gamma_D(\cdot|\psi)$ is finite, because $te^{-t}\le e^{-t/2}$ and the same summation applies to the potentials $V_e/2$, for which $\sum_ke^{-V_e(k)/2}<\infty$ as $V_e(k)\ge v_0|k|$. So the entropy, which is $\E_\psi H_D+\log Z_D(\psi)$, is finite. Finally $\E_\psi|h(x)|<\infty$: along a path in $D$ from $x$ to its first vertex off $D$ the height changes by at most $H_D(h)/v_0$, hence
$|h(x)|\le\max_{\partial D}|\psi|+H_D(h)/v_0$ for $x\in D$. We use that
\begin{equation}\label{cons:eq:var}
\E_\psi H_D-S(\gamma_D(\cdot|\psi))=-\log Z_D(\psi)\ \le\ \E_\sigma H_D-S(\sigma)
\end{equation}
for every law $\sigma$ on the $h$ with $h=\psi$ off $D$ for which $\E_\sigma H_D$ and $S(\sigma)$ are finite (relative entropy is non-negative).

\emph{Clamping.} For $u:V(G)\to\{0,1,2,\dots\}$ that changes by at most $1$ along edges let $h^u(x)=\max(-u(x),\min(u(x),h(x)))$. As $|\min(p,q)-\min(p',q')|\le\max(|p-p'|,|q-q'|)$, and likewise for the maximum, we have $|h^u(x)-h^u(y)|\le\max(|h(x)-h(y)|,1)$ on every edge, hence
\begin{equation}\label{cons:eq:clamp}
V_e(h^u(x)-h^u(y))\le V_e(h(x)-h(y))+v_1 ,\qquad|h^u|\le|h| .
\end{equation}

\emph{Step 1: $\E_\mu V_e(h(x)-h(y))<\infty$ for every edge $e=xy$.} Fix $\psi$, let $a=\max_{\partial D}|\psi|$ and $u=\max(a-d,0)$. For $h$ with $h=\psi$ off $D$ let $Th$ be the height function that equals $h^u$ on $D$ and $\psi$ off $D$; it has the prescribed exterior again. On $\partial D$ we have $d=0$ and $u=a\ge|\psi|$, so there $\psi=h^u$. Thus $Th=h^u$ on $D\cup\partial D$, which contains both ends of every edge of $E(D)$, and \eqref{cons:eq:clamp} applies to $Th$ on these edges. Let $I_a$ be the set of the edges of $E(D)$ with $d\ge a$ at both ends. There $u=0$, so $Th=0$ at both ends, and the edge has energy $V_e(0)=0$ after the clamping. The other edges of $E(D)$ gain at most $v_1$ each, and so $H_D(h)-H_D(Th)\ge\sum_{e\in I_a}V_e(h(x)-h(y))-v_1|E(D)|$. Let
$q(h)=\prod_{x\in D}\frac13\,2^{-|h(x)-Th(x)|}$. For each $k$ with $k=\psi$ off $D$ the sum of $q(h)$ over the $h$ with $Th=k$ is at most $1$, because $\sum_j2^{-|j|}=3$. Hence, all sums being over configurations that equal $\psi$ off $D$,
\[
\E_\psi\bigl[e^{H_D(h)-H_D(Th)}q(h)\bigr]=\frac1{Z_D(\psi)}\sum_he^{-H_D(Th)}q(h)\le\frac1{Z_D(\psi)}\sum_ke^{-H_D(k)}=1 .
\]
The means of $H_D(h)$, of $H_D(Th)\le H_D(h)+v_1|E(D)|$ and of $|h(x)|$, $x\in D$, under $\gamma_D(\cdot|\psi)$ are finite, so Jensen's inequality gives $\E_\psi[H_D(h)-H_D(Th)+\log q(h)]\le0$. Since $|h-Th|\le|h|$ on $D$,
\[
\E_\psi\sum_{e=xy\in I_a}V_e(h(x)-h(y))\ \le\ v_1|E(D)|+|D|\log3+(\log2)\sum_{x\in D}\E_\psi|h(x)| .
\]
From now on $V_e$ stands also for the random variable $V_e(h(x)-h(y))$, $e=xy$. Let $\mathcal G$ be the event that $a\le N/(8\kappa)$; it depends on the heights off $D$. Its complement has $\mu$-probability at most $|\partial D|\max_o\mu(|h(o)|>N/(8\kappa))$, which tends to $0$ because $|\partial D|\le CN$ and the means are finite. On $\mathcal G$ the set $I_a$ contains all edges whose ends $o+v$ have $v\in[N/4,3N/4]^2$, because $d\ge N/(4\kappa)$ at such ends. Integrating over $\psi$ with respect to $\mu$ and using the Gibbs property, we find for the translates
$e'$ of a given edge $e$ in this region, at least $N^2/5$ in number for large $N$, and for every $R$,
\[
\tfrac15N^2\bigl(\E_\mu\min(V_e,R)-R\,\mu(\mathcal G^c)\bigr)\le\E_\mu\Bigl[1_{\mathcal G}\sum_{e'}\min(V_{e'},R)\Bigr]\le CN^2 ,
\]
the first inequality being trivial if its left side is negative. Let $N\to\infty$ and then $R\to\infty$.

\emph{Step 2: $\E_\mu[-\log Z_D(\psi)]\le-\log Z_D(0)+o(N^2)$, where $\psi$ is $h$ off $D$.} Let $0<\delta<1/(8\kappa)$ and let $\mathcal G_\delta$ be the event $a\le\delta N$; again $\mu(\mathcal G_\delta^c)\to0$. On $\mathcal G_\delta$ let $D_a=\{x\in D:d(x)>a\}$. Let $\sigma$ be the law of the following height function: off $D$ it is $\psi$; on $D\setminus D_a$ it is $Th$, with $h$ distributed according to $\gamma_D(\cdot|\psi)$ and $T$ as in Step~1; and on $D_a$ it is an independent sample of the height law on $D_a$ with boundary value
$0$. So $\sigma$ is a law on the height functions that agree with $\psi$ off $D$. The vertices off $D_a$ adjacent to $D_a$ have $d\ge a$, so $Th=0$ there and the two parts fit: on $E(D_a)$ the energy is that of the sample with boundary value $0$, and on the edges of $E(D)\setminus E(D_a)$, which have no end in $D_a$, it is that of $Th$. The entropy of $\sigma$ is finite, because for fixed $\psi$ the clamped heights off $D_a$ take finitely many values and the law on $D_a$ has finite entropy, and it is at least that of its marginal on $D_a$. So \eqref{cons:eq:var}, first for $\sigma$ and then as an identity for $D_a$ with boundary value $0$, and \eqref{cons:eq:clamp} give
\[
-\log Z_D(\psi)\le-\log Z_{D_a}(0)+\sum_{e\in E(D)\setminus E(D_a)}(\E_\psi V_e+v_1).
\]
Moreover $Z_D(0)\le\Sigma^{|D\setminus D_a|}Z_{D_a}(0)$: sum first over the heights on $D_a$, which gives at most $Z_{D_a}(0)$ by Lemma~\ref{mea:lem:zero}, whose proof treats each edge by itself and holds on every connected, locally finite, infinite graph, the sums being finite by Lemma~\ref{abs:lem:norm}; then sum over $D\setminus D_a$ along a forest of paths on which $d$ decreases to $0$, whose edges have no end in $D_a$. By \eqref{cons:eq:layer} the sets $D\setminus D_a$ and $E(D)\setminus E(D_a)$ have at most $C(\delta N+1)N$ elements, and they are contained in the sets formed with $\delta N$ in the place of $a$, which do not depend on $\psi$. Off $\mathcal G_\delta$ we use
$-\log Z_D(\psi)\le\E_\psi H_D$, from \eqref{cons:eq:var}. With $0\le\log Z_D(0)\le|D|\log\Sigma$ we obtain
\[
\E_\mu[-\log Z_D(\psi)]\le-\log Z_D(0)+\mu(\mathcal G_\delta^c)|D|\log\Sigma+C(\delta N+1)N+\sum_{e\in E(D)}\E_\mu[1_{\mathcal G_\delta^c}V_e] ,
\]
where the finite means of Step~1 are absorbed in $C$. By Step~1 and invariance the $V_e$ are uniformly integrable, so the last sum is $o(N^2)$. Divide by $N^2$, let $N\to\infty$ and then $\delta\to0$.

\emph{Step 3: a law with boundary value $0$.} Let $\rho$ be the law of $\tilde h=h^d$, with $h$ distributed according to $\mu$ and $u=d$. It is $0$ off $D$, and $|\tilde h|\le|h|$. We claim
\begin{equation}\label{cons:eq:rho}
\E_\rho H_D-S(\rho)\le-\log Z_D(0)+o(N^2).
\end{equation}
\emph{Energy.} The energy on an edge changes only if $|h|>d$ at one of its ends, and then it grows by at most $v_1$. The expected number of such edges in $E(D)$ is $o(N^2)$, since $\mu(|h(o)|>a)\to0$ as $a\to\infty$ and all but $C(a+1)N$ of the edges have $d>a$ at both ends. So $\E_\rho H_D\le\E_\mu H_D+o(N^2)$. \emph{Entropy.} Let $\mu_D$ be the law of $h$ on $D$ under $\mu$; its entropy is finite because the means are (Lemma~\ref{mea:lem:shannon}). On $D$ we have
$d\ge1$, so $h(x)$ and $\tilde h(x)$ have the same sign, and $h(x)$ is determined by $\tilde h(x)$ and $W_x=|h(x)|-|\tilde h(x)|\ge0$. An integer variable $W\ge0$ of mean $t$ has entropy at most $\varphi(t)=(t+1)\log(t+1)-t\log t$, $\varphi(0)=0$: for $t>0$ its relative entropy with respect to the geometric law $k\mapsto t^k/(t+1)^{k+1}$ is $\varphi(t)-S(W)\ge0$, and for $t=0$ it is constant. Since $\varphi'(t)=\log(1+1/t)>0$, $\varphi$ is increasing, and $\varphi(t)\to0$ as $t\to0$. So $S(\mu_D)\le S(\rho)+\sum_{x\in D}\varphi(\E_\mu W_x)$, and $\E_\mu W_x=\E_\mu\max(|h(x)|-d(x),0)$ is bounded, and small when $d(x)$ is large, uniformly in $x$; by \eqref{cons:eq:layer} the sum is $o(N^2)$. \emph{The measure $\mu$.}
Conditioning lowers entropy (Lemma~\ref{mea:lem:shannon}(b)), and by the Gibbs property the conditional law of $h$ given the heights off $D$ is $\gamma_D(\cdot|\psi)$. So $S(\mu_D)\ge\E_\mu S(\gamma_D(\cdot|\psi))$, and by \eqref{cons:eq:var} and Step~2
\begin{equation}\label{cons:eq:muD}
\E_\mu H_D-S(\mu_D)\le\E_\mu\bigl[\E_\psi H_D-S(\gamma_D(\cdot|\psi))\bigr]=\E_\mu[-\log Z_D(\psi)]\le-\log Z_D(0)+o(N^2);
\end{equation}
here $\E_\mu H_D$ is finite by Step~1. The three estimates give \eqref{cons:eq:rho}.

\emph{Step 4: a small penalty.} Fix $m\ge1$, put $U(k)=1$ for $|k|\ge m$ and $U(k)=0$ otherwise. For $\varepsilon\ge0$ and a finite set $D'$ let $\PP^\varepsilon_{D'}$ be the law with boundary value $0$ and the weight $\exp(-H_{D'}(h)-\varepsilon\sum_{x\in D'}U(h(x)))$, $Z^\varepsilon_{D'}$ the sum of the weights. The derivative of $-\log Z^\varepsilon_D$ in $\varepsilon$ is $\sum_{x\in D}\PP^\varepsilon_D(|h(x)|\ge m)$, and it is non-increasing in
$\varepsilon$, since its derivative is minus the variance of $\sum_{x\in D}U(h(x))$. Therefore, by the variational inequality for $\PP^\varepsilon_D$ with the law $\rho$, by \eqref{cons:eq:rho} and by $|\tilde h|\le|h|$,
\begin{align*}
-\log Z_D(0)+\varepsilon\sum_{x\in D}\PP^\varepsilon_D(|h(x)|\ge m)&\le-\log Z^\varepsilon_D\le\E_\rho\Bigl[H_D+\varepsilon\sum_{x\in D}U(h(x))\Bigr]-S(\rho)\\
&\le-\log Z_D(0)+o(N^2)+\varepsilon\sum_{x\in D}\mu(|h(x)|\ge m).
\end{align*}
So for every fixed $\varepsilon>0$, as $N\to\infty$,
\begin{equation}\label{cons:eq:average}
\sum_{x\in D_N}\PP^\varepsilon_{D_N}(|h(x)|\ge m)\ \le\ N^2\sum_{o\in O}\mu(|h(o)|\ge m)+o(N^2).
\end{equation}

\emph{Step 5: from the box to $D_0$.} For $D'\subset D$ finite and every vertex $x$ we have $\PP^\varepsilon_{D'}(|h(x)|\ge m)\le\PP^\varepsilon_D(|h(x)|\ge m)$. To see this, note first that Theorem~\ref{thm:absassoc} applies to the graph $G$ and the set $D$: $G$ is connected, locally finite and simple, $D$ is finite and not all of $V(G)$, the potentials are real, even, convex and summable, with second differences that are non-increasing on $\{0,1,2,\dots\}$, and the boundary value is $0$. By this theorem the law of $|h|$ under $\PP_D$ satisfies the lattice condition \eqref{abs:eq:lattice}. A factor $\prod_xg(|h(x)|)$ with $g>0$ does not affect this condition, since $\{\xi(x)\vee\zeta(x),\xi(x)\wedge\zeta(x)\}=\{\xi(x),\zeta(x)\}$. So the law of $|h|$ under $\PP^\varepsilon_D$ satisfies it too; it is positive on all of $\{0,1,2,\dots\}^D$, and is associated by
Lemma~\ref{abs:lem:pairs}(a). As $U(0)=0$, $\PP^\varepsilon_{D'}$ is $\PP^\varepsilon_D$ conditioned on $\{h=0\text{ on }D\setminus D'\}$, and the inequality follows as in the proof of Lemma~\ref{cons:lem:growth}(a). Now let $D'=D_0+v$. For all but $CN$ of the $v\in\{0,\dots,N-1\}^2$ (with $C$ depending on $D_0$) this set lies in $D_N$, and then $\PP^\varepsilon_{D_0}(|h(o)|\ge m)\le\PP^\varepsilon_{D_N}(|h(o+v)|\ge m)$ by invariance. Sum over $o$ and $v$, insert
\eqref{cons:eq:average}, divide by $N^2$ and let $N\to\infty$:
\[
\sum_{o\in O}\PP^\varepsilon_{D_0}(|h(o)|\ge m)\le\sum_{o\in O}\mu(|h(o)|\ge m)\qquad(\varepsilon>0).
\]
The set $D_0$ is fixed; let $\varepsilon\to0$. This is \eqref{cons:eq:dominate}. For the last assertion choose $O$ so that it contains $x$ and sum \eqref{cons:eq:dominate} over $m\ge1$: $\E_{D_0}|h(x)|\le\sum_{o\in O}\E_\mu|h(o)|$.
\end{proof}

Neither planarity nor ergodicity, extremality or the FKG inequality of $\mu$ is used. That an invariant Gibbs measure has minimal free energy per site is one half of the variational principle. For gradient measures, and for isotropic and for Lipschitz potentials and perturbations of them, it is part of Sheffield's Theorem~6.3.1 \cite{She05}, which says that an ergodic gradient measure of finite slope is a Gibbs measure if and only if its specific free energy is the least possible one for its slope. For the specific free energy of shift-invariant measures that are not gradient measures Sheffield refers to Georgii \cite[Chapters~14 and~15]{Geo11}, as quoted in \cite[Chapter~2]{She05}. With other means Lammers and Ott obtain a stronger comparison on planar graphs: in the proof of \cite[Theorem~2.7]{LO24} they take an ergodic Gibbs measure of mean $0$, use that it is extremal, and find that $|h|$ in a finite set is stochastically dominated by $|h|$ under this measure.

\begin{lemma}[First and second moments]\label{cons:lem:moments}
Let $G$ and the $V_e$ be as in Lemma~\ref{cons:lem:growth}, $D$ finite, $x\in D$, $M=\E_D|h(x)|$ and $s=\lfloor4M\rfloor+1$. Then $\E_Dh(x)^2\le5s^2$. So $\sup_D\E_D|h(x)|=\infty$ if and only if $\sup_D\E_Dh(x)^2=\infty$.
\end{lemma}
\begin{proof}
The mean $M$ is finite: this was shown at the beginning of the proof of Theorem~\ref{cons:thm:dominate}, and the argument holds without invariance if $v_0$ is taken as the smallest $V_e(1)$ on the finite set $E(D)$. Let $p(k)=\PP_D(h(x)=k)$; it is positive, because the potentials are finite, and even, because $h\mapsto-h$ preserves the weight and the boundary value $0$. \emph{Log-concavity:} this is a case of \cite[Lemma~8.2.4]{She05}, where it is proved by cluster swapping; it also follows from the proof of Lemma~\ref{mea:lem:zero}, which holds on $G$, as was said in Step~2 above. Let $W_0$ be the weight with boundary value $0$, and let $f_-$, $f_0$, $f_+$ be the product of $W_0$ with the indicator of $\{h(x)=k-1\}$, of $\{h(x)=k\}$ and of $\{h(x)=k+1\}$. For $g,g'\in\Z^D$ let $\underline u,\overline u$ be the rounded averages of $g$ and $g'$. Then
$f_-(g)f_+(g')\le f_0(\underline u)f_0(\overline u)$: if $g(x)\ne k-1$ or $g'(x)\ne k+1$, the left side is $0$; otherwise $\underline u(x)=\overline u(x)=k$, no indicator vanishes, and the inequality is \eqref{mea:eq:mid} with $\psi=0$. The theorem \cite[Theorem~1.2]{HKS} used there gives the same inequality for the sums over $\Z^D$, and division by $Z_D(0)^2$ gives $p(k-1)p(k+1)\le p(k)^2$. So $p(j+s)/p(j)$ is non-increasing in $j$. By Markov's inequality $\PP_D(|h(x)|\ge s)\le M/s<\frac14$.
Hence $\sum_{0\le k<s}p(k)\ge\frac38$ and $\sum_{k\ge s}p(k)\le\frac18$. So $p(j+s)\le\frac13p(j)$ for some $j\in[0,s)$, and then for all $j\ge s$. With $b_i=\sum_{is\le k<(i+1)s}p(k)$ this gives $b_i\le\frac183^{-(i-1)}$ for $i\ge1$, and
\[
\E_Dh(x)^2\le2s^2\sum_{i\ge0}(i+1)^2b_i\le s^2\Bigl(2+\frac14\sum_{j\ge0}(j+2)^23^{-j}\Bigr)=\frac{37}8\,s^2 .
\]
So bounded first moments give bounded second moments. The other direction is the Cauchy--Schwarz inequality.
\end{proof}

\subsection{Invariant Gibbs measures}\label{cons:ssec:gibbs}

\begin{corollary}[No shift-invariant Gibbs measure of finite mean]\label{cons:cor:gibbs}
In each of the following cases there is no Gibbs measure $\mu$ with $\E_\mu|h(x)|<\infty$ for all $x$ that is invariant under a group of translations of rank two contained in the group named.
\begin{enumerate}
\item[(a)] The square lattice with the group $\Z^2$, and super-Gaussian potentials $V_h$, $V_v$ on the horizontal and on the vertical edges, $V_h(0)=V_v(0)=0$, that satisfy \eqref{sqr:eq:S}. For $V_h=V_v=V$ the condition is $V(k+1)-V(k)\le\log2$ for all $k\ge0$. This contains the solid-on-solid model
$V(k)=b|k|$ for $0<b\le\log2$ and the anisotropic one with $b_h,b_v>0$ and $e^{-b_h}+e^{-b_v}\ge1$.
\item[(b)] The square lattice with the group $\Z^2$, and $V(k)=\lambda k^2/2$ with $0<\lambda\le\log2$.
\item[(c)] The triangular lattice with the group $\Z^2$, and one super-Gaussian potential $V$ with $V(0)=0$ and $V(1)\le\frac12\log2$. This contains $V(k)=b|k|^{\gamma}$ for $0<b\le\frac12\log2$ and $1\le\gamma\le2$, and so the solid-on-solid model for $0<b\le\frac12\log2$ and the integer-valued Gaussian field
$V(k)=\lambda k^2/2$ for $0<\lambda\le\log2$.
\item[(d)] A graph $G$ with the group $\Lambda_G$ and potentials $V_B$ as in Theorem~\ref{thm:blocks}, all $V_B$ super-Gaussian.
\end{enumerate}
In all cases $\E_{D_n}h(x)^2\to\infty$ for every sequence $(D_n)$ of finite sets such that each vertex belongs to $D_n$ for all large $n$; here $x$ is any vertex.

The condition on the mean can be omitted if \cite[Theorem~2.7]{LO24} is used as stated; see Remark~\ref{cons:rem:scope}.
\end{corollary}
\begin{proof}
\emph{Unbounded second moments.} In case (a) the potentials are strictly increasing on $\{0,1,2,\dots\}$, as was shown above, and Theorem~\ref{thm:square} gives $\sup_D\E_D|h(x)|=\infty$ for every $x$. In case (b) Theorem~\ref{thm:gauss} says that the variance of $h(0)$ is unbounded along boxes. The mean of $h(0)$ is $0$ by the symmetry
$h\mapsto-h$, so $\sup_D\E_Dh(0)^2=\infty$; by translation the same holds at every vertex. In case (c) the second difference is largest at $k=0$, where it is $2V(1)\le\log2$. So all second differences are at most $\log2$, and Corollary~\ref{cor:seconddiff} gives $\sup_D\E_D|h(x)|=\infty$ for every $x$. In case (d) hypothesis~\eqref{hyp:afa} holds by the last sentence of Theorem~\ref{thm:blocks}, and the theorem gives
$\sup_D\E_D|h(x)|=\infty$ for every $x$. In all cases Lemma~\ref{cons:lem:growth}(b) gives the last assertion of the corollary.

\emph{Conclusion.} Let $\mathcal L$ be a group of translations of rank two contained in the group named, so that $\mathcal L\cong\Z^2$. The group named acts freely on the vertices, with finitely many orbits, and the potentials are invariant under it. For the two lattices this is clear, their vertex set being $\Z^2$. In case (d) the finiteness of the number of orbits is part of Definition~\ref{def:blocks}, the invariance as well, and the action is free because a translation other than the identity fixes no vertex. As $\mathcal L$ has finite index in the group named, it has the same properties. The graphs are simple, connected, locally finite and infinite. Suppose that $\mu$ is an $\mathcal L$-invariant Gibbs measure with finite means. Theorem~\ref{cons:thm:dominate} gives $\sup_D\E_D|h(x)|<\infty$ for every $x$, and by Lemma~\ref{cons:lem:moments} the second moments are bounded too. This contradicts the last assertion of the corollary.

\emph{The examples.} For $V(k)=b|k|$ the second difference is $2b$ at $k=0$ and $0$ for $k\ge1$; for $V(k)=\lambda k^2/2$ it is $\lambda$ at every $k$. Let $V(k)=b|k|^\gamma$ with $1<\gamma<2$ and $f(s)=bs^\gamma$ for $s>0$. For $k\ge1$ we have $V''(k)=\int_{-1}^1(1-|s|)f''(k+s)\,ds$, and $f''(s)=b\gamma(\gamma-1)s^{\gamma-2}$ is
decreasing, so $V''$ is non-increasing on $\{1,2,\dots\}$; and $V''(1)=b(2^\gamma-2)\le2b=V''(0)$.
\end{proof}

\begin{corollary}[The kagome lattice]\label{cons:cor:kagome}
Let $G$ be the kagome lattice: its vertices are the mid-points of the edges of the triangular lattice, and two of them are joined if
they lie on two sides of one triangle. Let the edges of the triangles of $G$ that come from up triangles carry the potential $V_1$
and those that come from down triangles the potential $V_2$, where $V_1$, $V_2$ are super-Gaussian, $V_i(0)=0$ and
$V_i(1)\le\frac12\log2$. Then $\sup_D\E_D|h(x)|=\infty$ for every vertex $x$, $\E_{D_n}h(x)^2\to\infty$ for every sequence of finite
sets such that each vertex belongs to $D_n$ for all large $n$, and there is no Gibbs measure of finite mean that is invariant under
a group of translations of rank two of the lattice.
\end{corollary}
\begin{proof}
The two kinds of triangles are faces of $G$, every edge lies in exactly one of them and every vertex in exactly two; take them as
triangle blocks. The translations of the triangular lattice preserve the blocks and their potentials and have three orbits of
vertices. For a super-Gaussian $V_i$ the second difference is largest at $0$, where it is $2V_i(1)\le\log2$. So
Theorem~\ref{thm:blocks} applies, with \eqref{hyp:afa} by its last sentence, and gives
$\sup_D\E_D|h(x)|=\infty$ for every vertex $x$. The divergence of the second moments follows from this by Lemma~\ref{cons:lem:growth}(b), and the last assertion is
Corollary~\ref{cons:cor:gibbs}(d).
\end{proof}
For example $V_i(k)=b_i|k|$ with $0<b_i\le\frac12\log2$, and $V_i(k)=\lambda_ik^2/2$ with $0<\lambda_i\le\log2$. The degree of the
kagome lattice is $4$, so that \cite[Theorem~2.5]{LO24} gives the absence of shift-invariant Gibbs measures, of finite or infinite
mean, for slopes at most $\frac14\log2$.

Of \cite{LO24} the proofs of the two corollaries use Theorem~2.8, in the form of Theorem~\ref{thm:absassoc}, and not Theorem~2.7.

\begin{remark}[What is printed and what is added]\label{cons:rem:gibbs}
For the solid-on-solid model the absence of a shift-invariant Gibbs measure is \cite[Theorem~2.5]{LO24} for $b\le\frac14\log2$ on the square lattice and for $b\le\frac16\log2$ on the triangular lattice, and more generally for symmetric convex potentials whose slopes are at most these numbers, super-Gaussian or not. For the integer-valued Gaussian field on the square
lattice it follows for $\lambda\le\frac23\log2$ from \cite[Theorem~1.2]{AHPS} and \cite[Theorem~2.7]{LO24}. For the Gaussian field on the triangular lattice the condition of \cite[Theorem~10.1]{AHPS}, with degree $6$ and hence divisibility of order $6$, reads $\lambda\le\frac19\log2$. These printed statements, for the Gaussian field together with \cite[Theorem~2.7]{LO24}, exclude all shift-invariant Gibbs measures, without a condition on the mean. What is added, to our knowledge, is the rest of the explicit ranges in (a), (b) and (c): for measures of finite mean by the proof given here, and for all shift-invariant Gibbs measures if \cite[Theorem~2.7]{LO24} is used as stated. In case (d) with edge blocks only, the absence of a shift-invariant Gibbs measure, again without a condition on the mean, is \cite[Theorem~2.5]{Lam20}.

Lammers conjectures for the square lattice that there is no shift-invariant Gibbs measure for convex symmetric potentials with $V(1)\le V(0)+\log2$ \cite[Section~4.2]{Lam20}. Case~(a) contains this for the solid-on-solid model and for measures of finite mean, in the full range $b\le\log2$ of the conjecture; for all shift-invariant Gibbs measures it does so with \cite[Theorem~2.7]{LO24} as stated. For one potential with the value $\infty$, namely $V(0)=0$, $V(\pm1)=\log\phi$ and $V(k)=\infty$ for $|k|\ge2$, with $\phi=(1+\sqrt5)/2$, the conclusion of the conjecture is \cite[Corollary~1.5]{HosG}, in the author's preprint; Corollary~\ref{cons:cor:gibbs}, whose potentials are finite, does not cover this case. The conjecture itself is not settled here: it bounds the first slope only, it admits
the value $\infty$, and it includes the Gaussian field for $\log2<\lambda\le2\log2$. The upper end of this range is not in line with numerical work. The field is in Lammers' class exactly when $V(1)=\lambda/2\le\log2$
\cite[Definition~2.4]{Lam20}, that is $\lambda\le2\log2=1.3862\ldots$, whereas Hasenbusch and Pinn estimate that the roughening point of this field on $\Z^2$ is at
$\lambda=1.3306(4)$ \cite{HP97}. For $\lambda$ between the two numbers their estimate puts the model in the smooth phase, where one
expects a shift-invariant Gibbs measure to exist. A numerical estimate does not disprove a conjecture, and it does not touch its
solid-on-solid case, whose range $b\le\log2$ lies below the estimate $0.80608(2)$ of \cite{HP97}. For the triangular lattice he writes that it is ``perhaps reasonable to expect'' delocalisation of convex symmetric models whenever $V(1)-V(0)\le\frac12\log2$. For finite super-Gaussian potentials case~(c) confirms this, in finite volume and, in the same sense as before, for Gibbs measures.

The corollary is about super-Gaussian potentials only. An example of a potential of another kind is $V(0)=0$, $V(k)=\log\frac{10}9+(|k|-1)\log2$ for $k\ne0$: its slopes are at most $\log2$, so Theorem~\ref{thm:square} applies, but its second difference increases from $2\log\frac{10}9$ at $k=0$ to $\log\frac95$ at $k=1$, and neither Theorem~\ref{cons:thm:dominate} nor \cite[Theorem~2.7]{LO24} is available.
For such potentials see Proposition~\ref{cons:prop:general}.
\end{remark}

\begin{remark}[The unconditional form through the theorem of Lammers and Ott, and why we do not rest on it]\label{cons:rem:scope}
If the theorem of Lammers and Ott \cite[Theorem~2.7]{LO24} is used as stated, then in each of the cases (a)--(d) of Corollary~\ref{cons:cor:gibbs} there is no Gibbs measure at all, of finite or of infinite mean, that is invariant under a group of translations of rank two contained in the group named. For they state that for symmetric super-Gaussian potentials on a shift-invariant planar graph the set of all shift-invariant Gibbs measures is empty if and only if the second moments with boundary value $0$ diverge along every sequence of finite sets that exhausts the graph, and by the last assertion of Corollary~\ref{cons:cor:gibbs} they do. To see that the theorem applies, compare the definitions. In the cases of Corollary~\ref{cons:cor:gibbs} let $\mathcal L$ be a group of translations of rank two contained in the group named. The graph with $\mathcal L$ is a shift-invariant planar graph in the sense of \cite[Definition~2.1]{LO24}: it is connected and has a locally finite planar embedding that is invariant under $\mathcal L$ (for the two lattices take the edges as straight segments). The potentials are finite,
convex, even, and invariant under $\mathcal L$. Since $V(k)\ge V(1)|k|$ with $V(1)>0$, the sum $\sum_ke^{-\beta V(k)}$ is finite for every $\beta>0$. The second differences are non-increasing on $\{0,1,2,\dots\}$. So the potentials form a symmetric super-Gaussian potential in the sense of
\cite[Definition~2.3]{LO24}, which allows different functions on different edges. We take the inverse temperature $\beta=1$ there. The finite-volume measures of \cite[Definition~2.4]{LO24} with boundary value $0$ carry the weight on all edges with at least one end in the finite set, and are $0$ off it; they are the height laws of this paper.

We do not rest the corollary on this theorem for two reasons. First, the corollary is to have its proof in this paper, and our proof, through Theorem~\ref{cons:thm:dominate}, needs the condition on the mean. Second, there is an input of the printed proof that we have not found printed with a proof in the generality used here. The proof of \cite[Theorem~2.7]{LO24}, in the direction needed here, takes an ergodic Gibbs measure and uses that it is extremal; this gives the FKG inequality and finite moments of the heights. For extremality the authors refer to Sheffield~\cite{She05}. His Theorem~9.1.1 is stated for nearest-neighbour convex potentials on $\Z^2$ and for gradient measures of minimal specific free energy. That every ergodic gradient Gibbs measure of finite slope is of this kind is part of his Theorem~6.3.1, stated for perturbed isotropic and for perturbed Lipschitz potentials; he writes that it is not known whether it extends to all
simply attractive potentials \cite[p.~91]{She05}. This covers, for the gradients of measures of finite slope, case (b) and, as we read his definitions, case (a) when $|V_h-V_v|\le c\,(V_h+V_v)$ for a constant $c<1$, as for $V_h=V_v$ and for the solid-on-solid model with two slopes (write the potential as the isotropic potential $\frac12(V_h+V_v)$ plus $\pm\frac12(V_h-V_v)$ on the two classes of edges; it is then perturbed isotropic in his sense \cite[Section~1.1.4]{She05}); the passage from the gradients to the heights is explained in \cite[Section~5.2]{Lam20}. For the other pairs $V_h$, $V_v$ of case (a) and for cases (c) and (d) we have not found the extremality printed with a proof; Lammers states it for all shift-invariant planar graphs and all convex potentials \cite[Section~5.2]{Lam20}. This describes what we found in print; it is not an objection to the theorem, and we claim no error in it.
\end{remark}

\subsection{A logarithmic lower bound on the square lattice}\label{cons:ssec:log}

\begin{corollary}[A logarithmic lower bound on the square lattice]\label{cons:cor:log}
There is a universal constant $c>0$ with the following property. Let every edge of $\Z^2$ carry the same potential $V$, and let $V$ be either
\begin{enumerate}
\item[(a)] super-Gaussian with $V(0)=0$ and $V(k+1)-V(k)\le\log2$ for all $k\ge0$, for example $V(k)=b|k|$ with $0<b\le\log2$, or
\item[(b)] $V(k)=\lambda k^2/2$ with $0<\lambda\le\log2$.
\end{enumerate}
Then for every $n\ge8000$ and every finite set $D\subset\Z^2$ that contains the box $[-(n-1),n-1]^2$,
\[
\E_D\,h(0)^2\ \ge\ c\,\log n .
\]
The mean of $h(0)$ is $0$, so the left side is the variance. The constant $c$ does not depend on $V$, $b$ or $\lambda$.
\end{corollary}
\begin{proof}
By Lammers~\cite[Definitions~1.1--1.4]{Lam22}, a super-Gaussian potential function is an unbounded, convex, symmetric function $V:\Z\to\R$ whose second difference is non-increasing on $\{0,1,2,\dots\}$, it is placed on every edge of $\Z^2$, the law on a finite set has the weight of all edges with at least one end in the set and boundary value $0$, and
$V$ is called delocalising if the variance of the height at a vertex tends to infinity as the finite set increases to $\Z^2$. The laws are those of this paper. In both cases $V$ is super-Gaussian and unbounded, and by the last assertion of Corollary~\ref{cons:cor:gibbs}, cases (a) and (b), it is delocalising.

By \cite[Theorem~4]{Lam22} there is a universal constant $T_{\mathrm{gap}}>0$ such that, for every delocalising super-Gaussian potential, all $n\ge8000$ and all $1\le m\le n/8$, the average $H_m$ of $h$ over the sites of $(-m,m)^2\cap\Z^2$ that are not in $(-(m-1),m-1)^2$ has, in the box $(-n,n)^2\cap\Z^2$ with boundary
value $0$, a variance of at least $T_{\mathrm{gap}}\log(n/m)$. For $m=1$ the average is $H_1=h(0)$. This is the assertion for $D=(-n,n)^2\cap\Z^2=[-(n-1),n-1]^2\cap\Z^2$, with $c=T_{\mathrm{gap}}$. For larger $D$ it follows from Lemma~\ref{cons:lem:growth}(a).
\end{proof}

The corollary follows from the theorems above and \cite[Theorem~4]{Lam22}, a preprint; Lemma~\ref{cons:lem:growth} is used for the passage between sequences of sets.

\begin{remark}[Inputs of the logarithmic bound]\label{cons:rem:loginputs}
Corollary~\ref{cons:cor:log} uses \cite[Theorem~4]{Lam22} as stated, for the boxes $(-n,n)^2\cap\Z^2$ with boundary value $0$; we have not reproved it. Its proof rests on a coarse-graining inequality \cite[Lemma~9]{Lam22} for the largest probability of a circuit at height $1$ over all domains between two boxes, where the domains need not be boxes and may have holes; on the Russo--Seymour--Welsh theory of K\"ohler-Schindler and Tassion, quoted there as Theorem~3.3; and on the FKG inequality for the absolute
value from \cite{LO24}. The argument is written for quadratic potentials and extended to all super-Gaussian potentials in \cite[Section~13]{Lam22}.
\end{remark}

For the Gaussian field the bound extends to coefficients that vary from edge to edge, and to a part of the range on the triangular lattice. Recall from Definition~\ref{def:setting} that $T$ is the square lattice with the diagonals $\{x,x+(1,-1)\}$ added, and that every edge of $T$ lies in exactly one up triangle $\Delta(i,j)=\{(i,j),(i+1,j),(i,j+1)\}$; its three edges are a horizontal one, a vertical one and a diagonal.

\begin{corollary}[Gaussian fields with varying coefficients; the triangular lattice]\label{cons:cor:loginhom}
Let $c$ be the constant of Corollary~\ref{cons:cor:log}. Let every edge $e$ of $T$ carry a number $\lambda_e$, with $\lambda_e>0$ on the edges of $\Z^2$ and $\lambda_e\ge0$ on the diagonals, and suppose that on every up triangle, in the notation of Lemma~\ref{gau:lem:local}, $\lambda_{\rm h}+\lambda_{\rm d}\le\log2$, $\lambda_{\rm v}+\lambda_{\rm d}\le\log2$ and
\begin{equation}\label{cons:eq:corner}
\lambda_{\rm d}^2\ \le\ (\log2-\lambda_{\rm h}-\lambda_{\rm d})\,(\log2-\lambda_{\rm v}-\lambda_{\rm d}) ;
\end{equation}
this is the case if $\lambda_{\rm h}+2\lambda_{\rm d}\le\log2$ and $\lambda_{\rm v}+2\lambda_{\rm d}\le\log2$. For finite $D$ let $\E_D$ be the mean of the height law that is $0$ off $D$ and has the weight $\exp(-\lambda_e(h(x)-h(y))^2/2)$ on each edge $e=xy$ of $T$ that meets $D$. Then for every vertex $x$, every $n\ge8000$ and every finite set $D$ that contains the box $x+[-(n-1),n-1]^2$,
\[
\E_D\,h(x)^2\ \ge\ c\,\log n .
\]
In particular this holds
\begin{enumerate}
\item[(a)] on the square lattice, if $0<\lambda_e\le\log2$ for every edge, without any periodicity; for example for the anisotropic field with the coefficients $\lambda_h,\lambda_v\in(0,\log2]$ on the horizontal and on the vertical edges;
\item[(b)] on the triangular lattice, if $0<\lambda_e\le\frac13\log2$ for every edge; for example for the field with one coefficient $0<\lambda\le\frac13\log2$.
\end{enumerate}
\end{corollary}
\begin{proof}
The hypothesis is invariant under shifts, so let $x=0$. Compare with $\lambda'_e=\log2$ on the edges of $\Z^2$ and $\lambda'_e=0$ on the diagonals. Then $\rho_{\rm h}=\log2-\lambda_{\rm h}$, $\rho_{\rm v}=\log2-\lambda_{\rm v}$ and $\rho_{\rm d}=-\lambda_{\rm d}$, and the matrix in \eqref{gau:eq:local} has the diagonal entries $\log2-\lambda_{\rm h}-\lambda_{\rm d}$ and $\log2-\lambda_{\rm v}-\lambda_{\rm d}$ and the entry $\lambda_{\rm d}$ off the diagonal. It is positive semidefinite by hypothesis. By Lemma~\ref{gau:lem:local}, $\E_Dh(0)^2$ is at least the second moment of $h(0)$ for the square lattice with $V(k)=(\log2)k^2/2$, in the same set $D$. By Corollary~\ref{cons:cor:log}(b) with $\lambda=\log2$ this is at least $c\log n$. If $\lambda_{\rm h}+2\lambda_{\rm d}$ and $\lambda_{\rm v}+2\lambda_{\rm d}$ are at most $\log2$, both factors on the right of \eqref{cons:eq:corner} are at least $\lambda_{\rm d}$. This gives (b), and (a) with $\lambda_{\rm d}=0$.
\end{proof}

For $\lambda_{\rm h}=\lambda_{\rm v}$ condition \eqref{cons:eq:corner} says $\lambda_{\rm h}+2\lambda_{\rm d}\le\log2$; for unequal coefficients it allows more, for example $(\lambda_{\rm h},\lambda_{\rm v},\lambda_{\rm d})=(\frac7{10},\frac25,\frac15)\log2$, where equality holds. In the range of Corollary~\ref{gau:cor:inhom} outside \eqref{cons:eq:corner}, such as $\lambda_{\rm h}=\frac43\log2$, $\lambda_{\rm v}=\frac12\log2$, $\lambda_{\rm d}=0$, we have divergence without a rate.

For equal coefficients Lemma~\ref{gau:lem:local} shows that the form of $T$ with the coefficient $\lambda$ lies between the forms of $\Z^2$ with the coefficients $\lambda$ and $3\lambda$. The factor $3$ is the best possible in such a comparison. To see this, let $m\ge3$, $t=2\pi/m$, let $N$ be a multiple of $m$, and let $h(i,j)=\sin(t(i-j))$ on a box of $N\times N$ sites and $h=0$ off the box. The $O(N)$ edges at the boundary of the box contribute $O(N)$ to both forms. Inside, the squared increments have the averages $1-\cos t$ along horizontal and vertical edges and $1-\cos2t$ along diagonals, over a full period. So, as $N\to\infty$, the quotient of the forms of $T$ and of $\Z^2$ with equal coefficients tends to $1+\frac{1-\cos2t}{2(1-\cos t)}=1+2\cos^2\frac t2=2+\cos t$, and this tends to $3$ as $m\to\infty$. On the triangular lattice Theorem~\ref{thm:deloc} gives delocalisation up to $\lambda=\log2$, and for $\frac13\log2<\lambda\le\log2$ we have no rate. There is no circularity: Corollary~\ref{cons:cor:log} rests on Theorem~\ref{thm:gauss}, and this on the unbounded means on $T$, not on a rate there.

For Gaussian fields the order $\log n$ is the right one in boxes, if the coefficients are bounded below. This is the familiar comparison with the real-valued Gaussian field; we include the short argument.

\begin{proposition}[Upper bound for Gaussian fields]\label{cons:prop:upper}
Let the edges of $T$ carry numbers $\lambda_e\ge0$, with $\lambda_e\ge\lambda_*>0$ on the edges of $\Z^2$, and let $\E_D$ be as in Corollary~\ref{cons:cor:loginhom}. Then for every $n\ge1$ and every $D\subset[-(n-1),n-1]^2\cap\Z^2$ with $0\in D$
\[
\E_D\,h(0)^2\ \le\ \frac{2}{3\lambda_*}\,\bigl(1+\log(2n-1)\bigr).
\]
\end{proposition}
\begin{proof}
\emph{Comparison with the real-valued field} \cite[(2.1), (2.2)]{AHPS}. Let $A=A_{\lambda,D}$, $v\in\R^D$ and $a=A^{-1}v$. Completing the square we get
\[
\E_D\,e^{\langle v,h\rangle}=e^{\frac12\langle v,A^{-1}v\rangle}\,\frac{S(a)}{S(0)},\qquad S(a)=\sum_{h\in\Z^D}e^{-\frac12\langle h-a,A(h-a)\rangle}.
\]
By the Poisson summation formula $S(a)$ is a positive constant times $\sum_{\xi\in2\pi\Z^D}e^{-\frac12\langle\xi,A^{-1}\xi\rangle}\cos\langle\xi,a\rangle$, so $S(a)\le S(0)$. With $v=t\mathbf 1_0$ and $t\to0$, as in the proof of Lemma~\ref{gau:lem:compare}, this gives $\E_Dh(0)^2\le(A^{-1})_{00}$. Moreover $(A^{-1})_{00}=\sup h(0)^2/\langle h,Ah\rangle$ over the $h\in\R^D$, $h\ne0$, by the Cauchy--Schwarz inequality for the form $A$, with equality for $h=A^{-1}\mathbf 1_0$. It remains to bound $h(0)^2$ by $\langle h,Ah\rangle$.

\emph{A flow from $0$ out of the box.} Let $X_0=0$, and from $X_k=(a,b)$, $a+b=k$, let the random path $X$ go to $(a+1,b)$ with probability $\frac{a+1}{k+2}$ and to $(a,b+1)$ with probability $\frac{b+1}{k+2}$. Then $X_k$ is uniformly distributed on the $k+1$ points $(a,b)$ with $a,b\ge0$, $a+b=k$. This is clear for $k=0$, and if it holds for $k$, a point $(a,b)$ with $a+b=k+1$ is reached with probability $\frac1{k+1}\bigl(\frac a{k+2}+\frac b{k+2}\bigr)=\frac1{k+2}$. The point $X_{2n-1}$ has a coordinate $\ge n$ and lies outside the box, so $h(X_{2n-1})=0$. Hence
\[
h(0)=\sum_{k=0}^{2n-2}\mathbb E\bigl[h(X_k)-h(X_{k+1})\bigr]=\sum_{e}\theta_e\,(h(e^-)-h(e^+)),
\]
where $\theta_e$ is the probability that the path uses the edge $e=e^-e^+$ of $\Z^2$ in its first $2n-1$ steps; an edge can be used at one time only. By the Cauchy--Schwarz inequality $h(0)^2\le\bigl(\sum_e\theta_e^2\bigr)\lambda_*^{-1}\langle h,Ah\rangle$, and
\[
\sum_e\theta_e^2=\sum_{k=0}^{2n-2}\ \sum_{a+b=k}\frac{(a+1)^2+(b+1)^2}{(k+1)^2(k+2)^2}=\sum_{k=0}^{2n-2}\frac{2k+3}{3(k+1)(k+2)}\le\frac23\sum_{k=1}^{2n-1}\frac1k\le\frac23\bigl(1+\log(2n-1)\bigr),
\]
because $\sum_{a+b=k}((a+1)^2+(b+1)^2)=2\sum_{j=1}^{k+1}j^2=\frac13(k+1)(k+2)(2k+3)$.
\end{proof}

So for fixed $\lambda$ the variance of $h(0)$ in the box $[-(n-1),n-1]^2$ is of the order $\log n$ on the square lattice for $0<\lambda\le\log2$ and on the triangular lattice for $0<\lambda\le\frac13\log2$; the same holds with coefficients that vary in $[\lambda_*,\log2]$ or $[\lambda_*,\frac13\log2]$. Logarithmic upper bounds of this kind are known; for the square lattice Lammers mentions that they follow from Gaussian domination \cite[after Theorem~4]{Lam22}.

\begin{remark}[Range and limits of the logarithmic bound]\label{cons:rem:log}
From the literature alone the same argument gives the bound for the solid-on-solid model with $b\le\frac14\log2$, by \cite[Theorems~2.5 and~2.7]{LO24} and \cite[Theorem~4]{Lam22}, and for the Gaussian field with $\lambda\le\frac23\log2$, by \cite[Theorem~1.2]{AHPS} and \cite[Theorem~4]{Lam22}. What is added is the range above these values, up to $\log2$.

Apart from the Gaussian fields of Corollary~\ref{cons:cor:loginhom} we claim the bound only on the square lattice with one potential. For the graphs of Theorem~\ref{thm:blocks} we have not examined the symmetries that \cite[Section~1.3.1]{Lam22} requires. Three further cases deserve a word. For $V_h\ne V_v$ the model lacks the rotation by $\pi/2$, which the generalisation in \cite[Section~1.3.1]{Lam22} requires. For quadratic potentials this does no harm, since the symmetry is needed only for the homogeneous field with which one compares (Corollary~\ref{cons:cor:loginhom}(a)); we know no such comparison for other super-Gaussian potentials. For the triangular lattice Lammers states that his theory extends to models with a rotation by $\pi/3$, but ``without giving a formal, complete justification'' \cite[Section~1.3.2]{Lam22}. For the Gaussian field with $\lambda\le\frac13\log2$ the bound on the triangular lattice follows from that on the square lattice (Corollary~\ref{cons:cor:loginhom}(b)). And
for potentials that are not super-Gaussian the theorem is not available, except for the convolutions of super-Gaussian weights in \cite[Theorem~8]{Lam22}.
\end{remark}

\subsection{Escape from bounded intervals, and the Villain model}\label{cons:ssec:villain}

A large variance does not by itself say that the height is typically large. For the height laws of this section it does, since their one-point laws are log-concave. The following bound makes this explicit. Together with a theorem of Aizenman, Harel, Peled and Shapiro it gives a statement on a spin model.

\begin{lemma}[Escape from bounded intervals]\label{cons:lem:escape}
\begin{enumerate}
\item[(a)] Let $p$ be a probability on $\Z$ that is even and log-concave, that is, $p(k)^2\ge p(k-1)p(k+1)$ for all $k$ and $\{p>0\}$ is an interval. Let $\sigma^2=\sum_kk^2p(k)$. Then $\sigma^2<\infty$, and for every integer $r\ge0$
\begin{equation}\label{cons:eq:escape}
\sum_{|k|\le r}p(k)\ \le\ (2r+1)\,p(0)\ \le\ \frac{2r+1}{\sqrt{1+2\sigma^2}} .
\end{equation}
For $p(k)=\frac{1-q}{1+q}\,q^{|k|}$, $0<q<1$, and $r=0$ both inequalities are equalities.
\item[(b)] Let $G$ and the $V_e$ be as in Lemma~\ref{cons:lem:growth}, $D$ a finite set of vertices and $x$ a vertex. Then for every integer $r\ge0$
\[
\PP_D(|h(x)|\le r)\ \le\ \frac{2r+1}{\sqrt{1+2\,\E_Dh(x)^2}} .
\]
\end{enumerate}
\end{lemma}
The second inequality in~\eqref{cons:eq:escape}, with its equality case, is the case of even laws of a theorem of Bobkov, Marsiglietti and Melbourne~\cite[Theorem~1.1, (1.5)]{BMM22}: for a log-concave law on $\Z$ that is symmetric about a point, the largest atom is at most $(1+2\sigma^2)^{-1/2}$, where $\sigma^2$ is the variance, and two-sided geometric laws give equality. Their Proposition~8.3 also bounds the left side of~\eqref{cons:eq:escape} by $(2r+1)/\sqrt{1+2\sigma^2+2r(r+1)/3}$, which is smaller than the right side for $r\ge1$. The first inequality is elementary. We include a short proof.
\begin{proof}
(a) On the set where $p(k)>0$ the ratio $p(k+1)/p(k)$ is non-increasing in $k$, and $p(0)^2\ge p(1)p(-1)=p(1)^2$. So $p$ is non-increasing on $\{0,1,2,\dots\}$, and the first inequality follows. Let $a=p(0)>0$. If $a=1$, then $\sigma=0$ and the second inequality is trivial. Let $a<1$; then $p(1)>0$. Put $q=\frac{1-a}{1+a}\in(0,1)$ and $g(k)=a\,q^{|k|}$. Then $\sum_kg(k)=a\,\frac{1+q}{1-q}=1$, so $g$ is a probability with $g(0)=p(0)$, and
\begin{equation}\label{cons:eq:equalmass}
\sum_{k\ge1}p(k)=\sum_{k\ge1}g(k).
\end{equation}
For $k\ge0$ with $p(k)>0$ the ratio of $p(k+1)/g(k+1)$ to $p(k)/g(k)$ is $p(k+1)/(q\,p(k))$, which is non-increasing in $k$. As $p(0)/g(0)=1$, it follows that if $p(k)<g(k)$ for some $k\ge1$, then $p(j)<g(j)$ for all $j\ge k$: one of the ratios before $k$ is less than $1$, and so are all later ones. So there is $k_0\in\{1,2,\dots\}\cup\{\infty\}$ with $p\ge g$ on $[1,k_0)$ and $p<g$ on $[k_0,\infty)$. Hence $\sum_{k\ge m}p(k)\le\sum_{k\ge m}g(k)$ for every $m\ge1$: for $m\ge k_0$ this is clear, and for $m<k_0$ it follows from \eqref{cons:eq:equalmass} by subtracting the terms with $1\le k<m$. Since $k^2=\sum_{m=1}^k(2m-1)$,
\begin{align*}
\sigma^2=2\sum_{m\ge1}(2m-1)\sum_{k\ge m}p(k)\ &\le\ 2\sum_{m\ge1}(2m-1)\sum_{k\ge m}g(k)=2a\sum_{k\ge1}k^2q^k\\
&=2a\,\frac{q(1+q)}{(1-q)^3}=\frac{2q}{(1-q)^2}=\frac{1-a^2}{2a^2} .
\end{align*}
This is $a^2(1+2\sigma^2)\le1$, the second inequality. For $p=g$ the comparisons of the tail sums and of the second moments are equalities, and so for $r=0$ both inequalities in \eqref{cons:eq:escape} are equalities.

(b) If $x\notin D$, then $h(x)=0$ and the right side is $2r+1\ge1$. If $x\in D$, the law of $h(x)$ under $\PP_D$ is even and positive, and it is log-concave, as was shown in the proof of Lemma~\ref{cons:lem:moments}; see also \cite[Lemma~8.2.4]{She05}. Apply (a).
\end{proof}

So in all cases of Corollary~\ref{cons:cor:gibbs}, and for the vertices $x$ and the sequences $(D_n)$ named there, $\PP_{D_n}(|h(x)|\le r)\to0$ for every $r$. In the situation of Corollary~\ref{cons:cor:log} we have $\PP_D(|h(0)|\le r)\le(2r+1)/\sqrt{1+2c\log n}$. Nor is the qualitative statement new: that for the integer-valued Gaussian field the divergence of the variance and the log-concavity of the one-point laws imply $\PP(|h(x)|\le r)\to0$ is said in \cite[Section~2, (2.3)]{AHPS}, with reference to \cite[Section~8.2]{She05}.

\paragraph{The Villain model.} Let $\mathcal G$ be the square lattice or the hexagonal lattice, with graph distance $d$. On a finite subgraph the Villain model at inverse temperature $\beta>0$ with free boundary conditions is the law of spins $\sigma_u=e^{i\theta_u}$ with density proportional to
\[
\prod_{uv}\ \sum_{m\in\Z}\exp\Bigl(-\frac\beta2(\theta_u-\theta_v+2\pi m)^2\Bigr)
\]
with respect to $\prod_ud\theta_u$, the product over the edges of the subgraph; this is the normalisation of \cite[(1.4)]{AHPS}. We write $\sigma_u\cdot\sigma_v=\cos(\theta_u-\theta_v)$, $\langle\cdot\rangle_{\beta,x,R}$ for the mean on the ball $\{u:d(x,u)\le R\}$, and $\langle\sigma_u\cdot\sigma_v\rangle_\beta$ for the limit of the two-point function along finite subgraphs that increase to $\mathcal G$. The two-point functions are positive and grow with the subgraph, and so the limit exists \cite[(4.5) and Corollary~A.4]{AHPS}. In their Theorem~1.4 Aizenman, Harel, Peled and Shapiro show that delocalisation of the integer-valued Gaussian field on the dual graph, with $\lambda=1/\beta$, implies slow decay of $\langle\sigma_x\cdot\sigma_y\rangle_\beta$. With the ranges obtained here their theorem gives the following.

\begin{corollary}[Slow decay in the Villain model; Aizenman, Harel, Peled and Shapiro, with the present ranges]\label{cons:cor:villain}
Let $\mathcal G$ be the square lattice or the hexagonal lattice, and let $\beta\ge1/\log2=1.4426\ldots$ Then for every vertex $x$ and every integer $L\ge1$
\begin{equation}\label{cons:eq:villain}
\sum_{y:\,d(x,y)=L}\langle\sigma_x\cdot\sigma_y\rangle_\beta\ \ge\ \sum_{y:\,d(x,y)=L}\langle\sigma_x\cdot\sigma_y\rangle_{\beta,x,L}\ \ge\ 1 .
\end{equation}
Consequently $\langle\sigma_x\cdot\sigma_y\rangle_\beta$ does not decay exponentially in $d(x,y)$, and the susceptibility $\sum_y\langle\sigma_x\cdot\sigma_y\rangle_\beta$ is infinite; in finite volume $\sum_{y:\,d(x,y)\le R}\langle\sigma_x\cdot\sigma_y\rangle_{\beta,x,R}\ge R+1$ for every integer $R\ge1$. On the square lattice there is for every $x$ and $L\ge1$ a vertex $y$ with $d(x,y)=L$ and $\langle\sigma_x\cdot\sigma_y\rangle_\beta\ge1/(4L)$.
\end{corollary}
\begin{proof}
Put $\lambda=1/\beta$, so that $0<\lambda\le\log2$. The dual graph $\mathcal G^*$ is the square lattice or the triangular lattice, respectively. Both lattices and their duals are planar, connected, invariant under a group of translations of rank two, and without accumulation points of vertices, as is assumed in \cite{AHPS}. The integer-valued Gaussian field of \cite[(1.1)]{AHPS} on $\mathcal G^*$ has the weight $\exp(-\frac\lambda2\sum(h(u)-h(v))^2)$ on a box and is $0$ at the boundary vertices of the box; it is the height law of this paper for $V(k)=\lambda k^2/2$ and the set $D_n$ of the other vertices of the box, and each vertex belongs to $D_n$ for all large $n$. It is delocalised in the sense of \cite[Definition~1.1]{AHPS} if for every vertex $x$ of $\mathcal G^*$ the variance of $h(x)$ tends to infinity and $\PP_{D_n}(|h(x)|\le t)\to0$ for every $t<\infty$. The first is the last assertion of Corollary~\ref{cons:cor:gibbs}, case (b) for the square lattice and case (c) for the triangular lattice; the second follows from the first by Lemma~\ref{cons:lem:escape}(b). So \cite[Theorem~1.4]{AHPS} applies. It says that for every $L$ the maximum over $x$ of the sum in the middle of \eqref{cons:eq:villain} is at least $1$. This sum does not depend on $x$, because the automorphisms of $\mathcal G$ act transitively on its vertices (for the hexagonal lattice, translations and a rotation by $\pi$). The first inequality in \eqref{cons:eq:villain} holds because the two-point functions grow with the subgraph.

Summation over $L$ gives the statements on the susceptibility; in finite volume the sum over $d(x,y)=L$ in the ball of radius $R\ge L$ is at least the one in the ball of radius $L$, and $y=x$ contributes $1$. On the square lattice there are $4L$ vertices at distance $L$ from $x$.
\end{proof}

\begin{remark}[What is printed, what is added, and what is not claimed]\label{cons:rem:villain}
The step from heights to spins is entirely that of \cite[Theorem~1.4]{AHPS}, which we use as stated. Its proof is written out there for the square lattice, and the authors state that it applies to doubly-periodic planar graphs \cite[Section~5.2]{AHPS}. What is added is the range of $\beta$. On the square lattice \cite[Theorems~1.2 and~1.4]{AHPS} together give \eqref{cons:eq:villain} for $\beta\ge3/(2\log2)=2.1640\ldots$ On the hexagonal lattice \cite[Theorem~1.2]{AHPS} gives it for large $\beta$ without a number, and the condition of \cite[Theorem~10.1]{AHPS} for the triangular height lattice reads $\beta\ge9/\log2=12.98\ldots$ by our evaluation. Before that, Fr\"ohlich and Spencer proved a lower bound for the two-point function on the square lattice by a power of the distance, for $\beta$ larger than a constant that is not evaluated \cite[Theorem~5.4]{FS81}. To our knowledge no larger explicit range than $\beta\ge3/(2\log2)$ was in print; this rests on a search in which we examined $18$ works, six of them by a word search only, and which is described in the production record in the supplement (see Appendix~\ref{sec:howchecked}). The two lattices are not independent of each other: the hexagonal lattice is the square lattice with a quarter of the edges removed, and by \cite[Corollary~A.4]{AHPS} removing edges lowers the two-point functions. So the divergence of the susceptibility on the hexagonal lattice implies that on the square lattice at the same $\beta$.

The corollary gives a lower bound for sums over spheres. We do not claim a lower bound for every pair $x,y$, a value or a bound for a decay exponent, or that $1/\log2$ is near the transition, which simulations put at $\beta=0.752(5)$ on the square lattice~\cite{JN93}. The XY model with the cosine interaction is treated in Section~\ref{cons:ssec:xy}. Nothing is said about clock models.
\end{remark}

\subsection{The XY model with the cosine interaction}\label{cons:ssec:xy}

The heights dual to the XY model have the Bessel weights of Proposition~\ref{prop:instances}(iii). So the theorem for the triangular lattice, combined with theorems of van Engelenburg and Lis~\cite{vEL23}, gives a statement on this model too, first on the hexagonal lattice and then, by the comparison of the two lattices, on the square lattice.

Let $\mathcal G$ be the square lattice or the hexagonal lattice, with graph distance $d$. On a finite subgraph the XY model at inverse temperature $K>0$ with free boundary conditions is the law of spins $\sigma_u=e^{i\theta_u}$ with density proportional to $\prod_{uv}\exp(K\cos(\theta_u-\theta_v))$ with respect to $\prod_ud\theta_u$, the product over the edges of the subgraph; this is \cite[(1)]{vEL23} with $\beta=K$ and $J=1$. Again $\sigma_u\cdot\sigma_v=\cos(\theta_u-\theta_v)$, $\langle\cdot\rangle_{K,x,R}$ is the mean on the ball $\{u:d(x,u)\le R\}$, and $\langle\sigma_u\cdot\sigma_v\rangle_K$, or $\langle\sigma_u\cdot\sigma_v\rangle_{\mathcal G,K}$, is the limit of the two-point function along finite subgraphs that increase to $\mathcal G$. The two-point functions are non-negative and grow with the subgraph, by the inequalities of Ginibre \cite[Section~2, Model~3]{Gin70}; see \cite[(12) and Lemma~16]{vEL23}. Let $K_0=2.05821539590835\ldots$ be the root of $2(I_1(K)/I_0(K))^2=1$, as in Proposition~\ref{prop:instances}(iii).

\begin{corollary}[Slow decay in the XY model with the cosine interaction; van Engelenburg and Lis, with an explicit range]\label{cons:cor:xy}
Let $K\ge K_0$.
\begin{enumerate}
\item[(a)] Let $\mathcal G$ be the hexagonal or the square lattice. Then for every vertex $x$ and every integer $L\ge1$
\begin{equation}\label{cons:eq:xysphere}
\sum_{y:\,d(x,y)=L}\langle\sigma_x\cdot\sigma_y\rangle_K\ \ge\ \sum_{y:\,d(x,y)=L}\langle\sigma_x\cdot\sigma_y\rangle_{K,x,L}\ \ge\ 1 .
\end{equation}
Consequently $\langle\sigma_x\cdot\sigma_y\rangle_K$ does not decay exponentially in $d(x,y)$, and the susceptibility $\sum_y\langle\sigma_x\cdot\sigma_y\rangle_K$ is infinite.
\item[(b)] On the hexagonal lattice there are no constants $C<\infty$ and $\alpha>1$ such that $\langle\sigma_x\cdot\sigma_y\rangle_K\le C\,d(x,y)^{-\alpha}$ for all $x\ne y$.
\item[(c)] On the square lattice, with the maximum norm $|\cdot|_\infty$,
\[
\langle\sigma_x\cdot\sigma_y\rangle_K\ \ge\ \frac1{8\,|x-y|_\infty}\qquad\text{for all } x\ne y .
\]
In other words, the number $\beta_c$ of \cite[Theorem~1]{vEL23}, below which the two-point function on the square lattice decays exponentially and from which on it has this lower bound, satisfies $\beta_c\le K_0$.
\end{enumerate}
\end{corollary}
\begin{proof}
Let $\mathcal H$ be the hexagonal lattice, the dual graph of $T$; its faces are hexagons, one around each vertex of $T$. Statement numbers of~\cite{vEL23} are those of the published version.

\emph{1. The dual heights in a ball.} For $n\ge1$ let $B_n$ be the ball of radius $n$ about $0$ in $T$, and let $\mathcal H_n$ be the finite graph formed by the sides and corners of the hexagons around the vertices in $B_n$. These hexagons fill a closed disc. Indeed, three hexagons meet at every vertex of $\mathcal H$, so the boundary of their union consists of disjoint simple closed curves; and since $B_n=\{(i,j):|i|,|j|,|i+j|\le n\}$ and its complement are both connected in $T$, there is only one such curve. So the bounded faces of $\mathcal H_n$ are exactly these hexagons. Each edge of $\mathcal H_n$ is crossed by one edge of $T$ with at least one end in $B_n$, and each such edge of $T$ crosses one edge of $\mathcal H_n$. By \cite[(3), (4)]{vEL23} the dual height function $h$ of the XY model on $\mathcal H_n$ is $0$ on the outer face, and its law has the weight $\prod I_{h(u)-h(v)}(K)$, one factor for each edge of $\mathcal H_n$, where $u,v$ are the faces on its two sides. So it is the law with mean $\E_{B_n}$ for the weight $w(k)=I_k(K)/I_0(K)$; the factors $I_0(K)$ cancel. (An edge on the rim gives a factor against the height $0$, and several edges of one hexagon may do so.)

\emph{2. The mean in $B_n$ bounds the mean in every subset.} Let $D\subset B_n$, and let $A$ be the event that $h=0$ on $B_n\setminus D$, which has positive probability. Edges of $T$ that meet $B_n$ but not $D$ have height $0$ at both ends on $A$ and contribute the factor $w(0)=1$. So the law on $D$ is the law on $B_n$ conditioned on $A$. By \cite[Proposition~3]{vEL23}, applied to $\mathcal H_n$, the absolute values $|h|$ are positively associated under the law on $B_n$, for every $K>0$. For $R\ge1$ both $\min(|h(0)|,R)$ and $\mathbf 1_{A^c}$ are non-decreasing in $|h|$. As in the proof of Lemma~\ref{cons:lem:growth}(a) it follows that $\E_D\min(|h(0)|,R)\le\E_{B_n}\min(|h(0)|,R)$, and with $R\to\infty$ that $\E_D|h(0)|\le\E_{B_n}|h(0)|$.

\emph{3. The means are unbounded.} By Proposition~\ref{prop:instances}(iii) and Theorem~\ref{thm:deloc}, $\sup_D\E_D|h(0)|=\infty$, since $K\ge K_0$. Every finite $D$ lies in some $B_n$, so by~2 $\sup_n\E_{B_n}|h(0)|=\infty$.

\emph{4. Sums along a cut.} A \emph{cut} at the face $0$ of $\mathcal H$ is a bi-infinite self-avoiding path $\ell$ in $\mathcal H$ through an edge of this face; the two ends of the edge split its vertices into two infinite sets $\ell_+$ and $\ell_-$. By \cite[Proposition~9]{vEL23}, for every $\varepsilon\in(0,1)$ there is a constant $C$ that depends on $\varepsilon$ and $K$ only, such that
\[
\E_{B_n}|h(0)|\ \le\ C\sum_{a\in\ell_+,\,b\in\ell_-}\langle\sigma_a\cdot\sigma_b\rangle_{\mathcal H,K}^{\,2-\varepsilon}
\]
for every $n$ and every cut $\ell$. By~3 the sum is infinite, for every such $\varepsilon$ and $\ell$.

\emph{5. A straight cut.} Realise $\mathcal H$ as the brick wall: the vertex set is $\Z^2$, and the edges are all horizontal edges of the square lattice and the vertical edges between $(a,b)$ and $(a,b+1)$ with $a+b$ even. Its automorphisms act transitively on the faces, so we may take for the face $0$ one that has the edge between $(0,0)$ and $(1,0)$ on its boundary, and for $\ell$ the line $\Z\times\{0\}$, with $\ell_+=\{(a,0):a\ge1\}$ and $\ell_-=\{(a,0):a\le0\}$. There are $m$ pairs in $\ell_+\times\ell_-$ whose first coordinates differ by $m$, and two vertices of $\ell$ whose first coordinates differ by $m$ have distance $m$, in $\mathcal H$ and in the square lattice. So if $\langle\sigma_x\cdot\sigma_y\rangle_{\mathcal H,K}\le g(m)$ for all $x,y\in\ell$ with $d(x,y)=m\ge1$, then by~4
\begin{equation}\label{cons:eq:xycut}
\sum_{m\ge1}m\,g(m)^{2-\varepsilon}=\infty\qquad\text{for every }\varepsilon\in(0,1).
\end{equation}

\emph{6. Proof of \textup{(b)}, and no exponential decay.} If $g(m)=Cm^{-\alpha}$ with $\alpha>1$, choose $\varepsilon\in(0,1)$ with $\alpha(2-\varepsilon)>2$, which is possible since $\alpha>1$; then the sum in \eqref{cons:eq:xycut} is finite, a contradiction. This proves (b). In particular the two-point function on $\mathcal H$ has no bound $Ce^{-cd(x,y)}$ with $c>0$. Neither has the one on the square lattice: the brick wall is the square lattice with some edges removed, and by \cite[Lemma~16]{vEL23} removing an edge, that is, lowering its coupling constant from $1$ to $0$, does not increase the two-point functions, so that
\[
\langle\sigma_x\cdot\sigma_y\rangle_{\mathcal H,K}\ \le\ \langle\sigma_x\cdot\sigma_y\rangle_{\Z^2,K}\qquad\text{for all } x,y\in\Z^2 ;
\]
if the right side were at most $Ce^{-cd(x,y)}$, then \eqref{cons:eq:xycut} would fail for $g(m)=Ce^{-cm}$.

\emph{7. Proof of \textup{(a)}.} The first inequality in \eqref{cons:eq:xysphere} holds because the two-point functions grow with the subgraph. Let $S$ be the sum in the middle. It does not depend on $x$, because the automorphisms of $\mathcal G$ act transitively on the vertices. Suppose that $S<1$ for some $L$. Every vertex of the ball $\{u:d(x,u)\le L\}$ with a neighbour outside the ball has distance $L$ from $x$. So the inequality of Lieb and Rivasseau, in the form \cite[Lemma~17]{vEL23} for the infinite graph $\mathcal G$ and this ball, gives
\[
\langle\sigma_x\cdot\sigma_y\rangle_K\ \le\ \sum_{u:\,d(x,u)=L}\langle\sigma_x\cdot\sigma_u\rangle_{K,x,L}\,\langle\sigma_u\cdot\sigma_y\rangle_K\ \le\ S\max_{u:\,d(x,u)=L}\langle\sigma_u\cdot\sigma_y\rangle_K\qquad\text{if } d(x,y)>L .
\]
If $S=0$, then the two-point function vanishes at distances above $L$, which contradicts~6. Let $0<S<1$. Since $d(u,y)\ge d(x,y)-L$, we can iterate as long as the distance exceeds $L$, which is possible at least $d(x,y)/L-1$ times, and two-point functions are at most $1$. This gives $\langle\sigma_x\cdot\sigma_y\rangle_K\le S^{d(x,y)/L-1}$ whenever $d(x,y)>L$. That is exponential decay, which again contradicts~6. So $S\ge1$. Summation over $L$ shows that the susceptibility is infinite, and \eqref{cons:eq:xysphere} excludes exponential decay, since a sphere of radius $L$ has at most $4L$ vertices.

\emph{8. Proof of \textup{(c)}.} By \cite[Theorem~1]{vEL23} there is a number $\beta_c\in(0,\infty)$ such that the two-point function on the square lattice decays exponentially for $K<\beta_c$ and satisfies $\langle\sigma_x\cdot\sigma_y\rangle_K\ge1/(8|x-y|)$ for $K\ge\beta_c$ and $x\ne y$. By~6 the first alternative does not hold for our $K$. So $K\ge\beta_c$; in particular $\beta_c\le K_0$. The norm is not named in the statement of that theorem. Its proof \cite[Section~6]{vEL23} gives the bound $1/(8n)$ for all $x,y$ with $|x-y|_\infty=n$, and this is what is stated in (c).
\end{proof}

\begin{remark}[What is printed, what is added, and what is not claimed]\label{cons:rem:xy}
The step from heights to spins and the dichotomy on the square lattice are those of van Engelenburg and Lis~\cite{vEL23}; their Propositions~3 and~9, Lemmas~16 and~17 and Theorem~1 are used as stated. That $\beta_c$ is finite, with a lower bound for the two-point function by a power of the distance, is their theorem and, with a constant and an exponent that are not evaluated, that of Fr\"ohlich and Spencer \cite[Theorem~C]{FS81}. What is added is the number $K_0$. For the square lattice van Engelenburg and Lis print the condition $(I_1(K/2)/I_0(K/2))^2\ge\frac12$ \cite[proof of Theorem~15]{vEL23}; it evaluates to $K\ge2K_0=4.1164\ldots$ (our evaluation), and their argument needs only that it holds for large $K$. With an uneven splitting of the coupling in their construction, the bound $1/(8|x-y|_\infty)$ was shown for $K\ge3.2175354$ at pairs of sites of the same sublattice~\cite[Theorem~3.19(a)]{Q17}. For the hexagonal lattice they state no number; the condition of \cite[Theorem~10.1]{AHPS} for the triangular height lattice, which by \cite[Corollary~10.5]{AHPS} excludes exponential decay there, is $(I_1(K/6)/I_0(K/6))^3\ge\frac12$, with $d=6$ and $r=6$ in the notation there; it evaluates to $K\ge16.77\ldots$ (our evaluation). We have not found, in the works cited or searched, explicit values smaller than $3.2175354$ for the square lattice and than $16.77\ldots$ for the hexagonal lattice from which on slow decay is shown; what was searched, and the limits of the search, are described in the production record in the supplement (see Appendix~\ref{sec:howchecked}). On other lattices $K_0$ is not the first explicit value: for translation-invariant triangulations, such as the triangular lattice, van Engelenburg and Lis print the condition $I_1(K)/I_0(K)\ge\frac12$ \cite[proof of Theorem~15]{vEL23}, which evaluates to $K\ge1.1593\ldots$ (our evaluation). We say nothing on the XY model on these graphs.

On the hexagonal lattice we do not claim a lower bound for every pair $x,y$. We claim no value of a decay exponent and nothing on the position of the transition beyond the inequality in (c). Numerically the transition is near $1.12$ on the square lattice and near $1.76$ on the hexagonal lattice, in the parameter $K$ (twice the values $0.55985(25)$ and $0.880$ in~\cite{CPRV96}). Nothing is said about clock models.
\end{remark}

The same weights can be treated on the square lattice. For Gaussian weights this was done by removing the diagonals of $T$ (Section~\ref{gau:sec}); for Bessel weights the monotonicity that is needed is a theorem of van Engelenburg and Lis.

\begin{proposition}[Bessel weights on the square lattice]\label{cons:prop:besselsquare}
Let every edge $e$ of $\Z^2$ carry a number $K_e\ge K_0$. For finite $D\subset\Z^2$ let $\E_D$ be the mean of the height law that is $0$ off $D$ and has the weight $\prod_{e=xy}I_{h(x)-h(y)}(K_e)/I_0(K_e)$, the product over the edges of $\Z^2$ that meet $D$. Then $\E_{D_n}h(x)^2\to\infty$ for every vertex $x$ and every sequence $(D_n)$ of finite sets such that each vertex belongs to $D_n$ for all large $n$.
\end{proposition}
\begin{proof}
\emph{The monotonicity.} Let $\Gamma$ be a finite connected graph in which every edge $e$ carries the weight $w_{K_e}(k)=I_k(K_e)/I_0(K_e)$, $K_e>0$, and let $h$ be the height function on its vertices with $h=0$ at one vertex $\partial$. By \cite[Theorem~5.2]{vELdual}, which applies to these weights by the first example in \cite[Section~5.1]{vELdual}, the mean of $h(x)^2=(h(x)-h(\partial))^2$ is non-decreasing in every $K_e$. We apply this to $D\cup\{\partial\}$, where all vertices off $D$ are identified with $\partial$; edges with the same ends are kept.

\emph{Two limits.} The numbers $I_k(K)$ are positive by their power series, and $w_K(k)$ is the mean of $\cos(k\theta)$ for the probability on $[-\pi,\pi]$ with density proportional to $e^{K\cos\theta}$. So $0\le w_K(k)\le1=w_K(0)$. This probability concentrates at $\theta=0$ as $K\to\infty$ and tends to the uniform one as $K\to0$, so for fixed $k$ the ratio $w_K(k)$ tends to $1$ as $K\to\infty$ and to $\mathbf 1\{k=0\}$ as $K\to0$. Suppose that the edges of some set $E'$ are given the parameter $K$, and that the graph without $E'$ is still connected. The weights of the remaining edges, multiplied by $h(x)^2$, are summable, as one sees along a spanning tree. So by dominated convergence the mean of $h(x)^2$ converges, as $K\to\infty$, to its value for the graph without $E'$, and, as $K\to0$, to its value for the law conditioned on $h$ being equal at the two ends of every edge in $E'$.

\emph{Conclusion.} Let $x\in D\subset D'$ be finite sets. Start from the law on $D'$ on the square lattice with the parameters $K_e$. Lowering all of them to $K_0$ does not increase the mean of $h(x)^2$. Now join each vertex of $D'\setminus D$ to $\partial$ by an additional edge, and add the diagonals of $T$ that meet $D'$. With the parameter $\infty$ on the additional edges nothing has changed. Lower the parameter of the diagonals from $\infty$ to $K_0$ and that of the edges from $D'\setminus D$ to $\partial$ from $\infty$ to $0$. The mean of $h(x)^2$ does not increase, and at the end it is the one of the law on $D$ on the triangular lattice with the weight $w_{K_0}$. By Proposition~\ref{prop:instances}(iii), Theorem~\ref{thm:deloc} and the Cauchy--Schwarz inequality, this mean is larger than any given number if $D$ is chosen suitably. Take $D'=D_n$ with $n$ large.
\end{proof}

If all $K_e$ are equal to one $K\ge K_0$, a theorem of Lammers \cite[Theorem~8]{Lam22}, by which \cite[Theorem~4]{Lam22} holds for the weights $I_k(K)$ with every $K>0$, gives in addition $\E_{D_n}h(0)^2\ge c\log n$ for the boxes $D_n=[-(n-1),n-1]^2$ and $n\ge8000$, with a universal constant $c>0$, as in Corollary~\ref{cons:cor:log}.

\subsection{Potentials that are not super-Gaussian}\label{cons:ssec:general}

For the two lattices the super-Gaussian property can be dispensed with, if the comparison of the absolute heights is replaced by the arguments of Section~\ref{mea:sec}.

\begin{proposition}[Without the super-Gaussian property]\label{cons:prop:general}
There is no Gibbs measure with finite means that is invariant under a subgroup of $\Z^2$ of rank two
\textup{(i)} on the square lattice with potentials as in Theorem~\ref{thm:square};
\textup{(ii)} on the triangular lattice with a potential that satisfies \eqref{spi:eq:C1} and \eqref{spi:eq:C2}, the value $\infty$ being allowed.
\end{proposition}
\begin{proof}
Both cases are in the setting of Section~\ref{mea:ssec:setting}, with $V_i(1)<\infty$ for all $i$: in case (ii) $w(1)>0$ by \eqref{spi:eq:C1}. We use the notation of that section.

\emph{An ergodic measure.} Let $\mu$ be a measure as in the proposition, invariant under the subgroup $\mathcal L$, which has finite index in $\Z^2$. The average of the images of $\mu$ under one shift from each coset of $\mathcal L$ is a $\Z^2$-invariant Gibbs measure with finite means. By Lemmas~\ref{mea:lem:components} and~\ref{mea:lem:compgibbs} almost every ergodic component of it is shift-invariant, ergodic and Gibbs, with finite means. Let $\nu$ be one of them.

\emph{It has minimal free energy.} We go through Steps~1 and~2 of the proof of Theorem~\ref{cons:thm:dominate} and through \eqref{cons:eq:muD}, with $\nu$ in the place of $\mu$, $O=\{0\}$ and $D_N=B_N$. The super-Gaussian property is not used there. Potentials that are not strictly increasing or take the value $\infty$ require the following changes. Exterior configurations $\psi$ are admissible, as $\nu$-almost all are; then $0<Z_D(\psi)\le\Sigma^{|D|}$ by Lemma~\ref{mea:lem:Z}. Sums over $h$ run over the $h$ with $H_D(h)<\infty$, which carry the law $\gamma_D(\cdot|\psi)$. By Lemma~\ref{mea:lem:V}(b) we have $\sum_ke^{-V_e(k)/2}<\infty$, so that $\E_\psi H_D$ is finite as before, and $|k|\le(V_e(k)+c_1)/c_0$; so on $D$ the bound for $|h(x)|$ becomes $\max_{\partial D}|\psi|+(H_D(h)+c_1|E(D)|)/c_0$, and $\E_\psi|h(x)|$ is finite. Since $V_e$ is non-decreasing on $\{0,1,2,\dots\}$, clamping gives
\[
V_e(h^u(x)-h^u(y))\le\max\bigl(V_e(h(x)-h(y)),V_e(1)\bigr),
\]
so \eqref{cons:eq:clamp} holds with $v_1=\max_eV_e(1)<\infty$, and $H_D(Th)<\infty$ if $H_D(h)<\infty$. In Step~1 the sum over $h$ is therefore at most the sum over the $k$ of finite energy, which is $Z_D(\psi)$, and the differences to which Jensen's inequality is applied are differences of finite numbers. In Step~2 the law $\sigma$ lives on configurations of finite energy, and Lemma~\ref{mea:lem:zero} is stated for the present potentials. The proof of \eqref{cons:eq:muD} uses the Gibbs property, the finite means and the finite energy from Step~1 for its first two relations, and Step~2 for the last. This gives $e(\nu)<\infty$ and
\[
F_{B_N}(\nu)\le\E_\nu H_{D_N}-S(\nu\text{ on }B_N)\le-\log Z_N+o(N^2),
\]
where the first inequality holds because $I(B_N)\subset E(D_N)$ and the potentials are non-negative. By Proposition~\ref{mea:prop:floor}(c) the limit $f(\nu)$ of $N^{-2}F_{B_N}(\nu)$ exists and is at least $\ell$, and by part (a) $-N^{-2}\log Z_N\to\ell$, so that the display gives $f(\nu)\le\ell$. Hence $f(\nu)=\ell$.

\emph{It is extremal and associated.} So $\nu$ is shift-invariant, ergodic and Gibbs, it has finite means and finite energy $e(\nu)$, and $F_{B_N}(\nu)$ is finite for each $N$ and equal to $\ell N^2+o(N^2)$. These are the properties stated in Proposition~\ref{mea:prop:ergodic}. From there on Section~\ref{mea:sec} and the proofs in Appendix~\ref{mea:app} that belong to it use, besides the properties of the graph and of the potentials, the lemmas on entropy and the floor, only these properties of the measure, and neither \eqref{hyp:local} nor the way in which the measure was obtained: invariance, the finite means, the finite energy and the box free energy $\ell N^2+o(N^2)$ for the exchanged system (Lemmas~\ref{mea:lem:rho}--\ref{mea:lem:rhogibbs}); invariance, the finite means and the Gibbs property for the clusters (Lemmas~\ref{mea:lem:tau}--\ref{mea:lem:notinfinite}); the non-coexistence so obtained, invariance, the Gibbs property, ergodicity and the finite means for extremality; and the Gibbs property, convexity of the potentials and extremality for the FKG inequality. So Propositions~\ref{mea:prop:extremal} and~\ref{mea:prop:fkg} hold for $\nu$: it is extremal and satisfies the FKG inequality for all increasing events.

\emph{Conclusion.} In case (ii) $\nu$ is a good measure (Definition~\ref{def:good}), against Proposition~\ref{ncx:prop:nogood}. In case (i) $\nu$ is mixing under shifts, by the first statement of Corollary~\ref{mea:cor:mixing}. So it is a mixing measure in the sense of Definition~\ref{def:mixgood}, as in the proof of Lemma~\ref{sqr:lem:measure}. The proof of Theorem~\ref{thm:square} derives a contradiction from the existence of a mixing measure and the hypotheses of that theorem; the localisation hypothesis serves there only to provide the measure.
\end{proof}

Proposition~\ref{cons:prop:general} has a consequence for finite volumes that does not need positive association. Theorems~\ref{thm:deloc} and~\ref{thm:square} say that the means are unbounded if the finite set may be chosen freely. The next statement is about prescribed sets, for a vertex chosen at random in the set. Call a sequence $(F_n)$ of finite non-empty subsets of $\Z^2$ a \emph{F\o lner sequence} if $|F_n\triangle(F_n+u)|/|F_n|\to0$ for every $u\in\Z^2$. The boxes $B_n=\{0,\dots,n-1\}^2$ are an example.

\begin{proposition}[Averages over boxes]\label{box:prop:average}
Consider \textup{(i)} the square lattice with potentials $V_h$, $V_v$ as in Theorem~\ref{thm:square}, or \textup{(ii)} the triangular lattice with a potential that satisfies \eqref{spi:eq:C1} and \eqref{spi:eq:C2}, the value $\infty$ being allowed. Let $(F_n)$ be a F\o lner sequence and $\E_{F_n}$ the mean of the height law that is $0$ off $F_n$. Hypothesis~\eqref{hyp:afa} is not assumed.
\begin{enumerate}
\item[(a)] $\displaystyle\frac1{|F_n|}\sum_{v\in F_n}\E_{F_n}|h(v)|\ \longrightarrow\ \infty$. In particular $\displaystyle\lim_{N\to\infty}\frac1{N^2}\sum_{v\in B_N}\E_{B_N}|h(v)|=\infty$.
\item[(b)] For every $K$ the set of the $v\in F_n$ with $\E_{F_n}|h(v)|>K$ has at least $\delta|F_n|$ elements for all large $n$, with some $\delta>0$ that may depend on $K$ and on the sequence.
\item[(c)] There are squares $Q_1\subset Q_2\subset\cdots$, translates of boxes $B_N$, with union $\Z^2$ such that $\E_{Q_n}|h(x)|\to\infty$ for every $x\in\Z^2$.
\end{enumerate}
\end{proposition}
\begin{proof}
All means are finite by Lemma~\ref{grd:lem:gradient}(c). Suppose that (a) or (b) fails. Then there are a number $C$, a subsequence, along which we work from now on, and sets $A_n\subset F_n$ with
\begin{equation}\label{box:eq:most}
\varepsilon_n:=\frac{|F_n\setminus A_n|}{|F_n|}\to0,\qquad \sum_{v\in A_n}\E_{F_n}|h(v)|\le C|F_n| .
\end{equation}
If (a) fails, take $A_n=F_n$ and for $C$ a bound of the averages along a subsequence; if (b) fails for $K$, take $A_n=\{v\in F_n:\E_{F_n}|h(v)|\le K\}$ and $C=K$.

\emph{Averaging.} Let $\mu_n$ be the average over $v\in F_n$ of the laws of $\theta_vh$, with $h$ distributed according to the height law on $F_n$. Fix $x\in\Z^2$ and $R\ge1$. The sites $v+x$, $v\in F_n$, are distinct, and those off $F_n$ have height $0$. So by \eqref{box:eq:most}
\begin{equation}\label{box:eq:count}
\E_{\mu_n}\min(|h(x)|,R)=\frac1{|F_n|}\sum_{v\in F_n}\E_{F_n}\min(|h(v+x)|,R)\le\frac1{|F_n|}\sum_{u\in F_n}\E_{F_n}\min(|h(u)|,R)\le C+R\,\varepsilon_n .
\end{equation}
Hence $\mu_n(|h(x)|\ge R)\le C/R+\varepsilon_n$, and the $\mu_n$ are tight on finite windows.

\emph{The limit.} We follow the first proof in Appendix~\ref{mea:app:average}, where the localisation hypothesis serves only to bound the means. As there, along a further subsequence $\mu_n(f)\to\mu(f)$ for a probability measure $\mu$ on $\Z^{\Z^2}$ and every bounded $f$ that depends on finitely many heights. By \eqref{box:eq:count} $\E_\mu\min(|h(x)|,R)\le C$ for every $R$, so $\E_\mu|h(x)|\le C$ for every $x$. For $z\in\Z^2$ the law $\mu_n$ and its image under $\theta_z$ are averages over $F_n$ and over $F_n+z$, and differ in total variation by at most $|F_n\triangle(F_n+z)|/|F_n|\to0$; so $\mu$ is shift-invariant. To see that $\mu$ is carried by the admissible height functions, let $e=xy$ be an edge and $v\in F_n$. The potentials are invariant under shifts, so the shifted edge $e+v$ carries the potential of $e$. If it has one end or both ends in $F_n$, its factor is part of the weight of the height law on $F_n$, and its energy is finite almost surely; otherwise it joins two zeros. So $e$ has infinite energy with $\mu_n$-probability $0$. The indicator of this event depends on the two heights $h(x)$, $h(y)$ only, so the event has $\mu$-probability $0$ too, and there are countably many edges. Finally let $D$ be finite, $W\supset D\cup\partial D$ finite, and $f$ the indicator of $\{h=a\text{ on }W\}$, $a\in\Z^W$. If $D+v\subset F_n$, then $f$ and $\gamma_Df$ have the same mean under the law of $\theta_vh$. The number of the other $v\in F_n$ is at most $\sum_{d\in D}|F_n\setminus(F_n-d)|=o(|F_n|)$. Therefore $\mu_n(f)-\mu_n(\gamma_Df)\to0$, and since $f$ and $\gamma_Df$ are bounded and depend on the heights on $W$ only, $\mu(f)=\mu(\gamma_Df)$. These indicators determine a law.

So $\mu$ is a Gibbs measure with finite means that is invariant under $\Z^2$. By Proposition~\ref{cons:prop:general} there is none. This proves (a) and (b).

(c) By (a) for the boxes, $\max_{v\in B_N}\E_{B_N}|h(v)|\to\infty$ as $N\to\infty$. The height law on $B_N-v$ is the translate by $-v$ of the one on $B_N$. So for every $K$ there is a square $Q$, a translate of a box, with $\E_Q|h(0)|>K$. Let $c$ be the largest of the numbers $c_e$ of Lemma~\ref{grd:lem:gradient}; there are at most two different ones. By part~(c) of that lemma $\E_Q|h(0)|\le c\,d(0,y)$ for every $y\notin Q$, so $Q$ contains every vertex at graph distance at most $K/c$ from $0$. Choose the squares one after the other, $Q_n$ with $\E_{Q_n}|h(0)|>K_n$ and $K_n\ge n$ so large that $Q_n\supset Q_{n-1}$. Their union is $\Z^2$, and Corollary~\ref{grd:cor:every}(a) gives all vertices.
\end{proof}

Parts~(a) and~(b) are about a vertex chosen uniformly in the set, and in~(c) the position of $0$ in the square is not prescribed. We do not know whether $\E_D|h(0)|\to\infty$ along the boxes centred at $0$, or along every sequence that exhausts the lattice, when the absolute values are not positively associated.

\begin{remark}[The fraction in part~(b) does not depend on the sequence]\label{box:rem:uniform}
In the setting of Proposition~\ref{box:prop:average} fix the potentials and $K$. There are $\delta>0$, $\varepsilon>0$ and a finite set $U\subset\Z^2$ such that in every finite non-empty $F$ with $|F\triangle(F+u)|<\varepsilon|F|$ for all $u\in U$ at least $\delta|F|$ vertices $v$ satisfy $\E_F|h(v)|>K$.
Suppose not, and write $\Z^2=\{u_1,u_2,\dots\}$. Then for every $j$ there is a finite non-empty $G_j$ with $|G_j\triangle(G_j+u_i)|<|G_j|/j$ for all $i\le j$, in which fewer than $|G_j|/j$ vertices $v$ satisfy $\E_{G_j}|h(v)|>K$.
The sets $G_j$ form a F\o lner sequence, and the conclusion of part~(b) fails for it.
In particular the number $\delta$ in~(b) can be chosen independently of the sequence; only the index from which the bound holds depends on it.
The argument gives no value of $\delta$, and it does not show that the fraction tends to~$1$.
\end{remark}

\begin{remark}[A weaker form of the localisation hypothesis]\label{box:rem:weaker}
For the boxes there is a second way to the contradiction, which does not pass through Proposition~\ref{cons:prop:general}. In Theorem~\ref{thm:measure} the hypothesis~\eqref{hyp:local} can be replaced by
\[
\liminf_{N\to\infty}\frac1{N^2}\sum_{v\in B_N}\E_{B_N}|h(v)|<\infty .
\]
Let $C$ be larger than this lower limit, and choose the subsequence in Section~\ref{mea:ssec:min} among the $N$ for which the average is at most $C$. Hypothesis~\eqref{hyp:local} is used there twice. For $\E_{\mu_N}|h(x)|\le C$ use \eqref{box:eq:count} with $F_N=A_N=B_N$ and let $R\to\infty$. For the means under $\mu_N'$, the average over $v\in\mathcal V_N\supset B_N$, the same count gives $\E_{\mu'_N}|h(x)|\le|\mathcal V_N|^{-1}\sum_{u\in B_N}\E_{B_N}|h(u)|\le C$. The rest of Section~\ref{mea:sec} is unchanged. So under this weaker hypothesis there is a good measure on the triangular lattice and a mixing measure on the square lattice, and the proofs of Theorems~\ref{thm:deloc} and~\ref{thm:square} exclude them.
\end{remark}

\begin{remark}[With positive association]\label{box:rem:assoc}
If the absolute values are positively associated, much more is true. Let $M_r=\E_{[-r,r]^2}|h(0)|$. In the cases (a)--(c) of Corollary~\ref{cons:cor:gibbs} $M_r\to\infty$, by Lemma~\ref{cons:lem:moments} and the monotonicity in the proof of Lemma~\ref{gau:lem:boxes}, and by the same monotonicity $\E_D|h(v)|\ge M_r$ for every finite $D$ and every $v$ with $v+[-r,r]^2\subset D$.
\end{remark}

\space%
\section{The nearest printed results, and what the proofs rest on}\label{sec:literature}

This section has three parts. The first sets the printed statements that are closest to our theorems beside them. The second compares our ranges with numerical values of the roughening points. The third says what the proofs take from other texts, and which
statement of this paper rests on which source.

\subsection{The nearest printed results}\label{sec:printed}
Table~\ref{tab:nearest} lists them, as we read them at the places named. The ranges are set side by side in Table~\ref{tab:ranges}.

{\small
\setlength{\LTcapwidth}{\textwidth}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.21\textwidth}>{\raggedright\arraybackslash}p{0.31\textwidth}>{\raggedright\arraybackslash}p{0.20\textwidth}>{\raggedright\arraybackslash}p{0.20\textwidth}@{}}
\caption{The printed statements nearest to Theorems~\ref{thm:intro-tri}--\ref{thm:intro-blocks}.}\label{tab:nearest}\\
\toprule
work & what it proves & range & relation to this paper\\
\midrule
\endfirsthead
\toprule
work & what it proves & range & relation to this paper\\
\midrule
\endhead
\bottomrule
\endfoot
\multicolumn{4}{@{}l}{\emph{Explicit ranges}}\\\addlinespace[2pt]
Lammers \cite[Thm.~2.5]{Lam20} & no shift-invariant Gibbs measure for convex even potentials & shift-invariant planar graphs of maximum degree three, $V(\pm1)\le V(0)+\log2$ & source of the scheme and of the constant $\log2$; contains Theorem~\ref{thm:intro-blocks} for edge blocks only, up to the form of the conclusion\\\addlinespace[3pt]
Lammers \cite[Section~4.2]{Lam20} & conjecture: the same on the square lattice; an expectation for the triangular lattice & first slope only: $\log2$ on the square lattice, $\frac12\log2$ on the triangular lattice & we bound all slopes, or all second differences; the conjecture is not settled here; its solid-on-solid case, for measures of finite mean, is in Corollary~\ref{cons:cor:gibbs}(a)\\\addlinespace[3pt]
Lammers, Ott \cite[Thms.~2.5, 2.6]{LO24} & no shift-invariant Gibbs measure; the same at every slope of the surface & maximum degree $m$, slopes of the potential $\le(\log2)/m$; $\le(\log2)/(2m)$ & smaller ranges on the square and the triangular lattice, on more graphs, without positive association\\\addlinespace[3pt]
Lammers, Ott \cite[Thms.~2.7, 2.8]{LO24} & positive association of $|h|$; divergence of the variance in finite volume is equivalent to the absence of shift-invariant Gibbs measures & potentials with non-increasing second difference & Theorem~2.8 is used here (Theorem~\ref{thm:absassoc}); Theorem~2.7 is used in no proof; with it Corollary~\ref{cons:cor:gibbs} holds without the condition on the mean (Remark~\ref{cons:rem:scope})\\\addlinespace[3pt]
Aizenman, Harel, Peled, Shapiro \cite[Thms.~1.2, 1.4, 10.1]{AHPS} & divergence of the variance for the integer-valued Gaussian field & square lattice $\lambda\le\frac23\log2$; an explicit condition for periodic planar graphs, on the triangular lattice $\lambda\le\frac19\log2$ by our evaluation & source of the comparison inequality in Section~\ref{gau:sec}; Theorem~1.4, from heights to spins, is used in Corollary~\ref{cons:cor:villain}\\\addlinespace[3pt]
Glazman, Manolescu \cite[Thm.~1.1]{GM21}; Glazman, Lammers \cite[Thms.~1, 2]{GL23} & logarithmic variance for heights that change by at most one & triangular lattice, $t=1$; $\frac12\le t^2\le1$ & stronger than our case~(v) of Proposition~\ref{prop:instances}, which has no rate\\\addlinespace[3pt]
Glazman, Harel, Zelesko \cite[Thm.~2]{GHZ25} & every face is surrounded by infinitely many loops of the loop $O(n)$ model & hexagonal lattice, $1\le n\le2$, $\frac1{\sqrt2}\le x\le1$ & for $n=2$ the loops are level lines of the heights just named\\\addlinespace[3pt]
Karrila \cite[Thms.~1.1, 6.1]{Kar23} & two-sided logarithmic bounds for random Lipschitz functions & hexagonal lattice (Thm.~1.1) and some others, among them the square-octagon lattice (Thm.~6.1), weights between $1$ and $2$ & lattices of maximum degree three\\\addlinespace[3pt]
Hostetler \cite[Thm.~1.1, Cor.~1.5]{HosG} & logarithmic lower bound for the variance, and no shift-invariant Gibbs measure, for heights that change by at most one & square lattice, $t=1/\phi$ only, $\phi=(1+\sqrt5)/2$ & the author's preprint; one case of Lammers' conjecture, not covered here\\\addlinespace[6pt]
\multicolumn{4}{@{}l}{\emph{Without explicit values}}\\\addlinespace[2pt]
Fr\"ohlich, Spencer \cite{FS81} & logarithmic delocalisation of the solid-on-solid model and the integer-valued Gaussian field, by a multiscale expansion & flat potentials, square lattice & more precise, not explicit; exposition in~\cite{KP17}, which also states a conjecture for general potentials $U(k/M)$; on the proof for the solid-on-solid model see the remark in \cite[footnote~1]{OS25}\\\addlinespace[3pt]
Ott, Schweiger \cite[Thm.~1.1]{OS25} & lower bounds by the Gaussian free field, for every tilt & $e^{-\beta|k|^p}$, $0<p\le2$, small $\beta$, square lattice & includes non-convex potentials\\\addlinespace[3pt]
Garban, Sep\'ulveda \cite[Thm.~1.8]{GS24} & logarithmic lower bound for the variance at the centre of a box, uniformly in a shift of the lattice $\Z$ at each vertex & integer-valued Gaussian field with shifted fibres, square lattice, small $\beta$ & an extension of the theorem of~\cite{FS81}\\\addlinespace[3pt]
Wirth \cite[Thms.~1, 2]{Wir19} & the maximum in a box of side $L$ is at least of order $\log L$, with high probability & integer-valued Gaussian field, square lattice, small $\beta$ & by the method of~\cite{FS81}\\\addlinespace[3pt]
Bauerschmidt, Park, Rodriguez \cite[Thm.~1.1]{BPR1}, \cite[Thm.~1.1]{BPR2} & the scaling limit is a multiple of the Gaussian free field, on the torus and for the gradient field in infinite volume & integer-valued Gaussian field with finite-range interaction on $\Z^2$, high temperature & much more precise; no value of the temperature is given\\\addlinespace[3pt]
van Engelenburg, Lis \cite[Thms.~1, 15]{vEL23} & the two-point function of the XY model does not decay exponentially (on triangulations this is shown through delocalisation of the dual height function); on the square lattice it is at least $1/(8|x-y|)$ from the transition on & periodic planar graphs, low temperature; in the proof explicit conditions: for triangulations $I_1(K)/I_0(K)\ge\frac12$, that is, $K\ge1.1593\ldots$, and for the square lattice $K\ge4.1164\ldots$, both by our evaluation (lowered to $3.2175354$, on the even sublattice, in~\cite[Theorem~3.19(a)]{Q17}) & source of the step from heights to spins in Corollary~\ref{cons:cor:xy}\\\addlinespace[3pt]
van Engelenburg, Lis \cite[Thm.~5.4]{vELdual} & divergence of the variance for the heights dual to spin models & periodic planar graphs, low temperature of the spins & applies to the Bessel weights on the triangular lattice\\\addlinespace[3pt]
Dario, van Engelenburg, Garban \cite[Thms.~1.6, 1.9, 1.12]{DEG26} & logarithmic variance with disorder (Thm.~1.6) and for potentials of annealed Gaussian type & square lattice and shift-invariant graphs, large parameter & preprint; states the monotonicity in edge-dependent coefficients (Thm.~4.4), our Lemma~\ref{gau:lem:compare}\\\addlinespace[3pt]
Lammers \cite[Thm.~4]{Lam22} & if the variance is unbounded, it grows at least logarithmically & square lattice, potentials with non-increasing second difference & preprint; used for the rate in Corollary~\ref{cons:cor:log}\\\addlinespace[3pt]
Marchetti, Klein, Perez \cite{MKP90}; Marchetti \cite{Mar90}; Marchetti, Klein \cite{MK91} & power-law decay in two-dimensional lattice Coulomb gases & explicit bounds on the inverse temperature $\beta$ at low activity: $24\pi$ in the limit in~\cite{MKP90}, a smaller number in~\cite{Mar90}, and every $\beta>8\pi$ in~\cite{MK91} & another parameter region: the integer-valued Gaussian field is not a gas of low activity\\
\end{longtable}}

In two respects these results say more than our four theorems do as stated. Several of them have a rate, and the four theorems have none. And the theorems of Lammers and of Lammers and Ott exclude every shift-invariant Gibbs measure, while the four theorems speak of finite volumes. For super-Gaussian potentials Section~\ref{cons:sec} supplies a statement on Gibbs measures, with a proof given here for those of finite mean (Corollary~\ref{cons:cor:gibbs}) and by \cite[Theorem~2.7]{LO24} as stated for all of them (Remark~\ref{cons:rem:scope}, which says why we do not rest on this route), and, on the square lattice with one potential, a logarithmic lower bound (Corollary~\ref{cons:cor:log}, by \cite[Theorem~4]{Lam22}). For Gaussian fields Corollary~\ref{cons:cor:loginhom} adds edge-dependent coefficients and a part of the range on the triangular lattice. For the Bessel weights on the square lattice a logarithmic bound is noted after Proposition~\ref{cons:prop:besselsquare}. For other potentials we claim no rate.
For those of Theorems~\ref{thm:square} and~\ref{thm:deloc} that are not super-Gaussian Proposition~\ref{cons:prop:general} excludes the shift-invariant Gibbs measures of finite mean on the square and on the triangular lattice.
 What we add, to our knowledge, are the larger ranges, for the lattices named. On the triangular lattice our condition involves the second
differences only, so that the slopes may grow without bound.

\subsection{Comparison with numerical values}\label{sec:numerics}
Table~\ref{tab:numerics} sets the upper ends of our ranges beside published numerical estimates of the roughening points. All of them lie inside the numerically rough region, as they must.

\begin{table}[ht]\centering\small
\caption{Upper ends of the ranges and numerical roughening points. The last column is the quotient of the two. The estimates are converted to the parameters of this paper: in \cite{HP97} the Gaussian weight is $e^{-Kk^2}$, so $\lambda=2K$ with $K=0.6653(2)$; in \cite{Ari97} the variable is $u=e^{-2K}$, with $u=0.3678(10)$ and $u=0.442(14)$ on the triangular
lattice.}\label{tab:numerics}
\begin{tabular}{@{}llllll@{}}
\toprule
model & lattice & parameter & this paper & numerical value & quotient\\
\midrule
solid-on-solid & square & $b$ & $0.6931\ldots$ & $0.80608(2)$ \cite{HP97}, $0.8061(3)$ \cite{HMP94} & $0.86$\\
Gaussian & square & $\lambda$ & $0.6931\ldots$ & $1.3306(4)$ \cite{HP97} & $0.52$\\
solid-on-solid & triangular & $b$ & $0.3465\ldots$ & $0.5001(14)$ \cite{Ari97} & $0.69$\\
Gaussian & triangular & $\lambda$ & $0.6931\ldots$ & $0.816(32)$ \cite{Ari97} & $0.85$\\
\bottomrule
\end{tabular}
\end{table}

For the Bessel weights the comparison goes the other way round, since a large parameter makes the potential flat: our range begins at $K=2.0582154$, and series for the XY model on the hexagonal lattice put its transition near $1.76$ in the same parameter~\cite{CPRV96} (twice the value $0.880$ in the normalisation used there). On the square lattice the same bound $2.0582154$ for the spins (Corollary~\ref{cons:cor:xy}) stands beside $1.1197(5)$, twice the value $0.55985(25)$ that is quoted in~\cite{CPRV96}.

\subsection{What the proofs take from other texts}\label{sec:inputs}
The proofs use the following printed theorems as stated.
\begin{itemize}
\item \emph{Duminil-Copin, Raoufi and Tassion} \cite[Theorem~1.5]{DRT17}, quoted as Theorem~\ref{ncx:thm:DRT}: non-coexistence for a translation-invariant bond configuration with positive association and its dual. It is used on the triangular lattice (Proposition~\ref{prop:noncoex} and Lemma~\ref{ncx:lem:levnoncoex}) and, for the graphs with small blocks and the square lattice, in Proposition~\ref{prop:nopair}.
For the last use Appendix~\ref{pla:app:self} has a second proof, through a version for subsets of $\Z^2$ (Theorem~\ref{pla:thm:nopair}), following their proof, so that Theorems~\ref{thm:blocks} and~\ref{thm:square} can also be read without the printed theorem. Klausen and Kravitz~\cite{KK26} prove a half-plane non-coexistence theorem for bond percolation on the square lattice without positive association: for a translation-invariant ergodic measure with almost surely finitely many infinite clusters, the primal and the dual configuration cannot both percolate in the upper half-plane. It is not used here.
\item \emph{Ahlswede and Daykin} \cite[Theorem~1 and Corollary]{AD78}, the four functions theorem: in the exploration (Lemma~\ref{spi:lem:mean}), in the reflection step for level sets (Lemma~\ref{ncx:lem:AD}) and for the FKG inequality in finite volume (Proposition~\ref{mea:prop:fkg}).
\item \emph{Halikias, Klartag and Slomka} \cite[Theorems~1.1 and~1.2]{HKS}, two inequalities for sums over $\Z^n$: in the construction of the measure (Lemma~\ref{mea:lem:zero}, Proposition~\ref{mea:prop:fkg}); the second also for the bound on gradients in Lemma~\ref{grd:lem:gradient}, for the log-concavity in Lemma~\ref{cons:lem:moments}, and through Lemma~\ref{mea:lem:zero} in Theorem~\ref{cons:thm:dominate}.
\item \emph{Burton and Keane} \cite[final lemma]{BK89}, a combinatorial lemma on partitions (Lemma~\ref{ncx:lem:BK}).
\item \emph{Aizenman, Harel, Peled and Shapiro} \cite[Proposition~2.2]{AHPS}, which they derive from \emph{Regev and Stephens-Davidowitz} \cite[Theorem~2.1]{RSD17}: monotonicity of integer-valued Gaussian laws in the quadratic form. It is used in Section~\ref{gau:ssec:merge} and, for Corollary~\ref{cons:cor:loginhom}, in Section~\ref{cons:ssec:log}.
\item \emph{Aizenman, Harel, Peled and Shapiro} \cite[Theorem~1.4]{AHPS}: delocalisation of the integer-valued Gaussian field implies slow decay in the Villain model on the dual graph. It is used once, for Corollary~\ref{cons:cor:villain}, with \cite[(4.5) and Corollary~A.4]{AHPS}.
\item \emph{Van Engelenburg and Lis} \cite{vEL23}: the duality of the XY model and heights with Bessel weights, positive association of the absolute heights (Proposition~3), the bound of the mean height by a sum of spin correlations along a cut (Proposition~9), two consequences of the inequalities of Ginibre and of Lieb and Rivasseau (Lemmas~16 and~17), and the dichotomy on the square lattice (Theorem~1), whose proof uses the monotonicity inequalities of Messager and Miracle-Sole~\cite{MMS77} along the axes and along the diagonals. For plane rotators Corollary~2 there states the case of a reflection in the plane $x^1=-\frac12$, which gives the monotonicity along the axes; the diagonal case is written there for the Ising model (Theorem~1 and Corollary~1). They are used once, for Corollary~\ref{cons:cor:xy}. That the two-point functions are non-negative and grow with the graph is due to \emph{Ginibre} \cite[Section~2, Model~3]{Gin70}.
\item \emph{Van Engelenburg and Lis} \cite[Theorem~5.2]{vELdual}: for a class of weights that contains the Bessel weights the variance of a height difference is monotone in the parameter of each edge. It is used for Proposition~\ref{cons:prop:besselsquare}; the sentence after that proposition uses \cite[Theorem~8]{Lam22}.
\item \emph{Lammers} \cite[Theorem~4]{Lam22}, a preprint: a delocalised super-Gaussian potential on the square lattice has at least logarithmic variance. It is used for Corollary~\ref{cons:cor:log}, and through it for Corollary~\ref{cons:cor:loginhom}.
\item Textbook theorems from~\cite{Dur19}: the extension theorem of Kolmogorov, the $\pi$--$\lambda$ theorem, the convergence of Markov chains, and the existence of regular conditional laws (Appendix~\ref{mea:app:tools}).
\end{itemize}
The theorem of Lammers and Ott~\cite[Theorem~2.8]{LO24} is used as well, but its proof is reproduced here (Appendix~\ref{abs:app:absolute}). Likewise the second inequality of Lemma~\ref{cons:lem:escape}(a) is a printed result, the case of even laws of a theorem of Bobkov, Marsiglietti and Melbourne~\cite[Theorem~1.1, (1.5)]{BMM22}, and is proved again here. Theorem~2.7 of Lammers and Ott~\cite{LO24}, by which for super-Gaussian potentials the absence of shift-invariant Gibbs measures is equivalent to the divergence of the variance in finite volume, is used in no proof; it enters only where we say that with this theorem as stated the condition on the mean in Corollary~\ref{cons:cor:gibbs} can be omitted (Remark~\ref{cons:rem:scope}). Sheffield's cluster swapping~\cite{She05} is used too, and it is written out in Section~\ref{mea:sec}. Van Engelenburg, Heeney and Lis~\cite{vEHL26} extend cluster swapping to general classical spin models and use the representation to characterise planar Ising models by Pfaffian relations and to prove sharpness for a class of spin models. The scheme of the proofs is that of Lammers~\cite{Lam20}, and no theorem of that paper is used.

{\small
\setlength{\LTcapwidth}{\textwidth}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.34\textwidth}>{\raggedright\arraybackslash}p{0.32\textwidth}@{}}
\caption{What each main statement rests on. The second column names statements of this paper, the third the printed theorems that are used as stated. ``None'' means that the statement is proved here from the statements in the second column alone. Where \cite[Thm.~1.5]{DRT17} enters through Prop.~\ref{prop:nopair}, the second proof in Appendix~\ref{pla:app:self} can take its place.}\label{tab:deps}\\
\toprule
statement & rests on & taken from other texts\\
\midrule
\endfirsthead
\toprule
statement & rests on & taken from other texts\\
\midrule
\endhead
\bottomrule
\endfoot
\multicolumn{3}{@{}l}{\emph{The measure, and height differences}}\\\addlinespace[2pt]
Lemma~\ref{grd:lem:gradient} (gradients), Cor.~\ref{grd:cor:every} (one vertex and every vertex) & the proof of Lemma~\ref{mea:lem:zero}, Lemma~\ref{mea:lem:V}(b) & \cite[Thm.~1.2]{HKS}\\\addlinespace[3pt]
Prop.~\ref{mea:prop:ergodic} (an ergodic minimiser) & Lemmas~\ref{mea:lem:zero}, \ref{mea:lem:components}--\ref{mea:lem:entropycomp}, Prop.~\ref{mea:prop:floor}, \ref{mea:prop:average} & \cite[Thm.~1.2]{HKS}, in Lemma~\ref{mea:lem:zero}\\\addlinespace[3pt]
Prop.~\ref{mea:prop:coex} (non-coexistence of the two regions) & Lemmas~\ref{mea:lem:tau}, \ref{mea:lem:notfinite}, \ref{mea:lem:notinfinite} & none\\\addlinespace[3pt]
Prop.~\ref{mea:prop:extremal} (extremality) & Lemmas~\ref{mea:lem:offset}, \ref{mea:lem:means}, Prop.~\ref{mea:prop:coex} & none\\\addlinespace[3pt]
Prop.~\ref{mea:prop:fkg} (FKG inequality) & Lemmas~\ref{mea:lem:V}, \ref{mea:lem:tailcomp}, Prop.~\ref{mea:prop:extremal} & \cite{AD78}, in the form \cite[Thm.~1.1]{HKS}\\\addlinespace[3pt]
Theorem~\ref{thm:measure} (a good measure), Cor.~\ref{mea:cor:mixing} (mixing) & Prop.~\ref{mea:prop:ergodic}, \ref{mea:prop:extremal}, \ref{mea:prop:fkg} & as above\\\addlinespace[6pt]
\multicolumn{3}{@{}l}{\emph{The triangular lattice}}\\\addlinespace[2pt]
Prop.~\ref{prop:halfmean} (mean without percolation of one sign) & Lemmas~\ref{spi:lem:key}, \ref{spi:lem:triangle}, \ref{spi:lem:hidden}, \ref{spi:lem:mean}, \ref{lem:images} & \cite[Thm.~1, Cor.]{AD78}\\\addlinespace[3pt]
Prop.~\ref{ncx:prop:unique} (uniqueness) & Lemmas~\ref{ncx:lem:surgery}--\ref{ncx:lem:trif}, \ref{lem:images}, \ref{lem:aux3} & \cite[final lemma]{BK89}\\\addlinespace[3pt]
Prop.~\ref{prop:noncoex} (non-coexistence) & Prop.~\ref{ncx:prop:unique}, Lemmas~\ref{ncx:lem:dual}, \ref{lem:aux2}, \ref{lem:aux3} & \cite[Thm.~1.5]{DRT17}\\\addlinespace[3pt]
Prop.~\ref{ncx:prop:window} (windows around the integers) & Prop.~\ref{prop:halfmean}, \ref{prop:noncoex}, Lemmas~\ref{lem:images}, \ref{lem:aux3} & as above\\\addlinespace[3pt]
Prop.~\ref{prop:meaninterval} (windows between the integers) & Lemmas~\ref{ncx:lem:levunique}, \ref{ncx:lem:levnoncoex}, \ref{ncx:lem:mean1}, and through them \ref{ncx:lem:surgery}, \ref{ncx:lem:trif}, \ref{ncx:lem:dual}; Lemma~\ref{lem:images} & \cite[Thm.~1.5]{DRT17}, \cite[Cor.]{AD78}, \cite[final lemma]{BK89}\\\addlinespace[3pt]
Prop.~\ref{ncx:prop:nogood} (no good measure) & Prop.~\ref{ncx:prop:window}, \ref{prop:meaninterval} & as above\\\addlinespace[3pt]
Theorem~\ref{thm:deloc}, Cor.~\ref{cor:seconddiff} (Theorem~\ref{thm:intro-tri}) & Theorem~\ref{thm:measure}, Prop.~\ref{ncx:prop:nogood} & all of the above\\\addlinespace[6pt]
\multicolumn{3}{@{}l}{\emph{Small blocks and the square lattice}}\\\addlinespace[2pt]
Theorem~\ref{thm:absassoc} (association of $|h|$) & Lemmas~\ref{abs:lem:norm}, \ref{abs:lem:pairs}, \ref{abs:lem:twosites}, \ref{abs:lem:gks} & \cite[Thm.~2.8]{LO24}, with proof; \cite[Thm.~5.6.6]{Dur19}\\\addlinespace[3pt]
Prop.~\ref{prop:mixgood} (a mixing measure under positive association) & Prop.~\ref{abs:prop:limit}--\ref{abs:prop:onecluster}, \ref{abs:prop:prime}, \ref{abs:prop:split}, Lemmas~\ref{abs:lem:zero}, \ref{abs:lem:plusgibbs}, \ref{abs:lem:plusassoc} & \cite[Thms.~2.1.6, 5.6.6, A.3.1]{Dur19}\\\addlinespace[3pt]
Prop.~\ref{prop:onecluster} (one infinite cluster) & Prop.~\ref{pla:prop:unique}, Lemmas~\ref{pla:lem:joint}, \ref{pla:lem:modify}, \ref{blk:lem:monotone}, \ref{blk:lem:positive}, \ref{blk:lem:clusters} & none (compare \cite[Thm.~2]{BK89})\\\addlinespace[3pt]
Prop.~\ref{prop:nopair} (non-coexistence) & Lemmas~\ref{pla:lem:triang}, \ref{pla:lem:dual}, \ref{pla:lem:fkg}(b), \ref{blk:lem:graph} & \cite[Thm.~1.5]{DRT17}\\\addlinespace[3pt]
The same, second proof (Appendix~\ref{pla:app:self}) & Theorem~\ref{pla:thm:nopair}, Lemmas~\ref{pla:lem:separation}--\ref{pla:lem:cells}, \ref{pla:lem:fkg}(b), \ref{blk:lem:graph}(b) & none (proof after \cite[Thm.~1.5]{DRT17})\\\addlinespace[3pt]
Prop.~\ref{prop:bothkinds} (both signs percolate) & Lemmas~\ref{cen:lem:fair}--\ref{cen:lem:centre}, \ref{pla:lem:joint}, \ref{blk:lem:reflect}, \ref{blk:lem:clusters}, Prop.~\ref{prop:onecluster}, \ref{prop:nopair} & \cite[Thm.~1.5]{DRT17}, in Prop.~\ref{prop:nopair}\\\addlinespace[3pt]
Theorem~\ref{thm:blocks} (Theorem~\ref{thm:intro-blocks}) & Prop.~\ref{prop:mixgood}, \ref{prop:bothkinds}, \ref{prop:onecluster}, \ref{prop:nopair}, Lemmas~\ref{blk:lem:exclusion}, \ref{blk:lem:clusters}, \ref{cen:lem:coupling}, \ref{cen:lem:free}; Cor.~\ref{grd:cor:every}; Theorem~\ref{thm:absassoc} for the last sentence & those of Prop.~\ref{prop:mixgood}; \cite[Thm.~1.5]{DRT17}, in Prop.~\ref{prop:nopair}; \cite[Thm.~1.2]{HKS}, in Lemma~\ref{grd:lem:gradient}\\\addlinespace[3pt]
Cor.~\ref{grd:cor:blocks} (every sequence of sets) & Theorem~\ref{thm:blocks} & those of Theorem~\ref{thm:blocks}\\\addlinespace[3pt]
Theorem~\ref{thm:square} (Theorem~\ref{thm:intro-square}) & Cor.~\ref{mea:cor:mixing}, through Lemma~\ref{sqr:lem:measure}; Prop.~\ref{prop:bothkinds}, \ref{prop:onecluster}, \ref{prop:nopair}, Lemmas~\ref{pla:lem:joint}, \ref{blk:lem:clusters}, \ref{sqr:lem:shift}--\ref{sqr:lem:free} & those of Theorem~\ref{thm:measure}; \cite[Thm.~1.5]{DRT17}, in Prop.~\ref{prop:nopair}\\\addlinespace[6pt]
\multicolumn{3}{@{}l}{\emph{The Gaussian field on the square lattice}}\\\addlinespace[2pt]
Theorem~\ref{thm:gauss} (Theorem~\ref{thm:intro-gauss}) & Cor.~\ref{cor:seconddiff}, Theorem~\ref{thm:absassoc}, Lemmas~\ref{gau:lem:boxes}, \ref{gau:lem:compare} & \cite[Prop.~2.2]{AHPS}, from \cite[Thm.~2.1]{RSD17}; those of Cor.~\ref{cor:seconddiff}\\\addlinespace[3pt]
Cor.~\ref{gau:cor:inhom} (coefficients that vary) & as for Theorem~\ref{thm:gauss}, and Lemma~\ref{gau:lem:local} & as for Theorem~\ref{thm:gauss}\\\addlinespace[6pt]
\multicolumn{3}{@{}l}{\emph{Consequences: Gibbs measures, rates, and spin models}}\\\addlinespace[2pt]
Lemma~\ref{cons:lem:growth} (the second moment grows with the set) & Theorem~\ref{thm:absassoc} & those of Theorem~\ref{thm:absassoc}\\\addlinespace[3pt]
Theorem~\ref{cons:thm:dominate} (an invariant Gibbs measure bounds the finite volumes) & Theorem~\ref{thm:absassoc}, Lemmas~\ref{mea:lem:zero}, \ref{mea:lem:shannon}, \ref{blk:lem:gibbs}, \ref{abs:lem:norm}, \ref{abs:lem:pairs} & \cite[Thm.~1.2]{HKS}, in Lemma~\ref{mea:lem:zero}; those of Theorem~\ref{thm:absassoc}\\\addlinespace[3pt]
Lemma~\ref{cons:lem:moments} (first and second moments) & the proof of Lemma~\ref{mea:lem:zero} & \cite[Thm.~1.2]{HKS}\\\addlinespace[3pt]
Cor.~\ref{cons:cor:gibbs} (no shift-invariant Gibbs measure of finite mean) & Theorems~\ref{thm:square}, \ref{thm:gauss}, \ref{thm:blocks}, \ref{cons:thm:dominate}, Cor.~\ref{cor:seconddiff}, Lemmas~\ref{cons:lem:growth}(b), \ref{cons:lem:moments} & those of the statements in the second column\\\addlinespace[3pt]
Cor.~\ref{cons:cor:kagome} (kagome lattice) & Theorem~\ref{thm:blocks}, Lemma~\ref{cons:lem:growth}(b), Cor.~\ref{cons:cor:gibbs}(d) & those of Cor.~\ref{cons:cor:gibbs}\\\addlinespace[3pt]
Cor.~\ref{cons:cor:log} (logarithmic lower bound) & the last assertion of Cor.~\ref{cons:cor:gibbs} in cases (a), (b), Lemma~\ref{cons:lem:growth}(a) & \cite[Thm.~4]{Lam22}; those of Theorems~\ref{thm:square}, \ref{thm:gauss}\\\addlinespace[3pt]
Cor.~\ref{cons:cor:loginhom} (Gaussian fields with varying coefficients; the triangular lattice) & Cor.~\ref{cons:cor:log}(b), Lemma~\ref{gau:lem:local} & \cite[Prop.~2.2]{AHPS}; those of Cor.~\ref{cons:cor:log}\\\addlinespace[3pt]
Prop.~\ref{cons:prop:upper} (upper bound for Gaussian fields) & none & none (compare \cite[(2.1), (2.2)]{AHPS})\\\addlinespace[3pt]
Lemma~\ref{cons:lem:escape} (escape from bounded intervals) & the log-concavity in the proof of Lemma~\ref{cons:lem:moments}; part~(a) proves again the case of even laws of \cite[Thm.~1.1, (1.5)]{BMM22} & \cite[Thm.~1.2]{HKS}\\\addlinespace[3pt]
Cor.~\ref{cons:cor:villain} (Villain model) & the last assertion of Cor.~\ref{cons:cor:gibbs} in cases (b), (c), Lemma~\ref{cons:lem:escape} & \cite[Thm.~1.4, (4.5), Cor.~A.4]{AHPS}; those of Cor.~\ref{cons:cor:gibbs}\\\addlinespace[3pt]
Cor.~\ref{cons:cor:xy} (XY model with the cosine interaction) & Theorem~\ref{thm:deloc}, Prop.~\ref{prop:instances}(iii), the proof of Lemma~\ref{cons:lem:growth}(a) & \cite[Props.~3, 9, Lemmas~16, 17, Thm.~1]{vEL23}, the last with \cite{MMS77}; \cite[Section~2, Model~3]{Gin70}; those of Theorem~\ref{thm:deloc}\\\addlinespace[3pt]
Prop.~\ref{cons:prop:besselsquare} (Bessel weights on the square lattice) & Theorem~\ref{thm:deloc}, Prop.~\ref{prop:instances}(iii) & \cite[Thm.~5.2]{vELdual}; those of Theorem~\ref{thm:deloc}; for the logarithmic bound noted after it, \cite[Thms.~4, 8]{Lam22}\\\addlinespace[3pt]
Prop.~\ref{cons:prop:general} (without the super-Gaussian property) & Steps~1,~2 and \eqref{cons:eq:muD} of the proof of Theorem~\ref{cons:thm:dominate}; Lemmas~\ref{mea:lem:components}, \ref{mea:lem:compgibbs}, \ref{mea:lem:V}, \ref{mea:lem:Z}, \ref{mea:lem:zero}, \ref{mea:lem:shannon}; Prop.~\ref{mea:prop:floor}, \ref{mea:prop:extremal}, \ref{mea:prop:fkg}, \ref{ncx:prop:nogood}, Cor.~\ref{mea:cor:mixing}, the proof of Theorem~\ref{thm:square} & those of Theorems~\ref{thm:measure}, \ref{thm:deloc}, \ref{thm:square}\\\addlinespace[3pt]
Prop.~\ref{box:prop:average} (averages over boxes) & Prop.~\ref{cons:prop:general}, the first proof in Appendix~\ref{mea:app:average}, Lemma~\ref{grd:lem:gradient}, Cor.~\ref{grd:cor:every} & those of Prop.~\ref{cons:prop:general}\\
\end{longtable}}
\space%
\section{Summary and open problems}\label{sec:conclusion}

We have shown that integer-valued height functions with an even convex potential are delocalised on the triangular lattice when $V(1)>V(0)$ and no second difference of the potential exceeds $\log2$, and on the square lattice when every slope $V(k+1)-V(k)$, $k\ge0$, is positive and at most $\log2$, or, more generally, when the positive slopes of the potentials on horizontal and vertical edges satisfy the condition~\eqref{int:eq:S}.
For the integer-valued Gaussian field on the square lattice the variance at the centre of a box diverges for $0<\lambda\le\log2$, also if $\lambda$ varies from edge to edge in this range, and in one direction it may even exceed $\log2$ if it is smaller in the other (Corollary~\ref{gau:cor:inhom}); by a theorem of Aizenman, Harel, Peled and Shapiro this gives slow decay of correlations in the Villain model for $\beta\ge1/\log2$. For the XY model with the cosine interaction theorems of van Engelenburg and Lis~\cite{vEL23} and the result for the triangular lattice give slow decay of correlations on the hexagonal and on the square lattice for $K\ge2.0582154$. For periodic planar graphs whose edges fall into triangles and single edges, at most three at a vertex, there is a corresponding statement, with the bound $\log2$ on the second differences on triangles and on $V(1)$ on single edges, under the hypothesis that the absolute values of the heights are positively associated.
In each case the constant $\log2$ is the price of one fair coin, and it is the end of the argument; except for heights that change by at most one, we do not expect the behaviour of the surface to change there.

The following questions are left open.
\begin{itemize}
\item \emph{A rate.} The expected growth of the variance is logarithmic in the size of the domain. Lammers' dichotomy~\cite[Theorem~4]{Lam22} gives such a lower bound on the square lattice for potentials with non-increasing second difference, the same on all edges, as soon as the variance is known to be unbounded. With Theorems~\ref{thm:intro-square} and~\ref{thm:intro-gauss} this is Corollary~\ref{cons:cor:log}, which contains the solid-on-solid model and the Gaussian field up to $\log2$. For Gaussian fields the coefficients may vary from edge to edge (Corollary~\ref{cons:cor:loginhom}), and for the Bessel weights on the square lattice such a bound is noted after Proposition~\ref{cons:prop:besselsquare}. Open are the other potentials outside this class, different potentials on horizontal and vertical edges that are not quadratic, and the triangular lattice, where a rate is known for changes by at most one~\cite{GM21,GL23} and, by the same corollary, for the Gaussian field with $\lambda\le\frac13\log2$, but not for $\frac13\log2<\lambda\le\log2$.
\item \emph{The first slope only.} Lammers' conjecture for the square lattice~\cite[Section~4.2]{Lam20} asks for $V(1)\le V(0)+\log2$ and nothing else. Its solid-on-solid case, for Gibbs measures of finite mean, is contained in Corollary~\ref{cons:cor:gibbs}(a), and without the condition on the mean if \cite[Theorem~2.7]{LO24} is used as stated (Remark~\ref{cons:rem:scope}); in general it is not settled here. In our proof two edges with different heights at their ends are compared, and this is where the later slopes enter.
\item \emph{Arbitrary domains.} Do the means diverge along every sequence of finite sets that exhausts the lattice? For potentials for which the absolute values are positively associated this follows from an argument as in Lemma~\ref{gau:lem:boxes}. In general we do not know it. Proposition~\ref{box:prop:average} gives divergence for the average over the sites of a box, and along some sequence of squares that exhausts the lattice. Open is, for instance, the centre of the box $[-n,n]^2$, and whether the fraction of the sites $v$ of $B_N$ with $\E_{B_N}|h(v)|>K$ tends to one for every $K$.
\item \emph{Gibbs measures.} For super-Gaussian potentials Corollary~\ref{cons:cor:gibbs} excludes the shift-invariant Gibbs measures of finite mean.
Proposition~\ref{cons:prop:general} does so for the other potentials on the square and the triangular lattice that are treated here.
Can a shift-invariant Gibbs measure have an infinite mean? By \cite[Theorem~2.7]{LO24}, as stated, not for super-Gaussian potentials in the ranges of Corollary~\ref{cons:cor:gibbs} (Remark~\ref{cons:rem:scope}, where we say why we do not rest on it); a proof that does not pass through extremality would be of interest.
\item \emph{Positive association in Theorem~\ref{thm:intro-blocks}.} On the triangular lattice the construction of Section~\ref{mea:sec} makes this hypothesis superfluous, and on the square lattice it gives Theorem~\ref{thm:intro-square} without it. That construction is written for graphs on which the translations have a single orbit of vertices. An extension to several orbits might remove the hypothesis from Theorem~\ref{thm:intro-blocks}.
\item \emph{Up to the transition.} At the values of Table~\ref{tab:numerics} there is a gap between the end of our ranges and the numerical roughening points. It is smallest for the solid-on-solid model on the square lattice and for the Gaussian field on the triangular lattice, which the uncertainty of the numerical values does not separate, and largest for the Gaussian field on the square lattice. An argument that uses more than one coin per block, or larger blocks, might reduce it. The other side, explicit parameters at which the surface is localised, was
not considered here.
\end{itemize}
\space%
\section*{Acknowledgements}
\addcontentsline{toc}{section}{Acknowledgements}
\paragraph{Use of AI systems.} The proof presented in this paper, its verification and the text were produced by AI systems (Anthropic Claude models:
Claude Fable 5.2 as the directing agent, with Claude Opus, Sonnet and Haiku sub-agents) under the direction of the author, who set the goal, the strategy and the scope of the work and takes
responsibility for it. The refereeing was done by AI systems, not by human referees; a part of it was done by models of another family (OpenAI's \texttt{gpt-6.2-sol} and \texttt{gpt-6.3-astra}). The author has not
independently verified every step of the proof. Appendix~\ref{sec:howchecked} describes in brief how the work was produced and checked; the production record in the supplement has the details and the list of what was not done.

\paragraph{Support.} The author was supported by the U.S. Department of Energy, Office of Science, under the Funding Opportunity Announcement
Scientific Discovery through Advanced Computing: High Energy Physics, LAB 22-2580, and by the National Science Foundation under
Grant No.~2139536 (Characteristic Science Applications for the Leadership Class Computing Facility).
Any opinions, findings and conclusions or recommendations expressed in this material are those of the author(s) and do not
necessarily reflect the views of the National Science Foundation.
The computations for this work were carried out on the Big
Red~200 supercomputer at Indiana University. This research was supported in part by Lilly Endowment, Inc., through its support
for the Indiana University Pervasive Technology Institute.
Access to the OpenAI Codex tool used for the readings by \texttt{gpt-6.2-sol} named in Appendix~\ref{sec:howchecked} was provided by
Indiana University through its ChatGPT Edu licence.
The usage credits for the Anthropic Claude models that served as the main agents of this work were supplied by the author.
\space%

\space%
\appendix
\section{How this work was produced and checked}\label{sec:howchecked}

\paragraph{Use of AI systems.} The work was initiated and directed by the author, who set its goal and decided its strategy and scope. The proofs, the structured proofs and their verification were produced by AI
systems (Anthropic Claude models: Claude Fable 5.2 as the directing agent, with Claude Opus, Sonnet and Haiku sub-agents) under that direction. The paper was drafted by them and revised at the author's direction. The author has not
independently verified every step of the proof. The author takes responsibility for this work and for its presentation.

The kinds of checks were step-by-step readings by fresh AI agents, copies with planted errors, readings of parts by a model of another family (OpenAI's \texttt{gpt-6.2-sol}), exact numerical tests, comparison of citations with the sources, and literature searches. Two referee reports by a further AI model (OpenAI's \texttt{gpt-6.3-astra}) led to additions. The additions were read by blind AI readers on copies with planted errors, which were found, and most of the new proofs also by \texttt{gpt-6.2-sol}. The corrections that followed these readings were read once more by a blind AI reader. ``Refereed'' and ``reader'' always mean AI systems, not peer review by a journal.

Some passages had no second reader. Quoted results are used as stated; of their proofs only that of~\cite[Theorem~2.8]{LO24} was checked again in full, and two printed results are proved again here (Lemma~\ref{cons:lem:escape}, Appendix~\ref{pla:app:self}). The searches have limits, and one book~\cite{Geo11} could not be obtained.

All details and the complete list of what was not done are in the production record in the supplement, doi:10.5281/zenodo.25759940, beside structured proofs of an earlier version. The proof of record is the paper.
\space%
\section{Proofs for the spins, and three lemmas on good measures}\label{spi:app:spins}

This appendix contains the proof of the inequality for triangle factors, Lemma~\ref{spi:lem:triangle}, and three general lemmas on good
measures. The lemmas say that good measures can be shifted and reflected vertically, and that the two properties needed for
percolation arguments, the FKG inequality and ergodicity, pass from the heights to the heights together with the independent coins. The
proofs are routine in idea; the points that need care are the case of two hidden vertices in the first proof, and the
events depending on infinitely many heights and coins in the last two.

\subsection{Triangle factors prefer their reflection upwards}

The property to be shown is \eqref{spi:eq:R}: $G(u\vee v)\,G(1-(u\wedge v))\ge G(u)\,G(1-v)$. In case (i) of Lemma~\ref{spi:lem:triangle} we verify it for
each edge of the triangle separately. In the other two cases the function vanishes outside a set of two or four points, and we reduce the claim to raising
one coordinate at a time, which is Lemma~\ref{spi:lem:key}.

\begin{proof}[Proof of Lemma~\ref{spi:lem:triangle}]
\emph{Case (i).} Here $G$ is a product of factors $w(\cdot)$ over the three edges of $\Delta$, and it suffices to treat each factor. An edge with both
ends fixed gives a constant.

Consider an edge with one end free and the other fixed at a height $b\ge1$, so that the factor is $f(u)=w(u-b)$ for an integer $u$. If $u\ge v$, both sides of
\eqref{spi:eq:R} are $f(u)f(1-v)$. If $u<v$, the claim is $w(v-b)\,w(1-u-b)\ge w(u-b)\,w(1-v-b)$, which by evenness is
\[
w(v-b)\,w(u+b-1)\ \ge\ w(u-b)\,w(v+b-1).
\]
The arguments on the two sides have the same sum, and since $b\ge1$ and $u<v$, both $v-b$ and $u+b-1$ lie between $u-b$ and $v+b-1$. So this is
\eqref{spi:eq:lc}.

Consider an edge with both ends free, with the factor $f(u)=w(u_1-u_2)$ for $u=(u_1,u_2)$. Then $f(1-v)=f(v)$, and the claim is
$f(u\vee v)f(u\wedge v)\ge f(u)f(v)$. If $u$ and $v$ are ordered coordinatewise, equality holds. If $u_1\ge v_1$ and $u_2\le v_2$, the left side is
$w(u_1-v_2)\,w(v_1-u_2)$; both arguments lie between $v_1-v_2$ and $u_1-u_2$, and the sums agree, so \eqref{spi:eq:lc} applies. The remaining case is
symmetric.

\emph{Case (ii).} If $u\ge v$, both sides are equal. Let $u<v$. The right side $G(u)G(1-v)$ is non-zero only if $u$ and $1-v$ lie in $\{p,1-p\}$, and with $u<v$ this
forces $u=1-p$ and $v=p$. Then \eqref{spi:eq:R} reads $G(p)^2\ge G(1-p)^2$, which follows from Lemma~\ref{spi:lem:key}.

\emph{Case (iii).} Write $v'=1-v$. We may assume that $u$ and $v'$ both lie in the set of four points $\{p,1-p\}\times\{q,1-q\}$, since otherwise the right side
of \eqref{spi:eq:R} is $0$. Call the values $p$ and $q$ high, and $1-p$ and $1-q$ low. We look at one coordinate, $i$, of the two points
$u\vee v$ and $1-(u\wedge v)$ on the left side. If $u_i$ and $v_i'$ are both low, then $u_i<v_i$, and the two new values $\max(u_i,v_i)$ and
$1-\min(u_i,v_i)$ are both high. In all other cases the two new values are $u_i$ and $v_i'$: if $u_i$ is low and $v_i'$ high, or $u_i$ high and $v_i'$ low, then
$v_i=u_i$; if both are high, then $v_i$ is low, $v_i<u_i$. So \eqref{spi:eq:R} says the following: if in every coordinate in which $u$ and $v'$ are both low, both
are replaced by the high value, then the product $G(u)\,G(v')$ does not decrease.

This follows if raising a single coordinate from low to high, with the other coordinate held at any value $e$, does not decrease $G$. If $w(x-e)>0$, this is
Lemma~\ref{spi:lem:key} for the given $x\le0$ and this $e$, as $W$ and $s$ are symmetric in their arguments. If $w(x-e)=0$, then $G=0$ before the raise, and there is nothing to
show. We raise the coordinates one after the other, in $u$ and in $v'$.
\steps{Step 4}
\end{proof}

It is essential in the last step that Lemma~\ref{spi:lem:key} holds for every second height $e$, positive or not: once the first coordinate has been
raised, the second is raised next to a high value.

\subsection{Vertical shifts and reflections of a good measure}

Good measures come in families: one may add a constant to all heights or change their sign. We use this to move any window of
possible mean values to the window around $0$, and to exchange the roles of the two signs.

\begin{lemma}[Images of good measures]\label{lem:images}
Let $V$ be a potential and $\mu$ a good measure. Then the images of $\mu$ under $h\mapsto h-k$, $k\in\Z$, and under $h\mapsto-h$ are good. Hence so are
its images under all compositions of these maps, that is, under $h\mapsto h-k$ and $h\mapsto k-h$ for $k\in\Z$; in particular the laws of $-(h-k)$ and of $1-h$ are good.
\steps{Lemma A1}
\end{lemma}
\begin{proof}
It suffices to treat a single map $\tau$ of one of the two kinds, since then each of them maps the class of good measures into itself. The map $\tau$ is a
measurable bijection of $\Z^{V(T)}$ which acts at every vertex by the same bijection of $\Z$. Let $\mu'$ be the image of $\mu$.

\emph{Invariance and ergodicity.} The map $\tau$ commutes with the shifts, so $\mu'$ is shift-invariant. If an event $J$ is shift-invariant, so is $\tau^{-1}J$, and
$\mu'(J)=\mu(\tau^{-1}J)$ is $0$ or $1$.

\emph{Gibbs property.} We have $(\tau h)(x)-(\tau h)(y)=\pm(h(x)-h(y))$ with one sign for all edges, and $w$ is even. So $\tau h$ is admissible if and only if $h$ is, and for
finite $D$ the weight of $\tau h$ with boundary values $\tau\psi$ equals the weight of $h$ with boundary values $\psi$. As $\tau$ is a bijection of $\Z^D$, this gives
$\gamma_D(\tau^{-1}A\,|\,\psi)=\gamma_D(A\,|\,\tau\psi)$ for every event $A$ and every admissible $\psi$. Therefore
\[
\int\gamma_D(A\,|\,\psi')\,\mu'(d\psi')=\int\gamma_D(A\,|\,\tau\psi)\,\mu(d\psi)=\int\gamma_D(\tau^{-1}A\,|\,\psi)\,\mu(d\psi)=\mu(\tau^{-1}A)=\mu'(A).
\]

\emph{Finite mean.} This is clear from $|h(r)-k|\le|h(r)|+|k|$ and $|-h(r)|=|h(r)|$.

\emph{FKG inequality.} The map $h\mapsto h-k$ preserves the order, so $\tau^{-1}A$ is increasing if $A$ is, and the inequality for $\mu'$ at $A,B$ is that for $\mu$ at
$\tau^{-1}A,\tau^{-1}B$. For $h\mapsto-h$ and increasing $A,B$ the events $A_1=\tau^{-1}A$ and $B_1=\tau^{-1}B$ are decreasing, so their complements are increasing. Since
$\mu(A_1^c\cap B_1^c)=1-\mu(A_1)-\mu(B_1)+\mu(A_1\cap B_1)$,
\[
\mu(A_1\cap B_1)-\mu(A_1)\mu(B_1)=\mu(A_1^c\cap B_1^c)-\mu(A_1^c)\mu(B_1^c)\ge0.
\]
\steps{Lemma A1}
\end{proof}

If the coins $c$ are independent of $h$, then $-c$ has the law of $c$, so both $(\tau h,c)$ and $(\tau h,-c)$ consist of heights with law $\mu'$ and independent fair coins. All
statements on the spins therefore apply to them. \annot{(Lemma A1.)}

\subsection{The FKG inequality for heights and coins together}

The spins are non-decreasing functions of the heights and of the coins. To know that they satisfy the FKG inequality we need it for the pair
$(h,c)$, and for events that depend on infinitely many heights and coins, such as the existence of an infinite cluster. We order
$\Z^{V(T)}$, $\{-1,+1\}^U$ and their product coordinatewise. A probability measure $P$ on one of these spaces is said to satisfy the FKG inequality if
$P(A\cap B)\ge P(A)P(B)$ for any two increasing events of that space, whether or not they depend on finitely many coordinates only. We write $\kappa$ for the law of the
independent fair coins $(c(\Delta))_{\Delta\in U}$. That the product of two laws with the FKG inequality has it too is Lemma~9.2.3 of
Sheffield~\cite{She05}; we include a proof in the form we use, with the coins taken one by one. For the independent coins alone this is usually called Harris's inequality \cite[after Theorem~(2.27)]{Gri06}. Harris \cite[Lemma~4.1]{Har60} proves it for the edges of the square lattice, open independently with the same probability, and for two events each of which says that all edges of at least one of finitely many given finite sets are open; every increasing event of finitely many edges, other than the empty and the certain one, has this form. The notion of association is that of Esary, Proschan and Walkup \cite[Definition~1.1]{EPW67}, to whom Karlin and Rinott \cite[Definition~4.1]{KR80} attribute it.

\begin{lemma}[FKG inequality with coins]\label{lem:aux2}
If a probability measure $\mu$ on $\Z^{V(T)}$ satisfies the FKG inequality for all increasing events, then so does $\PP=\mu\times\kappa$ on $\Z^{V(T)}\times\{-1,+1\}^U$.
\steps{Lemma A2}
\end{lemma}
\begin{proof}
We pass from events to functions, then treat a product of two laws, then finitely many coins, and finally all coins by an $L^2$ limit.

\emph{From events to functions.} If a law $P$, with mean $\E$, satisfies the FKG inequality, then $\E[fg]\ge\E f\,\E g$ for all measurable increasing functions $f,g$ with values in $[0,1]$. Indeed
$f=\int_0^1\mathbf 1\{f>s\}\,ds$, the events $\{f>s\}$ and $\{g>t\}$ are increasing, and by Fubini
\[
\E[fg]=\int_0^1\!\!\int_0^1P(f>s,\,g>t)\,ds\,dt\ \ge\ \int_0^1\!\!\int_0^1P(f>s)\,P(g>t)\,ds\,dt=\E f\,\E g .
\]

\emph{Products of two laws.} Let $\mu_1$ and $\mu_2$ satisfy the FKG inequality and let $A,B$ be increasing events of the product space. The sections
$A_y=\{z:(y,z)\in A\}$ are increasing events, $(A\cap B)_y=A_y\cap B_y$, and $A_y\subset A_{y'}$ if $y\le y'$. So $y\mapsto\mu_2(A_y)$ and
$y\mapsto\mu_2(B_y)$ are measurable and increasing, with values in $[0,1]$. Using the inequality for $\mu_2$, and then the first part for $\mu_1$,
\[
\begin{aligned}
(\mu_1\times\mu_2)(A\cap B)&=\int\mu_2(A_y\cap B_y)\,\mu_1(dy)\ge\int\mu_2(A_y)\,\mu_2(B_y)\,\mu_1(dy)\\
&\ge\int\mu_2(A_y)\,\mu_1(dy)\int\mu_2(B_y)\,\mu_1(dy).
\end{aligned}
\]

\emph{Finitely many coins.} The increasing events of $\{-1,+1\}$ are the empty set, $\{+1\}$ and the whole space. Of two of them one contains the other, say $A\subset B$, and
$P(A\cap B)=P(A)\ge P(A)P(B)$. For $n$ coins use induction and the case of two factors.

\emph{All coins.} Number the coins $c_1,c_2,\dots$ and let $A,B$ be increasing events of $\{-1,+1\}^U$. Put
\[
f_n(c_1,\dots,c_n)=\kappa\bigl(c':(c_1,\dots,c_n,c'_{n+1},c'_{n+2},\dots)\in A\bigr),
\]
and define $g_n$ likewise with $B$. By independence and Fubini, $f_n$ is a version of the conditional expectation $\E[\mathbf 1_A\,|\,c_1,\dots,c_n]$. It has values in $[0,1]$ and is increasing because $A$
is. By the parts already shown, $\E[f_ng_n]\ge\E f_n\,\E g_n=\kappa(A)\kappa(B)$ for every $n$. Now $f_n$ is the orthogonal projection of $\mathbf 1_A$ in $L^2(\kappa)$ onto the functions of $c_1,\dots,c_n$.
These subspaces increase with $n$, and their union is dense, because every event is approximated in probability by events depending on finitely many coins. So $f_n\to\mathbf 1_A$ and
$g_n\to\mathbf 1_B$ in $L^2(\kappa)$. Since $0\le f_n,\mathbf 1_B\le1$,
\[
\bigl|\E[f_ng_n]-\kappa(A\cap B)\bigr|\le\E|f_n(g_n-\mathbf 1_B)|+\E|(f_n-\mathbf 1_A)\mathbf 1_B|\le\|g_n-\mathbf 1_B\|_2+\|f_n-\mathbf 1_A\|_2\to0 .
\]
Hence $\kappa(A\cap B)\ge\kappa(A)\kappa(B)$. The lemma follows from the case of two factors with $\mu_1=\mu$ and $\mu_2=\kappa$.
\steps{Lemma A2}
\end{proof}

\subsection{Ergodicity of heights and coins together}

Statements such as ``there is an infinite cluster of spin $+1$'' have probability $0$ or $1$ if the pair $(h,c)$ is ergodic. The coins are
independent, and for a far shift the coins that a given event essentially uses are replaced by fresh ones; the lemma says that the heights then decide alone. Shifts act on the coins by
$(\theta_vc)(\Delta)=c(\Delta+v)$ and on pairs by $\theta_v(h,c)=(\theta_vh,\theta_vc)$, $v\in\Z^2$.

\begin{lemma}[Ergodicity with coins]\label{lem:aux3}
If a probability measure $\mu$ on $\Z^{V(T)}$ is shift-invariant and ergodic, then $\PP=\mu\times\kappa$ is shift-invariant, and $\PP(J)$ is $0$ or $1$ for every event $J$ with
$\theta_v^{-1}J=J$ for all $v\in\Z^2$.
\steps{Lemma A3}
\end{lemma}
\begin{proof}
The measure $\PP$ is shift-invariant as a product of shift-invariant laws. We show first that a shift-invariant event $J$ is almost surely determined by the heights, and then use the
ergodicity of $\mu$. In the following, $\triangle$ between events is the symmetric difference.

\emph{The heights decide.} Let $\varepsilon>0$. The events that depend on the heights and on finitely many coins form an algebra which generates the product
$\sigma$-algebra. So there are a finite set $S\subset U$ and an event $J'$, depending only on $h$ and on the coins in $S$, with
$\PP(J\triangle J')<\varepsilon$. Choose $v$ such that $S+v$ and $S$ are disjoint. The event $J''=\theta_v^{-1}J'$ depends only on $h$ and on the coins in $S+v$, and
$\PP(J\triangle J'')=\PP(\theta_v^{-1}(J\triangle J'))<\varepsilon$ by the invariance of $J$ and of $\PP$. Given $h$, the events $J'$ and $J''$ are independent, because they use
different coins:
\[
\PP(J'\cap J''\,|\,h)=\PP(J'\,|\,h)\,\PP(J''\,|\,h)\qquad\text{almost surely}.
\]
On the one hand, $\E\bigl|\PP(J|h)-\PP(J'\cap J''|h)\bigr|\le\PP(J\triangle J')+\PP(J\triangle J'')<2\varepsilon$. On the other hand, as all these numbers lie in $[0,1]$,
\[
\bigl|\PP(J|h)^2-\PP(J'|h)\PP(J''|h)\bigr|\le\bigl|\PP(J|h)-\PP(J'|h)\bigr|+\bigl|\PP(J|h)-\PP(J''|h)\bigr| ,
\]
and the mean of the right side is less than $2\varepsilon$. Together, $\E\bigl|\PP(J|h)-\PP(J|h)^2\bigr|<4\varepsilon$. As $\varepsilon$ was arbitrary, $\PP(J|h)$ is almost surely $0$ or $1$.

\emph{Ergodicity of the heights.} By Fubini, $j(h)=\int\mathbf 1_J(h,c)\,\kappa(dc)$ is a version of $\PP(J|h)$. For every $h$ and every $v$, the invariance of $\kappa$ and that of $J$ give
\[
j(\theta_vh)=\int\mathbf 1_J(\theta_vh,c)\,\kappa(dc)=\int\mathbf 1_J(\theta_vh,\theta_vc)\,\kappa(dc)=\int\mathbf 1_J(h,c)\,\kappa(dc)=j(h).
\]
So $\{j=1\}$ is a shift-invariant event of the heights, and $\mu(j=1)$ is $0$ or $1$. As $j$ is almost surely $0$ or $1$, $\PP(J)=\int j\,d\mu=\mu(j=1)$ is $0$ or $1$.
\steps{Lemma A3}
\end{proof}

The lemma will be applied to the events that the number of infinite clusters of $\{\sigma=+1\}$ has a given value, and that $\{\sigma=+1\}$ has an infinite cluster, and to the same events for
$\{\sigma=-1\}$. They are shift-invariant because the map $(h,c)\mapsto\sigma$ commutes with the shifts. \annot{(Lemma A3.)}
\space%
\section{Proofs for the percolation arguments}\label{ncx:app}

This appendix contains the proof of the counting claim, which both uniqueness statements use, the proof of uniqueness for the level sets $\{h\ge1\}$ and $\{h\le0\}$, and the list of the hypotheses of the printed theorems with the place where each is checked. The notation is that of
Sections~\ref{ncx:sec:noncoex} and~\ref{ncx:sec:reflection}.

\subsection{Proof of the counting claim}\label{ncx:app:count}

Removing one of the sets $A_i$ cuts the infinite cluster $C$ into at least three infinite pieces, and each of them must cross the boundary of $\Lambda$. So $A_i$ defines a partition of the boundary points $Y$ into three parts. We show that two such partitions are always nested in the sense of Burton and Keane, and then count partitions instead of sets.

\begin{proof}[Proof of Lemma~\ref{ncx:lem:count}]
\emph{Infinite components reach $Y$.} Since $C$ is connected, every component of $C\setminus A_i$ has a vertex adjacent to $A_i$; as $A_i$ is finite and $T$ is locally finite, there are finitely many components. Let $E$ be an infinite one. It is not contained in the finite set $\Lambda$. If $E$ meets $\Lambda$, a path in $E$ from $\Lambda$ to $E\setminus\Lambda$ has a first vertex outside $\Lambda$, which
is in $\partial\Lambda$. If $E$ does not meet $\Lambda$, the vertex of $E$ adjacent to $A_i\subset\Lambda$ is in $\partial\Lambda$. So $E$ meets $Y$. This is why the outer boundary is used: points of the inner boundary may belong to $A_i$.

\emph{The partitions.} Put the components of $C\setminus A_i$ into three classes: two infinite ones alone, and all others, among them a third infinite one, together. Since $Y\cap A_i=\emptyset$, the classes cut $Y$ into three sets, which are non-empty by the first paragraph. This is a partition $P^i$ of $Y$; in particular $\#Y\ge3$.

\emph{Compatibility.} Let $i\ne l$. The set $A_l$ is connected and disjoint from $A_i$, so it lies in one component $E$ of $C\setminus A_i$. Likewise $A_i$ lies in one component $E'$ of $C\setminus A_l$. Let $E''\ne E$ be another component of $C\setminus A_i$. It is adjacent to $A_i$, so $E''\cup A_i$ is connected, and it does not meet $A_l$; so $E''\cup A_i\subset E'$. Hence
$C\setminus E\subset E'$, and $C=E\cup E'$. Let $P^i_a$ and $P^l_b$ be the parts of $Y$ cut out by the class containing $E$ and by the class containing $E'$. Then $Y=P^i_a\cup P^l_b$, so $P^i_a$ contains the two other parts of $P^l$. This is compatibility.

\emph{Distinctness.} If $P^i=P^l$, then $Y=P^i_a\cup P^l_b$ would be the union of at most two of the three non-empty parts of one partition, which is impossible.

So $P^1,\dots,P^j$ are $j$ distinct, pairwise compatible partitions of $Y$ into three non-empty subsets, and Lemma~\ref{ncx:lem:BK} gives $j\le\#Y-2$.
\steps{Step 7, Step 10.2}
\end{proof}

\subsection{Uniqueness for the level sets}\label{ncx:app:levunique}

The proof is parallel to that of Proposition~\ref{ncx:prop:unique}, with vertices in place of up triangles. It is shorter because the surgery changes the set $X$ on $L_n$ only and no coins occur.

\begin{proof}[Proof of Lemma~\ref{ncx:lem:levunique}]
By the symmetry $h\mapsto1-h$ of Section~\ref{ncx:ssec:red} it suffices to treat $X$. The number $N\in\{0,1,\dots,\infty\}$ of infinite clusters of $X$ is a shift-invariant function of $h$, so it is almost surely constant. The events that occur below are measurable. Indeed $\{N\ge j\}$ is the union over the $j$-tuples of vertices of the events that each
vertex lies in an infinite cluster and no two are connected. The event that all infinite clusters meet $L_k$ is a countable intersection over vertices, and the event that at least three infinite clusters meet $L_k$ is a finite union over triples in $L_k$. The map $h\mapsto h^n$ of Lemma~\ref{ncx:lem:surgery} is measurable. Let $X^n=\{x:h^n(x)\ge1\}$. Then $X\subset X^n$, and the
two sets agree off $L_n$. The ball $L_k$ is connected, as each of its vertices is joined to $0$ by a geodesic, which stays in $L_k$.

\emph{Finitely many, but more than one.} Suppose $N=N_0$ almost surely with $2\le N_0<\infty$. As $L_k$ increases to the whole lattice, for some $k$ the event that all infinite clusters of $X$ meet $L_k$ has positive probability, and by Lemma~\ref{ncx:lem:surgery}(c) for some $n>k$ so has its intersection $E$ with $\{h^n\ge1\text{ on }L_k\}$. Let $h\in E$. Then $L_k$ is a connected subset of $X^n$, so all
infinite clusters of $X$ lie in one cluster $C$ of $X^n$. Let $C'$ be an infinite cluster of $X^n$. By (F1) $C'\setminus L_n$ has an infinite component. Off $L_n$ the sets $X^n$ and $X$ agree, so this component is an infinite connected subset of $X$, lies in an infinite cluster of $X$, and thus in $C$. So $C'=C$. Hence $N=1$ on $E^n=\{h^n:h\in E\}$, and $\mu(E^n)>0$ by
Lemma~\ref{ncx:lem:surgery}(b), a contradiction.

\emph{Infinitely many.} Suppose $N=\infty$ almost surely. For some $k$ and some $n>k$, with positive probability at least three infinite clusters of $X$ meet $L_k$ and $h^n\ge1$ on $L_k$. Call this event $E$, let $h\in E$, and let $C_1,C_2,C_3$ be three such clusters. Since $X\cup L_k\subset X^n$ and $L_k$ is connected, they lie in one cluster $C$ of $X^n$. The set $C\setminus L_n$ is contained in $X$,
so each of its connected subsets lies in one cluster of $X$. By (F1) each $C_i\setminus L_n$ has an infinite component. The components $D_1,D_2,D_3$ of $C\setminus L_n$ that contain these are infinite, and distinct because they lie in distinct clusters of $X$. Join the finitely many points of $C\cap L_n$, a set that contains $L_k$, by paths in $C$; this gives a finite connected $A$ with $C\cap L_n\subset A\subset C$. Then
$C\setminus A\subset C\setminus L_n$, each $D_i\setminus A$ has an infinite component by (F1), and for $i=1,2,3$ these lie in different components of $C\setminus A$, because a connected subset of $C\setminus A$ lies in one component of $C\setminus L_n$. So for every $h\in E$ the set $X^n$ has an infinite cluster $C$ and a finite non-empty connected $A\subset C$ such that $C\setminus A$ has at least three infinite components. On
$E^n$ the set $X$ itself has this property, and $\mu(E^n)>0$ by Lemma~\ref{ncx:lem:surgery}(b). This contradicts Lemma~\ref{ncx:lem:trif} for $\mathcal S=X$.
\steps{Step 10.3}
\end{proof}

\subsection{The printed theorems and their hypotheses}\label{ncx:app:inputs}

The following table lists, for the argument of Section~\ref{ncx:sec:reflection}, each hypothesis of the three printed results as printed, and where it is verified. We use the printed statement of Theorem~\ref{ncx:thm:DRT}, which covers the triangular lattice; its printed proof is written in the coordinates of $\Z^2$.

{\small
\begin{longtable}{@{}p{0.32\textwidth}p{0.36\textwidth}p{0.25\textwidth}@{}}
\toprule
hypothesis as printed & here & from\\
\midrule
\endhead
\multicolumn{3}{@{}l}{\emph{Ahlswede and Daykin} \cite{AD78}}\\
$S$ is a distributive lattice & the box $Q_M$ & product of finite chains\\
four non-negative functions & $gF'$, $F$, $gF$, $F'$ & $w\ge0$, and $g\ge2$ on $Q_M$\\
the inequality for one-point sets & $g(v)F'(v)F(u)\le g(u\vee v)F(u\vee v)F'(u\wedge v)$ & Lemma~\ref{ncx:lem:reflect} and $0\le g(v)\le g(u\vee v)$\\
\midrule
\multicolumn{3}{@{}l}{\emph{Burton and Keane, the lemma on partitions} \cite{BK89}}\\
$Y$ finite with at least three elements & $Y=C\cap\partial\Lambda$ & proof of Lemma~\ref{ncx:lem:count}\\
partitions into three non-empty subsets & $P^1,\dots,P^j$ & the same\\
pairwise compatible, counted as distinct elements & shown & the same\\
\midrule
\multicolumn{3}{@{}l}{\emph{Duminil-Copin, Raoufi and Tassion} \cite{DRT17}}\\
$G$ planar, embedded & $T$ drawn with straight edges & proof of Lemma~\ref{ncx:lem:dual}\\
$G$ locally finite & every degree is $6$ & Definition~\ref{def:setting}\\
$G$ doubly periodic: invariant under a lattice isomorphic to $\Z\oplus\Z$ & the translations $\Z^2$ & proof of Lemma~\ref{ncx:lem:dual}\\
a translation-invariant law on bond configurations & the law of $\omega$ & $\mu$ is shift-invariant, and $h\mapsto\omega$ commutes with shifts\\
FKG inequality for any increasing events, also those that depend on infinitely many edges & the law of $\omega$ & $\mu$ is good, and $\omega$ is non-decreasing in $h$\\
almost surely a unique infinite component of $\omega$ & that of $X$ & existence: proof of Lemma~\ref{ncx:lem:levnoncoex}; uniqueness: Lemmas~\ref{ncx:lem:levunique}, \ref{ncx:lem:dual}\\
almost surely a unique infinite component of $\omega^*$ & that of $X^c$ & existence: proof of Lemma~\ref{ncx:lem:levnoncoex}; uniqueness: Lemmas~\ref{ncx:lem:levunique}, \ref{ncx:lem:dual}\\
\bottomrule
\end{longtable}}

The theorem of Duminil-Copin, Raoufi and Tassion does not ask for finite energy, ergodicity, independence, or reflection or rotation symmetry, and we claim none of these for $\omega$. Of the symmetries of the lattice only the translations are used. From \cite{BK89} we use only the lemma on partitions, not the
theorems, which are stated for site percolation on $\Z^d$, the uniqueness theorem with a finite energy condition. Apart from Lemma~\ref{ncx:lem:levnoncoex} the argument uses of $T$ only that it is connected and locally finite, that $\Z^2$ acts on it with one orbit, that the boundary of a box of side $M$ has $O(M)$ points, and that $\#\partial L_n=O(n)$.
\steps{Step 10.7}
\space%
\section{Proofs for the construction of the good measure}\label{mea:app}

This appendix contains the proofs that Section~\ref{mea:sec} postponed. The first two subsections collect general facts, on the growth of balls and on entropy and on conditional laws; the others follow the order of the main text. The notation is that of Section~\ref{mea:sec}. In particular $\mathcal H(\rho|M)$ is relative entropy, $S(\rho)$ is Shannon entropy, and
$\Omega_3$ is the space of triples $(h^1,h^2,r)$, on which shifts act on all three components. Two arguments carry more than bookkeeping: the volume gain when a law is not Gibbs (Appendix~\ref{mea:app:rhogibbs}) and the tree count (Appendix~\ref{mea:app:branching}).

\subsection{Spheres of the graph distance}\label{mea:app:spheres}

The cone argument needs that spheres grow at most linearly, for whatever directions $d_i$ generate the graph.

\begin{lemma}[Spheres]\label{mea:lem:spheres}
Let $\mathcal P$ be the convex hull of the points $\pm d_1,\dots,\pm d_m$ and $\varrho(x)=\min\{t\ge0:x\in t\mathcal P\}$. There are an integer $r_0\ge0$ with $\varrho(x)\le d(0,x)\le\varrho(x)+r_0$ for all $x\in\Z^2$, and a constant $c_T<\infty$ with $|\partial L_n|\le c_T(n+1)$ for all $n\ge0$. On the triangular and on the
square lattice $|\partial L_n|=6(n+1)$ and $|\partial L_n|=4(n+1)$.
\steps{D.61, D.64}
\end{lemma}
\begin{proof}
The $d_i$ generate $\Z^2$, so they do not lie on a line, and $\mathcal P$ is a convex polygon, symmetric about $0$, with $0$ in its interior. Let $u_1,\dots,u_q$ be its corners in cyclic order, $u_{q+1}=u_1$; each is one of the $\pm d_i$. The line through $u_j$ and $u_{j+1}$ supports $\mathcal P$, so it does not contain $0$, and $u_j,u_{j+1}$ are linearly independent. The cones
$\{su_j+s'u_{j+1}:s,s'\ge0\}$ cover the plane, and on the $j$-th cone $\varrho(su_j+s'u_{j+1})=s+s'$, because the segment from $u_j$ to $u_{j+1}$ lies in the boundary of $\mathcal P$.

If $d(0,x)=n$, then $x$ is a sum of $n$ vectors $\pm d_i$, so $x\in n\mathcal P$ and $\varrho(x)\le n$. For the other bound let $P_j$ be the finite set of the points of $\Z^2$ of the form $su_j+s'u_{j+1}$ with $0\le s,s'<1$, and let $r_0$ be the largest distance $d(0,y)$ of a point $y$ in the union of the $P_j$. Let $x=su_j+s'u_{j+1}\in\Z^2$ with $s,s'\ge0$, and $i=\lfloor s\rfloor$, $i'=\lfloor s'\rfloor$.
Then $y=x-iu_j-i'u_{j+1}\in P_j$, and $i+i'$ steps along edges lead from $y$ to $x$. So $d(0,x)\le r_0+i+i'\le r_0+\varrho(x)$.

If $x\in\partial L_n$, that is $d(0,x)=n+1$, then $n+1-r_0\le s+s'\le n+1$, so $n-1-r_0<i+i'\le n+1$. Thus $i+i'$ has at most $r_0+2$ values, for each of them there are at most $n+2$ pairs $(i,i')$, and $x$ is determined by $j,y,i,i'$. This gives the bound with $c_T=2(r_0+2)\sum_j|P_j|$.

On the triangular and the square lattice any two neighbouring corners form a basis of $\Z^2$ (the corners are $\pm(1,0),\pm(0,1),\pm(1,-1)$ and $\pm(1,0),\pm(0,1)$). So each $x\in\Z^2$ in the $j$-th cone is $iu_j+i'u_{j+1}$ with integers $i,i'\ge0$; then $d(0,x)\le i+i'=\varrho(x)$, hence $d(0,x)=\varrho(x)$. The points with $\varrho(x)=n+1$ are the $iu_j+i'u_{j+1}$ with $i\ge1$, $i'\ge0$, $i+i'=n+1$, each
once: $n+1$ of them for each of the $6$, respectively $4$, corners.
\steps{D.61, D.64}
\end{proof}

\subsection{Entropy, conditional laws and ergodic components}\label{mea:app:tools}

For a probability measure $\rho$ and a finite nonzero measure $M$ on the same space, $\mathcal H(\rho|M)=\int\log\frac{d\rho}{dM}\,d\rho$ if $\rho\ll M$, and $\mathcal H(\rho|M)=\infty$ otherwise. The spaces that occur are $\Omega$, $\Omega_3$, and the spaces of restrictions of their points to a set of vertices and edges, and finite products of these. On them conditional laws exist: for a probability
$\mu$ and a sub-$\sigma$-algebra $\mathcal G$ there is a family of probabilities $\mu^\omega$ such that $\omega\mapsto\mu^\omega(A)$ is a $\mathcal G$-measurable version of $\mu(A|\mathcal G)$ for each event $A$, and two such families agree almost everywhere. This is standard, see \cite[Theorems~2.1.22 and~4.1.17]{Dur19}; we recall the reason. Code an integer in $\{0,1\}^{\N}$ by a single $1$, and a number in $[0,\infty)$ by its integer part and by those binary digits of its fractional part that do not end in $1$s only. So each of the spaces is Borel isomorphic to a Borel subset $X'$ of a countable product $Y$ of copies of $\{0,1\}$, which is compact, and
$\mu$ becomes a law on $Y$ with $\mu(X')=1$. The events of $Y$ that depend on finitely many coordinates form a countable algebra $\mathcal A_0$. Choose versions of $\mu(A|\mathcal G)$ for $A\in\mathcal A_0$. Off one null set in $\mathcal G$ they are non-negative, finitely additive in $A$, and $1$ for $A=Y$. By compactness a set of $\mathcal A_0$ that is a countable disjoint union of sets of $\mathcal A_0$ is a finite one, so finite additivity gives countable additivity on $\mathcal A_0$, and there is an
extension to a probability $\mu^\omega$ on $Y$; on the null set put $\mu^\omega=\mu$. The events $A$ for which $\omega\mapsto\mu^\omega(A)$ is a $\mathcal G$-measurable version of $\mu(A|\mathcal G)$ form a monotone class that contains $\mathcal A_0$, so these are all events. In particular $\mu^\omega(X')=1$ almost everywhere, and on the exceptional null set we again put $\mu^\omega=\mu$. Two such families agree on $\mathcal A_0$ almost everywhere, hence almost everywhere as laws. The same coding shows that the
$\sigma$-algebras of these spaces are generated by countable algebras, on which laws are determined. \steps{D.3, D.4}

The following facts are standard, see Sheffield \cite[Section~2.1]{She05}: the lower bound and the convexity in Lemma~\ref{mea:lem:entropy} are contained in Lemma~2.1.1 there, the chain rule for two probabilities is Lemma~2.1.3, and (e) for two factors is Lemma~2.1.4. We include short proofs in the form we use.

\begin{lemma}[Relative entropy]\label{mea:lem:entropy}
\begin{enumerate}
\item[(a)] $\mathcal H(\rho|M)$ is well defined and at least $-\log M(X)$, $M(X)$ being the total mass. If $M$ is a probability, $\mathcal H(\rho|M)\ge0$ with equality only for $\rho=M$.
\item[(b)] $\mathcal H(\cdot|M)$ is convex; on a countable space it is lower semicontinuous under convergence of the probabilities of points to those of a probability.
\item[(c)] $($Chain rule$)$ If $M(dx,dy)=M_1(dx)\mathcal K(x,dy)$ on $X_1\times X_2$ with $M_1$ finite and nonzero and $\mathcal K$ a probability kernel, and $\rho$ has first marginal $\rho_1$ and conditional laws $\rho(dy|x)$, then
\[
\mathcal H(\rho|M)=\mathcal H(\rho_1|M_1)+\int\rho_1(dx)\,\mathcal H(\rho(\cdot|x)|\mathcal K(x,\cdot)).
\]
\item[(d)] $\mathcal H$ does not increase when both measures are replaced by their images under a measurable map.
\item[(e)] If $P$ is a probability on $X_1\times\dots\times X_n$ with marginals $P_i$, and $\mathcal K_i$ are probabilities on $X_i$, then $\mathcal H(P|\mathcal K_1\times\dots\times\mathcal K_n)\ge\sum_i\mathcal H(P_i|\mathcal K_i)$.
\end{enumerate}
\steps{D.4, D.5, D.6, D.7}
\end{lemma}
\begin{proof}
Let $\Phi(t)=t\log t$, $\Phi(0)=0$, a strictly convex function with $\Phi\ge-1/e$. (a) If $g=d\rho/dM$, then $\mathcal H(\rho|M)=\int\Phi(g)\,dM$, whose negative part is at most $M(X)/e$, and Jensen's inequality for $M/M(X)$ gives $-\log M(X)$. Equality forces $g$ to be constant. (b) Convexity is that of $\Phi$. On a countable space
$\mathcal H(\rho|M)=\sum_xM(x)\Phi(\rho(x)/M(x))$, with the value $0$ or $\infty$ for a term with $M(x)=0$ according as $\rho(x)=0$ or not; each term is lower semicontinuous in $\rho(x)$ and at least $-M(x)/e$, so Fatou's lemma applies. (c) If $\rho\ll M$ with density $g$, then $\rho_1\ll M_1$ with density $g_1(x)=\int g(x,y)\mathcal K(x,dy)$, and $\rho(dy|x)=(g(x,y)/g_1(x))\mathcal K(x,dy)$ for $\rho_1$-almost every $x$.
Integrate $\log g=\log g_1+\log(g/g_1)$; the negative parts of both terms are integrable, by (a) and by $\Phi\ge-1/e$. If $\rho$ is not absolutely continuous with respect to $M$, both sides are infinite: were the right side finite, then $\rho_1\ll M_1$, and $\rho(\cdot|x)\ll\mathcal K(x,\cdot)$ for $\rho_1$-almost every $x$; so an $M$-null set would have $\mathcal K(x,\cdot)$-null sections for $M_1$-almost every $x$, hence for $\rho_1$-almost every $x$, hence $\rho(\cdot|x)$-null sections for $\rho_1$-almost every $x$, hence $\rho$-measure $0$. It remains to see that the integrand on the right agrees $\rho_1$-almost everywhere with a measurable function, which is all that the integral needs.
Let $R(dx,dy)=\rho_1(dx)\mathcal K(x,dy)$, and let $\rho=gR+\rho(\,\cdot\,\cap N_0)$ with $R(N_0)=0$ be the Lebesgue decomposition. Write $N_{0,x}=\{y:(x,y)\in N_0\}$. For $\rho_1$-almost every $x$ we have $\mathcal K(x,N_{0,x})=0$, and, as one sees by testing on a countable algebra that generates the events of $X_2$,
\[
\rho(\,\cdot\,|x)=g(x,\cdot)\,\mathcal K(x,\cdot)+\rho(\,\cdot\,\cap N_{0,x}|x).
\]
For such $x$ the integrand is $\infty$ if $\rho(N_{0,x}|x)>0$, and it is $\int\Phi(g(x,y))\,\mathcal K(x,dy)$ if $\rho(N_{0,x}|x)=0$. Both $\rho(N_{0,x}|x)$ and this integral are measurable in $x$, because the integral of a non-negative measurable function of $(x,y)$ against a probability kernel is measurable in $x$; for the second one apply this to $\Phi(g)+1/e\ge0$. (d) We may assume $\rho=gR$, $R$ the reference measure. The density of the image of $\rho$ with respect to that of $R$ is the conditional mean of $g$ given the map, under $R$ normalised; apply the conditional Jensen inequality for $\Phi$ and integrate. (e) By induction on $n$. Write $\mathcal K'=\mathcal K_2\times\dots\times\mathcal K_n$ and
$P'$ for the marginal of $P$ on the last $n-1$ factors. By (c), $\mathcal H(P|\mathcal K_1\times\mathcal K')=\mathcal H(P_1|\mathcal K_1)+\int P_1(dy_1)\mathcal H(P(\cdot|y_1)|\mathcal K')$; by (c) again the integral is $\mathcal H(P|P_1\times\mathcal K')$, and by (d), for the projection that forgets the first factor, this is at least $\mathcal H(P'|\mathcal K')$.
\steps{D.4, D.5, D.6, D.7}
\end{proof}

\begin{lemma}[Shannon entropy]\label{mea:lem:shannon}
\textup{(a)} An integer variable $X$ with $\E|X|<\infty$ has $S(X)\le\log3+(\log2)\E|X|$. \textup{(b)} For $S(X)<\infty$ and a $\sigma$-algebra $\mathcal G$ let $S(X|\mathcal G)=\E\sum_k\eta(\PP(X=k|\mathcal G))$, $\eta(t)=-t\log t$. Then $0\le S(X|\mathcal G)\le S(X)$; $S(X|\mathcal G)$ does not increase if $\mathcal G$ is enlarged, and does not change if $\mathcal G$ is enlarged by
null sets; and $S(X_1,\dots,X_n)=\sum_iS(X_i|X_1,\dots,X_{i-1})\le\sum_iS(X_i)$. \textup{(c)} If $\mathcal G_n$ increases to $\mathcal G$, then $S(X|\mathcal G_n)$ decreases to $S(X|\mathcal G)$.
\steps{D.8}
\end{lemma}
\begin{proof}
(a) The measure $M(k)=2^{-|k|}$ on $\Z$ has mass $3$, and the relative entropy of the law of $X$ with respect to it is $-S(X)+(\log2)\E|X|$; use Lemma~\ref{mea:lem:entropy}(a). (b) $\eta$ is concave and non-negative on $[0,1]$: use the conditional Jensen inequality. The chain rule is the logarithm of the product formula for the joint probabilities, all terms being non-negative. (c) For fixed $k$,
$\PP(X=k|\mathcal G_n)$ is the projection of $1_{\{X=k\}}$ on increasing closed subspaces of $L^2$, so it converges in $L^2$ to $\PP(X=k|\mathcal G)$, and $\E\eta(\PP(X=k|\mathcal G_n))\to\E\eta(\PP(X=k|\mathcal G))$. Each of these numbers is at most $\eta(\PP(X=k))$, which is summable over $k$; so dominated convergence applies.
\steps{D.8}
\end{proof}

For a shift-invariant probability $\mu$ on $\Omega$ or $\Omega_3$ let $\mathcal I$ be the $\sigma$-algebra of the events $A$ with $\theta_v^{-1}A=A$ for all $v$, and let $\mu^\omega$ be the conditional laws of $\mu$ given $\mathcal I$, the \emph{ergodic components}. For a function $u$ let $A_Nu=N^{-2}\sum_{v\in B_N}u\circ\theta_v$. \steps{D.0, D.9, D.10}

\begin{lemma}[Mean ergodic theorem]\label{mea:lem:ergodic}
For $u\in L^1(\mu)$, $A_Nu\to\E_\mu[u|\mathcal I]$ in $L^1(\mu)$, and in $L^2(\mu)$ if $u\in L^2(\mu)$. The same holds on every probability space on which $\Z^2$ acts by measure-preserving maps.
\steps{D.9}
\end{lemma}
\begin{proof}
For a single transformation the convergence in $L^1$ is part of the ergodic theorem \cite[Theorem~6.2.1]{Dur19}. For the squares $B_N$ the following short argument suffices.
In $L^2$ the space splits into the orthogonal sum of the invariant functions $J$ and the closed span $J'$ of the functions $u-u\circ\theta_v$: a function orthogonal to all of the latter is invariant, and for $f\in J$ and every $u$ one has $\langle f,u-u\circ\theta_v\rangle=\langle f,u\rangle-\langle f\circ\theta_{-v},u\rangle=0$, so $J$ is orthogonal to $J'$. The averages $A_N$ are contractions, fix $J$, and tend to $0$ on $J'$, since
$\|A_N(u-u\circ\theta_v)\|\le N^{-2}|B_N\triangle(B_N+v)|\,\|u\|$. An almost everywhere invariant function agrees almost everywhere with an exactly invariant one, namely $\limsup_NA_Nu$ (for unbounded $u$ pass to $\arctan u$). So the limit is $\E_\mu[u|\mathcal I]$. For $u\in L^1$ approximate by bounded functions.
\steps{D.9}
\end{proof}

The decomposition of an invariant Gibbs measure into ergodic ones is standard, see Sheffield \cite[Lemmas~3.2.2 and~3.2.4]{She05} and also Georgii \cite[Theorems~14.15 and~14.17]{Geo11}, as quoted in \cite[Section~3.2]{She05}; we include the proofs, since the potentials may take the value infinity.

\begin{lemma}[Ergodic components]\label{mea:lem:components}
For $\mu$-almost every $\omega$, $\mu^\omega$ is shift-invariant and ergodic. Moreover $\int u\,d\mu=\int\bigl(\int u\,d\mu^\omega\bigr)\mu(d\omega)$ for measurable $u\ge0$; so if $\int u\,d\mu<\infty$, then $\int u\,d\mu^\omega<\infty$ for almost every $\omega$.
\steps{D.10}
\end{lemma}
\begin{proof}
The last sentence is the defining property of conditional laws. Let $\mathcal A_0$ be a countable generating algebra. For $J\in\mathcal I$, $\mu(\theta_v^{-1}A\cap J)=\mu(\theta_v^{-1}(A\cap J))=\mu(A\cap J)$, so $\mu(\theta_v^{-1}A|\mathcal I)=\mu(A|\mathcal I)$; apply this to the countably many $A\in\mathcal A_0$ and $v\in\Z^2$. For ergodicity choose, by Lemma~\ref{mea:lem:ergodic} and a diagonal argument, a sequence $N_j$ such that
$A_{N_j}1_A$ converges $\mu$-almost surely for all $A\in\mathcal A_0$, and let $g_A=\limsup_jA_{N_j}1_A$. This is an exactly invariant version of $\mu(A|\mathcal I)$. For almost every $\omega$ and all $A\in\mathcal A_0$: $g_A(\omega)=\mu^\omega(A)$; $A_{N_j}1_A\to g_A$ $\mu^\omega$-almost surely; and $\int(g_A-g_A(\omega))^2d\mu^\omega=0$, because
$\E[g_A^2|\mathcal I]-2g_A\E[g_A|\mathcal I]+g_A^2=0$. Fix such an $\omega$ for which $\mu^\omega$ is also shift-invariant. Then $g_A=\mu^\omega(A)$ holds $\mu^\omega$-almost surely. For $J\in\mathcal I$, invariance gives $\int1_JA_{N_j}1_A\,d\mu^\omega=\mu^\omega(A\cap J)$ for every $j$, and in the limit $\mu^\omega(A\cap J)=\mu^\omega(A)\mu^\omega(J)$. This extends from $\mathcal A_0$ to all events $A$, and $A=J$ gives
$\mu^\omega(J)\in\{0,1\}$.
\steps{D.10}
\end{proof}

\begin{lemma}[Components of Gibbs measures]\label{mea:lem:compgibbs}
If $\mu$ is a shift-invariant Gibbs measure on $\Omega$, or a shift-invariant Gibbs measure for triples on $\Omega_3$, then so is $\mu^\omega$ for $\mu$-almost every $\omega$.
\steps{D.11}
\end{lemma}
\begin{proof}
Write $\Gamma_D$ for the kernels in both cases, and $\mathcal O_D$ for the events that depend only on what $\Gamma_D$ does not resample. Let $D$ be finite and $J\in\mathcal I$. Given $\varepsilon>0$ there is an event $J'$ depending on finitely many coordinates with $\mu(J\triangle J')<\varepsilon$; a suitable shift $\theta_v^{-1}J'$ is in $\mathcal O_D$, and $\mu(J\triangle\theta_v^{-1}J')=\mu(J\triangle J')<\varepsilon$ as $J$ and
$\mu$ are invariant. So $J$ agrees up to a null set with an event $J''\in\mathcal O_D$. For bounded measurable $u$, as $\Gamma_D$ leaves alone what generates $\mathcal O_D$, $\mu(1_{J''}u)=\mu(\Gamma_D(1_{J''}u))=\mu(1_{J''}\Gamma_Du)$. Hence $\mu(u|\mathcal I)=\mu(\Gamma_Du|\mathcal I)$ almost surely. Apply this to $u=1_A$ for the $A$ in a countable generating algebra and to the countably many finite $D$: $\mu^\omega\Gamma_D=\mu^\omega$ for all $D$, for almost every $\omega$. Admissibility
has $\mu$-probability one, hence $\mu^\omega$-probability one for almost every $\omega$.
\steps{D.11}
\end{proof}

\subsection{The floor}\label{mea:app:floor}

\begin{proof}[Proof of Proposition~\ref{mea:prop:floor}]
(a) Put $a_N=-N^{-2}\log Z_N$, which lies in $[-\log\Sigma,0]$ by Lemma~\ref{mea:lem:Z}. Restricting the sum to $h=0$ on $B_{M'}\setminus B_M$ gives $Z_{M'}\ge Z_M$ for $M'\ge M$. The $k^2$ translates of $B_N$ by $(N+\kappa)(i,j)$, $0\le i,j<k$, lie in $B_{k(N+\kappa)}$, and no edge joins two of them, because points of different translates differ by at least $\kappa+1$ in some coordinate. Restricting the sum to $h=0$ off the
translates gives $Z_{k(N+\kappa)}\ge Z_N^{k^2}$. For fixed $N$ and $M\ge N+\kappa$ let $k=\lfloor M/(N+\kappa)\rfloor$; then $a_M\le(k^2/M^2)N^2a_N$, so $\limsup_Ma_M\le(N/(N+\kappa))^2a_N$ for every $N$, and $\limsup a_M\le\liminf a_N$. In particular $-\log Z_{N-2\kappa}=\ell N^2+o(N^2)$.

(b) Let $B'=\{\kappa,\dots,N-1-\kappa\}^2$. Then $|Y|=N^2-(N-2\kappa)^2=4\kappa(N-\kappa)$. All neighbours of $B'$ lie in $B_N$, so $I(B_N)$ is the disjoint union of $I(Y)$ and $E(B')$. Let $M$ be the measure on $\Z^{B_N}$ with weights $e^{-H_{B_N}(h)}\prod_{y\in Y}2^{-|h(y)|}$. Sum first over the heights on $B'$, given the heights $\psi$ on $Y$: the inner sum is
$Z_{B'}(\psi)\le Z_{B'}(0)=Z_{N-2\kappa}$ by Lemma~\ref{mea:lem:zero}. The remaining sum over $\psi$ of $e^{-H_Y(\psi)}\prod_y2^{-|\psi(y)|}$ is at most $3^{|Y|}$, as $H_Y\ge0$ and $\sum_a2^{-|a|}=3$. So $0<M(\Z^{B_N})\le3^{|Y|}Z_{N-2\kappa}$, the mass being positive because $h=0$ has weight $1$. Since $S(\rho)$ and the means are finite and $H_{B_N}\ge0$,
\[
\mathcal H(\rho|M)=F_{B_N}(\rho)+(\log2)\sum_{y\in Y}\E_\rho|h(y)|,
\]
both sides being infinite if $\E_\rho H_{B_N}=\infty$. By Lemma~\ref{mea:lem:entropy}(a) the left side is at least $-\log M(\Z^{B_N})$, which gives \eqref{mea:eq:box}.

(c) \emph{Entropy.} Order $\Z^2$ lexicographically; let $\mathcal F^-$ be generated by the heights at the $x<0$, and let $P_k$ be the set of the $x<0$ in $[-k,k]^2$. By the chain rule, $S(\rho\text{ on }B_N)$ is the sum over $x\in B_N$ of the conditional entropies of $h(x)$ given the heights at the earlier points of $B_N$. Each is at least $S_\rho(h(0)|\mathcal F^-)$ by shift-invariance and Lemma~\ref{mea:lem:shannon}(b). If
$x+[-k,k]^2\subset B_N$, it is at most $S_\rho(h(0)|h\text{ on }P_k)$, and the at most $4kN$ other terms are at most $S_\rho(h(0))<\infty$. As $k\to\infty$ the upper bound tends to $S_\rho(h(0)|\mathcal F^-)$ by Lemma~\ref{mea:lem:shannon}(c). So
\begin{equation}\label{mea:eq:sformula}
s(\rho)=S_\rho(h(0)|\mathcal F^-)\in[0,S_\rho(h(0))].
\end{equation}
\emph{Energy.} Let $d_i=(\alpha,\beta)$ and $N>\kappa$. There are $(N-|\alpha|)(N-|\beta|)$ edges of class $i$ in $I(B_N)$, and the mean of $V_i$ is the same on all of them; so $N^{-2}\E_\rho H_{B_N}\to e(\rho)$, also when this is infinite. Hence $f(\rho)$ exists and equals $e(\rho)-s(\rho)$. Finally divide \eqref{mea:eq:box} by $N^2$: the sum over $Y$ is $|Y|\,\E_\rho|h(0)|$ with $|Y|\le4\kappa N$, and
$-\log Z_{N-2\kappa}=\ell N^2+o(N^2)$. So $f(\rho)\ge\ell$.
\steps{D.13, D.14, D.15, D.16}
\end{proof}

\subsection{Averaging and tiling}\label{mea:app:average}

\begin{proof}[Proof that $\mu$ is a shift-invariant Gibbs measure with $\E_\mu|h(x)|\le C$]
Under the law of $\theta_vh$ with $h$ distributed according to $\nu_N$, the height at $x$ is the old height at $x+v$, which is $0$ off $B_N$ and has mean modulus at most $C$ by \eqref{hyp:local} otherwise. So $\E_{\mu_N}|h(x)|\le C$, and by Markov's inequality the laws $\mu_N$ are tight on finite windows, uniformly in $N$. Choose a subsequence along which $\mu_N(h=a\text{ on }W)$ converges for all finite $W$ and all $a\in\Z^W$. The limits sum to one over $a$ by tightness;
they are consistent, since for $W\subset W'$ Fatou's lemma gives one inequality between the limit for $W$ and the sum of the limits for $W'$, and both sides have total sum one. So they define a probability $\mu$ on $\Omega$. Point masses that converge to those of a probability converge in $\ell^1$ (Scheff\'e's lemma), so $\mu_N(u)\to\mu(u)$ along the subsequence for every bounded $u$ that depends on finitely many heights. Fatou's lemma gives $\E_\mu|h(x)|\le C$. The law $\mu_N$ and its image under a fixed shift $\theta_u$ are averages over $B_N$ and $B_N+u$, so they differ in total
variation by at most $N^{-2}|B_N\triangle(B_N+u)|\to0$; hence $\mu$ is shift-invariant.

\emph{Admissibility.} Let $xy$ be an edge and $v\in B_N$. The shifted edge either meets $B_N$, and then its energy is finite $\nu_N$-almost surely, or it joins two zeros. So the event that $xy$ has infinite energy has $\mu_N$-probability $0$; as it depends on two heights only, its $\mu$-probability is $0$ too.

\emph{Gibbs property.} Let $D$ be finite, $W\supset D\cup\partial D$ finite, and $u$ the indicator of $\{h=a\text{ on }W\}$. Then $\gamma_Du$ is bounded by $1$ and depends on the heights on $W$ only. If $D+v\subset B_N$, then $\nu_N\gamma_{D+v}=\nu_N$, because the weight of $\nu_N$ is the product over $E(D+v)$ times a factor that does not depend on the heights in $D+v$; so $u$ and $\gamma_Du$ have the same mean under the law of $\theta_vh$. The number of
$v\in B_N$ with $D+v\not\subset B_N$ is $O(N)$. So $|\mu_N(u)-\mu_N(\gamma_Du)|=O(1/N)$ and $\mu(u)=\mu(\gamma_Du)$. The indicators $u$ determine a law.
\steps{D.18, D.19}
\end{proof}

\begin{proof}[Proof of \eqref{mea:eq:identity} and \eqref{mea:eq:tiling}]
We have $\nu_N(h)=e^{-H^+(h)}/Z_N$. As $te^{-t}\le(2/e)e^{-t/2}$, the mean of $H^+$ is at most $(2/e)Z_N^{-1}\sum_he^{-H^+(h)/2}$. The potentials $V_i/2$ have the summable weights $w_i^{1/2}$ (Lemma~\ref{mea:lem:V}(b)), so this sum is finite by Lemma~\ref{mea:lem:Z} applied to them. Taking means in $-\log\nu_N(h)=H^+(h)+\log Z_N$ gives \eqref{mea:eq:identity}.

The set $\mathcal V_N$ is $\{-(k-1),\dots,N-1\}^2$. Fix $a\in B_k$. The boxes $v+B_k$, $v\in a+k\Z^2$, tile $\Z^2$. An edge that does not meet $B_N$ joins two zeros and has energy $0$, so the sum of the energies $H_{v+B_k}$ over $v\in\mathcal V_N\cap(a+k\Z^2)$ is at most $H^+$. These boxes cover $B_N$ and $h$ is constant off $B_N$, so by subadditivity (Lemma~\ref{mea:lem:shannon}(b), with one variable for each box) the sum of the entropies is at
least $S(\nu_N)$. All these quantities are finite. So the sum of $F_{v+B_k}(\nu_N)$ over these $v$ is at most $\E_{\nu_N}H^+-S(\nu_N)=-\log Z_N$; sum over the $k^2$ choices of $a$.
\steps{D.17, D.20}
\end{proof}

\subsection{Entropy of ergodic components}\label{mea:app:components}

\begin{lemma}[Entropy per site and components]\label{mea:lem:entropycomp}
Let $\mu$ be a shift-invariant law on $\Omega$ with $\E_\mu|h(0)|<\infty$, $\mu^\omega$ its ergodic components and $\mathcal F^-$ the lexicographic past in \eqref{mea:eq:sformula}. Every event of $\mathcal I$ agrees up to a $\mu$-null set with an event of $\mathcal F^-$, and $s(\mu)\le\int s(\mu^\omega)\mu(d\omega)<\infty$.
\steps{D.22, D.23}
\end{lemma}
\begin{proof}
Let $J\in\mathcal I$ and $\varepsilon>0$, and let $J'$ depend on the heights in a finite box $W$ with $\mu(J\triangle J')<\varepsilon$. For $v=(-j,0)$ with $j$ large, $W+v$ lies in the past; so $\theta_v^{-1}J'\in\mathcal F^-$, and $\mu(J\triangle\theta_v^{-1}J')<\varepsilon$ by invariance. This is the first claim.

By \eqref{mea:eq:sformula}, the first claim and Lemma~\ref{mea:lem:shannon}(b), $s(\mu)=S_\mu(h(0)|\mathcal F^-)=S_\mu(h(0)|\mathcal F^-\vee\mathcal I)\le S_\mu(h(0)|\mathcal G_k)$, where $\mathcal G_k$ is generated by $\mathcal I$ and the heights on $P_k$. Conditioning on $\mathcal I$ first, one finds that the conditional law of $h(0)$ given $\mathcal G_k$ is, at $\omega$, the conditional law of $h(0)$ given the heights on $P_k$ under $\mu^\omega$; so
\[
S_\mu(h(0)|\mathcal G_k)=\int S_{\mu^\omega}(h(0)|h\text{ on }P_k)\,\mu(d\omega).
\]
As $k\to\infty$ the integrand decreases to $S_{\mu^\omega}(h(0)|\mathcal F^-)=s(\mu^\omega)$, for almost every $\omega$. It is dominated by $S_{\mu^\omega}(h(0))\le\log3+(\log2)\E_{\mu^\omega}|h(0)|$, which is $\mu$-integrable. Dominated convergence gives the claim.
\steps{D.22, D.23}
\end{proof}

\subsection{Measurability and shifts of clusters}\label{mea:app:measurable}

The event that $x$ and $y$ are joined by an open path that avoids a given finite set $K$ of vertices is a countable union, over finite paths, of events that depend on finitely many coordinates. As balls of $T$ are finite, the event that the component of $x$ in the graph of the vertices off $K$ with the open edges between them is infinite is, for
$x\notin K$, a countable combination of such events. With $K=\emptyset$ it follows that $\{x\in\mathcal T_c^\pm\}$ is measurable, and so is the event that there are at least $j$ infinite clusters with $g<0$: it is the union over $j$-tuples of vertices of the events that all of them lie in $\mathcal T_c^-$ and no two are joined by an open path. The law $Q$ is shift-invariant, since $\nu$ is and the reserves are independent and identically distributed. As $V_{e+v}=V_e$, the values
of $\mathrm{En}$, $\mathrm{Ex}$, $t$ and $g$ at the shifted triple $\theta_v(\varphi^1,\varphi^2,r)$ are those at the shifted edge or vertex for the old triple; so the states of the edges, the clusters and the regions $\mathcal T_c^\pm$ are carried along by shifts. \steps{D.25}

\subsection{The exchanged system is a Gibbs measure}\label{mea:app:rhogibbs}

\begin{proof}[Proof of Lemma~\ref{mea:lem:rhogibbs}]
What has to be shown is \eqref{mea:eq:gain}; the conclusion was drawn in the main text. The idea is that resampling a law $\rho$ that is not Gibbs in one window lowers its relative entropy by a fixed amount, and that in disjoint windows these amounts add up.

\emph{The window.} By Lemma~\ref{mea:lem:rho}(a), $\psi^1$ and $\psi^2$ are admissible under $\rho$. If $\rho$ is not a Gibbs measure for triples, then $\rho\Gamma_D\ne\rho$ for some finite $D$, and there is a finite $W$ containing $D$ and $\partial D$ such that the marginals $\rho_W$ and $(\rho\Gamma_D)_W$ (heights on $W$, reserves on $I(W)\supset E(D)$) differ. Let $j=\min(1,\mathcal H(\rho_W|(\rho\Gamma_D)_W))>0$.

\emph{Many windows.} Let $W$ lie in a translate of $\{0,\dots,q-1\}^2$. For $N\ge4\kappa+q$ the inner square $B_N\setminus Y$, of side $N-2\kappa$, contains $\lfloor(N-2\kappa)/q\rfloor^2\ge N^2/(16q^2)$ disjoint translates of that square. So there are $n\ge c'N^2$ disjoint translates $W_i=W+v_i$ in $B_N\setminus Y$, $c'=1/(16q^2)$. Let $D_i=D+v_i$, let $y_i$ be the heights on $D_i$ together with the reserves on $E(D_i)$, and $x$ all other coordinates
on $B_N$. As $E(D_i)\subset I(W_i)$, the sets $E(D_i)$ are disjoint, and an edge has ends in at most one $D_i$. Let $\mathcal K_i(x,dy_i)$ be the law of $y_i$ under $\Gamma_{D_i}$; it depends only on the heights on $\partial D_i\subset W_i$. (Where $Z_{D_i}(h^1)$ or $Z_{D_i}(h^2)$ vanishes, take for $\mathcal K_i(x,\cdot)$ the law with all heights $0$ on $D_i$ and independent exponential reserves; the set of these $x$ has measure $0$ for $\widehat M_{B_N}$ and for the measure $M_1$
below.) The density $e^{-\sum t(e)}$ is a product over edges. Collecting the edges of each $E(D_i)$ gives
\[
\widehat M_{B_N}(dx,dy)=M_1(dx)\prod_i\mathcal K_i(x,dy_i),
\]
where $M_1$ contains the weights of the remaining edges, the factors $2^{-|h^1(y)|-|h^2(y)|}$, $y\in Y$, and $\prod_iZ_{D_i}(h^1)Z_{D_i}(h^2)$. It is finite and nonzero, with the mass of $\widehat M_{B_N}$.

\emph{Resampling.} Let $\rho_x$ be the law of $x$ under $\rho$ and $\rho'(dx,dy)=\rho_x(dx)\prod_i\mathcal K_i(x,dy_i)$. The chain rule, used for $\rho$ and for $\rho'$, gives
\[
\mathcal H(\rho_{B_N}|\widehat M_{B_N})=\mathcal H(\rho'|\widehat M_{B_N})+\int\rho_x(dx)\,\mathcal H\Bigl(\rho(dy|x)\Bigm|\prod_i\mathcal K_i(x,\cdot)\Bigr).
\]
By Lemma~\ref{mea:lem:entropy}(e) the integral is at least $\sum_i\int\rho_x(dx)\,\mathcal H(\rho(dy_i|x)|\mathcal K_i(x,\cdot))$, and by the chain rule the $i$-th term is the relative entropy of the law of $(x,y_i)$ under $\rho$ with respect to $\rho_x(dx)\mathcal K_i(x,dy_i)$. Project both laws to the coordinates on $W_i$. The first becomes $\rho_{W_i}$. Since $\psi^1,\psi^2$ are admissible under $\rho$, the partition functions $Z_{D_i}(\psi^1)$ and
$Z_{D_i}(\psi^2)$ are positive almost surely, and the second becomes $(\rho\Gamma_{D_i})_{W_i}$. By Lemma~\ref{mea:lem:entropy}(d) and the shift-invariance of $\rho$ the $i$-th term is at least $\mathcal H(\rho_W|(\rho\Gamma_D)_W)\ge j$. This is \eqref{mea:eq:gain} with $k_0=c'j$.

\emph{Conclusion.} By Lemma~\ref{mea:lem:entropy}(a) and the bound $(3^{|Y|}Z_{N-2\kappa})^2$ for the mass of $\widehat M_{B_N}$, $\mathcal H(\rho'|\widehat M_{B_N})\ge2\ell N^2+o(N^2)$; nothing else about $\rho'$, which need not be shift-invariant, is used. As $\rho$ is shift-invariant with finite means, the sum in \eqref{mea:eq:Ftriple} is at most $4\kappa N$ times a constant. So $F_{B_N}(\rho)\ge(2\ell+k_0)N^2-o(N^2)$, which contradicts \eqref{mea:eq:rhoupper}.
\steps{D.36, D.37, D.38}
\end{proof}

\subsection{Branching boxes}\label{mea:app:branching}

\begin{proof}[Proof of Lemma~\ref{mea:lem:branch}]
That $\Lambda$ is branching is an event: it says that for one of the finitely many nonempty $K\subset\Lambda$, connected by open edges between its own points, $g(y)<0$ for every $y$ joined to $K$ by an open path, and there are three vertices off $K$, each joined to a point of $K$ by an open edge, whose components off $K$ are infinite and different (see Appendix~\ref{mea:app:measurable}).

As $\mathcal N=\infty$, for some $k$ the probability that three different old clusters meet $L_k$ is $>1/2$. Choose $n>k$ with $\tau(U_{n,k})>1/2$, and let $E$ be the intersection of the two events. For $o\in E$ the three clusters $\mathcal C_1,\mathcal C_2,\mathcal C_3$ lie in one new cluster $\mathcal C$, by Lemma~\ref{mea:lem:join}(d). Each $\mathcal C_i\setminus L_n$ has an infinite component. It is connected by open edges with both ends off $L_n$, where $\Theta_n$ changes
nothing. For different $i$ these components lie in different components of $\mathcal C\setminus L_n$, since by Lemma~\ref{mea:lem:join}(b) a component of $\mathcal C\setminus L_n$ lies in one cluster of $o$. So $\mathcal C\setminus L_n$ has at least three infinite components.

The set $\mathcal C\cap L_n$ is finite and nonempty but need not be connected. As $\mathcal C$ is connected, there is a finite set $K\subset\mathcal C$ that contains it and is connected by open edges between its own points: add the vertices of finitely many paths in $\mathcal C$. Each of the three infinite components has an infinite component after the removal of the finite set $K$, and since $\mathcal C\setminus K\subset\mathcal C\setminus L_n$, these lie in different components of
$\mathcal C\setminus K$. So for $\Theta_n(o)$ some box $\{-R,\dots,R\}^2$ is branching, with $R$ depending on $o$. The event that some such box is branching therefore contains $\Theta_n(E)$, which has positive probability by Lemma~\ref{mea:lem:cone}(e). These events increase with $R$, so for some fixed $R$ the probability is positive.
\steps{D.45}
\end{proof}

\begin{proof}[Proof of Lemma~\ref{mea:lem:count}]
We contract $\mathcal C$ to a finite graph and count the leaves of a tree in it. Let $\mathcal J$ be the set of the components of $\mathcal C\setminus(K_1\cup\dots\cup K_j)$. As $\mathcal C$ is connected, each of them has a vertex adjacent in $\mathcal C$ to some $K_i$; so $\mathcal J$ is finite. Call the infinite elements of $\mathcal J$ \emph{marked}.

\emph{Every marked component meets $\partial\Lambda$.} Let $J$ be marked. It is infinite, so it is not contained in $\Lambda$. If it meets $\Lambda$, a path in $J$ from $\Lambda$ to its complement contains a vertex of $\partial\Lambda$. If it does not, its vertex adjacent to some $K_i\subset\Lambda$ is in $\partial\Lambda$. As the elements of $\mathcal J$ are disjoint, $|\mathcal C\cap\partial\Lambda|$ is at least the number of marked elements.

\emph{There are at least $j+2$ marked components.} Let $\mathcal G$ be the finite graph whose nodes are $K_1,\dots,K_j$ and the elements of $\mathcal J$, two nodes being joined if an edge of $\mathcal C$ joins them. It is connected, and the components of $\mathcal G$ minus the node $K_i$ correspond to the components of $\mathcal C\setminus K_i$. An infinite component of $\mathcal C\setminus K_i$ is a union of finitely many nodes, so it contains a marked one, the sets $K_l$ being finite. So
$\mathcal G$ minus $K_i$ has at least three components that contain marked nodes. Let $\mathcal S$ be a spanning tree of $\mathcal G$. Each component of $\mathcal G$ minus $K_i$ is a union of components of $\mathcal S$ minus $K_i$, so at least three components of $\mathcal S$ minus $K_i$ contain marked nodes. Let $\mathcal S_1$ be the union of all paths in $\mathcal S$ between marked nodes; it is a tree whose leaves are marked. For three marked nodes in different components of $\mathcal S$ minus $K_i$, the paths
between them pass through $K_i$ and use three different neighbours of $K_i$. So each $K_i$ is a node of $\mathcal S_1$ of degree at least three. In a finite tree with at least two nodes the sum of $(\text{degree}-2)$ over all nodes is $-2$; so the number of leaves is $2$ plus the sum of $(\text{degree}-2)$ over the nodes of degree at least three, which is at least $2+j$.
\steps{D.46}
\end{proof}

\subsection{Tail components, their means and the offset}\label{mea:app:tail}

\begin{proof}[Proof of Lemma~\ref{mea:lem:tailcomp}]
\emph{Convergence.} For $J\in\mathcal O_{L_n}$ and an event $A$, $\nu\gamma_{L_n}=\nu$ gives $\nu(A\cap J)=\nu(1_J\gamma_{L_n}(A|\cdot))$, because $\gamma_{L_n}$ leaves the heights off $L_n$ alone. On the event $\{Z_{L_n}>0\}$, which has probability one, $\gamma_{L_n}(A|\cdot)$ is a function of the heights off $L_n$. So $\gamma_{L_n}(A|\cdot)=\nu(A|\mathcal O_{L_n})$ almost surely. In $L^2(\nu)$ these are the projections of $1_A$ on the decreasing closed subspaces $L^2(\mathcal O_{L_n})$, so
they converge to the projection on the intersection. An element of the intersection has for each $n$ an $\mathcal O_{L_n}$-measurable version $u_n$, and $\limsup_nu_n$ is a $\mathrm{TAIL}$-measurable version; so the intersection is $L^2(\mathrm{TAIL})$, and the limit is $\nu(A|\mathrm{TAIL})$. By a diagonal choice there is a sequence $n_i$ such that, for $\nu$-almost every $\phi$, $\gamma_{L_{n_i}}(A|\phi)\to\nu^\phi(A)$ for all $A$ in a countable generating algebra $\mathcal A_0$.

\emph{Gibbs property and means.} For $J\in\mathrm{TAIL}$, a finite $D$ and bounded $u$, $\nu(1_Ju)=\nu(1_J\gamma_Du)$, since $J\in\mathcal O_D$. So $\nu(u|\mathrm{TAIL})=\nu(\gamma_Du|\mathrm{TAIL})$. With $u=1_A$, $A\in\mathcal A_0$, and all finite $D$ this gives $\nu^\phi\gamma_D=\nu^\phi$ for all $D$, for almost every $\phi$. Admissibility and finite means are inherited because $\nu=\int\nu^\phi\nu(d\phi)$.

\emph{Extremality.} The argument is that of Lemma~\ref{mea:lem:components}. For $A\in\mathcal A_0$ let $g_A=\limsup_i1_{\{Z_{L_{n_i}}>0\}}\gamma_{L_{n_i}}(A|\cdot)$, a $\mathrm{TAIL}$-measurable version of $\nu(A|\mathrm{TAIL})$. For almost every $\phi$, with $p=\nu^\phi$ and for all $A\in\mathcal A_0$: $p$ is Gibbs, $g_A(\phi)=p(A)$, $\gamma_{L_{n_i}}(A|\cdot)\to g_A$ $p$-almost surely, and $\int(g_A-g_A(\phi))^2dp=0$. For $J\in\mathrm{TAIL}$ we have
$p(A\cap J)=\int_J\gamma_{L_{n_i}}(A|\cdot)\,dp$ for all $i$, and in the limit $p(A\cap J)=p(A)p(J)$. This extends to all events $A$, and $A=J$ gives $p(J)\in\{0,1\}$.
\steps{D.49, D.50}
\end{proof}

\begin{proof}[Proof of Lemma~\ref{mea:lem:oneempty}]
Let $\nu_1,\nu_2$ be extremal Gibbs measures and $J=\{\mathcal T_c^+=\emptyset\}$. Open and closed edges, clusters and the regions are defined by the same words for every triple, an edge with $\mathrm{En}(e)=\infty$ being closed; with this convention Lemma~\ref{mea:lem:sign} holds for every triple. For every $n$ the event $J$ is determined by the heights off $L_n$ and the reserves of the edges not meeting $L_n$. Indeed $\mathcal T_c^+$ is nonempty if and only if there is an infinite connected set of
vertices off $L_n$, joined by open edges not meeting $L_n$, with $g>0$: an infinite cluster minus the finite set $L_n$ has an infinite component, and the converse is clear.

For fixed $(h^2,r)$ the section of $J$ in $h^1$ is therefore a tail event, and it has $\nu_1$-probability $u(h^2,r)\in\{0,1\}$. By Fubini's theorem $u$ is measurable with respect to the $h^2(x)$, $x\notin L_n$, and the $r(e)$, $e\notin E(L_n)$, for every $n$. So for fixed $r$ the event $\{h^2:u(h^2,r)=1\}$ is a tail event, of $\nu_2$-probability $u'(r)\in\{0,1\}$. Finally $u'$ is measurable with respect to the $r(e)$, $e\notin E(L_n)$, for every $n$, and by Kolmogorov's zero-one law it is almost surely constant. So $P(J)\in\{0,1\}$; the same holds for $\mathcal T_c^-$.

Since $Q=\iint(\nu^{\phi^1}\times\nu^{\phi^2}\times\pi)\,\nu(d\phi^1)\nu(d\phi^2)$, Proposition~\ref{mea:prop:coex} gives, for almost every $(\phi^1,\phi^2)$ and all of the countably many $c$, $P(\mathcal T_c^+\ne\emptyset,\ \mathcal T_c^-\ne\emptyset)=0$. If neither $P(\mathcal T_c^+=\emptyset)$ nor $P(\mathcal T_c^-=\emptyset)$ were $1$, both would be $0$, and both regions would be almost surely nonempty: a contradiction.
\steps{D.51}
\end{proof}

\begin{proof}[Proof of \eqref{mea:eq:equiv} and of the statements beside it]
The $\sigma$-algebra $\mathrm{TAIL}$ is mapped to itself by shifts, since each $L_n+v$ lies in some $L_{n'}$. For $J\in\mathrm{TAIL}$ and an event $A$, shift-invariance of $\nu$ gives
\[
\nu(\theta_v^{-1}A\cap\theta_v^{-1}J)=\nu(A\cap J)=\int_J\nu^\phi(A)\,\nu(d\phi)=\int_{\theta_v^{-1}J}\nu^{\theta_v\phi}(A)\,\nu(d\phi).
\]
So $\phi\mapsto\nu^{\theta_v\phi}(A)$ is a version of $\nu(\theta_v^{-1}A|\mathrm{TAIL})$, as is $\phi\mapsto\nu^\phi(\theta_v^{-1}A)$. By uniqueness of conditional laws $\nu^{\theta_v\phi}$ is the image of $\nu^\phi$ under $\theta_v$, for almost every $\phi$ and all $v$; this gives the statement on means. Next, $\bar h(\cdot;x)=\E_\nu[h(x)|\mathrm{TAIL}]$, which is integrable with mean $\E_\nu h(0)$. Finally $(\phi^1,\phi^2)\mapsto P(\mathcal T_c^+=\emptyset)$ is measurable, so
$b$, the least $c$ for which it is $1$, is measurable. The law $P$ for $(\theta_v\phi^1,\theta_v\phi^2)$ is the image under $\theta_v$ of the law $P$ for $(\phi^1,\phi^2)$, as $\pi$ is shift-invariant, and $\mathcal T_c^+$ is carried along by shifts; so $b$ is the same for both pairs.
\steps{D.55}
\end{proof}
\space%
\section{Proofs for the block law}\label{blk:app}

This appendix contains the proofs that Section~\ref{blk:sec} postponed: the drawing of the graph of vertices, edges and faces, the
monotonicity of the law of a block, the description of the clusters, and the two general lemmas on mixing and on Gibbs measures. The proof of
monotonicity is the one with a point of its own; the others are bookkeeping. The notation is that of Section~\ref{blk:sec}.

\subsection{The graph of vertices, edges and faces}\label{blk:app:graph}

\begin{proof}[Proof of Lemma~\ref{blk:lem:graph}(b)]
\emph{The graph.} By the definition of $\widehat G$ and part (a) every pair of elements is joined at most once, so $\widehat G$ is simple. It is
connected: $G$ is connected, an edge of $G$ gives in $\widehat G$ the path from one end over the edge to the other end, and each edge and each
face is adjacent to a vertex of $G$. It is locally finite, because the degrees in $G$ are finite and the faces are bounded by finite cycles.
The group acts freely on vertices, edges and faces, with finitely many orbits, as noted after Definition~\ref{def:blocks}.

\emph{The drawing.} Represent an edge $e$ of $G$ by an interior point $p_e$ of the arc $e$, and use the two halves of the arc as the curves
from $p_e$ to the two ends. Consider a face $f$, bounded by the cycle $C$. It is the inside of $C$. It is not the outside, since otherwise all of
$G$ would lie in the closed inside of $C$, a bounded set, while the vertices $o+v$, $v\in\Lambda_G$, are unbounded. So $f$ is the inside of a
simple polygon $P$. As vertices of $P$ we count the corners of $f$, the bends of the arcs and the points $p_e$ on the boundary; thus angles of
$180$ degrees are allowed. We have to join a point $p_f$ of $f$ to the corners of $f$ and to the points $p_e$ on its boundary by arcs in $f$
that are disjoint except at $p_f$.

We first show that $P$, with these vertices, has a triangulation by diagonals, a diagonal being a segment between two vertices whose relative
interior lies inside $P$. Meisters \cite[p.~650]{Mei75} obtains such triangulations by cutting off ears, which exist by his Two Ears Theorem \cite[p.~648]{Mei75}, and the diagonal $vq$ found below is also used in his proof \cite[p.~649, Case~2]{Mei75}. We include a short proof in which angles of $180$ degrees are allowed. A diagonal cuts $P$ into two simple polygons with fewer vertices, so by induction it is enough to find one diagonal
if $P$ has more than three vertices. Let $v$ be a vertex that is a corner of the convex hull of $P$; the angle of $P$ at $v$ is less than $180$
degrees. Let $u,w$ be the neighbours of $v$ on $P$, and let $\Delta$ be the closed triangle $uvw$.

Suppose first that $\Delta$ contains further vertices of $P$, and let $q$ be one of those with the largest distance from the line $uw$. As $P$ is simple,
$q$ is not on the sides $vu$ and $vw$. The line through $q$ parallel to $uw$ (the line $uw$ itself if $q$ is on it) cuts off from $\Delta$ a triangle $\Delta'$ with the corner $v$,
and $q$ is a relative interior point of the side $s$ of $\Delta'$ opposite to $v$. No vertex of $P$ is in the interior of $\Delta'$. So an edge of $P$
that met this interior would meet the boundary of $\Delta'$ in two points, not both on $s$, and hence would meet one of the other two sides of $\Delta'$ off $s$; these are parts of $vu$ and $vw$, and as $P$ is simple no other
edge meets them there, while $vu$ and $vw$ themselves do not meet the interior. So no edge meets the interior of $\Delta'$, and since near $v$ this interior
is inside $P$, all of it is. It contains the relative interior of the segment $vq$, which is therefore a diagonal.

Suppose now that $\Delta$ contains no further vertex. The same argument with $\Delta'=\Delta$ and $s=uw$ shows that the interior of $\Delta$ is inside
$P$ and meets no edge. An edge that met the relative interior of $uw$ would then lie on the line $uw$; since no vertex lies between $u$ and $w$, it would contain $u$
and $w$, so it would be the edge $uw$, and $P$ would be a triangle. So no edge meets the relative interior of $uw$, which is therefore inside $P$, and $uw$ is a diagonal.

Now let $P'$ be a strictly convex polygon with the same number of vertices, in the same cyclic order. It has the triangulation with the same
combinatorics. The affine maps between corresponding triangles agree on common sides, so they form a homeomorphism of $P$ onto $P'$. In $P'$ the
straight segments from an interior point to the vertices are disjoint except at that point; their preimages are the arcs we want. The arcs cut $f$ into triangles whose corners are $p_f$, a corner of $f$ and a point $p_e$ next to it on the boundary.

The points $p_e$ are chosen first, for one edge in every orbit of $\Lambda_G$, and translated. Then the construction is made for one face in
every orbit, and translated; this is unambiguous because $\Lambda_G$ acts freely on edges and faces. Different faces are disjoint, so no
crossings arise.
\steps{AV I.1}
\end{proof}

\subsection{Monotonicity of the block law}\label{blk:app:monotone}

The proof of Lemma~\ref{blk:lem:monotone} raises the heights one at a time and by one, and compares the probabilities of up-sets. While the
signs do not change, this is a matter of the monotonicity of the gap, Lemma~\ref{blk:lem:gap}, and, as long as no height is above $0$, of the monotonicity in
$x_1,x_2,x_3$ of the sums $T_K$ defined below. Inequality \eqref{blk:eq:twotone} is needed only when the number of heights above $0$ changes from none to one.

\begin{proof}[Proof of Lemma~\ref{blk:lem:monotone}]
One passes from $h$ to $h'$ on $B$ by finitely many raises of a single height by $1$. All integer values of the heights on $B$ are allowed, and
domination is transitive. So let $h'$ arise from $h$ by one such raise. An increasing function on the finite set $\mathcal J_B$ is a constant
plus a sum of increments, which are at least $0$, times indicators of up-sets. So it suffices to compare the probabilities of up-sets
$\mathcal U$. A non-empty up-set contains the state ``all''.

\emph{Edge blocks.} $X_B$ is ``all'' with probability $1-\chi(a,b)$ if both heights are at most $0$, and with probability $0$ otherwise. A
raise after which both heights are still at most $0$ lowers a depth, so it does not lower $\chi(a,b)$, by Lemma~\ref{blk:lem:gap}(i). Any
other raise leads to probability $0$.

\emph{Triangle blocks.} The non-empty up-sets are the full set and the sets $\mathcal U_K$ of \eqref{blk:eq:upsets}, where $K=\emptyset$ and
$K=\{1,2,3\}$ are allowed. We distinguish cases according to the number of heights that are at least $1$. It is $0$ before and after the raise,
or $0$ before and $1$ after, or $1$ before and after, or at least $2$ after the raise.

\emph{No height above $0$, before and after.} A depth falls, so none of $x_1,x_2,x_3$ decreases. All states are allowed, and $\mathcal U_K$ has
the probability $a_*+\sum_{k\in K}a_k=1-T_K$ with
\[
T_K=a_0+\sum_{k\notin K}a_k .
\]
We show that $T_K$, as a function of $(x_1,x_2,x_3)\in(0,1)^3$, is non-decreasing in each variable. If $|K|=3$, then $T_K=a_0$ is the minimum of
the three products $f_1,f_2,f_3$. If $|K|=2$, then $T_K=f_k$ for the index $k\notin K$. Both are non-decreasing. If $K=\{k\}$ and $i,j$ are the
other two indices, then
\[
T_K=f_i+f_j-a_0=\max\bigl(f_j,\ f_i,\ f_i+f_j-f_k\bigr),\qquad f_i+f_j-f_k=x_k(x_i+x_j)-x_ix_j .
\]
This function is continuous, and along a line parallel to an axis it is piecewise polynomial with finitely many pieces. On a piece where it
equals $f_i$ or $f_j$ it is non-decreasing. On a piece where it equals $x_k(x_i+x_j)-x_ix_j$, the product $f_k=x_ix_j$ is the smallest of the
three, so $x_k\ge x_i$ and $x_k\ge x_j$, and the partial derivatives $x_i+x_j$, $x_k-x_j$, $x_k-x_i$ with respect to $x_k$, $x_i$, $x_j$ are at
least $0$. If $K=\emptyset$, then
\[
T_K=f_1+f_2+f_3-2a_0=x_{\max}x_{\mathrm{mid}}+x_{\max}x_{\min}-x_{\mathrm{mid}}x_{\min} .
\]
It is continuous, and in the region of a fixed order of $x_1,x_2,x_3$ its derivatives with respect to $x_{\max}$, $x_{\mathrm{mid}}$,
$x_{\min}$ are $x_{\mathrm{mid}}+x_{\min}$, $x_{\max}-x_{\min}$, $x_{\max}-x_{\mathrm{mid}}$, all at least $0$. The conclusion is the same.

\emph{No height above $0$ before, one after.} The height of a vertex $k$ goes from $0$ to $1$. Its depth is $0$ before and after, so
$x_1,x_2,x_3$ do not change. After the raise $X_B$ is the pair opposite $k$ with probability $a_k/(a_0+a_k)$, and $0$ otherwise. An up-set that
is not full and does not contain this pair has probability $0$ after the raise. Let $\mathcal U$ be an up-set that is not full and contains the
pair. Before the raise its probability is at least $a_k+a_*$, so we need
\[
\frac{a_k}{a_0+a_k}\le a_k+a_* .
\]
Let $i,j$ be the other two indices. By \eqref{blk:eq:sumone},
\[
(a_0+a_k)(a_k+a_*)-a_k=(a_0+a_k)(a_k+a_*)-a_k(a_0+a_i+a_j+a_k+a_*)=a_0a_*-a_k(a_i+a_j).
\]
At least one of $a_1,a_2,a_3$ is $0$. If $a_k=0$, the right side is $a_0a_*>0$. Otherwise $a_i$ or $a_j$ is $0$, and the right side is at least
$0$ by \eqref{blk:eq:twotone}.

\emph{One height above $0$, before and after.} Let $k$ be the vertex of height $1+c$ and let $i,j$ have the heights $-a,-b$. By
\eqref{blk:eq:onepair}, $X_B$ is the pair opposite $k$ with probability
\[
p=\max\Bigl(0,\ 1-\frac{\chi(a,b)}{\chi(a,c)},\ 1-\frac{\chi(a,b)}{\chi(b,c)}\Bigr),
\]
and $0$ otherwise. If the height at $k$ is raised, $c$ becomes $c+1$, neither $\chi(a,c)$ nor $\chi(b,c)$ increases, and so $p$ does
not increase. If the height at $i$ is raised, then $a\ge1$ becomes $a-1$, and we have to show that $p$ is non-decreasing in $a$. The term
$1-\chi(a,b)/\chi(b,c)$ is, by Lemma~\ref{blk:lem:gap}(i). For the other term write
\[
1-\frac{\chi(a,b)}{\chi(a,c)}=1-e^{-(\mathrm{gap}(a,b)-\mathrm{gap}(a,c))} .
\]
If $b\le c$, it is at most $0$ for all $a$, by Lemma~\ref{blk:lem:gap}(i), and does not affect the maximum. If $b>c$, it is non-decreasing in
$a$ by Lemma~\ref{blk:lem:gap}(ii). So $p$ is non-decreasing in $a$. The same argument applies to $j$.

\emph{At least two heights above $0$ after the raise.} Then at most one height is at most $0$, so $X_B=0$ after the raise by
Lemma~\ref{blk:lem:reflect}(b), and the domination is clear.
\steps{AV I.5}
\end{proof}

\subsection{Clusters are chains of blocks}\label{blk:app:clusters}

\begin{proof}[Proof of Lemma~\ref{blk:lem:clusters}(b), (c)]
(b) Let $j$ be a state of $B$ and $j'$ a state of $B'\ne B$, and let $u\in|j|$ and $u'\in|j'|$ be equal or adjacent. We first show that one of
$u,u'$ is a vertex of $G$. Suppose that neither is, and that one of them, say $u$, is an edge. Two different edges are not adjacent in
$\widehat G$, so either $u'=u$, and then $u$ is an edge of both blocks; or $u'$ is a face adjacent to $u$, and then $u'=B'$ by part (a), so $u$
is an edge of the cycle bounding $B'$, and again an edge of both blocks. This is impossible, as the blocks partition the edges. If $u$ and $u'$
are both faces, they are equal, as two faces are never adjacent, and $B=u=u'=B'$ by part (a), a contradiction.

So, up to exchanging the roles, $u'$ is a vertex of $G$. If $u$ is a vertex, then $u=u'$, as two vertices of $G$ are not adjacent in
$\widehat G$, and this vertex is common. If $u$ is an edge or a face, then $u'$ is an end or a corner of $u$, so $u'\in|j|$ by part (a).

(c) For a class $\mathcal C$ of linked blocks let $U_{\mathcal C}$ be the union of the $|X_B|$, $B\in\mathcal C$. Each of these sets is
connected and contains the joined vertices, by part (a), and linked blocks have a common joined vertex. So $U_{\mathcal C}$ is connected.
Suppose that elements of $U_{\mathcal C}$ and $U_{\mathcal C'}$ with $\mathcal C\ne\mathcal C'$ were equal or adjacent. By (b) there would be
blocks $B\in\mathcal C$ and $B'\in\mathcal C'$ whose sets $|X_B|$, $|X_{B'}|$ have a common vertex of $G$; by part (a) it is in both joined sets,
and $B$ and $B'$ would be linked. So the sets $U_{\mathcal C}$ are the clusters of $\mathcal R_X$.

For the second claim, the vertices of $G$ in $U_{\mathcal C}$ are those of the joined sets of the blocks in $\mathcal C$, by part (a), and a
chain of linked blocks puts them into one class of the relation generated by ``in the joined set of the same $X_B$''. Conversely, two vertices in
the joined set of the same $X_B$ are both in $|X_B|$, so they lie in the same $U_{\mathcal C}$. As the relation is generated by such pairs, each
of its classes is contained in one $U_{\mathcal C}$. The argument for $\mathcal R_Y$ is the same.
\steps{AV I.9}
\end{proof}

\subsection{Facts on mixing}\label{blk:app:mixing}

\begin{proof}[Proof of Lemma~\ref{blk:lem:mixing}]
(a) Let $A,B$ be events and $\varepsilon>0$. There are $A_0,B_0$ in the algebra with $m(A\,\triangle\,A_0)<\varepsilon$ and
$m(B\,\triangle\,B_0)<\varepsilon$. Indeed, the events that have such approximations for every $\varepsilon$ form a $\sigma$-algebra:
complements and finite unions are clear, and a countable union is approximated by its finite partial unions; and this $\sigma$-algebra contains
the algebra. By invariance
\[
|m(A\cap\theta_v^{-1}B)-m(A_0\cap\theta_v^{-1}B_0)|\le2\varepsilon,\qquad |m(A)m(B)-m(A_0)m(B_0)|\le2\varepsilon ,
\]
the first uniformly in $v$. Let $|v|\to\infty$ and then $\varepsilon\to0$.

(b) For two rectangles $A_1\times A_2$ and $B_1\times B_2$ the probability of the intersection of the first with the preimage of the second is
the product of the corresponding probabilities in the two systems, and it converges to the product of the limits. This extends to finite disjoint
unions of rectangles, which form an algebra that generates the events, and (a) applies.

(c) Let $A$ and $B$ depend on finite sets of coordinates. Since the action on $I$ is free, for given $i,i'\in I$ at most one $v$ maps $i$ to
$i'$. So for $|v|$ large the coordinates on which $\theta_v^{-1}B$ depends are disjoint from those of $A$, and the two events are independent.
Events depending on finitely many coordinates form an algebra that generates the events, and (a) applies.

(d) Let $m'$ be the image of $m$ under $f$. As $f$ commutes with the actions, $f^{-1}(\theta_v^{-1}B)=\theta_v^{-1}f^{-1}(B)$. So $m'$ is
preserved, and
\[
m'(A\cap\theta_v^{-1}B)=m\bigl(f^{-1}(A)\cap\theta_v^{-1}f^{-1}(B)\bigr)\longrightarrow m'(A)\,m'(B).
\]

(e) If $\theta_v^{-1}A=A$ for all $v$, then $m(A)=m(A\cap\theta_v^{-1}A)\to m(A)^2$, so $m(A)\in\{0,1\}$.

(f) Approximating $f$ uniformly by simple functions one obtains from mixing that $\mathrm{Cov}(f,f\circ\theta_v)\to0$ as $|v|\to\infty$. The
variance of the average is
\[
(2n+1)^{-4}\sum_{|v|,|v'|\le n}\mathrm{Cov}(f\circ\theta_v,f\circ\theta_{v'}),\qquad
\mathrm{Cov}(f\circ\theta_v,f\circ\theta_{v'})=\mathrm{Cov}(f,f\circ\theta_{v'-v}).
\]
Let $|f|\le M$, let $\varepsilon>0$, and let $R$ be such that $|\mathrm{Cov}(f,f\circ\theta_v)|\le\varepsilon$ for $|v|>R$. At most
$(2n+1)^2(2R+1)^2$ of the pairs have $|v'-v|\le R$. So the variance is at most $\varepsilon+M^2(2R+1)^2/(2n+1)^2$, and it tends to $0$. The mean
of the average is $\E_mf$ by invariance.
\steps{AV II.7}
\end{proof}

\subsection{Resampling given the whole outside}\label{blk:app:gibbs}

The definition of a Gibbs measure tests with functions of finitely many heights. Part (a) of Lemma~\ref{blk:lem:gibbs} removes this
restriction, and part (b) adds the states. The point of (b) is that the states of the pieces that do not meet $D$ depend on the heights off $D$
only, so that they carry no additional information on the heights in $D$.

\begin{proof}[Proof of Lemma~\ref{blk:lem:gibbs}]
(a) The probability $\gamma_D(h_D=c\,|\,\psi)$ depends on $\psi$ only through the heights on $\partial D$, so it is $\mathcal O_D$-measurable in
$\psi$. Fix $c\in\Z^D$, and let $\mathcal A$ be the class of the events $A\in\mathcal O_D$ with
\begin{equation}\label{blk:eq:test}
\nu(\mathbf 1_A\,\mathbf 1\{h_D=c\})=\nu\bigl(\mathbf 1_A\,\gamma_D(h_D=c\,|\,\cdot)\bigr).
\end{equation}
Let $A$ be a cylinder event in $\mathcal O_D$. Then $f=\mathbf 1_A\mathbf 1\{h_D=c\}$ is bounded and depends on finitely many heights, and
$\gamma_Df=\mathbf 1_A\,\gamma_D(h_D=c\,|\,\cdot)$, because under $\gamma_D(\cdot\,|\,\psi)$ the heights off $D$ are those of $\psi$. So
$\nu(f)=\nu(\gamma_Df)$ gives $A\in\mathcal A$. The class $\mathcal A$ contains the whole space and is closed under proper differences and, by
monotone convergence, under increasing unions. The cylinder events in $\mathcal O_D$ are closed under intersections and generate $\mathcal O_D$.
So $\mathcal A=\mathcal O_D$ by the $\pi$-$\lambda$ theorem. By linearity and uniform approximation by simple functions, \eqref{blk:eq:test}
holds with every bounded $\mathcal O_D$-measurable function $k$ in the place of $\mathbf 1_A$.

For $\Phi$ as in the lemma put $\Phi_c(\psi)=\Phi(c,\psi)$, a bounded $\mathcal O_D$-measurable function. Then
$\Phi=\sum_c\mathbf 1\{h_D=c\}\Phi_c$, and $\gamma_D\Phi=\sum_c\gamma_D(h_D=c\,|\,\cdot)\,\Phi_c$ is $\mathcal O_D$-measurable. With $k\,\Phi_c$
in the place of $k$,
\[
\nu(k\,\Phi)=\sum_c\nu\bigl(k\,\Phi_c\,\mathbf 1\{h_D=c\}\bigr)=\sum_c\nu\bigl(k\,\Phi_c\,\gamma_D(h_D=c\,|\,\cdot)\bigr)=\nu(k\,\gamma_D\Phi).
\]
The sums may be exchanged with $\nu$ by dominated convergence, the partial sums being bounded by $\sup|k|\,\sup|\Phi|$.

(b) A piece with a vertex in $D$ contains an edge with an end in $D$; there are finitely many such edges, and each is in one piece. So
$\mathcal B_D$ is finite. Let $k$ be bounded and $\widehat{\mathcal O}_D$-measurable, that is, a measurable function of the outside
$\mathrm{out}$. Let $\tilde k(h)=\E[k\,|\,h]$ be its integral, for fixed heights off $D$, over independent $j_B$ with the laws
$p_B(\cdot\,|\,h)$, $B\notin\mathcal B_D$. These pieces have no vertex in $D$, so $\tilde k$ depends on the heights off $D$ only.

We check that $\tilde k$ is $\mathcal O_D$-measurable. For $k=\mathbf 1\{h\text{ off }D\text{ is in }A\}\prod_{B\in F}\mathbf 1\{j_B=l_B\}$, with
an event $A$ and a finite set $F$ of pieces not in $\mathcal B_D$, we have
$\tilde k=\mathbf 1\{h\text{ off }D\text{ is in }A\}\prod_{B\in F}p_B(l_B\,|\,h)$, and $p_B(l_B\,|\,h)$ is a function of finitely many integer
heights off $D$. The events with such indicators are closed under intersections and generate $\widehat{\mathcal O}_D$, and the events whose
indicator $k$ has an $\mathcal O_D$-measurable $\tilde k$ form a $\lambda$-system. So the $\pi$-$\lambda$ theorem gives the claim for the
indicators of all events of $\widehat{\mathcal O}_D$, and uniform approximation by simple functions gives it for all bounded $k$.

Now fix $c$ and $(i_B)$ and put $\Phi(h)=\mathbf 1\{h_D=c\}\prod_{B\in\mathcal B_D}p_B(i_B\,|\,h)$. Given $h$, the $j_B$ with
$B\in\mathcal B_D$ are independent of those with $B\notin\mathcal B_D$. So
\[
\E\bigl[k\,\mathbf 1\{h_D=c,\ j_B=i_B\text{ for }B\in\mathcal B_D\}\bigr]=\nu(\tilde k\,\Phi)=\nu(\tilde k\,\gamma_D\Phi)
\]
by (a). Moreover
\[
\gamma_D\Phi(h)=\gamma_D(h_D=c\,|\,h)\prod_{B\in\mathcal B_D}p_B\bigl(i_B\,\big|\,(c,h\text{ off }D)\bigr)=q_D\bigl(c,(i_B)\,\big|\,\mathrm{out}\bigr)
\]
is a function of the heights off $D$. So the last member of the previous display is $\E[k\,q_D(c,(i_B)|\mathrm{out})]$, which is the first claim.
For the second write $f$ as the sum over the values of the inside, use the first claim with $k\,f(c,(i_B),\mathrm{out})$ in the place of $k$, and
exchange sum and expectation by dominated convergence.
\steps{AV II.19}
\end{proof}
\space%
\section{Proofs for the mixing measure}\label{abs:app}

This appendix contains the longer proofs of Section~\ref{abs:sec}, in the order in which the statements occur there. The notation is that of
Section~\ref{abs:ssec:setting}.

\subsection{Association and domination from the lattice condition}\label{abs:app:pairs}

The heart of the matter is part~(b). We run two Markov chains, with stationary laws $p$ and $r$, that resample one coordinate at a time. The lattice condition says
that a larger configuration pushes a resampled coordinate upwards, so the two chains can be kept in order.

\begin{proof}[Proof of Lemma~\ref{abs:lem:pairs}]
\emph{Part \textup{(b)}, $I$ finite.} If $S$ is empty, $I$ has one point and $r=p$. Let $S$ be non-empty. In one step of the chain for $p$ we choose $x\in S$ uniformly and replace the value at $x$ by one drawn from the conditional law under $p$ given the other values; likewise for $r$. For $f\in I$ and $k\in I_x$ let $f^k$ be $f$ with the value $k$ at $x$.
Let $f\le g$ and $k,k+1\in I_x$. The lattice condition for $f^{k+1}$ and $g^k$ gives $p(g^{k+1})\,p(f^k)\ge p(f^{k+1})\,p(g^k)$, and $\phi(g^{k+1})\ge\phi(g^k)$. Hence
\[
\frac{r(g^{k+1})}{r(g^k)}\ \ge\ \frac{p(f^{k+1})}{p(f^k)} .
\]
So the conditional law of the new value at $x$ for $r$, given $g$, has larger ratios of consecutive probabilities than the one for $p$, given $f$. A law $\rho'$ on a finite interval whose ratios of consecutive probabilities are larger than those of $\rho$ dominates $\rho$. Indeed $\rho'/\rho$ is then non-decreasing, and for increasing $F$
\[
\sum_kF(k)\rho'(k)-\sum_kF(k)\rho(k)=\tfrac12\sum_{k,l}\rho(k)\rho(l)\,\bigl(F(k)-F(l)\bigr)\Bigl(\frac{\rho'(k)}{\rho(k)}-\frac{\rho'(l)}{\rho(l)}\Bigr)\ge0 .
\]
So if both chains choose the same $x$ and draw the new values as quantiles of one uniform variable, then two chains started at the same point stay ordered, the one for $r$ above.
Both chains are irreducible, since $I$ is a product and single coordinates can be changed at will, and aperiodic, since they stay put with positive probability. Their stationary laws are $p$ and $r$: if $f$ has the law $p$ and the value at a fixed $x$ is redrawn from its conditional law, the law remains $p$. By the convergence theorem for finite Markov chains
\cite[Theorem~5.6.6]{Dur19} the laws of the chains converge to $p$ and $r$. So $r$ dominates $p$.

\emph{Part \textup{(a)}, $I$ finite.} For bounded increasing $F,G$ take $\phi=G+c$ in (b), with a constant $c$ such that $\phi>0$. This gives $\E[F(G+c)]\ge\E[F]\,\E[G+c]$.

\emph{$I$ infinite.} Let $I_n=I\cap[-n,n]^S$. The conditioned law $p(\cdot|I_n)$ satisfies the lattice condition on the finite product $I_n$. Let $n\to\infty$ in $\E[FG|I_n]\ge\E[F|I_n]\,\E[G|I_n]$, and likewise in (b); the functions are bounded and $p(I_n)\to1$.

\emph{Part \textup{(c)}.} If $(s,t)$ and $(s',t')$ are ordered in the same way in both coordinates, there is equality. Otherwise let $s\le s'$ and $t\ge t'$, the other case being an exchange of names. We have to show that $U(t-s')+U(t'-s)\le U(t-s)+U(t'-s')$. Put $m=t'-s'$ and $M=t-s$; then $m\le M$. The numbers $t-s'$ and $t'-s$ lie in $[m,M]$ and have the
sum $m+M$. The function $u\mapsto U(m+u)+U(M-u)$ is convex on $\{0,\dots,M-m\}$ and symmetric, so its maximum is attained at the ends and equals $U(m)+U(M)$.

The weight of $\gamma_D(\cdot|\psi)$ is a product of factors of this kind, one for each edge inside $D$, and of functions of one coordinate, for the edges that leave $D$; the latter give equality in the lattice condition. The indicator of $\{h\ge\alpha\text{ on }S\}$ is the indicator of a product of intervals. The weights can be normalised by Lemma~\ref{abs:lem:norm}, and they
are positive exactly on a product of intervals. So (a) applies.
\steps{AV I.11}
\end{proof}

\subsection{The absolute value is associated}\label{abs:app:absolute}

We prove Theorem~\ref{thm:absassoc}, after Lammers and Ott \cite[Section~6]{LO24}. Two lemmas prepare the proof. The first reduces the lattice condition to configurations that differ at two sites. It is the analogue on $\Z_{\ge0}^S$ of
Grimmett's Theorem~(2.22) \cite{Gri06}, to which Lammers and Ott refer.

\begin{lemma}[Two sites are enough]\label{abs:lem:twosites}
Let $S$ be finite, and let $g>0$ on $\Z_{\ge0}^S$ satisfy $g(z+e_u+e_v)\,g(z)\ge g(z+e_u)\,g(z+e_v)$ for all $z$ and all $u\ne v$ in $S$, where $e_u$ are the unit vectors. Then $g$ satisfies the lattice condition \eqref{abs:eq:lattice}.
\steps{AV X.2}
\end{lemma}
\begin{proof}
For vectors $a,b\ge0$ with disjoint supports let $\Phi(z;a,b)=\log\dfrac{g(z+a+b)\,g(z)}{g(z+a)\,g(z+b)}$. Then $\Phi(z;a+a',b)=\Phi(z;a,b)+\Phi(z+a;a',b)$, and the same holds in the last argument. So $\Phi(z;a,b)$ is a sum of terms $\Phi(z';e_u,e_v)$ with $u$ in the support of $a$ and $v$ in that of $b$, hence $u\ne v$, and each of them is $\ge0$ by
hypothesis. For $\xi,\zeta\in\Z_{\ge0}^S$ take $z=\xi\wedge\zeta$, $a=\xi-z$ and $b=\zeta-z$. These have disjoint supports, and $z+a+b=\xi\vee\zeta$.
\steps{AV X.2}
\end{proof}

The second lemma contains the inequalities of Griffiths \cite{Gri67} and of Kelly and Sherman \cite{KS68}, and the consequence for partition functions that is used; compare \cite[Lemma~6.1]{LO24}. The proof with a second copy of the spins is in the manner of Ginibre \cite{Gin70}.

\begin{lemma}[Correlations of the ferromagnetic Ising model]\label{abs:lem:gks}
Let $S$ be finite and $K_A\ge0$ for the sets $A$ of a finite family of subsets of $S$. For $s\in\{1,-1\}^S$ let $s_A=\prod_{x\in A}s_x$, let $Z(K)=\sum_s\exp(\sum_AK_As_A)$, and let $\langle\cdot\rangle_K$ be the corresponding means. Then
$\langle s_A\rangle_K\ge0$ and $\langle s_As_B\rangle_K\ge\langle s_A\rangle_K\langle s_B\rangle_K$. Consequently $Z$ is non-decreasing in $K$, and
\[
Z(K+M+M')\,Z(K)\ \ge\ Z(K+M)\,Z(K+M')\qquad\text{for } M,M'\ge0 .
\]
\steps{AV X.3}
\end{lemma}
\begin{proof}
Expand the exponential. Then $Z\langle s_A\rangle$ is a combination with coefficients $\ge0$ of sums over $s$ of products of the $s_B$, and each such sum is $0$ or $2^{|S|}$. This is the first inequality. For the second let $t$ be an independent copy of $s$ and write $t=su$ with $u\in\{1,-1\}^S$. Then
\[
Z^2\bigl(\langle s_As_B\rangle-\langle s_A\rangle\langle s_B\rangle\bigr)=\sum_{s,t}s_A(s_B-t_B)\,e^{\sum_CK_C(s_C+t_C)}
=\sum_u(1-u_B)\sum_ss_As_B\,e^{\sum_CK_C(1+u_C)s_C}\ \ge0
\]
by the first inequality, applied with the couplings $K_C(1+u_C)\ge0$. Since $\partial\log Z/\partial K_A=\langle s_A\rangle\ge0$, $Z$ is non-decreasing. Since $\partial^2\log Z/\partial K_A\partial K_B=\langle s_As_B\rangle-\langle s_A\rangle\langle s_B\rangle\ge0$,
\begin{multline*}
\log Z(K+M+M')-\log Z(K+M)-\log Z(K+M')+\log Z(K)\\
=\int_0^1\!\!\int_0^1\sum_{A,B}M_AM'_B\,\frac{\partial^2\log Z}{\partial K_A\partial K_B}(K+\sigma_1M+\sigma_2M')\,d\sigma_1\,d\sigma_2\ \ge0 .
\end{multline*}
\steps{AV X.3}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:absassoc}]
\emph{The three factors.} Let $\xi\in\Z_{\ge0}^S$, extended by $0$ off $S$, and for an edge $e=xy$ with an end in $S$ let $K_e(\xi)=\frac12\bigl(V_e(\xi(x)+\xi(y))-V_e(\xi(x)-\xi(y))\bigr)$. For signs $s_x$, with $s_x=1$ off $S$, evenness of $V_e$ gives
\[
V_e\bigl(s_x\xi(x)-s_y\xi(y)\bigr)=\tfrac12\bigl(V_e(\xi(x)-\xi(y))+V_e(\xi(x)+\xi(y))\bigr)-s_xs_yK_e(\xi).
\]
Each $h$ with $|h|=\xi$ arises from $2^{z(\xi)}$ choices of $s$, where $z(\xi)$ is the number of zeros of $\xi$ in $S$. So the weight of $\{|h|=\xi\}$ is
\[
g(\xi)=2^{-z(\xi)}f(\xi)\,Z(K(\xi)),\qquad f(\xi)=\exp\Bigl(-\tfrac12\sum_{e=xy}\bigl(V_e(\xi(x)-\xi(y))+V_e(\xi(x)+\xi(y))\bigr)\Bigr),
\]
with $Z$ as in Lemma~\ref{abs:lem:gks} for the sets $\{x,y\}\cap S$; this is \eqref{abs:eq:threefactors}. We have $g>0$, and $g$ is summable by Lemma~\ref{abs:lem:norm}. Since $V_e$ is even and convex, it is non-decreasing on $\{0,1,\dots\}$, and $|\xi(x)-\xi(y)|\le\xi(x)+\xi(y)$; so $K_e\ge0$. Moreover $K_e$ is non-decreasing in $\xi(x)$ and in $\xi(y)$: raising
$\xi(x)=a$ by $1$, with $\xi(y)=b$, changes it by $\frac12\bigl([V_e(a+b+1)-V_e(a+b)]-[V_e(a-b+1)-V_e(a-b)]\bigr)\ge0$, by convexity.

\emph{Two sites.} We verify the hypothesis of Lemma~\ref{abs:lem:twosites} for $g$. Let $u\ne v$ in $S$, $\xi(u)=a$, $\xi(v)=b$, and for $k,l\in\{0,1\}$ let $\xi^{kl}$ be $\xi$ with $a,b$ replaced by $a+k,b+l$. We treat the three factors one after the other.

The factor $2^{-z}$ is a product of functions of one coordinate and gives equality.

In $f$ only an edge between $u$ and $v$ depends on both coordinates. If there is one, let $V$ be its potential, $i=|a-b|$ and $j=a+b$. The two numbers $|a+1-b|$ and $|a-b-1|$ are $i+1$ and $|i-1|$ in some order, and
\[
\begin{aligned}
2\log\frac{f(\xi^{11})f(\xi^{00})}{f(\xi^{10})f(\xi^{01})}
&=-2V(i)-V(j+2)-V(j)+V(i+1)+V(i-1)+2V(j+1)\\
&=V''(i)-V''(j+1)\ \ge0,
\end{aligned}
\]
since $0\le i\le j+1$ and $V''$ is non-increasing on $\{0,1,\dots\}$.

For $Z$ put $K=K(\xi^{00})$, $M=K(\xi^{10})-K\ge0$ and $M'=K(\xi^{01})-K\ge0$. We claim that $K(\xi^{11})\ge K+M+M'$. For edges other than $uv$ at most one of the two coordinates matters, and there is equality. For the edge $uv$
\begin{align*}
&K_{uv}(\xi^{11})-K_{uv}(\xi^{10})-K_{uv}(\xi^{01})+K_{uv}(\xi^{00})\\
&\qquad=\tfrac12\bigl(V(j+2)-2V(j+1)+V(j)\bigr)+\tfrac12\bigl(V(i+1)+V(i-1)-2V(i)\bigr)\\
&\qquad=\tfrac12\bigl(V''(j+1)+V''(i)\bigr)\ge0 .
\end{align*}
By Lemma~\ref{abs:lem:gks}, $Z(K(\xi^{11}))\,Z(K)\ge Z(K+M+M')\,Z(K)\ge Z(K+M)\,Z(K+M')$.

So Lemma~\ref{abs:lem:twosites} applies, $g$ satisfies the lattice condition, and Lemma~\ref{abs:lem:pairs}(a) with $I=\Z_{\ge0}^S$ gives association.
\steps{AV X.4}
\end{proof}

\subsection{The limit is mixing}\label{abs:app:mixing}

\begin{proof}[Proof of Proposition~\ref{abs:prop:mixing}]
\emph{Decoupling.} Let $S_1,S_2$ be finite, disjoint and without an edge between them. Then $E(S_1\cup S_2)$ and $I(S_1\cup S_2)$ are disjoint unions, $k_+$ is a sum, and $W_{S_1\cup S_2}=W_{S_1}W_{S_2}$. So under $P_{S_1\cup S_2}$ the coordinates belonging to $S_1$ and those belonging to $S_2$ are independent, with the laws $P_{S_1}$ and $P_{S_2}$.

\emph{Decreasing events.} Let $A,B$ be decreasing cylinder events, and let $n$ be so large that $S_1=\mathrm{ball}(o,n)$ contains all vertices, and both ends of all edges, on which they depend. For $|a|$ large the translate $S_1+a$ does not meet $\mathrm{ball}(o,n+1)$: the group acts freely, so for given vertices $x,y$ at most one $a$ has $x+a=y$, and the balls are finite. Then $S_1$ and
$S_1+a$ are disjoint and there is no edge between them. Proposition~\ref{abs:prop:limit} for the decreasing event $A\cap\theta_a^{-1}B$, and decoupling, give
\[
\mathbf P(A\cap\theta_a^{-1}B)\ \le\ P_{S_1\cup(S_1+a)}(A\cap\theta_a^{-1}B)=P_{S_1}(A)\,P_{S_1}(B),
\]
where $P_{S_1+a}(\theta_a^{-1}B)=P_{S_1}(B)$ because the potentials are invariant. Let $|a|\to\infty$ and then $n\to\infty$: $\limsup_{|a|\to\infty}\mathbf P(A\cap\theta_a^{-1}B)\le\mathbf P(A)\mathbf P(B)$.

\emph{Increasing events.} For increasing cylinder events $A,B$ we take complements: $\mathbf P(A\cap\theta_a^{-1}B)=1-\mathbf P(A^c)-\mathbf P(B^c)+\mathbf P(A^c\cap\theta_a^{-1}B^c)$, so again $\limsup\mathbf P(A\cap\theta_a^{-1}B)\le\mathbf P(A)\mathbf P(B)$. The association of $\mathbf P$ and its invariance give $\mathbf P(A\cap\theta_a^{-1}B)\ge\mathbf P(A)\mathbf P(B)$ for every $a$. So the limit is
$\mathbf P(A)\mathbf P(B)$.

\emph{All events.} By \eqref{abs:eq:elementary} the indicator of an elementary cylinder event $\{\xi=\alpha\text{ on }S,\ \omega=\beta\text{ on }J\}$ is a finite combination with integer coefficients of indicators of increasing cylinder events. By bilinearity the limit relation holds for elementary cylinder events and for their finite disjoint unions. Every cylinder event is a countable disjoint
union of elementary ones, so for all events $A,B$ and every $\delta>0$ there are finite disjoint unions $A_0,B_0$ of elementary cylinder events with $\mathbf P(A\triangle A_0)<\delta$ and $\mathbf P(B\triangle B_0)<\delta$. By the invariance of $\mathbf P$
\[
|\mathbf P(A\cap\theta_a^{-1}B)-\mathbf P(A_0\cap\theta_a^{-1}B_0)|\le2\delta,\qquad|\mathbf P(A)\mathbf P(B)-\mathbf P(A_0)\mathbf P(B_0)|\le2\delta .
\]
Let $|a|\to\infty$ and then $\delta\to0$. So $\mathbf P$ is mixing, and therefore ergodic by Lemma~\ref{blk:lem:mixing}(e).
\steps{AV II.8}
\end{proof}

\subsection{One infinite cluster or none}\label{abs:app:onecluster}

We verify the hypothesis of Proposition~\ref{pla:prop:unique} for the graph $G$, the system $(\Omega_+,\mathbf P)$, which is ergodic by Proposition~\ref{abs:prop:mixing}, and the random subgraph $\mathcal W$ that consists of all vertices and the open edges. We
write $\mathcal W(z)$ for the subgraph of $z=(\xi,\omega)$. The hypothesis is a condition on modifications that enlarge the subgraph: for every finite set $S$ of vertices and every event $A$ with $\mathbf P(A)>0$ there is an event $A'$ with $\mathbf P(A')>0$ such that for each $z'\in A'$ there are $z\in A$ and a finite
non-empty set $Q$ of vertices for which $\mathcal W(z)\subset\mathcal W(z')$ with a finite difference, $Q$ is connected in $\mathcal W(z')$, and every infinite cluster of $\mathcal W(z)$ that meets $S$ meets $Q$.

\begin{proof}[Proof of Proposition~\ref{abs:prop:onecluster}]
\emph{Changing a configuration in a ball.} Let $B$ be a ball in $G$. We call $c=(\xi|_B,\omega|_{E(B)})$ the \emph{inside}; it has countably many values. The rest of $(\xi,\omega)$ is the \emph{outside}, which contains $\eta=\xi|_{\partial B}$. For an inside value $c$ let
\[
\Pi(c;\eta)=\prod_{e=xy\in E(B)}w_e(\xi(x)-\xi(y))\,p_e^{\omega_e}(1-p_e)^{1-\omega_e}.
\]
We claim: if $\Pi(c;\eta)>0$ and $\Pi(c';\eta)>0$, there is a constant $c_1>0$ such that for every event $O$ of the outside
\begin{equation}\label{abs:eq:energy}
\mathbf P(\text{inside}=c',\ O,\ \xi|_{\partial B}=\eta)\ \ge\ c_1\,\mathbf P(\text{inside}=c,\ O,\ \xi|_{\partial B}=\eta).
\end{equation}
Let the finite set $D$ contain $B\cup\partial B$. Then all edges of $E(B)$ are in $I(D)$. Change the inside from $c$ to $c'$ in a configuration of positive weight $W_D$ with $\xi|_{\partial B}=\eta$. The factors of the edges not in $E(B)$ do not change, those of $E(B)$ change by the factor $\Pi(c';\eta)/\Pi(c;\eta)$, and $k_+$ changes by at most $|B|+|E(B)|$, since at most $|B|$ vertices and $|E(B)|$ edges are put in or taken out. So
\eqref{abs:eq:energy} holds for $P_D$ with $c_1=2^{-|B|-|E(B)|}\,\Pi(c';\eta)/\Pi(c;\eta)$. By Proposition~\ref{abs:prop:limit} it holds for $\mathbf P$ if $O$ is a cylinder event, and then for all $O$, since every outside event is approximated by cylinder events of the outside for the sum of the two finite measures in \eqref{abs:eq:energy}.

\emph{The enlargement.} Given $\eta$ let $m=1+\max_{\partial B}\eta$, and let $c'(\eta)$ be the inside with $\xi=m$ on $B$ in which an edge of $E(B)$ is open if and only if both its ends have $\xi>0$. Then $\Pi(c'(\eta);\eta)>0$, because $1-p_e>0$ always, and $p_e>0$ at the open edges by Proposition~\ref{abs:prop:joint}(i).

\emph{The hypothesis.} Let $S$ and $A$ be given, and let $B$ be a ball that contains $S$. We intersect $A$ with the almost sure event that every open edge has both ends in $\{\xi>0\}$. For some values $c,\eta$ the event $\{\text{inside}=c,\ \xi|_{\partial B}=\eta\}\cap A$ has positive probability; it is of the form
$\{\text{inside}=c\}\cap O$ with an outside event $O\subset\{\xi|_{\partial B}=\eta\}$. Here $\Pi(c;\eta)>0$, since otherwise this event would be contained in a cylinder event of $P_D$-probability $0$ for all large $D$. Let $A'=\{\text{inside}=c'(\eta)\}\cap O$. By \eqref{abs:eq:energy}, $\mathbf P(A')>0$. For $z'\in A'$ let $z\in A$ be the configuration
with the same outside and the inside $c$, and let $Q=B$. An edge of $E(B)$ that is open in $z$ has both ends in $\{\xi>0\}$ for $z$. An end in $\partial B$ has the same value $\eta>0$ in $z'$, and an end in $B$ has the value $m>0$ in $z'$; so the edge is open in $z'$. Hence $\mathcal W(z)\subset\mathcal W(z')$, with a finite difference. The ball $B$ is connected by edges inside $B$, and these
are open in $z'$. Finally $S\subset B=Q$, so a cluster that meets $S$ meets $Q$.

By Proposition~\ref{pla:prop:unique} there is almost surely at most one infinite cluster of open edges. The number of infinite clusters is invariant and $\mathbf P$ is ergodic, so this number is almost surely a constant $n_0\in\{0,1\}$.
\steps{AV II.11, AV II.10}
\end{proof}

\subsection{The infinite cluster with a fixed sign}\label{abs:app:plus}

\begin{proof}[Proof of Lemma~\ref{abs:lem:plusgibbs}]
Let $A_n(h)=(2n+1)^{-2}\sum_{|a|\le n}\mathbf 1\{h(x_0+a)\ge1\}$. The averages of a bounded function over the translations with $|a|\le n$ converge in $L^2$ to its mean under every probability measure that is mixing, by Lemma~\ref{blk:lem:mixing}(f). So $A_n\to q^+$ in $L^2(\mu^+)$ and $A_n\to q^-$ in $L^2(\mu^-)$, and along a subsequence $n_k$ both hold almost surely. Let
\[
J=\Bigl\{\limsup_kA_{n_k}>\tfrac12(q^++q^-)\Bigr\}.
\]
Then $\mu^+(J)=1$ and $\mu^-(J)=0$, so $\mu'(J)=\frac12$ and $\mu^+=\mu'(\cdot\,|\,J)$.

Let $D$ be finite. Changing $h$ on $D$ changes $A_n$ by at most $|D|(2n+1)^{-2}$, since $x_0+a\in D$ for at most $|D|$ of the $a$; this tends to $0$. So $h\in J$ if and only if the configuration that equals $h$ off $D$ and $0$ on $D$ is in $J$: the event $J$ is determined by the heights off $D$.

Let $f$ be bounded and depend on finitely many heights, and let $\chi$ be bounded and depend on finitely many heights off $D$. Under $\gamma_D(\cdot|\psi)$ the heights off $D$ are those of $\psi$, so $\gamma_D(\chi f)=\chi\,\gamma_Df$, and the Gibbs property of $\mu'$ (Proposition~\ref{abs:prop:prime}) gives $\mu'(\chi f)=\mu'(\chi\,\gamma_Df)$. The events $O$ off $D$ with
$\mu'(\mathbf 1_Of)=\mu'(\mathbf 1_O\,\gamma_Df)$ form a $\lambda$-system that contains the cylinder events off $D$, a $\pi$-system; so by \cite[Theorem~2.1.6]{Dur19} the identity holds for all events off $D$, and in particular for $J$. Therefore
\[
\mu^+(f)=2\mu'(\mathbf 1_Jf)=2\mu'(\mathbf 1_J\,\gamma_Df)=\mu^+(\gamma_Df).
\]
\steps{AV II.16}
\end{proof}

\begin{proof}[Proof of Lemma~\ref{abs:lem:plusassoc}]
Fix $A$, $B$, $n\ge1$ and $\delta\in(0,\frac12)$. Let $\mathcal E$ consist of the four events $A$, $B$, $A\cap B$ and the whole space. We choose $a_1,\dots,a_n\in\Lambda_G$ one after the other such that, with $x_j=x_0+a_j$ and $D_j=\{h(x_i)\ge1\text{ for }i\le j\}$,
\[
\bigl|\mu^\pm(E\cap D_j)-\mu^\pm(E\cap D_{j-1})\,q^\pm\bigr|\ \le\ \frac{\delta\,(q^+)^n}{n}\qquad\text{for all }E\in\mathcal E\text{ and both signs}.
\]
This is possible, since $\{h(x_j)\ge1\}$ is the translate $\theta_{a_j}^{-1}\{h(x_0)\ge1\}$ and $\mu^+$, $\mu^-$ are mixing. As $q^\pm\le1$, adding these estimates gives
\begin{equation}\label{abs:eq:powers}
\bigl|\mu^\pm(E\cap D_n)-\mu^\pm(E)\,(q^\pm)^n\bigr|\ \le\ \delta\,(q^+)^n .
\end{equation}
Since $\mu'=\frac12(\mu^++\mu^-)$ and $q^+>q^-\ge0$, \eqref{abs:eq:powers} for the whole space gives $\mu'(D_n)\ge\frac12\mu^+(D_n)\ge\frac12(1-\delta)(q^+)^n>0$. Let $\nu=\mu'(\cdot\,|\,D_n)$ and $t=(q^-/q^+)^n$. Dividing the numerator and the denominator of
\[
\nu(E)=\frac{\mu^+(E\cap D_n)+\mu^-(E\cap D_n)}{\mu^+(D_n)+\mu^-(D_n)}
\]
by $(q^+)^n$ and using \eqref{abs:eq:powers} we get
\[
\nu(E)=\frac{\mu^+(E)+t\,\mu^-(E)+r_1}{1+t+r_2},\qquad|r_1|,|r_2|\le2\delta .
\]
Let first $\delta\to0$, with $n$ fixed, and then $n\to\infty$, so that $t\to0$. Then $\nu(E)\to\mu^+(E)$ for the four events $E\in\mathcal E$; the measure $\nu$ depends on $\delta$ and $n$. By Proposition~\ref{abs:prop:prime}, with $S=\{x_1,\dots,x_n\}$ and $\alpha=1$, $\nu(A\cap B)\ge\nu(A)\,\nu(B)$. This inequality passes to the limit.
\steps{AV II.17}
\end{proof}
\space%
\section{Proofs for planar percolation}\label{pla:app:planar}

This appendix contains the long proofs of Section~\ref{pla:sec:planar}: the counting argument for branching places, and the association of events that depend on infinitely many coordinates.

\subsection{Trifurcations have density zero: proof of Lemma~\ref{pla:lem:density}}\label{pla:app:density}

We compare two counts. By invariance the number of disjoint branching places in a box of side $R$ is of order $R^2$ in the mean. On the other hand every branching place needs its own edge out of the box, and there are only of order $R$ of them. The
second count is made in a forest obtained from the clusters by contracting the branching places to points and keeping only bi-infinite paths.

\begin{proof}
\emph{Boxes.} Let $D_0$ be a finite set of representatives of the vertex orbits of $\Gamma$ and $\mathcal V_R=\{d+v:d\in D_0,\ |v|\le R\}$. Since the action is free, every vertex is $d+v$ for exactly one pair $(d,v)$. By invariance of $\Gamma$ and finiteness of its edges modulo $\Lambda_G$ there is $r_0$ such that $|v-v'|\le r_0$ whenever $d+v$ and $d'+v'$ are neighbours. So
there is a constant $C$ such that at most $CR$ edges of $\Gamma$ lead from $\mathcal V_R$ to its complement, for all $R\ge1$.

Suppose that the lemma is false. Then for some integer $r$ the event $\mathcal T_0$ that there is a set $J$ as in the lemma inside $\mathcal V_r$ has a probability $p>0$, and so has, for every $v$, the event $\mathcal T_v$ that there is one inside $\mathcal V_r+v$. The sets $\mathcal V_r+v$ with $v\in(2r+1)\Z^2$ are disjoint. The set $I_R$ of those
$v\in(2r+1)\Z^2$ with $\mathcal V_r+v\subset\mathcal V_R$ has at least $cR^2$ elements for large $R$, with a constant $c>0$. So the mean of the number $t$ of the $v\in I_R$ for which $\mathcal T_v$ occurs is at least $cpR^2$. We show that $t\le CR$ always, which is a contradiction for large $R$.

\emph{Contraction.} For each $v\in I_R$ for which $\mathcal T_v$ occurs choose a set $J_v\subset\mathcal V_r+v$ as in the lemma and contract it in $\mathcal W$ to one vertex $z_v$. This gives a locally finite graph $\mathcal W'$. For $v'\ne v$ the set $J_{v'}$ is connected and disjoint from $J_v$, so it lies in one component of $\mathcal K\setminus J_v$, where $\mathcal K$ is the cluster of $J_v$, or in another cluster. Hence
the components that remain of the cluster of $z_v$ in $\mathcal W'$ when $z_v$ is removed are the images of the components of $\mathcal K\setminus J_v$, and infinite ones have infinite images, since only finitely many finite sets are contracted. So at least three of them are infinite.

\emph{A forest of bi-infinite paths.} Choose a spanning tree in every infinite cluster of $\mathcal W'$. A component left by the removal of $z_v$ is a union of branches of the tree at $z_v$, and there are finitely many branches, because $z_v$ has finite degree. So each infinite component contains an infinite branch, and in it there is an infinite simple path that starts at $z_v$: one goes on, step by step, to a neighbour behind which there are
infinitely many vertices. Let $\mathcal F$ be the union of all bi-infinite simple paths in the trees. It is a forest, all its vertices have degree at least $2$, and $z_v$ belongs to it and has degree at least $3$, as one sees by combining any two of the three paths.

\emph{Counting.} Call the $z_v$ and the non-contracted vertices in $\mathcal V_R$ the inside vertices of $\mathcal W'$. Let $U$ be a component of the subgraph of $\mathcal F$ spanned by its inside vertices, and let $t_U$ be the number of the $z_v$ in $U$. Since $U$ is a finite tree, the number of edges of $\mathcal F$ that leave $U$ is
\[
\sum_{u\in U}\deg_{\mathcal F}(u)-2(|U|-1)=\sum_{u\in U}(\deg_{\mathcal F}(u)-2)+2\ \ge\ t_U+2 .
\]
Each of these edges leads to a vertex that is not inside, so it comes from an edge of $\Gamma$ between $\mathcal V_R$ and its complement, and it leaves only one $U$. Summing over all $U$ we get $t\le CR$.
\steps{AV II.9}
\end{proof}

\subsection{Events that are monotone on a set of full measure: proof of Lemma~\ref{pla:lem:fkg}(b)}\label{pla:app:fkg}

We approximate the two events from inside by compact sets and replace these by increasing events that depend on finitely many coordinates only. Compactness gives the convergence, and the set $\mathcal Z_0$ enters only at the end, where a limit configuration has to belong to the original event.

\begin{proof}
Passing to complements changes neither side of the difference: $\PP(\mathcal A^c\cap\mathcal A'^c)-\PP(\mathcal A^c)\PP(\mathcal A'^c)=\PP(\mathcal A\cap\mathcal A')-\PP(\mathcal A)\PP(\mathcal A')$. So let both events be increasing on $\mathcal Z_0$.

\emph{Compact sets inside an event.} The space $\mathcal Z$ is a countable product of countable discrete sets $\mathcal X_1,\mathcal X_2,\dots$, with the metric $\sum_i2^{-i}1\{z_i\ne z'_i\}$. We claim that for every event $\mathcal A$ and every $\varepsilon>0$ there is a compact $\mathcal K\subset\mathcal A$ with $\PP(\mathcal A\setminus\mathcal K)<2\varepsilon$. Consider the class of the events $\mathcal A$
such that for every $\varepsilon>0$ there are a closed set $\mathcal C$ and an open set $\mathcal O$ with $\mathcal C\subset\mathcal A\subset\mathcal O$ and $\PP(\mathcal O\setminus\mathcal C)<\varepsilon$. It contains the closed sets, because a closed set is the decreasing intersection of its open $1/n$-neighbourhoods. It is closed under complements. It is closed under countable unions: choose $\mathcal C_i,\mathcal O_i$ for $\mathcal A_i$ with
$\varepsilon2^{-i-1}$, and take the union of all $\mathcal O_i$ and the union of finitely many $\mathcal C_i$. So it contains all events. Moreover, choose finite sets $\mathcal T_i\subset\mathcal X_i$ with $\PP(z_i\notin\mathcal T_i)<\varepsilon2^{-i}$. Then $\mathcal K_0=\prod_i\mathcal T_i$ is compact, by a diagonal argument, and $\PP(\mathcal K_0)\ge1-\varepsilon$. The set $\mathcal K=\mathcal C\cap\mathcal K_0$ has the claimed property.

\emph{The inequality.} If $\PP(\mathcal A)=0$ or $\PP(\mathcal A')=0$, there is nothing to show. Otherwise let $\varepsilon$ be smaller than both probabilities. By the claim, applied to the events $\mathcal A\cap\mathcal Z_0$ and $\mathcal A'\cap\mathcal Z_0$ with $\varepsilon/2$ in the place of $\varepsilon$, and since $\PP(\mathcal Z_0)=1$, there are compact sets $\mathcal K\subset\mathcal A\cap\mathcal Z_0$ and $\mathcal K'\subset\mathcal A'\cap\mathcal Z_0$ with $\PP(\mathcal A\setminus\mathcal K)<\varepsilon$ and $\PP(\mathcal A'\setminus\mathcal K')<\varepsilon$. Let
\[
\mathcal C_n=\{z:\ \text{there is }\zeta\in\mathcal K\text{ with }\zeta\le z\text{ in the first }n\text{ coordinates}\}.
\]
This is an increasing event that depends on finitely many coordinates, it contains $\mathcal K$, and $\mathcal C_{n+1}\subset\mathcal C_n$. Let $z\in\bigcap_n\mathcal C_n$, with $\zeta_n\in\mathcal K$, $\zeta_n\le z$ in the first $n$ coordinates. A subsequence of $(\zeta_n)$ converges to some $\zeta\in\mathcal K$. Convergence means that every coordinate is finally constant, so $\zeta\le z$. If in addition $z\in\mathcal Z_0$, then $z\in\mathcal A$, because
$\zeta\in\mathcal A\cap\mathcal Z_0$ and $\mathcal A$ is increasing on $\mathcal Z_0$. Hence
\[
\mathcal K\subset\bigcap_n\mathcal C_n\qquad\text{and}\qquad\mathcal Z_0\cap\bigcap_n\mathcal C_n\subset\mathcal A .
\]
With the events $\mathcal C'_n$ defined in the same way for $\mathcal K'$, and with part (a) of the lemma for the indicators of $\mathcal C_n$ and $\mathcal C'_n$,
\[
\PP(\mathcal A\cap\mathcal A')\ge\lim_n\PP(\mathcal C_n\cap\mathcal C'_n)\ge\lim_n\PP(\mathcal C_n)\,\PP(\mathcal C'_n)\ge\PP(\mathcal K)\,\PP(\mathcal K')\ge(\PP(\mathcal A)-\varepsilon)(\PP(\mathcal A')-\varepsilon).
\]
Let $\varepsilon\to0$.
\steps{AV III.4}
\end{proof}
\space%
\section{A self-contained proof of non-coexistence}\label{pla:app:self}

This appendix proves Proposition~\ref{prop:nopair} a second time, without Theorem~\ref{ncx:thm:DRT}. With it Theorems~\ref{thm:blocks} and~\ref{thm:square} do not depend on that theorem. The appendix first shows that two complementary infinite connected subsets of $\Z^2$ cannot have a periodic and associated law (Theorem~\ref{pla:thm:nopair}); the two longer lemmas are proved in Appendices~\ref{pla:app:half} and~\ref{pla:app:crossing}. It then carries
the theorem over to the graph $\widehat G$ of vertices, edges and faces, by replacing every vertex of $\widehat G$ by a cell of lattice points. The notation is that of Section~\ref{pla:sec:planar}.

\subsection{Two complementary infinite clusters cannot be associated}\label{pla:ssec:nopair}

We begin with the square lattice, without any reference to heights. In this subsection, up to Theorem~\ref{pla:thm:nopair}, ``connected'', ``path'' and ``component'' refer to the nearest-neighbour adjacency of $\Z^2$. Fix an integer $N\ge1$. For a random subset $\mathcal S$ of $\Z^2$ with complement $\mathcal S^c=\Z^2\setminus\mathcal S$ we consider three properties:
\begin{description}
\item[\rm\emph{periodicity:}] the law of $\mathcal S$ is invariant under the shifts by $N\Z^2$;
\item[\rm\emph{association:}] $\mathrm P(\mathcal A\cap\mathcal A')\ge\mathrm P(\mathcal A)\,\mathrm P(\mathcal A')$ for all events $\mathcal A$, $\mathcal A'$ that are increasing in $\mathcal S$;
\item[\rm\emph{coexistence:}] almost surely $\mathcal S$ and $\mathcal S^c$ are both infinite and connected.
\end{description}

\begin{theorem}[No associated pair of complementary infinite clusters]\label{pla:thm:nopair}
There is no random subset $\mathcal S$ of $\Z^2$ that has the three properties of periodicity, association and coexistence.
\steps{AV V.5}
\end{theorem}

Theorems of this kind in the plane have a longer history. Gandolfi, Keane and Russo~\cite{GKR88} consider laws on $\{0,1\}^{\Z^2}$ that are invariant under the two translations and the two axis reflections, ergodic under each translation separately and positively correlated, and show that if occupied sites percolate then there is exactly one infinite occupied cluster and all vacant $*$-clusters are finite. A related theorem, with finite energy among its hypotheses and a proof by a geometric argument of Zhang, is \cite[Theorem~5.18]{GHM}. According to~\cite{DRT17} their theorem, quoted above as Theorem~\ref{ncx:thm:DRT}, was also proved for percolation on self-dual polygon configurations by Bollob\'as and Riordan~\cite{BR10}. Theorem~\ref{pla:thm:nopair} is not new: it is contained in Theorem~9.3.1 of Sheffield~\cite{She05}, and Duminil-Copin, Raoufi and Tassion~\cite[Theorem~1.5]{DRT17} prove the analogous statement for a bond configuration on a periodic planar graph and its dual. We include a proof for random subsets of $\Z^2$, the form that is used in this appendix. The proof follows the one in
\cite{DRT17}: the lemma on half-planes, the comparison of the crossing probabilities of a rectangle and of the rectangle that is one unit higher, and the choice of the critical height are theirs. We give all details, for sites rather than bonds and dual bonds, so that this appendix does not depend on the printed theorem.

The idea is as follows. In a rectangle, $\mathcal S$ cannot cross from left to right while $\mathcal S^c$ crosses from bottom to top. A large square is met by the infinite cluster of $\mathcal S$ with probability close to $1$, and by association there is one side of the rectangle to which it is connected with probability close to $1$. Moving the square to a place where the preference for
the side changes, one finds a square that is connected to two opposite sides. So $\mathcal S$ crosses each large rectangle in one of the two directions with probability close to $1$, and so does $\mathcal S^c$. For a rectangle of given width we then look for the height at which the direction of the crossing by $\mathcal S$ changes, and obtain a contradiction there. Figure~\ref{fig:pla-rectangle} shows crossings of a rectangle.
\begin{figure}[htbp]\centering\includegraphics{fig_pla-rectangle.pdf}
\caption{Crossings of a rectangle, drawn for $N=1$ and $s=4$. The outlines enclose the sites of the squares $Q_u$ (solid), $Q_{u'}$
(dotted) and $Q_u+(0,N)$ (dashed). The square $Q_u$ is joined by a path of $\mathcal S$ to the bottom side of $R_{n,k}$, and its
shift by $(0,N)$ to the top side of $R_{n,k+1}$ (the dashed line). Both paths belong to one cluster of $\mathcal S$, which therefore
crosses $R_{n,k+1}$ from bottom to top. Then $\mathcal S^c$ cannot cross $R_{n,k+1}$ from left to right. Schematic.}
\label{fig:pla-rectangle}\end{figure}

We now carry this out in four lemmas. All three properties are symmetric in $\mathcal S$ and $\mathcal S^c$: by passing to complements, association holds for two events that are decreasing in $\mathcal S$, that is, increasing in $\mathcal S^c$, and by induction for finitely many such events. They are also preserved by reflections in the axes, by the exchange of the axes and by shifts of $\Z^2$.
Let $\mathbb H=\{(x,y)\in\Z^2:x\ge0\}$ be the right half-plane; the \emph{column} is the set $\{x=0\}$. \steps{AV V (head), AV V.5}

\begin{lemma}[Separation by a path]\label{pla:lem:separation}
Let $p$ be a simple path in $\mathbb H$ from $(0,y_1)$ to $(0,y_3)$, $y_1<y_3$.
\begin{enumerate}
\item[(a)] Let $y_1<y_2<y_3$ and let $(0,y_2)$ not lie on $p$. Every connected subset of $\mathbb H$ that is disjoint from $p$ and contains $(0,y_2)$ is contained in a finite set determined by $p$, and contains no point $(0,y)$ with $y>y_3$ or $y<y_1$.
\item[(b)] If $D$ and $D'$ are disjoint connected subsets of $\mathbb H$, there are no four points on the column which, in the order of their heights, lie alternately in $D$ and in $D'$.
\item[(c)] In a rectangle $\{0,\dots,a\}\times\{0,\dots,b\}$ a path from the left to the right side and a path from the bottom to the top side have a common vertex.
\end{enumerate}
\steps{AV V.1}
\end{lemma}
\begin{proof}
We use the winding number of a closed polygonal curve $\gamma$ about a point off it: it is locally constant in the point, it is $0$ far away, and it is $\pm1$ if some ray from the point meets $\gamma$ exactly once and crosses it there. Let $\gamma$ be a closed lattice path and let $u,u'$ be neighbouring sites not on $\gamma$. The segment $uu'$ does not meet $\gamma$, since two unit lattice edges meet only in lattice points. So the winding number
is the same about $u$ and $u'$, hence constant on connected sets of sites off $\gamma$, and it is $0$ about sites outside a square that contains $\gamma$.

(a) Close $p$ on the left: let $\gamma$ be $p$ followed by $(0,y_3)$, $(-1,y_3)$, $(-1,y_3-1),\dots,(-1,y_1)$, $(0,y_1)$. The ray from $(0,y_2)$ to the left meets $\gamma$ only once, on the straight part in the column $x=-1$, and crosses it there. So the winding number about $(0,y_2)$ is $\pm1$. If $y>y_3$ or $y<y_1$ and $(0,y)$ is not on $p$, the ray from $(0,y)$ to the left does not meet $\gamma$, and the winding number about $(0,y)$ is $0$. A connected subset of
$\mathbb H$ that is disjoint from $p$ is disjoint from $\gamma$, so the winding number is constant on it. If it contains $(0,y_2)$, it lies in the finite set of the sites with winding number $\pm1$ and does not contain $(0,y)$.

(b) Suppose that $(0,y_1),(0,y_3)\in D$ and $(0,y_2),(0,y_4)\in D'$ with $y_1<y_2<y_3<y_4$; the other case is obtained by exchanging $D$ and $D'$. Apply (a) to a simple path in $D$ between the first two points and to the connected set $D'$, which contains $(0,y_2)$ and $(0,y_4)$.

(c) Let $p$ be the first path, from $(0,y)$ to $(a,y')$, and close it below: let $\gamma$ be $p$ followed by $(a+1,y')$, then down to $(a+1,-1)$, left to $(-1,-1)$, up to $(-1,y)$, and back to $(0,y)$. From a point $(x,0)$ of the bottom side that is not on $p$ the downward ray meets $\gamma$ once, in the row $-1$, so the winding number is $\pm1$. From a point $(x',b)$ of the top side that is not on $p$ the upward ray does not
meet $\gamma$, so the winding number is $0$. The second path stays in the rectangle. If it had no vertex in common with $p$, it would avoid $\gamma$, and the two numbers would be equal.
\steps{AV V.1}
\end{proof}

Part (c) is the discrete form of Lemma~2 of Maehara~\cite{Mae84}, where it is derived from Brouwer's fixed point theorem. \annot{(AV, list of printed inputs.)}

\begin{lemma}[Half-planes]\label{pla:lem:half}
Let $\mathcal S$ have the properties of periodicity, association and coexistence, and let $\mathcal A$ be one of the sets $\mathcal S$, $\mathcal S^c$.
\begin{enumerate}
\item[(a)] The probability $q_s(\mathcal A)=\mathrm P(\mathcal A\cap[0,sN)^2=\emptyset)$ tends to $0$ as $s\to\infty$, and for each half-plane $\{x\ge c\}$, $\{x\le c\}$, $\{y\ge c\}$, $\{y\le c\}$ the probability that $\mathcal A$ is contained in it is $0$.
\item[(b)] Almost surely, for each of these half-planes $\mathbb H'$, all components of $\mathcal S\cap\mathbb H'$ and of $\mathcal S^c\cap\mathbb H'$ are finite.
\end{enumerate}
\steps{AV V.2}
\end{lemma}

The proof is in Appendix~\ref{pla:app:half}. Its main case is easily described. Take a large square far to the right of the column. By association it is connected within $\mathbb H$ to the lower part of the column with probability close to $1$, or to the upper part. If there is a height at which the preference changes, then two neighbouring squares are connected one to the part below and the other
to the part above a short window of the column, and, the infinite cluster being unique, to each other. The path so obtained, together with Lemma~\ref{pla:lem:separation}(a), encloses every component of the complementary set that starts in the window. The case that the preference never changes needs a separate argument with Lemma~\ref{pla:lem:separation}(b). Figure~\ref{fig:pla-halfplane} shows how a change of preference closes off a window of the column.
\begin{figure}[htbp]\centering\includegraphics{fig_pla-halfplane.pdf}
\caption{A change of preference closes off a window $\{0\}\times[jN,(j+1)N)$ of the column (drawn for $N=1$). If $\mathcal A\cap Q$
is joined in $\mathcal A\cap\mathbb H$ to the column below the window, $\mathcal A\cap(Q+(0,2N))$ to the column above it, and the two
squares lie in one component, then a path of $\mathcal A$ joins the part of the column below the window to the part above it. Every
component of $\mathcal A^c\cap\mathbb H$ that meets the window is then finite (shaded: part of one). Schematic.}
\label{fig:pla-halfplane}\end{figure}

To find a square whose preference changes in both directions at once we use a combinatorial lemma.

\begin{lemma}[A grid lemma]\label{pla:lem:grid}
Let $a,b\ge1$. On the grid $\{0,\dots,a\}\times\{0,\dots,b\}$ let the set $A$ contain the bottom row and not meet the top row, and let the set $A'$ contain the left column and not meet the right column. Then there are $u,u'$ in the grid with
\begin{equation}\label{pla:eq:steps}
u'-u\in\{\pm(1,0),\ \pm(0,1),\ \pm(1,1)\}
\end{equation}
such that exactly one of $u,u'$ lies in $A$ and exactly one lies in $A'$.
\steps{AV V.3}
\end{lemma}
\begin{proof}
Let $g=(g_1,g_2)$ with $g_1=1$ on $A$ and $-1$ off $A$, and $g_2=1$ on $A'$ and $-1$ off $A'$. Cut every unit square by its diagonal in the direction $(1,1)$ and extend $g$ linearly to the triangles. On the bottom, right, top and left side of the rectangle we have $g_1=1$, $g_2=-1$, $g_1=-1$ and $g_2=1$, respectively. So $g$ maps the corners, counterclockwise from $(0,0)$, to $(1,1)$, $(1,-1)$, $(-1,-1)$, $(-1,1)$, and it maps each side of the rectangle
into the side of the square $[-1,1]^2$ between the images of its ends. Hence $g$ on the boundary of the rectangle is homotopic, within the boundary of the square, to a curve that runs once round it, and has winding number $\pm1$ about $0$. If $g$ had no zero in the rectangle, this curve could be contracted without meeting $0$ and its winding number would be $0$. So $g=0$ at a point of some triangle. The values of $g$ at the three corners of the triangle lie in $\{-1,1\}^2$, and $0$ is in their
convex hull. If no two of the values were opposite, they would be at most two different neighbouring corners of the square, whose convex hull lies in a side and does not contain $0$. So two corners $u,u'$ of the triangle have opposite values.
\steps{AV V.3}
\end{proof}

For $n,k\ge1$ let $R_{n,k}=[0,nN)\times[0,kN)$, a rectangle in $\Z^2$, and call its extreme rows and columns its bottom, top, left and right side. Let $\ch(n,k)$ be the probability that a component of $\mathcal S\cap R_{n,k}$ meets the left and the right side, and $\cv(n,k)$ the probability that a component of $\mathcal S\cap R_{n,k}$ meets the bottom and the top side. Let
$\ch^c(n,k)$ and $\cv^c(n,k)$ be the same probabilities for $\mathcal S^c$.

\begin{lemma}[Crossing probabilities]\label{pla:lem:crossing}
Let $\mathcal S$ have the properties of periodicity, association and coexistence. As $\min(n,k)\to\infty$,
\begin{equation}\label{pla:eq:crossing}
\max\{\ch(n,k),\,\cv(n,k+1)\}\to1\qquad\text{and}\qquad\max\{\ch^c(n,k),\,\cv^c(n,k)\}\to1 .
\end{equation}
\steps{AV V.4}
\end{lemma}

The proof is in Appendix~\ref{pla:app:crossing}. The point of the first statement is the height $k+1$ in the second entry. It is a little stronger than the statement with $k$ in both entries, because $\cv(n,k)$ is non-increasing in $k$, and it is this gain that produces the contradiction: it links the crossings of two rectangles of consecutive heights. It is obtained by
joining a square to the bottom side of $R_{n,k}$ and the square one unit higher to the top side of $R_{n,k+1}$.

\begin{proof}[Proof of Theorem~\ref{pla:thm:nopair}]
Suppose that $\mathcal S$ has the three properties. By Lemma~\ref{pla:lem:separation}(c) a left-right crossing of a rectangle by one of the sets $\mathcal S$, $\mathcal S^c$ excludes a bottom-top crossing by the other. So $\ch+\cv^c\le1$ and $\ch^c+\cv\le1$ at every $(n,k)$, hence $\min\{\ch,\cv\}\le1-\max\{\ch^c,\cv^c\}$, and by Lemma~\ref{pla:lem:crossing}
\begin{equation}\label{pla:eq:minzero}
\min\{\ch(n,k),\,\cv(n,k)\}\to0\qquad\text{as }\min(n,k)\to\infty .
\end{equation}

\emph{Long thin rectangles.} Let $k$ be fixed and $n\to\infty$. Then $\ch(n,k)\to0$, because a crossing joins the finite set $\{0\}\times[0,kN)$ to the distance $nN-1$ within $\mathcal S\cap\mathbb H$, whose components are finite by Lemma~\ref{pla:lem:half}(b). And $\cv(n,k)\to1$: by Lemma~\ref{pla:lem:half}(a) the connected set $\mathcal S$ almost surely meets $\{y<0\}$ and $\{y\ge kN\}$, so a path in
$\mathcal S$ crosses the strip $0\le y<kN$ from its bottom to its top row within the strip; with probability tending to $1$ as $r\to\infty$ there is such a path in $|x|\le r$, and we may shift by an element of $N\Z\times\{0\}$. In the same way, for fixed $n$ and $k\to\infty$, $\cv(n,k)\to0$ and $\ch(n,k)\to1$.

\emph{The critical height.} It follows that for every $n$ the set $\{k\ge1:\cv(n,k)\ge\ch(n,k)\}$ is bounded, and that for every $k_0$ it contains $k_0$ if $n$ is large. So for large $n$ it has a maximum $k_n$, and $k_n\to\infty$. Since $\cv(n,k_n)\ge\ch(n,k_n)$, \eqref{pla:eq:minzero} gives $\ch(n,k_n)\to0$, and then the first limit in \eqref{pla:eq:crossing} gives $\cv(n,k_n+1)\to1$. By the choice of
$k_n$ we have $\ch(n,k_n+1)>\cv(n,k_n+1)$. So $\ch(n,k_n+1)$ and $\cv(n,k_n+1)$ both tend to $1$, which contradicts \eqref{pla:eq:minzero}.
\steps{AV V.5}
\end{proof}

\subsection{Half-planes: proof of Lemma~\ref{pla:lem:half}}\label{pla:app:half}

Part (a) is a direct consequence of periodicity. For part (b) we look from the column at a square far to the right. The infinite cluster of $\mathcal A$ meets the square and also the left half-plane, so the square is connected within $\mathbb H$ to the column, and by association it prefers the points below or the points above a given height. Either the preference changes at some height,
and then a path of $\mathcal A$ closes off a window of the column; or it never changes, and then $\mathcal A$ has a component in $\mathbb H$ that reaches the column at arbitrarily low, or arbitrarily high, points. If the first case occurs for one of the two sets, it occurs for both. The second case, for both sets, is excluded by planarity and periodicity. The scheme of the first case is that of the
proof of the corresponding claim in \cite[proof of Theorem~1.5]{DRT17}.

\begin{proof}
(a) By periodicity $q_{2s}(\mathcal A)=\mathrm P(\mathcal A\cap[-sN,sN)^2=\emptyset)$, and this tends to $\mathrm P(\mathcal A=\emptyset)=0$. As $q_s$ is non-increasing in $s$, $q_s\to0$. Again by periodicity $\mathrm P(\mathcal A\subset\{x\ge c\})=\mathrm P(\mathcal A\subset\{x\ge c+jN\})$ for every $j$, and as $j\to\infty$ this tends to $\mathrm P(\mathcal A=\emptyset)=0$. The other half-planes are treated alike.

(b) By the symmetries of the three properties it suffices to consider the half-plane $\mathbb H$. An infinite component of $\mathcal A\cap\mathbb H$ that does not meet the column has no neighbour in $\mathcal A$ off $\mathbb H$. So it is a component of the connected set $\mathcal A$, hence equal to $\mathcal A$, and $\mathcal A\subset\mathbb H$. This has probability $0$ by (a). So only components that meet the column matter. The proof has three claims. A change of preference closes a window of the column (Claim 1). Without a change of preference there is a component that meets the column at arbitrarily low, or at arbitrarily high, points (Claim 2). It is impossible that both sets have such components with positive probability (Claim 3).

\emph{A distant square.} Fix $\mathcal A\in\{\mathcal S,\mathcal S^c\}$ and integers $s,m\ge1$. Let $Q=(mN,0)+[0,sN)^2$ and
\[
\varepsilon=\max\bigl\{1/s,\ (2q_s(\mathcal A))^{1/2}\bigr\},
\]
so that $\varepsilon\to0$ as $s\to\infty$. For an integer $j$ let $a_j$ be the probability that some point of $\mathcal A\cap Q$ is joined in $\mathcal A\cap\mathbb H$ to a point $(0,y)$ with $y<jN$, and $b_j$ the same with $y\ge jN$. If $\mathcal A$ meets $Q$ and also a shift of $Q$ by an element of $N\Z^2$ that is contained in $\{x<0\}$, then a path in $\mathcal A$ joins the two, and up to its first point on the column it runs in $\mathbb H$. So one of the two events
occurs. Hence neither occurs with probability at most $2q_s(\mathcal A)$, and by association for the complements of the two events
\[
(1-a_j)(1-b_j)\le2q_s(\mathcal A)\le\varepsilon^2 .
\]
So $a_j\ge1-\varepsilon$ or $b_j\ge1-\varepsilon$, for every $j$. Moreover $a_j$ is non-decreasing in $j$. Let $I=I_{\mathcal A}(s,m)=\{j:a_j\ge1-\varepsilon\}$. We say that $\mathcal A$ has, for $(s,m)$, a \emph{change of preference} if $I$ is neither empty nor the set of all integers; that it \emph{prefers down} if $I$ is the set of all integers; and that it \emph{prefers up} if $I=\emptyset$.

\emph{Claim 1: a change of preference closes a window.} In this case let $j=\min I$. Then $a_j\ge1-\varepsilon$ and $b_{j-1}\ge1-\varepsilon$. Shift the event of $b_{j-1}$ by $(0,2N)$: with probability at least $1-\varepsilon$ the set $\mathcal A\cap(Q+(0,2N))$ is joined in $\mathcal A\cap\mathbb H$ to $\{(0,y):y\ge(j+1)N\}$. And with probability at least $1-\varepsilon$ the set $\mathcal A\cap Q$ is joined in $\mathcal A\cap\mathbb H$ to
$\{(0,y):y<jN\}$. The probability that all points of $\mathcal A$ in $Q\cup(Q+(0,2N))$ lie in one component of $\mathcal A\cap\mathbb H$ tends to $1$ as $m\to\infty$ while $s$ is fixed. Indeed, for the fixed finite set $[0,sN)^2\cup([0,sN)^2+(0,2N))$ the points of $\mathcal A$ in it are joined in $\mathcal A$ within the distance $r$ with a probability that tends to $1$ as $r\to\infty$, since $\mathcal A$ is connected; now shift by $(mN,0)$ with $mN>r$. So with probability at least
$1-2\varepsilon-o(1)$, $m\to\infty$, a simple path in $\mathcal A\cap\mathbb H$ joins a point of the column below the window $\{0\}\times[jN,(j+1)N)$ to a point of the column above it. By Lemma~\ref{pla:lem:separation}(a), every component of $\mathcal A^c\cap\mathbb H$ that meets the window is then finite. By periodicity the same lower bound holds for the window $\{0\}\times[0,N)$. We have shown:
\begin{equation}\label{pla:eq:window}
\begin{aligned}
&\text{if }\mathcal A\text{ has a change of preference for arbitrarily large }s\text{ and, for each of these, for arbitrarily}\\
&\text{large }m,\text{ then almost surely no infinite component of }\mathcal A^c\cap\mathbb H\text{ meets the column;}
\end{aligned}
\end{equation}
first for the window $\{0\}\times[0,N)$, and then for all its shifts.

\emph{Claim 2: without a change of preference there is an unbounded contact.} If $\mathcal A$ prefers down, the events of the $a_j$ decrease as $j$ decreases, and each has probability at least $1-\varepsilon$. So with probability at least $1-\varepsilon$ the finite set $\mathcal A\cap Q$ is joined in $\mathcal A\cap\mathbb H$ to points of the column at arbitrarily low heights, and then some component of $\mathcal A\cap\mathbb H$ meets the column at arbitrarily low heights. If $\mathcal A$ prefers up, then
$b_j\ge1-\varepsilon$ for all $j$, and with probability at least $1-\varepsilon$ some component of $\mathcal A\cap\mathbb H$ meets the column at arbitrarily high heights.

\emph{First alternative: the hypothesis of \eqref{pla:eq:window} holds for some $\mathcal A\in\{\mathcal S,\mathcal S^c\}$.} Then almost surely no infinite component of $\mathcal A^c\cap\mathbb H$ meets the column. So $\mathcal A^c$ cannot prefer down or up when its $\varepsilon$ is less than $1$. Hence $\mathcal A^c$ has a change of preference for all large $s$ and all $m$, and \eqref{pla:eq:window} for $\mathcal A^c$ shows that almost surely no infinite component of $\mathcal A\cap\mathbb H$ meets the column. Both
claims are proved.

\emph{Second alternative: it holds for neither.} Then there is $s_0$, and for every $s\ge s_0$ there is $m_0(s)$, such that for all $s\ge s_0$ and $m\ge m_0(s)$ neither $\mathcal S$ nor $\mathcal S^c$ has a change of preference for $(s,m)$. Choose such $s$ and $m$ with $\varepsilon<\frac12$ for both sets. Then with positive probability the events found for $\mathcal S$ and for $\mathcal S^c$ occur together.

\emph{Claim 3: two unbounded contacts are impossible.} Suppose that both sets prefer down. Then a component of $\mathcal S\cap\mathbb H$ and a component of $\mathcal S^c\cap\mathbb H$, which are disjoint connected sets, both meet the column at arbitrarily low heights, so there are four points on the column that lie alternately in the two. This is impossible by Lemma~\ref{pla:lem:separation}(b). If both prefer up, the argument is the same.

Suppose that one prefers down and the other one up, say $\mathcal S^c$ down and $\mathcal S$ up; otherwise exchange them. Let $\mathcal E$ be the event that there are a component $D$ of $\mathcal S^c\cap\mathbb H$ that meets the column at arbitrarily low heights and a component $D'$ of $\mathcal S\cap\mathbb H$ that meets it at arbitrarily high heights; $\mathrm P(\mathcal E)>0$. The component $D$ is unique, since two such components would alternate on the column. No
point $(0,y)$ of $D$ lies above a point $(0,y')$ of $D'$: otherwise a point of $D$ below $y'$, the point $(0,y')$, the point $(0,y)$ and a point of $D'$ above $y$ would alternate. As $D'$ meets the column, the height $\max\{y:(0,y)\in D\}$ is finite on $\mathcal E$. The event $\mathcal E$ is invariant under the shift by $(0,N)$, and this height changes by $N$ under it. So by periodicity a finite random variable would have, conditionally on $\mathcal E$, the same
law as itself plus $N$, which is impossible.
\steps{AV V.2}
\end{proof}

\subsection{Crossing probabilities: proof of Lemma~\ref{pla:lem:crossing}}\label{pla:app:crossing}

We place a square of side $sN$ at every position $u$ of a grid in the rectangle and ask to which of the four sides it is connected. By association one side is reached with probability close to $1$. The grid lemma gives two neighbouring positions between which the preference changes both from bottom to top and from left to right. Such positions are far from all sides, by the lemma on half-planes; so the two squares belong to the same cluster, and the
probabilities of reaching opposite sides are nearly equal there. This is the scheme of the proof of Lemma~4.1 in \cite{DRT17}, with the grid lemma for the choice of the place.

\begin{proof}
The function $\cv(n,k)$ is non-increasing in $k$: a crossing of $R_{n,k+1}$ from bottom to top contains one of $R_{n,k}$, namely the part of a path from the bottom row up to its first point in the row $y=kN-1$. The same holds for $\cv^c$. So the second statement of the lemma follows from the first one for $\mathcal S^c$ in the place of $\mathcal S$, and it suffices to prove the first one for $\mathcal S$.

\emph{The four sides.} Fix $s$ and let $n,k>s$; write $R=R_{n,k}$. For $u$ in the grid $\{0,\dots,n-s\}\times\{0,\dots,k-s\}$ let $Q_u=Nu+[0,sN)^2$, and let $\jb_u$, $\jt_u$, $\jl_u$, $\jr_u$ be the probabilities that $\mathcal S\cap Q_u$ has a point joined in $\mathcal S\cap R$ to the bottom, top, left and right side of $R$; we then say that $Q_u$ is joined to that side. Let $\varepsilon\ge0$ be given by $\varepsilon^4=q_s(\mathcal S)$. If $\mathcal S$ meets $Q_u$, there is a path in $\mathcal S$ from $Q_u$ to
the outside of $R$, because $\mathcal S$ is infinite and connected, and its part before it leaves $R$ ends on one of the four sides. So by association for four decreasing events
\[
(1-\jb_u)(1-\jt_u)(1-\jl_u)(1-\jr_u)\le\varepsilon^4,\qquad\text{hence}\qquad\max\{\jb_u,\jt_u,\jl_u,\jr_u\}\ge1-\varepsilon .
\]

\emph{Preferences.} Let $A$ be the set of the $u$ with $\jb_u\ge\jt_u$, with the bottom row of the grid put in and the top row taken out. Let $A'$ be the set of the $u$ with $\jl_u\ge\jr_u$, with the left column put in and the right column taken out. These corrections cost little. For $u$ in the bottom row $\jt_u$ is at most the probability that a point of $\mathcal S\cap Q_u$ is joined in $\mathcal S\cap\{y\ge0\}$ to the height $kN-1$. By periodicity this
probability does not depend on the abscissa of $u$, and by Lemma~\ref{pla:lem:half}(b) it tends to $0$ as $k\to\infty$. In the same way $\jb_u$ is small for $u$ in the top row (use the half-plane $\{y\le kN-1\}$, shifted to $\{y\le-1\}$), $\jr_u$ in the left column and $\jl_u$ in the right column. So there is $\delta=\delta(s;n,k)$, tending to $0$ as $\min(n,k)\to\infty$, with
\begin{equation}\label{pla:eq:prefer}
\begin{aligned}
&\jb_u\ge\jt_u-\delta\ \text{ on }A,\qquad&&\jt_u\ge\jb_u-\delta\ \text{ off }A,\\
&\jl_u\ge\jr_u-\delta\ \text{ on }A',&&\jr_u\ge\jl_u-\delta\ \text{ off }A' .
\end{aligned}
\end{equation}
Let $u,u'$ be as in Lemma~\ref{pla:lem:grid} for $A$ and $A'$.

\emph{The pair is far from the sides.} We claim: if $q_{s-1}(\mathcal S)<\frac12$, which forces $s\ge2$ as $q_0=1$, then the distance of $u$ to the four sides of the rectangle tends to $\infty$ as $\min(n,k)\to\infty$. Otherwise there is a sequence of pairs $(n,k)$ with $\min(n,k)\to\infty$ along which $u$ is within a constant distance of one fixed side. We show that then, along a subsequence, each of the four sides is reached by $Q_u$ or by $Q_{u'}$ with
probability tending to $0$.

Let the fixed side be the left one. By Lemma~\ref{pla:lem:half}(b) for $\{x\ge0\}$ and by periodicity, there being finitely many positions modulo vertical shifts by $N$, the probability that $\mathcal S\cap(Q_u\cup Q_{u'})$ has a point joined in $\mathcal S\cap R$ to the distance $\varrho$ or more tends to $0$ as $\varrho\to\infty$, uniformly in the sequence. The right side is far away, so $\jr_u,\jr_{u'}\to0$, and for the one of $u,u'$ that is not in $A'$ also $\jl\le\jr+\delta\to0$. Along a subsequence
the top side is far away or the bottom side is. If the top side is, then $\jt_u,\jt_{u'}\to0$, and for the one not in $A$ also $\jb\le\jt+\delta\to0$. If the bottom side is, then $\jb_u,\jb_{u'}\to0$, and for the one in $A$ also $\jt\le\jb+\delta\to0$.

The other sides are treated in the same way, directly and not by a reflection, since a reflection in one axis would turn the difference $(1,1)$ in \eqref{pla:eq:steps} into $(1,-1)$. Near the right side the half-plane $\{x\le-1\}$, shifted, gives $\jl_u,\jl_{u'}\to0$, and $\jr\le\jl+\delta\to0$ for the one in $A'$; top and bottom are as before. Near the bottom side the half-plane $\{y\ge0\}$ gives $\jt_u,\jt_{u'}\to0$, and
$\jb\le\jt+\delta\to0$ for the one not in $A$. Near the top side the half-plane $\{y\le-1\}$, shifted, gives $\jb_u,\jb_{u'}\to0$, and $\jt\le\jb+\delta\to0$ for the one in $A$. In the last two cases the right or the left side is far away along a subsequence; then $\jr_u,\jr_{u'}\to0$ and $\jl\to0$ for the one not in $A'$, or $\jl_u,\jl_{u'}\to0$ and $\jr\to0$ for the one in $A'$.

So, along the subsequence, the probability that $\mathcal S\cap Q_u\cap Q_{u'}$ has a point joined to some side tends to $0$. But for each of the six differences in \eqref{pla:eq:steps} the set $Q_u\cap Q_{u'}$ contains a shift of $[0,(s-1)N)^2$ by an element of $N\Z^2$. So it meets $\mathcal S$ with probability at least $1-q_{s-1}(\mathcal S)>\frac12$, and then it is joined to a side. This contradiction proves the claim.

\emph{Opposite sides are nearly equally likely.} Let $\alpha$ be the probability that the points of $\mathcal S$ in $Q_u\cup Q_{u'}\cup(Q_u+(0,N))$ are not all contained in one component of $\mathcal S\cap R$. By the claim $\alpha\to0$ as $\min(n,k)\to\infty$, because $\mathcal S$ is connected: there are finitely many relative positions, and by periodicity the points are joined within a bounded distance with probability close to $1$. If $Q_u$ is joined to a side, $\mathcal S$ meets $Q_{u'}$, and the
event of $\alpha$ does not occur, then $Q_{u'}$ is joined to that side. So with $\eta=\varepsilon^4+\alpha$ each of $\jb$, $\jt$, $\jl$, $\jr$ differs by at most $\eta$ between $u$ and $u'$. One of $u,u'$ is in $A$, where $\jb\ge\jt-\delta$, and the other one is not, and there $\jt\ge\jb-\delta$. The same holds for $A'$. Hence
\[
|\jb_u-\jt_u|\le\delta+2\eta,\qquad|\jl_u-\jr_u|\le\delta+2\eta .
\]

\emph{Conclusion.} One of the four probabilities at $u$ is at least $1-\varepsilon$. If it is $\jl_u$ or $\jr_u$, both are at least $1-\varepsilon-\delta-2\eta$. Outside the event of $\alpha$ the two connections belong to one component, so $\ch(n,k)\ge1-2(\varepsilon+\delta+2\eta)-\alpha$.

If it is $\jb_u$ or $\jt_u$, both are at least $1-\varepsilon-\delta-2\eta$. With probability $\jb_u$ the square $Q_u$ is joined to the bottom side in $\mathcal S\cap R$. By periodicity, with probability $\jt_u$ the square $Q_u+(0,N)$ is joined in $\mathcal S\cap(R+(0,N))$ to the top row of $R+(0,N)$, which is the top row of $R_{n,k+1}$. Outside the event of $\alpha$ these two connections belong to one component of $\mathcal S\cap R_{n,k+1}$. So
$\cv(n,k+1)\ge1-2(\varepsilon+\delta+2\eta)-\alpha$.

In both cases, since $\delta,\alpha\to0$ and $\eta\to\varepsilon^4$,
\[
\liminf_{\min(n,k)\to\infty}\max\{\ch(n,k),\cv(n,k+1)\}\ge1-2\varepsilon-4\varepsilon^4
\]
for every large $s$. As $s\to\infty$, $\varepsilon\to0$ by Lemma~\ref{pla:lem:half}(a).
\steps{AV V.4}
\end{proof}

\subsection{From the square lattice to block states}\label{pla:ssec:cells}

The last step carries Theorem~\ref{pla:thm:nopair} over to the graph $\widehat G$. The holes of the sets are filled as in Section~\ref{pla:ssec:coex}. The sets live on $\widehat G$ rather than on $\Z^2$, and this is
repaired by replacing every vertex of $\widehat G$ by a cell of lattice points.

\begin{lemma}[Cells]\label{pla:lem:cells}
There are an integer $N\ge1$ and a partition of $\Z^2$ into finite, connected, non-empty sets $W_u$, $u\in V(\widehat G)$, such that $W_{u+v}=W_u+Nv$ for $v\in\Lambda_G=\Z^2$, and such that $W_u$ and $W_{u'}$ contain neighbouring sites whenever $u$ and $u'$ are adjacent in $\widehat G$.
\steps{AV V.6}
\end{lemma}

To see this, draw $\widehat G$ in the plane without crossings and periodically, and lay a very fine square grid over the drawing. The cell of $u$ contains the grid points in a small disc about $u$. Along each edge of $\widehat G$ runs a grid path from the disc of one end to the disc of the other; its first point goes to the end where the path starts, and all its other points go to the other end. The grid points left over are attached to the nearest cells. The details are in Appendix~\ref{pla:app:cells}. Figure~\ref{fig:pla-cells} shows two adjacent vertices $u,u'$ of $\widehat G$, the arc between them and a lattice path that follows it.
\begin{figure}[htbp]\centering\includegraphics{fig_pla-cells.pdf}
\caption{Two adjacent vertices $u,u'$ of $\widehat G$, the arc $c$ between them and a lattice path that follows $c$. The cell of a
vertex contains the lattice points in a disc about it. The sites of the path strictly between $t$ (its last site in the disc of $u$
before $t'$) and $t'$ (its first site in the disc of $u'$) are given to $u'$, except for the first one, which is given to $u$. Blue
discs: cell of $u$; red squares: cell of $u'$; grey dots: sites not yet labelled, which are attached to nearby cells afterwards.
Schematic: in the proof the discs contain many more sites relative to the distance to other arcs.}
\label{fig:pla-cells}\end{figure}

\begin{proof}[Second proof of Proposition~\ref{prop:nopair}]
Suppose that there are such maps $A$, $A'$, and let $\widehat A(z)$ and $K(z)$ be the sets obtained in the first proof by filling the holes. They are complementary, connected in $\widehat G$ and infinite, they are measurable and covariant, and $\widehat A(z)\subset\widehat A(z')$ for $z\le z'$ in $\mathcal Z_0$.

\emph{Transfer to $\Z^2$.} With the cells $W_u$ of Lemma~\ref{pla:lem:cells} let
\[
\mathcal S(z)=\bigcup_{u\in\widehat A(z)}W_u,\qquad\text{so that}\qquad\Z^2\setminus\mathcal S(z)=\bigcup_{u\in K(z)}W_u .
\]
Both sets are infinite, since the cells are disjoint and non-empty. Both are connected in $\Z^2$, since every cell is connected and the cells of adjacent $u,u'$ contain neighbouring sites. This is coexistence. Since $\widehat A$ is covariant and $\PP$ is invariant, the law of $\mathcal S$ is invariant under $N\Z^2$; this is periodicity. If an event $\mathcal A$ is increasing in $\mathcal S$, then
$\{z\in\mathcal Z_0:\mathcal S(z)\in\mathcal A\}$ is increasing on $\mathcal Z_0$, because $\widehat A(z)\subset\widehat A(z')$ for $z\le z'$ in $\mathcal Z_0$; so association follows from Lemma~\ref{pla:lem:fkg}(b). This contradicts Theorem~\ref{pla:thm:nopair}.
\steps{AV V.7}
\end{proof}

\subsection{Cells: proof of Lemma~\ref{pla:lem:cells}}\label{pla:app:cells}

The cells are read off from a drawing of $\widehat G$ on a fine grid: a disc of grid points for every vertex and a grid path for every edge, most of which is given to one of its two ends. What has to be checked is that the grid paths of different edges do not come near each other.

\begin{proof}
We use the drawing of $\widehat G$ of Lemma~\ref{blk:lem:graph}(b), in the plane, without crossings and invariant under $\Lambda_G=\Z^2$, in which the edges of $\widehat G$ are simple arcs, any two of which meet only at common ends. By compactness and finiteness modulo $\Lambda_G$ there is $\rho>0$ such that the closed discs $D(u,\rho)$ about the vertices $u$ of $\widehat G$ are disjoint, with distances at least $\rho$, and such that each arc has distance at least $\rho$ from the discs $D(u,\rho)$ of all $u$ that are not its ends. The
parts of the arcs outside the open discs of radius $\rho/2$ about all vertices are compact and pairwise disjoint, and modulo $\Lambda_G$ only finitely many pairs of them have distance at most $1$. So there is $\delta\in(0,1)$ such that these parts of different arcs have distance at least $\delta$. Choose $N$ with $10/N<\min(\rho/2,\delta)$, and let the site $x\in\Z^2$ stand for the point $x/N$ of the plane.

\emph{Grid paths.} Let $c$ be an arc from $u$ to $u'$. The closed squares of side $1/N$ with corners in $\Z^2/N$ that meet $c$ have a connected union, as $c$ is connected, so any two of them are linked by a chain of such squares in which consecutive ones have a common corner. The corners of all these squares therefore form a connected set of sites, within distance $2/N$ of $c$. It contains a site within $2/N$ of $u$ and one within $2/N$ of $u'$. Choose a simple lattice path in it from the first to the second. Let $t'$ be its first site in
$D(u',\rho)$, let $t$ be its last site before $t'$ in $D(u,\rho)$, and let $\pi_c$ be the set of the sites strictly between $t$ and $t'$. It is not empty, since the two discs have distance at least $\rho>1/N$. Its sites are outside $D(u,\rho)$ and $D(u',\rho)$ by choice, and outside all other discs $D(u'',\rho)$, because they are within $2/N$ of $c$. Each of them is within $2/N$ of a point of $c$ whose distance from $u$ and from $u'$ is at least $\rho-2/N>\rho/2$; this point is also far from the other
vertices, so it belongs to the part of $c$ outside the small discs. So for different arcs the sets $\pi_c$ have distance at least $\delta-4/N>0$; in particular they are disjoint.

\emph{Labels.} Give the label $u$ to the sites in $D(u,\rho)$. For an arc $c$ from $u$ to $u'$ give the label $u$ to the first site of $\pi_c$, the one next to $t$, and the label $u'$ to the others. Make these choices for one arc in every $\Lambda_G$-orbit and carry them over by the shifts $Nv$. No site gets two labels. The set labelled $u$ is connected. First, the sites in a disc of radius $\rho N\ge5$, in lattice units, are connected: from a site that differs from the centre by more than $\frac12$ in some coordinate, one step in this
coordinate reduces the distance to the centre, and the at most four sites that remain at the end form the corners of a unit square, a side, or a point. Secondly, the attached pieces of the $\pi_c$ are connected and contain a neighbour of the disc: the first site is next to $t$, and the others, if there are any, form the end part of $\pi_c$, next to $t'$. The labels $u$ and $u'$ occur at neighbouring sites, namely at the first site of $\pi_c$ and at its successor in $\pi_c$ or, if there is none, at $t'$.

\emph{The remaining sites.} Label the remaining sites in the order of their lattice distance to the labelled set, each with the label of a neighbour that is nearer to that set; make the choice for one site in every orbit of $N\Z^2$, which acts freely on the sites, and carry it over by shifts. By periodicity these distances are bounded. So every label is used for finitely many sites, and the labelled sets stay connected. Let $W_u$ be the set of the sites with the label $u$.
\steps{AV V.6}
\end{proof}
\space%
\end{document}